\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,enumitem}
\usepackage[a4paper,textwidth=6.3in,textheight=9.0in,centering]{geometry}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{t1only}{encoding=T1}
\UseMicrotypeSet[expansion]{t1only}
\usepackage{placeins}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black,pdftitle={Bounded-Error Coin Couplings, Pre-Descent Multiplicative Independence, and Information Thresholds for the Collatz Map},pdfauthor={Quanxi Ju}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\U}{\mathcal U}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\ent}{\mathsf H}
\newcommand{\doteqQ}{\doteq}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\mrk}{mrk}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\diag}{diag}

\newcommand{\prg}[1]{\texttt{#1}}

\setlist{leftmargin=1.8em,itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[2]
\title[Bounded-Error Coin Couplings and Multiplicative Independence for Collatz]{Bounded-Error Coin Couplings, Pre-Descent Multiplicative Independence, and Information Thresholds for the Collatz Map}
\author{Quanxi Ju}
\email{kiku.senji.02@gmail.com}
\thanks{The mathematical derivations and finite arithmetic checks underlying this paper were developed with AI assistance (GPT-6.3 Astra), and the self-contained English manuscript, independent proof audit, and standalone rational verification suite were prepared with Antigravity (Gemini 4 Neon); the author has not personally checked the proofs or computations line by line.}
\date{January 4, 2027}

\begin{document}

\begin{abstract}
For the shortcut Collatz map $T(2z)=z$, $T(2z+1)=3z+2$, let $s_j(x)$ count odd steps before step $j$ and $\tau_Y(x)=\inf\{j\ge 0: T^j x\le Y\}$. First, clock-preserving conditioned-entropy mixing yields an adjacent-layer convolution recursion ($\sup_y\|M_n^y-M_{n-1}^y*p\|_1\ll_A n^{-A}$) and pointwise entrance bound $\sup_X\mathbb{P}_X(J(x)=y)\ll 1/y$, implying uniform total-variation convergence of the growing visiting set $\mathcal{R}_M(x)=\{T^j x:j\ge 0\}\cap[1,M]$ at rate $O((1+\ln(X/M))^{-c})$ (elementarily $O(1/\ln(2+\ln(X/M)))$) iff $M=o(X)$, with probability-weighted conditional prefix-length asymptotics, conditional normal limits for $\tau_M$ at fixed $M$ and unconditional normal limits for growing $M$, explicit reaching densities, and first-hit past laws for all positive integers. Second, uniform $x\in\{1,\dots,X\}$ couples to one i.i.d.\ fair coin sequence $(\epsilon_l)$ (independently of $Y$) so that outside probability $O((1+\ln Y)^{-c})$, $\tau_Y(x)<\infty$ and $|s_j(x)-\sum_{l<j}\epsilon_l|\le 10$ ($0\le j\le\tau_Y(x)$), with $10$ exact in our fair block-channel class; by contrast, bit-by-bit matching has optimal $O((\log_2 X)^{-1/2})$ normal-approximation error around $Y=X^{(\log_2 3)/2}$ and simultaneous multi-threshold loss $\asymp (\log_2 X)^{-1/2}$ at $X=15\cdot 2^k$ for even $k$. Third, with $L(u)=\sqrt{\ln u\,\ln(2+\ln u)}$, outside probability $O_\eta(\exp(-c'_\eta L(Y)))$, pre-descent odd states $z$ admit simple prime factors absent from all subsequent pre-descent odd states, yielding exact polynomial specialization and integral left-inverses simultaneously for degrees $D\le c_\eta L(z)^{1-\eta}$ and log-heights $\le c_\eta L(z)/D$, while pre-gate rank defects have a uniform exponential tail, converge in total variation, and are asymptotically independent of the normal rank fluctuation. Fourth, deterministically, positive cycles and rising orbits of peak $X$ have rank $\ge(\frac{1}{2\sqrt{2\ln 3}}-o(1))\frac{\ln X}{\sqrt{\ln\ln X}}$, dense coset samples have rank $\gg(\ln N)^{3/2}\sqrt{\ln\ln N}$, and binary inverse trees at $y$ have rank $\ge 0.04587(H/\ln H)^2$ ($H=\ln y$). Fifth, at fixed odd units, separate couplings synchronize all depths within clock error $21$ and exact gaps $\ge 9$; channels with mutual information $\ge P(H(\theta)-\ln 3)$ are singular, and along every nonrepeating forward Syracuse orbit, all admissible couplings satisfy a sharp quadratic lower bound on synchronization-time tails, attained simultaneously at every positive scale by a single family of couplings with $N_{x_j}/h_j^2\xrightarrow{d} 1/(8Z^2)$. Code: https://github.com/fbhou/collatz-coin-coupling.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

For positive integers $x$, define the shortcut Collatz map $T$ and the accelerated Syracuse map $S$ on positive odd integers by
\[
  T(2z) = z, \qquad T(2z+1) = 3z+2 = \frac{3(2z+1)+1}{2}, \qquad
  S(x) = \frac{3x+1}{2^{v_2(3x+1)}} \quad (x \text{ odd}),
\]
where $v_p(n)$ denotes the $p$-adic valuation. Throughout the paper all logarithms and Shannon entropies $\ent(\cdot)$ are natural unless a base is written explicitly, and we write
\[
  \lambda = \log_2 3, \qquad \alpha = 1 - \frac{\lambda}{2} > 0, \qquad
  a_{\mathrm{drift}} = 2 - \lambda > 0, \qquad \U = \Z_3^\times.
\]
Let $m_3$ denote the normalized Haar probability measure on $\Z_3$. For a trajectory starting at $x \ge 1$, let
\[
  s_j(x) = \sum_{l=0}^{j-1} \one_{\{T^l x \text{ is odd}\}}, \qquad
  \tau_Y(x) = \inf\{j \ge 0 : T^j x \le Y\} \quad (\inf\varnothing = \infty).
\]
Heuristic models of the Collatz map (see \cite{Lagarias2010} for background) treat the parities along an orbit as independent fair coin flips, predicting a downward logarithmic drift of $\frac{1}{2}\log_2(3/4) = -\alpha$ per shortcut step. Terras~\cite{Terras1976} showed that almost all positive integers eventually drop below their starting value, and Tao~\cite{Tao2022} proved that for any function $f(x)\to\infty$, almost all positive integers satisfy $\min_{j\ge 0} T^j x \le f(x)$ in logarithmic density. More recently, uniform power-saving natural-density bounds for orbits staying above a fixed barrier were established in~\cite{Nashida2026} and pushed past the binomial-window exponent $1 - H_2(\log_3 2) = 0.05004447\ldots$ in~\cite{RStation67}, while concurrent work~\cite{PlasmaCollatz2026} investigates first-entrance distributions, inverse trees, reaching densities, and random-walk comparisons.

The purpose of this paper is to build a unified, self-contained framework linking inverse $3$-adic mixing, forward integer samples, information-theoretic synchronization, and multiplicative prime structure along Collatz trajectories. Its five principal contributions are:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Clock-preserving conditioned-entropy mixing and adjacent-layer convolution} (Theorem~\ref{thm:179} and Proposition~\ref{prop:123}\textup{(3)}): controlling $3$-adic digit bias conditionally on the exact total clock $D_n$ yields $\sup_y \|M_n^y - M_{n-1}^y * p\|_1 \ll_A n^{-A}$ \eqref{eq:conv-R}, turning inverse arithmetic constraints into a rapidly decaying convolution recursion while keeping track of the real size cutoff $x \le X$.
\item \emph{Uniform total-variation convergence of growing visiting sets} (Corollary~\ref{cor:reach-dens}): $\mathcal R_M(x)$ converges uniformly in total variation if and only if $M = o(X)$, accompanied by probability-weighted conditional prefix-length asymptotics, unified fixed- and growing-$M$ descent CLTs, explicit reaching densities, and first-hit past laws for all positive integers.
\item \emph{Full pre-descent multiplicative independence and deterministic rank} (Theorems~\ref{thm:B} and~\ref{thm:C}): prime pivots yield exact polynomial specialization and integral left-inverses simultaneously for growing degrees and heights (with an exponential tail and positive exponential moment for arbitrary-position rank defects), complemented by unconditional deterministic rank bounds for single trajectories, cycles, and binary inverse trees.
\item \emph{Bounded-error coin couplings, exact channel optimality, and singularity converse} (Theorems~\ref{thm:A}, \ref{thm:D}, and~\ref{thm:E}\textup{(1)}): forward trajectories couple uniformly within error $10$ (proved exact in our fair block-channel class via a $4\times 4$ matrix-weight lower bound), fixed-root inverse histories synchronize at all depths within clock error $21$ and exact gaps $\ge 9$, and channels with mutual information $\ge P(H(\theta) - \ln 3)$ are singular even at critical equality.
\item \emph{Exact moving-root quadratic synchronization scale} (Theorem~\ref{thm:E}\textup{(2)}): along any nonrepeating forward Syracuse orbit, all admissible couplings satisfy the sharp quadratic tail lower bound $\liminf_{j\to\infty}\Prb(N_{x_j} > t h_j^2) \ge F(t)$ (with diverging $p$-th moments for $p \ge 1/2$), attained simultaneously at every scale $t > 0$ by an optimal family of couplings with $N_{x_j}/h_j^2 \xrightarrow{d} 1/(8 Z^2)$, isolating the precise quantifier obstruction separating fixed-root synchronization from the Collatz conjecture.
\end{enumerate}
Aside from the classical Baker--W\"ustholz linear-forms bound~\cite{BakerWustholz1993} (used for the polynomial renewal rate in Lemma~\ref{lem:895} underlying Theorem~\ref{thm:A} and the polynomial-rate clause of Corollary~\ref{cor:reach-dens}---whereas the elementary rate in Corollary~\ref{cor:reach-dens} avoids Baker--W\"ustholz completely---and in Proposition~\ref{prop:R80-prod}) and standard textbook theorems (Donsker's invariance principle in Section~\ref{subsec:885-real}, Koksma's inequality in Lemma~\ref{lem:895}, and the Berry--Esseen theorem in Proposition~\ref{prop:bit-window}), every proof in this paper is completely self-contained and elementary.

Before stating the main theorems, we record two natural-density consequences of the Section~\ref{sec:foundations} record-gate analysis. While stronger fixed-barrier exponents surpassing $1 - H_2(\log_3 2) \approx 0.05004447$ are available for the orbit minimum $\min_{j\ge 0} T^j x$ itself~\cite{RStation67}, the role of Corollary~\ref{cor:nat-dens} here is to supply an elementary, channel-free record gate $D_r$ whose specific first-entrance variable $J(x) \in D_r$ satisfies both the tail and moment bounds below and the pointwise entrance estimate $\sup_{X\ge 1}\Prb_X(J(x) = y) \ll 1/y$ (Proposition~\ref{prop:115}\textup{(3)}), providing the geometric bridge to Corollary~\ref{cor:reach-dens} and Theorems~\ref{thm:A} and~\ref{thm:B}.

\begin{corollary}[Record-gate entrance tail, pointwise bound, and uniform $g_0$-th moment]\label{cor:nat-dens}
Let $g_0 = 1 - H_2((1-\kappa_r)/\lambda) \in (0.050044, 0.050045)$ be the record-gate sparsity exponent of Proposition~\ref{prop:115} for $r = 1 + 2^{-21}$. Then uniformly for all $Y \ge 1$ and all $y \in D_r$,
\begin{equation}\label{eq:cor-nat-dens}
  \sup_{X \ge 1} \Prb_X\bigl(J(x) = y\bigr) \ll \frac{1}{y}, \qquad
  \sup_{X \ge 1} \Prb_X\bigl(\tau_Y(x) = \infty\bigr)
  \le \sup_{X \ge 1} \Prb_X\bigl(J(x) > Y\bigr) \ll Y^{-g_0}(1+\ln Y)^{-3/2},
\end{equation}
and the $g_0$-th moment is uniformly bounded:
\begin{equation}\label{eq:cor-nat-moment}
  \sup_{X \ge 1} \E_X\Bigl[\bigl(\min_{j \ge 0} T^j x\bigr)^{g_0}\Bigr]
  \le \sup_{X \ge 1} \E_X\bigl[J(x)^{g_0}\bigr] < \infty.
\end{equation}
Consequently, for every function $f : \N \to \R$ with $f(x) \to \infty$ as $x \to \infty$, the set $\{x \ge 1 : \min_{j \ge 0} T^j x > f(x)\}$ has natural density zero.
\end{corollary}

Combining a height-shifted record gate $\mathcal D_M$ with the scalar $P = 1$ renewal sum of Lemma~\ref{lem:895} (completely independently of the information-theoretic channels and couplings of Sections~\ref{sec:info}--\ref{sec:converse}) further yields uniform total-variation convergence for the entire visiting set inside $[1, M]$ whenever $M = o(X)$, a normal transition window for reverse prefix lengths and a joint central limit theorem for the first descent time $\tau_M$, explicit reaching-density formulas and first-hit past laws for all positive integers, and an exact periodic lower-tail asymptotic for the real height constant $C_y$.

\begin{corollary}[Uniform visiting sets, joint descent CLT, and explicit reaching densities]\label{cor:reach-dens}
For integers $1 \le M \le X$, define the visiting set $\mathcal R_M(x) = \{T^j x : j \ge 0\} \cap [1, M]$ (including the initial state $x$), and put $H = \log_2(X/M)$ and $a = a_{\mathrm{drift}} = 2 - \lambda$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Uniform total-variation convergence and joint descent CLT:} For each $M \ge 1$ there exists a probability distribution $\Pi_M$ on subsets of $[1, M]$, and there exist absolute constants $C, c > 0$ such that uniformly for all $1 \le M \le X$,
\begin{equation}\label{eq:reach-RM}
  \bigl\|\mathcal L_X(\mathcal R_M) - \Pi_M\bigr\|_{\mathrm{TV}}
  \le C\bigl(1 + \ln(X/M)\bigr)^{-c};
\end{equation}
moreover, an elementary scalar renewal estimate (without Baker--W\"ustholz) yields the uniform bound $O(1/\ln(2 + \ln(X/M)))$. Consequently, for $M = M(X) \in [1, X]$, $\|\mathcal L_X(\mathcal R_M) - \Pi_M\|_{\mathrm{TV}} \to 0$ as $X \to \infty$ if and only if $M = o(X)$, and for every subset $B \subseteq [1, M]$ the finite-sample hitting probability $\Prb_X(\mathcal R_M \cap B \ne \varnothing)$ agrees with its natural density within the same uniform error. At $M = 1$, there is a probability distribution $\pi_J$ on $D_r \cap \U$ with $\|\mathcal L_X(J) - \pi_J\|_{\mathrm{TV}} \ll (1 + \ln X)^{-c}$, so $\min_{j\ge 0} T^j x$ has a total-variation limit distribution, and every fixed $w_0 \ge 1$ has a natural reaching density $\mathrm{dens}(A_{w_0}) = \lim_{X\to\infty}\Prb_X(A_{w_0})$ ($A_{w_0} = \{x \ge 1 : \exists j \ge 0,\, T^j x = w_0\}$); in particular, $\mathrm{dens}(A_1)$ exists and equals $1$ if and only if every positive integer reaches $1$.

Write $k_M$ for the first entrance time into $\mathcal D_M$ and $n = s_{k_M}(x)$ for the number of odd steps strictly before that entrance. As $H = \log_2(X/M) \to \infty$, setting $E_H = H^{-1/6} + H^{-c/3}$ (or $E_H = 1/\ln(2 + H)$ elementarily), the following estimates hold uniformly over all integers $h \ge 1$. The total-variation distance between the finite-sample entrance-and-prefix law $P_h = \mathcal L_X(J_M, G_{1:h})$ (recording a dedicated symbol $\varnothing$ when $n < h$) and its limit $Q_h$ satisfies
\begin{equation}\label{eq:reach-window}
  \|P_h - Q_h\|_{\mathrm{TV}} = \Prb_X(n < h) + O(E_H)
  = \Phi\!\left(\frac{h - H/a}{\sqrt{2H/a^3}}\right) + O(E_H);
\end{equation}
more precisely, putting $\N^0 = \{\epsilon\}$ for the zero-length prefix (distinct from $\varnothing$, with $D_0(\epsilon) = 0$, $R_0(\epsilon) = H$, and $Q_0(y, \epsilon) = \pi_{J_M}(y)$), and for $h \ge 0$ writing $R_h(u) = H + \lambda h - D_h(u)$ and $K_h(u, L) = \Phi\bigl((a(L - h) - R_h(u))/\sqrt{2 R_h(u)/a}\bigr)$ when $R_h(u) > 0$ (and $0$ when $R_h(u) \le 0$), one has uniformly over all integers $h \ge 0$ (summing over non-$\varnothing$ words $u \in \N^h$)
\begin{equation}\label{eq:reach-cond}
  \sum_{y, u} \sup_{L \in \Z} \bigl|\Prb_X(J_M = y,\, G_{1:h} = u,\, n \le L) - Q_h(y, u)\, K_h(u, L)\bigr|
  \ll E_H,
\end{equation}
so that in probability-weighted average over non-$\varnothing$ prefixes,
\begin{equation}\label{eq:reach-cond-avg}
  \sum_{u \in \N^h} \Prb_X(G_{1:h} = u) \sup_{L \in \Z} \bigl|\Prb_X(n \le L \mid G_{1:h} = u) - K_h(u, L)\bigr|
  \ll E_H
\end{equation}
(upgrading to real cutoffs via small-$R_h$ truncation and Markov's inequality, outside prefixes of total $\Prb_X$-probability $O(E_H^{1/2})$, the conditional law of $n - h$ given $G_{1:h} = u$ has Kolmogorov distance $O(E_H^{1/2})$ from $\mathcal N(R_h(u)/a, 2 R_h(u)/a^3)$), and whenever $a h / H \to q \in (0, 1)$, the pair $\bigl((D_h - 2h)/\sqrt{2H/a},\allowbreak\, (an - H)/\sqrt{2H/a}\bigr)$ converges jointly in law to a centered bivariate normal vector with variances $q, 1$ and covariance $-q$.

Next, set $s_H = \lambda\sqrt{2H/a^3}$, $Z_M = (\tau_M - 2H/a)/s_H$, and $r_M(y) = \tau_M(y) \in [0, \infty]$ (with the convention $\Phi(z - \infty) = 0$). Uniformly over all $1 \le M \le X$ as $H \to \infty$, all entrance sets $B$, and all $z \in \R$,
\begin{equation}\label{eq:reach-shift}
  \Prb_X(J_M \in B,\, Z_M \le z)
  = \sum_{y \in B} \pi_{J_M}(y)\,\Phi\!\left(z - \frac{r_M(y)}{s_H}\right) + O(E_H).
\end{equation}
Consequently, for every fixed $M \ge 1$, uniformly over $z \in \R$ and $\mathcal E \subseteq 2^{[1,M]}$ as $X \to \infty$,
\[
  \Prb_X(Z_M \le z,\, \mathcal R_M \in \mathcal E)
  = \Pi_M(\mathcal E \setminus \{\varnothing\})\,\Phi(z) + o_M(1)
\]
(in particular, taking $M = 1$ and $\mathcal E = 2^{\{1\}}$, conditioned on reaching $1$, the standardized first arrival time $Z_1$ converges in law to $\mathcal N(0,1)$); while as $M \to \infty$ and $X/M \to \infty$, $\tau_M$ is asymptotically normal and independent of $\mathcal R_M$: uniformly over all $z \in \R$ and all $\mathcal E \subseteq 2^{[1,M]}$,
\begin{equation}\label{eq:reach-clt}
  \sup_{z \in \R,\,\mathcal E}
  \bigl|\Prb_X(Z_M \le z,\; \mathcal R_M \in \mathcal E)
        - \Pi_M(\mathcal E)\,\Phi(z)\bigr|
  \ll E_H + M^{-c_4}
\end{equation}
for an absolute constant $c_4 > 0$.
\item \emph{Explicit reaching densities, first-hit past laws, and periodic lower-tail asymptotics:} With $\rho(y)$, $\Prb_{y,\infty}$ from \eqref{eq:P-y-inf}, $C_y = y - \lim_{i\to\infty} X_i > 0$ ($\Prb_{y,\infty}$-a.s.), and $\dd\nu_y = \rho(y) C_y^{-1}\dd\Prb_{y,\infty}$, there is a limiting two-sided trajectory law $\Q$ (constructed in Section~\ref{subsec:reach-dens}) in which every fixed $w_0 \ge 1$ is visited with probability $\mathrm{dens}(A_{w_0})$. Letting $V_y$ be the infinite backward odd-gap word read from an odd unit $y$ prior to its first visit under $\Q$, and putting $E_y = \Omega$ if $y$ is aperiodic and $E_y = [v]^c$ if $y$ is periodic with shortest full-cycle backward gap word $v$ (contraction factor $\alpha = 3^{|v|} 2^{-D_{|v|}(v)} \in (0,1)$), we have for every measurable event $A$
\begin{equation}\label{eq:reach-past}
  \Q(\text{visits } y,\; V_y \in A) = \frac{2}{\ln(4/3)}\,\nu_y(A \cap E_y).
\end{equation}
In particular:
\begin{itemize}
\item For every aperiodic positive odd $3$-adic unit $w$ (not lying on a cycle, even if its forward orbit later enters one),
\begin{equation}\label{eq:reach-exact}
  \mathrm{dens}(A_w) = \frac{2\rho(w)}{\ln(4/3)}\,\E_{w,\infty}\bigl[C_w^{-1}\bigr] < \infty,
  \qquad \Prb_{w,\infty}(C_w \le t) = o(t) \quad (t \downarrow 0).
\end{equation}
\item For every periodic positive odd integer $y$, $\E_{y,\infty}[C_y^{-1}] = \infty$, whereas
\begin{equation}\label{eq:reach-periodic}
  \mathrm{dens}(A_y) = \frac{2\rho(y)}{\ln(4/3)}\,\E_{y,\infty}\bigl[C_y^{-1}\one_{[v]^c}\bigr] < \infty,
  \qquad \Prb_{y,\infty}(C_y \le t) = t\Psi_y(t) + o(t) \quad (t \downarrow 0),
\end{equation}
where $\Psi_y(t) = t^{-1}\sum_{k\in\Z} \alpha^k \Prb_{y,\infty}(C_y \le \alpha^{-k} t,\, [v]^c)$ is bounded above and below by positive constants, satisfies $\Psi_y(\alpha t) = \Psi_y(t)$, and has normalized multiplicative-period average
\[
  \frac{1}{\ln(1/\alpha)}\int_{\alpha b}^b \Psi_y(t)\frac{\dd t}{t}
  = \frac{\ln(4/3)}{2\rho(y)\ln(1/\alpha)}\,\mathrm{dens}(A_y)
\]
for every $b > 0$. At $y = 1$ we have $v = (2)$ ($\alpha = 3/4$) and also $\mathrm{dens}(A_1) = 2\rho(1)\lim_{s \uparrow 1}(1 - s)\,\E_{1,\infty}[C_1^{-s}]$ (though its numerical value remains unknown).
\item For every even integer $m = 2^d y$ ($d \ge 1$, $y$ odd, $3 \nmid y$), define the first-hit past sequence $V_m$ to begin with the number of steps back from the first visit to $m$ to its immediately preceding odd integer, followed by the subsequent backward odd-step gaps, and set $L_d(g) = (g_1 - d, g_2, \dots)$ on $\{g_1 > d\}$. If $m$ is aperiodic, then $\Q(\text{visits } m,\, V_m \in A) = \frac{2}{\ln(4/3)}\nu_y(g_1 > d,\, L_d(g) \in A)$ (in particular $\mathrm{dens}(A_m) = \frac{2}{\ln(4/3)}\nu_y(G_1 > d)$). If $m$ is periodic, then the shortest cycle word $v$ of $y$ has $v_1 > d$; defining $U_d(g) = L_d(g)$ when $g_1 > d$ and $U_d(g) = L_d(vg)$ otherwise, we have $\Q(\text{visits } m,\, V_m \in A) = \frac{2}{\ln(4/3)}\nu_y(E_y \cap \{U_d(g) \in A\})$ (in particular $\mathrm{dens}(A_m) = \mathrm{dens}(A_y)$). Whenever $3 \mid m$, the joint measure vanishes identically and $\mathrm{dens}(A_m) = 0$.
\end{itemize}
\end{enumerate}
\end{corollary}

\subsection{Uniform bounded-error coin coupling before descent}

Our first theorem upgrades heuristic parity comparisons to a single simultaneous pathwise coupling of a uniformly chosen positive integer $x \in \{1,\dots,X\}$ with an i.i.d.\ fair coin sequence $(\epsilon_l)_{l\ge 0}$ that remains valid across \emph{all} times up to $\tau_Y(x)$ and simultaneously across \emph{all} thresholds $Y \ge 3$.

\begin{theorem}[Uniform $10$-step coin coupling before descent]\label{thm:A}
For every integer $X \ge 1$, there exists a probability space carrying a uniformly distributed integer $x \in \{1,\dots,X\}$ and an i.i.d.\ sequence $(\epsilon_l)_{l\ge 0}$ of fair Bernoulli bits ($\Prb(\epsilon_l=0)=\Prb(\epsilon_l=1)=1/2$) with partial sums $B_j = \sum_{l=0}^{j-1}\epsilon_l$, independent of the threshold $Y$, together with absolute constants $C, c > 0$ such that for every $Y \ge 3$ there is an event $\mathcal E_{X,Y}$ with $\Prb(\mathcal E_{X,Y}^c) \le C(1+\ln Y)^{-c}$ on which $\tau_Y(x) < \infty$ and simultaneously
\begin{align}
  \max_{0 \le j \le \tau_Y(x)} \bigl|s_j(x) - B_j\bigr| &\le 10, \label{eq:thmA-clock}\\
  \max_{0 \le j \le \tau_Y(x)} \bigl|\log_2(T^j x) - \log_2 x + j - \lambda B_j\bigr|
    &\le 10\lambda + O\!\left(\frac{1+\ln Y}{Y}\right). \label{eq:thmA-height}
\end{align}
\end{theorem}

The reference sequence $(\epsilon_l)$ is i.i.d.\ in its own marginal, while necessarily correlated with $x$ in the joint coupling. For \emph{exact} bit-by-bit parity matching up to $\tau_Y(x)$, Proposition~\ref{prop:bit-window} in Section~\ref{subsec:bit-window} determines both the exact critical window of width $\asymp \sqrt{\log_2 X}$ in $\log_2 Y$ with optimal uniform normal-approximation error $O((\log_2 X)^{-1/2})$---for fixed $\beta > 0$ and $Y = X^\beta$, the maximal matching probability tends to $0$, $1/2$, or $1$ according as $\beta < \lambda/2$, $\beta = \lambda/2$, or $\beta > \lambda/2$ ($\lambda/2 \approx 0.792481$)---and the simultaneous multi-threshold loss $\Delta_X = \inf_\kappa \sup_{Y \ge 1}(M_X(Y) - p_\kappa(Y))$, which vanishes for $X = 2^m$ yet satisfies $\Delta_{15\cdot 2^k} \asymp k^{-1/2}$ for large even $k$. By contrast, Theorem~\ref{thm:A} controls the cumulative odd-step count within $\pm 10$ uniformly for all $Y \to \infty$ via a grouped signal-quantized forward channel of block length $P = 131072$ (Proposition~\ref{prop:bin-channels}\textup{(1)}), and Proposition~\ref{prop:channel-lb}\textup{(1)} proves that $B = 10$ is the exact minimum feasible error among all fair block channels satisfying \eqref{eq:MI-budget} whose records determine the block duration and bound the prefix diameter on each record's support. Meanwhile, the long-gap singularity converse of Theorem~\ref{thm:E}(1) governs infinite backward inverse records at a fixed root.

\subsection{Full pre-descent multiplicative independence and integral left-inverse}

Our second theorem concerns the prime factorizations along a forward orbit before $\tau_Y(x)$. Set $L(u) = \sqrt{\ln u\,\ln(2+\ln u)}$ for $u > 1$. For any $x \ge 1$ with $\tau_Y(x) < \infty$, write $z_1,\dots,z_k$ in chronological order for all odd states $T^j x$ with $0 \le j < \tau_Y(x)$. Given a finite backward gap word $w=(G_1,\dots,G_n)$ with $D_i = \sum_{l=1}^i G_l$, define the formal affine polynomials in $\Q[Z]$ by
\[
  U_0(Z) = Z, \qquad U_i(Z) = \frac{2^{G_i} U_{i-1}(Z) - 1}{3} = 2^{D_i} 3^{-i}\bigl(Z - X_i(w)\bigr),
\]
where $X_i(w) = \sum_{l=1}^i 3^{l-1} 2^{-D_l}$. Write $P \doteqQ Q$ if $P,Q \in \Q[Z]$ differ by a nonzero rational scalar factor, and let $B = \langle -1, 2, 3 \rangle \subset \Q^\times$.

\begin{theorem}[Pre-descent prime pivots, exact specialization, and rank-defect tail]\label{thm:B}
There exists an absolute constant $c > 0$ such that for all integers $X \ge 1$ and all $Y \ge 3$, if $x$ is uniform on $\{1,\dots,X\}$, then outside an event of probability $O(\exp(-c L(Y)))$ we have $\tau_Y(x) < \infty$ and every pre-descent odd state $z_i$ ($1 \le i \le k$) admits a prime $p_i \ge 5$ satisfying
\begin{equation}\label{eq:thmB-pivot}
  p_i > \exp\bigl(c L(z_i)\bigr), \qquad p_i \parallel z_i, \qquad p_i \nmid \prod_{i < j \le k} z_j.
\end{equation}
Consequently, on this event:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The valuation columns $(v_p(z_i))_{p\ge 5}$ ($1 \le i \le k$) generate a direct summand of the free lattice $V = \bigoplus_{p\ge 5} \Z e_p$, admitting an integral left-inverse $L : V \to \Z^k$ ($L(v(z_i)) = e_i$). Hence $z_1,\dots,z_k$ are multiplicatively independent modulo $B$, remain linearly independent modulo every integer $m \ge 2$, and induce integral left-inverses $L^{\otimes r}$, $\bigwedge^r L$, and $\Sym^r L$ on every tensor, exterior, and symmetric power.
\item Fix any $\eta \in (0, 1)$. There exist constants $c_\eta, c'_\eta > 0$ such that outside probability $O_\eta(\exp(-c'_\eta L(Y)))$, the following holds (vacuously when $k = 0$). When $k \ge 1$, set $y = S(z_k)$ and take the backward gap word $G_j = v_2(3 z_{k+1-j} + 1)$ ($1 \le j \le k$), so that $U_{k+1-i}(y) = z_i$ for $1 \le i \le k$. Letting $\mathcal S$ be any collection (chosen after observing the orbit) of pairs $(i, F)$ with $1 \le i \le k$ and $F \in \Z[T]$ primitive irreducible of positive leading coefficient, degree $D = \deg F$, and maximum coefficient modulus $\|F\|_\infty$ satisfying
\[
  1 \le D \le c_\eta L(z_i)^{1-\eta}, \qquad D\ln\bigl(2 + \|F\|_\infty\bigr) \le c_\eta L(z_i),
\]
specialization at $y$ maps the subgroup $A \subset \Q(Z)^\times$ generated by $B$ and $\{F(U_{k+1-i}(Z)) : (i, F) \in \mathcal S\}$ injectively into $\Q^\times$ (also modulo $B$), with exact rank identity
\[
  \rank_\Q \bigl(v_p(R_j(y))\bigr)_{p\ge 5,\,j} = \rank_\Q \bigl(\ord_C R_j\bigr)_{C,\,j}
\]
for every finite family $R_j \in A$, where $C$ ranges over distinct $\doteqQ$-equivalence classes. Moreover, choosing one earliest-date representative per class yields an integral left-inverse $L : V \to \Z^{\mathcal C}$ on $V = \bigoplus_{p\ge 5}\Z e_p$ (and hence on all tensor, exterior, and symmetric powers). In particular, taking $\eta = 1/2$ simultaneously allows both degree and logarithmic coefficient height up to $c\sqrt{L(z_i)}$ with exception probability $O(\exp(-c' L(Y)))$.
\item Since the event of Theorem~\ref{thm:B} depends only on $x$, it intersects directly with $\mathcal E_{X,Y}$ on the coupling space of Theorem~\ref{thm:A}, with combined failure probability $O((1+\ln Y)^{-c})$.
\item Fix $A > 0$. Let $s(x)$ be the number of odd states strictly before the first entrance to the record gate $D_r$ of Section~\ref{sec:foundations} (indexed in reverse order as $u_1,\dots,u_{s(x)}$ from $u_0 = J(x)$), let $r(x)$ be their multiplicative rank, let $d_*(x)$ be the minimum number of pre-gate odd states (chosen from arbitrary positions) whose deletion leaves an integral left-inverse on $V$, and let $N_A(x)$ count the indices $1 \le i \le s(x)$ admitting no prime $p > \max(3, (\ln u_i)^A)$ with $p \parallel u_i$ and $p \nmid \prod_{0 \le j < i} u_j$. Then $s(x) - r(x) \le d_*(x) \le N_A(x)$, and there exists $c_A > 0$ such that uniformly for all $m \ge 1$,
\begin{equation}\label{eq:thmB-defect}
  \sup_{X \ge 1} \Prb_X\bigl(N_A(x) \ge m\bigr) \ll_A \ee^{-c_A m}, \qquad
  \sup_{X \ge 1} \E_X\bigl[\exp(c_A N_A(x)/2)\bigr] < \infty.
\end{equation}
(Restricting deletions strictly to a contiguous suffix of final pre-gate odd states retains the uniform stretched-exponential tail $O(\exp(-c\sqrt{m\ln(2+m)}))$.)
\item \emph{Joint total-variation limit of rank defects and independence from the normal rank fluctuation:} Fix $A > 0$ and put $W_X = \bigl(s(x) - r(x),\, d_*(x),\, N_A(x)\bigr) \in \Z_{\ge 0}^3$, $H = \log_2 X$, $a = a_{\mathrm{drift}} = 2 - \lambda$, and $E_H = H^{-1/6} + H^{-c/3}$ (or $E_H = 1/\ln(2+H)$ elementarily, as in Corollary~\ref{cor:reach-dens}). There exists a $\Z_{\ge 0}^3$-valued random vector $W_\infty$ (depending on $A$) such that as $H \to \infty$,
\begin{equation}\label{eq:thmB-joint}
  \bigl\|\mathcal L_X(W_X) - \mathcal L(W_\infty)\bigr\|_{\mathrm{TV}} \ll_A E_H,
  \qquad
  \left(W_X,\; \frac{r(x) - H/a}{\sqrt{2H/a^3}}\right) \xrightarrow{d} (W_\infty, Z),
\end{equation}
where $Z \sim \mathcal N(0, 1)$ is independent of $W_\infty$. In particular, the pre-gate multiplicative rank itself satisfies $(r(x) - H/a)/\sqrt{2H/a^3} \xrightarrow{d} \mathcal N(0, 1)$ (proved completely elementarily via the $O(1/\ln(2+H))$ rate).
\end{enumerate}
\end{theorem}

The forward time direction in \eqref{eq:thmB-pivot}---requiring $p_i$ to avoid all \emph{subsequent} pre-descent odd states $z_j$ ($j > i$), while permitting $p_i$ to divide earlier states $z_j$ ($j < i$, as occurs at $x = 23$, $Y = 4$ along $(23, 35, 53, 5)$)---is sufficient for triangular valuation pivots and is mathematically necessary: as we verify at the end of Section~\ref{sec:pivots}, for any fixed threshold $Y \ge 3$, the probability that the final pre-descent odd state $z_k$ carries a prime dividing no earlier odd state $z_i$ ($i < k$) tends to $0$ as $X \to \infty$.

\subsection{Deterministic multiplicative rank for single trajectories, cycles, and inverse trees}

Theorems~\ref{thm:A} and~\ref{thm:B} govern almost all positive integers before a large barrier $Y$, leaving open what can happen along a single prescribed orbit or a hypothetical nontrivial cycle. Our third theorem provides an unconditional deterministic counterpoint: every positive cycle and every individual trajectory rising sufficiently above its starting value must accumulate large multiplicative rank as a function of its peak height $X$, every distinct prefix with $\ln x_0 = o(N)$ (or positive cycle) accumulates length-dependent rank on dense coset samples, and every large odd $3$-adic unit root $y$ deterministically possesses a binary inverse tree of quadratic multiplicative rank.

Here $\mrk(E)$ denotes the dimension over $\Q$ of the $\Q$-span of the prime valuation vectors $(v_p(x))_p$ for $x \in E \subset \Q_{>0}$.

\begin{theorem}[Deterministic single-orbit, cycle, and inverse-tree rank]\label{thm:C}
The following unconditional bounds hold without any probabilistic averaging.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Local coset and peak/cycle height bounds:} Let $x_j = S^j x_0$ with $H = \ln x_0$ and $x_j \ge x_0$ for $0 \le j \le L$. Fix $a > 0$ and let $L = (a+o(1))H/\sqrt{\ln H}$ as $H\to\infty$. If $m$ selected indices lie in a union of $s$ cosets of a common multiplicative group of rank $r$, then
\begin{equation}\label{eq:thmC-local}
  r \ge \frac{m - s}{1 + 2a^2 \ln 3} - o(L)
\end{equation}
uniformly in the sample, group, and coset representatives. Consequently, for any odd trajectory with $H_{\max} = \max_{0\le i\le N}\ln x_i \to \infty$ satisfying $H_{\max} - \ln x_0 \ge \ln(3/2)\bigl(1 + H_{\max}/\sqrt{2\ln 3\,\ln H_{\max}}\bigr)$, or for any full positive odd cycle of maximum $X = \ee^{H_{\max}} \to \infty$,
\begin{equation}\label{eq:thmC-peak}
  \mrk\{x_i\} \ge \left(\frac{1}{2\sqrt{2\ln 3}} - o(1)\right)\frac{\ln X}{\sqrt{\ln\ln X}},
\end{equation}
where $0.33731 < (2\sqrt{2\ln 3})^{-1} < 0.33732$.
\item \emph{Dense coset samples and cycles by length:} Let $x_0,\dots,x_{N-1}$ be either a prefix of $N$ distinct odd states with $\ln x_0 = o(N)$, or the $N$ distinct odd states of a positive cycle of least odd period $N$. Fix $0 < \delta, \epsilon \le 1$. If at least $\delta N$ of these states lie in at most $N^{1-\epsilon}$ cosets of a common multiplicative group of rank $r$ (all chosen after observing the orbit), then
\begin{equation}\label{eq:thmC-dense}
  \liminf_{N\to\infty} \frac{r}{(\ln N)^{3/2}\sqrt{\ln\ln N}}
  \ge \frac{\sqrt{3/2}}{\sqrt{\ln(9/2)}\, C_{\mathrm{uni}}^{3/2}} (\delta\epsilon)^{3/2},
\end{equation}
where $C_{\mathrm{uni}} < 4.973$ is the power-law unified support-and-valuation coding constant of Lemma~\ref{lem:R80-ent}, so the leading coefficient exceeds $0.0900$.
\item \emph{Deterministic binary inverse trees:} For every odd integer $y > 0$ with $3\nmid y$, let $A_l(y)$ be the set of $2^l$ depth-$l$ odd ancestors obtained by repeatedly taking the two inverse edges $z \leftarrow (2^e z - 1)/3$ with $1 \le e \le 6$ and $2^e z \equiv 4, 7 \pmod 9$. Writing $H = \ln y$, if $l = \lfloor a \log_2 H \rfloor$ with $0 < a < 2$ then $\mrk A_l(y) = (1-o(1))2^l$, and for $l = \lceil 2\log_2 H\rceil$,
\begin{equation}\label{eq:thmC-tree}
  \liminf_{y\to\infty} \frac{\mrk A_l(y)}{(H/\ln H)^2}
  \ge \left(\frac{0.84}{2(14524/4096 - \log_2 3)}\right)^2 > 0.04587454.
\end{equation}
\end{enumerate}
\end{theorem}

Additional deterministic variants---variable-height weighted coset bounds and distinctness of all $3^L$ bounded-multiplicity products on elevated segments (using Baker--W\"ustholz)---are proved in Section~\ref{sec:R80}.

\subsection{Fixed-root all-depth synchronization and information thresholds}

The proof of Theorem~\ref{thm:A} (and the intersection in Theorem~\ref{thm:B}\textup{(3)}) rests on an information-theoretic analysis of inverse Collatz trees, whereas Theorem~\ref{thm:B}\textup{(1),(2),(4)} is proved independently in Section~\ref{sec:pivots}. Let $(G_i)_{i\ge 1}$ be i.i.d.\ positive geometric random variables with $\Prb_0(G_i = e) = \theta q^{e-1}$ ($e \ge 1$, $q = 1-\theta$), mean $a = 1/\theta > \lambda$, entropy $H(\theta) = a\ln a - (a-1)\ln(a-1)$, partial sums $D_n = \sum_{i=1}^n G_i$, and $3$-adic series
\[
  X_n = \sum_{i=1}^n 3^{i-1} 2^{-D_i}, \qquad Y = \lim_{n\to\infty} X_n \in \U.
\]
Define the per-step mutual-information allowance
\begin{equation}\label{eq:Xi-def}
  \Xi(\theta) = H(\theta) - (\ln 3)\bigl(1 + \ln(a/\lambda)\bigr).
\end{equation}
Three parameters play special roles: the fair parameter $\theta = 1/2$ ($\Xi = 0.0321597596\ldots$), the shortcut-count parameter $\theta = 1/4$ ($\Xi = 0.1337059666\ldots$), and the ordinary-step parameter $\theta = (5-\sqrt{21})/2$ ($\Xi = 0.1403754940\ldots$).

For a fixed positive odd $3$-adic unit $y$ (such as $y=1$) and $\theta = 1/2$, set $\rho_n(y) = 3^n \Prb_0(X_n \equiv y \bmod 3^n)$. We prove elementarily in Section~\ref{sec:foundations} that $\rho(y) = \lim_{n\to\infty}\rho_n(y) \in (0,\infty)$ exists for every positive odd unit $y$, while $\rho(u) := \lim_{n\to\infty}\rho_n(u) = 0$ for every positive odd integer $u$ with $3 \mid u$. Let $\Prb_{y,n}$ be the law of $(G_i)_{i\ge 1}$ conditioned on $X_n \equiv y \bmod 3^n$ (continuing independently after step $n$), and let $\Prb_{y,\infty}$ be the infinite integer inverse-history law defined on length-$l$ cylinders $w$ by assigning weight $0$ whenever $X_l(w) \not\equiv y \bmod 3^l$ and, when $X_l(w) \equiv y \bmod 3^l$ (so $u_l(w) := 2^{D_l(w)}3^{-l}(y - X_l(w)) \in \N$ is positive and odd),
\begin{equation}\label{eq:P-y-inf}
  \Prb_{y,\infty}(w) = \frac{3^l 2^{-D_l(w)}\, \rho\bigl(u_l(w)\bigr)}{\rho(y)}.
\end{equation}
In particular, compatible cylinders whose residual state $u_l(w)$ is divisible by $3$ (for example $y=1$, $G_1 = 6$, $u_1 = 21$) receive $\Prb_{y,\infty}$-weight $0$. Every state $u_i = 2^{D_i} 3^{-i}(y - X_i)$ along a word in the support of $\Prb_{y,n}$ ($i \le n$) or $\Prb_{y,\infty}$ ($i \ge 0$) is an actual positive odd integer with $S^i u_i = y$.

\begin{theorem}[Fixed-root all-depth synchronization, real heights, and pathwise pivots]\label{thm:D}
Let $G^0 = (G_i^0)_{i\ge 1}$ be i.i.d.\ fair geometric gaps ($\theta=1/2$) with partial sums $D_i^0$. For every fixed positive odd $y$ with $3 \nmid y$ (in particular $y = 1$), there exist simultaneous couplings of $G^0$ with all finite-depth conditioned words $G^{(n)} \sim \Prb_{y,n}$ ($n \ge 1$) and the infinite history $G^{(\infty)} \sim \Prb_{y,\infty}$ (all countable collections of roots $y$ may share the same $G^0$) satisfying the prefix agreement $G^{(n)}_{1:\lfloor n - n^{\eta_{\mathrm{pref}}}\rfloor} = G^{(\infty)}_{1:\lfloor n - n^{\eta_{\mathrm{pref}}}\rfloor}$ for all sufficiently large $n$ (for a fixed $\eta_{\mathrm{pref}} \in (0,1)$) and each of the following (with separate couplings for \textup{(1)} and \textup{(2)}):
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Uniformly bounded clock error, real heights, and invariance principle:} Almost surely there exist a finite random time $N_y$ (taken to be the earliest nonnegative integer with the following property) and a random constant $0 < C_y < y$ such that for all $N_y \le i \le n \le \infty$,
\begin{equation}\label{eq:thmD-clock}
  \bigl|D_i^{(n)} - D_i^0\bigr| \le 21, \qquad
  D_i^{(n)} = D_i^0 \quad \text{whenever } 8192 \mid i,
\end{equation}
and for every $0 < \delta < \ln(4/3)$ and all sufficiently large $i \le n \le \infty$,
\begin{equation}\label{eq:thmD-height}
  3^i 2^{-D_i^0} u_i^{(n)} = 2^{b_{i,n}}\bigl(C_y + O_{\delta,\mathrm{sample}}(\ee^{-\delta i})\bigr),
\end{equation}
where $b_{i,n} = D_i^{(n)} - D_i^0 \in [-21,21]$ ($0$ when $8192 \mid i$). Moreover, for every integer $t \ge 0$, the piecewise-linear interpolation on the grid $\{i/m : 0 \le i \le m\}$ of $\bigl((D_i^{(m+t)}-2i)/\sqrt{2m},\,(\ln u_i^{(m+t)}-i\ln(4/3))/(\sqrt{2m}\ln 2)\bigr)_{0\le i\le m}$ converges in law on $C([0,1])^2$ to $(W,W)$ (standard Brownian motion) uniformly in $t \in \N_0$.
\item \emph{Exact long-gap identity and boundary frequency tables:} With $P = 65536$ and $L = 9$, almost surely after a finite random block index and depth, in every full $P$-block: (i) the positions and exact values of all gaps $\ge 9$ coincide identically between $G^{(n)}$, $G^{(\infty)}$, and $G^0$; (ii) the short gaps in $\{1,\dots,8\}$ differ only by a within-block permutation; and (iii) at every block boundary $jP$, the cumulative frequency table of all gap values and the cumulative clock $D_{jP}$ match identically from step $1$ with zero initial offset. For any fixed pattern length $k \ge 1$, increasing $P$ also keeps the $\ell^1$ discrepancy of all length-$j$ subword counts ($j \le k$) bounded along all prefixes.
\item \emph{Haar-a.e.\ unweighted parameters:} For $\theta = 1/4$ (resp.\ $\theta = (5-\sqrt{21})/2$), let $G^0 \sim \mathrm{Geom}(\theta)^{\otimes\N}$ and let $G^{(n)}$ (conditioned on $X_n \equiv y \bmod 3^n$) and $G^{(\infty)}$ (conditioned on $Y = y$) be the conditioned laws of Theorem~\ref{thm:881}\textup{(II)}. Then for $m_3$-a.e.\ $y \in \U$, the all-depth prefix agreement, bounded clock synchronization (analogous to \eqref{eq:thmD-clock}, with $B = 30, P = 8192$, resp.\ $B = 36, P = 8192$), and exact long-gap and boundary-frequency synchronization (analogous to \textup{(2)}, with $L = 15, P = 65536$, resp.\ $L = 18, P = 131072$) hold under separate couplings.
\item \emph{Pathwise late prime pivots and polynomial specialization:} On the coupling of \textup{(1)}, almost surely there exists a finite random $N$ such that for all $N \le i \le n \le \infty$, every ancestor $u_i^{(n)}$ has a prime $p_i > \exp(\sqrt{i\ln(2+i)})$ with $p_i \parallel u_i^{(n)}$ and $p_i \nmid \prod_{0\le j < i} u_j^{(n)}$. More generally, for every fixed $\eta \in (0, 1)$ there exists $c_\eta > 0$ such that almost surely there is a finite random $N_\eta$ with the following property: for every depth $n \in [N_\eta, \infty]$ and every finite collection $\mathcal S$ of pairs $(i, F)$ with $N_\eta \le i \le n$ and $F \in \Z[T]$ primitive irreducible of positive leading coefficient satisfying $1 \le D \le c_\eta L(u_i^{(n)})^{1-\eta}$ and $D\ln(2 + \|F\|_\infty) \le c_\eta L(u_i^{(n)})$ ($D = \deg F$), specialization at $y$ is injective on the subgroup of $\Q(Z)^\times$ generated by $B$ and $\{F(U_i(Z)) : (i, F) \in \mathcal S\}$ (also modulo $B$) and satisfies the exact rank identity of Theorem~\ref{thm:B}\textup{(2)}; ordering the resulting $\doteqQ$-classes on $[N_\eta, n]$ ($n \le \infty$) by earliest appearance date yields a single integral left-inverse on $V = \bigoplus_{p\ge 5}\Z e_p$ (including for infinite collections when $n = \infty$).
\end{enumerate}
\end{theorem}

Our final theorem supplies an information-theoretic singularity converse (including the critical equality case) and isolates the quantifier obstacle preventing fixed-root synchronization from resolving the Collatz conjecture. Given a block length $P \ge 1$ and a Markov kernel $K(w,\cdot)$ from $\N^P$ to a countable alphabet $\mathcal S$, apply $K$ independently to consecutive $P$-blocks $W_1, W_2, \dots$ of an i.i.d.\ geometric word to produce an output sequence $\Omega = (S_1, S_2, \dots)$ with product marginal $\Lambda$, and let $I_0(W;S) = \ent(W) - \ent(W\mid S)$ be the one-block mutual information. Apply the same kernel independently to the blocks of a conditioned inverse word.

\begin{theorem}[Mutual-information singularity converse and moving-root obstruction]\label{thm:E}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Singularity converse (including critical equality):} Suppose
\begin{equation}\label{eq:thmE-converse}
  I_0(W;S) \ge P\bigl(H(\theta) - \ln 3\bigr).
\end{equation}
Then the infinite conditioned record law is mutually singular to $\Lambda$ in both of the following settings:
\begin{itemize}
\item $\theta = 1/2$, for every fixed positive odd $y \in \U$ under $\Prb_{y,\infty}$;
\item $\theta \in \{1/4,\, (5-\sqrt{21})/2\}$, for $m_3$-a.e.\ $y \in \U$ under the law conditioned on $Y=y$.
\end{itemize}
In particular, no coupling can make the conditioned and independent block records agree eventually with positive probability. For $\theta = 1/2$, recording the exact positions and values of all gaps $\ge 5$ has per-step entropy $h_5(1/2) = 0.320435\ldots > \ln(4/3) = 0.287682\ldots$, so exact eventual matching of all gaps $\ge 5$ is impossible at every positive odd unit root $y$.
\item \emph{Moving-root quadratic synchronization scale:} Let $x$ be any positive odd $3$-adic unit whose forward Syracuse orbit $x_j = S^j x$ ($j \ge 0$) consists of pairwise distinct integers, set $h_j = (2 - \lambda)j + \log_2 x_j \asymp j$ and $F(t) = 2\Phi\bigl(\frac{1}{2\sqrt{2t}}\bigr) - 1$ ($t > 0$), and let $\mathcal C_j$ denote the class of all couplings at root $y = x_j$ satisfying \eqref{eq:thmD-clock} (with earliest synchronization time $N_{x_j}$). Then in \emph{every} family of couplings $\kappa_j \in \mathcal C_j$ (with no independence assumed across roots),
\begin{equation}\label{eq:thmE-obstruction}
  \liminf_{j\to\infty} \Prb_{\kappa_j}\bigl(N_{x_j} > t h_j^2\bigr) \ge F(t) \qquad (\forall t > 0);
\end{equation}
in particular, $\Prb_{\kappa_j}(N_{x_j} > i_j) \to 1$ for every sequence $i_j = o(j^2)$, and $\E_{\kappa_j}[(N_{x_j}/h_j^2)^p] \to \infty$ for every $p \ge 1/2$. Conversely, there exists a single admissible family $\kappa_j^* \in \mathcal C_j$ attaining equality in \eqref{eq:thmE-obstruction} simultaneously for all $t > 0$; thus
\begin{equation}\label{eq:thmE-opt}
  \lim_{j\to\infty} \inf_{\kappa \in \mathcal C_j} \Prb_\kappa\bigl(N_{x_j} > t h_j^2\bigr)
  = F(t) \qquad (\forall t > 0),
\end{equation}
and the optimal family satisfies $N_{x_j}/h_j^2 \xrightarrow{d} 1/(8 Z^2)$ where $Z \sim \mathcal N(0,1)$.
\end{enumerate}
\end{theorem}

Conceptually, Theorem~\ref{thm:E}\textup{(2)} explains why fixed-root all-depth synchronization (Theorem~\ref{thm:D}) cannot by itself close the quantifier gap to the Collatz conjecture. Moving the root $j$ steps forward along a hypothetical nonrepeating Syracuse orbit forces the conditioned inverse law $\Prb_{x_j,\infty}$ to retain a deterministic backward prefix of length $\approx j$ carrying a linear clock-drift offset $h_j \asymp j$. Because an independent fair geometric random walk fluctuates only on the diffusive scale $\sqrt{n}$, absorbing an $O(j)$ offset requires waiting time $n \asymp h_j^2 \asymp j^2$, producing the sharp quadratic tail lower bound $F(t)$ across all admissible couplings (with diverging $p$-th moments for all $p \ge 1/2$). The exact limit law $N_{x_j}/h_j^2 \xrightarrow{d} 1/(8 Z^2)$ characterizes the optimal asymptotic efficiency in \eqref{eq:thmE-opt}, attained simultaneously at every scale $t > 0$ by $\kappa_j^*$; by contrast, non-optimal admissible couplings can delay synchronization arbitrarily (for example, starting from the optimal coupling $\kappa_j^*$---where $\Prb(N_{x_j} > m_j) = o(1)$ for $m_j = 8192\lceil j^3/8192\rceil$---and swapping the first two length-$m_j$ blocks of $G^0$ preserves \eqref{eq:thmD-clock} for all $i \ge 2 m_j$ while yielding $\Prb(\widetilde N_{x_j} \le m_j) \le \Prb(N_{x_j} > m_j) + O(m_j^{-1/2}) = o(1)$, since synchronization at $m_j$ on $\{N_{x_j} \le m_j\}$ requires two independent $m_j$-block sums to coincide, whence $\widetilde N_{x_j}/h_j^2 \xrightarrow{\Prb} +\infty$).

Note also that a substantial gap remains between the sufficient mutual-information budget $I_0(W;S)/P < \Xi(\theta)$ of Section~\ref{sec:info} and the singularity threshold $I_0(W;S)/P \ge H(\theta) - \ln 3$ of Theorem~\ref{thm:E}(1). At $\theta = 1/2$ ($\Xi(1/2) \approx 0.032160$ versus $\ln(4/3) \approx 0.287682$), the per-step long-gap entropies satisfy $h_5 \approx 0.320435 > \ln(4/3)$, $h_6 \approx 0.182382$, $h_7 \approx 0.102146$, $h_8 \approx 0.056519 \in (\Xi(1/2), \ln(4/3))$, and $h_9 \approx 0.030975 < \Xi(1/2)$; thus threshold $9$ is achievable, threshold $5$ is impossible, and thresholds $6, 7, 8$ remain open. Within the budget $I_0(W;S)/P < \Xi(1/2)$ itself, Propositions~\ref{prop:bin-channels} and~\ref{prop:channel-lb} determine the exact minimum feasible forward odd-count error to be $B = 10$ and pin the optimal backward clock error to $[17, 21]$. Here the optimization is over block channels satisfying \eqref{eq:MI-budget} whose records determine the block duration and bound the diameter of every prefix statistic on each record's support.

\subsection{Organization and proof dependencies}

The paper has a modular dependency structure, allowing several main results to be read independently:
\begin{itemize}
\item \emph{Elementary foundations and natural-density descent:} Section~\ref{sec:foundations} proves fair conditioned-entropy mixing (Theorem~\ref{thm:179}), strict-tree decomposition and fixed-sum bounds via adjacent-layer convolution (Proposition~\ref{prop:123}), residual $3$-adic equidistribution, lower density, and finiteness of $\rho(y)$ (Lemma~\ref{lem:rho-finite}), and the record gate $D_r$ with sharpened Terras-bijection sparsity (Proposition~\ref{prop:115}), immediately yielding Corollary~\ref{cor:nat-dens} completely elementarily (using neither Lemma~\ref{lem:rho-finite}(2)--(3) nor information channels).
\item \emph{Arithmetic pre-descent independence:} Section~\ref{sec:pivots} flows directly from Section~\ref{sec:foundations} (via Theorems~\ref{thm:887} and~\ref{thm:889} and Proposition~\ref{prop:891}) to prove Theorem~\ref{thm:B}(1),(2),(4) completely elementarily, without using Sections~\ref{sec:info}--\ref{sec:forward} or Baker--W\"ustholz; Theorem~\ref{thm:B}(3) intersects with $\mathcal E_{X,Y}$ from Theorem~\ref{thm:A}, and Theorem~\ref{thm:B}(5) combines Section~\ref{sec:pivots} with Corollary~\ref{cor:reach-dens} at the end of Section~\ref{sec:pivots}.
\item \emph{Deterministic single-orbit, cycle, and inverse-tree rank:} Section~\ref{sec:R80} is completely self-contained and proves Theorem~\ref{thm:C} (plus Propositions~\ref{prop:R80-var} and~\ref{prop:R80-prod}, with only the latter invoking Baker--W\"ustholz) independently of Sections~\ref{sec:foundations}--\ref{sec:pivots}.
\item \emph{Information-theoretic synchronization, forward coin coupling, and reaching densities:} Sections~\ref{sec:info}--\ref{sec:converse} build on Section~\ref{sec:foundations} to establish Theorems~\ref{thm:D}(1)--(3) (via grouped signal-quantized channels for $B = 10, 21$, carry kernels for unweighted parameters, and Donsker's theorem for the invariance principle) and~\ref{thm:E} elementarily. Section~\ref{sec:forward} transfers the forward channel ($B = 10$, $P = 131072$) to uniform integers while preserving the size cutoff $x \le X$ (using Baker--W\"ustholz and Koksma's inequality in Lemma~\ref{lem:895}) to prove Theorem~\ref{thm:A}, establishes the optimal bit-by-bit matching window and simultaneous multi-threshold loss (Proposition~\ref{prop:bit-window}, using Berry--Esseen), and proves the entire Corollary~\ref{cor:reach-dens} using only Section~\ref{sec:foundations} and the scalar $P = 1$ clause of Lemma~\ref{lem:895} (completely independently of Sections~\ref{sec:info}--\ref{sec:converse}, with an elementary variant avoiding Baker--W\"ustholz). Finally, Theorem~\ref{thm:D}(4) combines Theorem~\ref{thm:881}(I), the coupling of Section~\ref{sec:channels}, and Section~\ref{sec:pivots}.
\end{itemize}
Finally, Section~\ref{sec:verify} collects all certified rational enclosures and deterministic finite verification counts.

\section{Elementary mixing, strict-tree decomposition, and the record gate}\label{sec:foundations}

Throughout this section we take fair i.i.d.\ positive geometric gaps $\Prb_0(G_i = e) = 2^{-e}$ ($e \ge 1$), with $D_n = \sum_{j=1}^n G_j$ and $X_n = \sum_{j=1}^n 3^{j-1} 2^{-D_j}$ ($D_0 = X_0 = 0$).

\subsection{Fair conditioned-entropy mixing}\label{subsec:179}

For integers $1 \le m \le q$ and $n \ge 1$, define the total variation discrepancy of the higher $3$-adic digits given the total clock $D_n$:
\[
  \mathcal J_{m,q}^{(n)} = \sum_{d\ge n} \sum_{z \bmod 3^q}
  \Bigl|\Prb_0(D_n = d,\, X_n \equiv z \bmod 3^q)
        - 3^{m-q}\Prb_0(D_n = d,\, X_n \equiv z \bmod 3^m)\Bigr|.
\]

\begin{theorem}[Fair mixing with preserved total clock]\label{thm:179}
Recall $\lambda = \log_2 3$ and $\alpha = 1 - \lambda/2 > 0$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $c < \bigl(4\ln(1/\alpha)\bigr)^{-1}$ and all $1 \le m \le q \le n$,
\begin{equation}\label{eq:179-1}
  \mathcal J_{m,q}^{(n)} \ll_c \exp\!\bigl(-c(\ln(1+m))^2\bigr).
\end{equation}
\item For every fixed $A > 0$, there exists $\delta = \delta(A) > 0$ such that whenever $1 \le m \le q \le (1+\delta)n$,
\begin{equation}\label{eq:179-2}
  \mathcal J_{m,q}^{(n)} \ll_A m^{-A}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Write $\xi_h \in \{0,1,2\}$ for the $h$-th lowest base-$3$ digit of $X_n$, and define for $h \ge 1$
\[
  J(n,h) = \E_0\Bigl|\E_0\bigl[\ee^{2\pi \mathrm i \xi_h/3} \mid D_n,\, X_n \bmod 3^{h-1}\bigr]\Bigr|^2 \in [0,1].
\]
Note that for any probability vector $p=(p_0,p_1,p_2)$, letting $\widehat p(1) = \sum_{r=0}^2 p_r \ee^{2\pi\mathrm i r/3}$ and $j(p) = 3\sum_{r=0}^2 p_r^2 - 1$, Parseval's identity on $\Z/3\Z$ gives $2|\widehat p(1)|^2 = j(p)$, so $J(n,h) = \frac{1}{2}\E_0[j(p)]$.

\emph{Step 1: Submultiplicativity.} For $0 \le l \le n$ and $h > l$, split $X_n = X_l + 3^l 2^{-D_l} X'_{n-l}$ with independent $X'_{n-l}$ and clock $D'_{n-l} = D_n - D_l$. Revealing $(D_l, D'_{n-l}, X_l \bmod 3^{h-1}, X'_{n-l} \bmod 3^{h-l-1})$ refines the conditioning $\sigma$-algebra, which by conditional Jensen can only increase $J(n,h)$. Conditioned on these data, the carry into the $h$-th trit is deterministic and multiplying by the $3$-adic unit $2^{-D_l}$ either fixes or conjugates the additive character $\ee^{2\pi\mathrm i \cdot/3}$, so the conditional expectation factors up to a unit phase as the product of the two independent factors. Taking squared moduli and averaging yields
\begin{equation}\label{eq:179-submult}
  J(n,h) \le J(l,h)\, J(n-l, h-l) \qquad (0 \le l \le n,\ h > l).
\end{equation}
In particular, $J(n, n+K)$ is nonincreasing in $n$ for every fixed $K \ge 0$. Moreover, if $h \le n$, the $h$-th trit depends only on $G_1,\dots,G_h$, and $D_n = D_h + D'_{n-h}$ adds independent noise, so $J(n,h) \le J(h,h)$.

\emph{Step 2: Logarithmic sum bound.} Fix $1 < b < 2/\lambda$ and put $M = \lfloor b l \rfloor$. Let $W = (G_1,\dots,G_l)$ and $U = 2^{D_l} X_l \in \N$. Given $D_l$, the integer $U$ uniquely determines $W$: subtracting $3^{l-1}$ gives $2^{G_l}(2^{D_{l-1}} X_{l-1})$, whose $2$-adic valuation recovers $G_l$, and repeating peels off $G_{l-1},\dots,G_2$, leaving $G_1 = D_l - \sum_{j=2}^l G_j$. Therefore
\[
  \ent(X_l \bmod 3^M \mid D_l) \ge \ent(W) - \ent(D_l) - \ent\bigl(\lfloor U/3^M \rfloor \mid D_l\bigr).
\]
Under the fair geometric law, $\Prb_0(W) = 2^{-D_l}$, so $\ent(W) = \E_0[D_l]\ln 2$. Any nonnegative integer random variable of mean $v$ has entropy at most $1 + \ln(1+v)$ (achieved by comparing against the geometric distribution of mean $v$). Applying this bound to $D_l$ (mean $2l$) and conditionally to $\lfloor U/3^M\rfloor$ given $D_l$ (using $\lfloor U/3^M\rfloor \le 2^{D_l}3^{-M} X_l$, $\E_0[X_l] = l/3$, and Jensen's inequality on $\ln(1 + 2^{D_l}3^{-M} X_l) \le (D_l\ln 2 - M\ln 3)_+ + \ln(1+X_l)$), we get
\begin{align*}
  \ent(D_l) &\le 1 + \ln(1+2l), \\
  \ent\bigl(\lfloor U/3^M\rfloor \mid D_l\bigr) &\le 1 + \ln(1 + l/3) + \E_0\bigl[(D_l\ln 2 - M\ln 3)_+\bigr].
\end{align*}
Using the identity $x - (x-y)_+ = y - (y-x)_+$,
\[
  \E_0[D_l]\ln 2 - \E_0\bigl[(D_l\ln 2 - M\ln 3)_+\bigr]
  = M\ln 3 - \E_0\bigl[(M\ln 3 - D_l\ln 2)_+\bigr].
\]
Since $b\lambda < 2$, the negative binomial lower tail gives $\E_0[(M\ln 3 - D_l\ln 2)_+] = O_b(l \ee^{-c_b l})$. Thus the total conditional entropy defect satisfies $M\ln 3 - \ent(X_l \bmod 3^M \mid D_l) \ll_b 1 + \ln l$. On the other hand, for any ternary distribution $p$, elementary convexity of $t\ln t$ ($t\ln t - t + 1 \ge \frac{1}{6}(t-1)^2$ for $t \in [0,3]$, applied to $t = 3p_r$) gives $\ln 3 - \ent(p) \ge \frac{1}{2}\sum_{r=0}^2 (p_r - 1/3)^2 = \frac{1}{6} j(p) = \frac{1}{3}|\widehat p(1)|^2$. By the chain rule for entropy,
\begin{equation}\label{eq:179-sum}
  \sum_{h=1}^{\lfloor b l \rfloor} J(l,h) \ll_b 1 + \ln l.
\end{equation}

\emph{Step 3: Geometric iteration.} Fix $0 < \xi < \alpha$ and choose $1 < b < 2/\lambda$ and $\tau > 0$ such that $1 - 1/b - \tau > \xi$. Set $J_K(h) = J(h-K, h)$ for $0 \le K \le h$. For $h$ sufficiently large and $K \le \lfloor \xi h \rfloor$, let $l = \lceil h/b \rceil$. By \eqref{eq:179-sum}, there exists $j \in [(1-\tau)h, h]$ with $J(l,j) \ll_\xi (1+\ln h)/h$. Since $j - l \ge \lfloor \xi h \rfloor$, monotonicity and \eqref{eq:179-submult} yield
\begin{equation}\label{eq:179-step}
  J_K(h) \le J_K(j) \le J(l,j)\, J_K(j-l) \le C_\xi \frac{1+\ln h}{h}\, J_K(\lfloor \xi h \rfloor).
\end{equation}
Iterating $h \mapsto \lfloor \xi h \rfloor$ for $K = 0$ until hitting a fixed threshold $h_0(\xi)$ adds $\sum_i \ln h_i = \frac{(\ln h)^2}{2\ln(1/\xi)} + O_\xi(\ln h\,\ln\ln(3h))$, yielding $\ln J_0(h) \le -\frac{(\ln h)^2}{2\ln(1/\xi)} + O_\xi(\ln h\,\ln\ln(3h))$.

For \textup{(2)}, fix $A > 0$ and $\xi = \alpha/2$, and set $R = 2\lceil A \rceil + 4$. Choose $\delta_A \in (0, \xi^R/4)$ so that for $h \ge h_0(A)$ and $0 \le K \le \delta_A h$, all $R$ iterates satisfy $K \le \lfloor \xi h_r \rfloor$ and $h_r \ge \frac{1}{2}\xi^r h$. Applying \eqref{eq:179-step} exactly $R$ times gives $J_K(h) \ll_A (\ln(3h)/h)^R \ll_A h^{-2A-3}$ uniformly for $0 \le K \le \delta_A h$ (for bounded $h < h_0(A)$ the bound is trivial).

\emph{Step 4: Digit-by-digit resampling.} Resampling trits $m+1,\dots,q$ one by one and applying Cauchy--Schwarz on $\Z/3\Z$, where $\sum_{r=0}^2 |p_r - 1/3| \le \sqrt{3\sum_{r=0}^2 (p_r - 1/3)^2} = \sqrt{j(p)} = \sqrt{2|\widehat p(1)|^2}$, we obtain
\begin{equation}\label{eq:179-cs}
  \mathcal J_{m,q}^{(n)} \le \sum_{h=m+1}^q \sqrt{2 J(n,h)}.
\end{equation}
For $h \le n$ we bound $J(n,h) \le J_0(h)$; for $n < h \le (1+\delta)n$ we have $K = h - n \le \frac{\delta}{1+\delta} h \le \delta h$, so choosing $\delta = \delta_A$ gives $\sqrt{2J(n,h)} \ll_A h^{-A-3/2}$, and summing over $h > m$ yields \eqref{eq:179-2}. For $q \le n$, summing $\sqrt{2J_0(h)}$ over $h > m$ and letting $\xi \uparrow \alpha$ yields \eqref{eq:179-1}.
\end{proof}

\subsection{Strict-tree decomposition, fixed-sum bounds, and finiteness of \texorpdfstring{$\rho(y)$}{rho(y)}}\label{subsec:123}

Fix a slope $\gamma \in (\lambda, 2)$ (by default $\gamma_0 = 8/5$ unless noted otherwise) and set $C_\gamma = \sum_{i=1}^\infty 3^{i-1} 2^{-\gamma i} = (2^\gamma - 3)^{-1} < \infty$. Define the strict-growth events and densities
\begin{align*}
  \Gamma_n &= \{D_i > \gamma i \text{ for all } 1 \le i \le n\}, \\
  A_n^y &= 3^n \one_{\Gamma_n} \one_{\{X_n \equiv y \bmod 3^n\}}, \qquad a_n(y) = \E_0[A_n^y] \quad (a_0 = 1), \\
  \rho_n(y) &= 3^n \Prb_0(X_n \equiv y \bmod 3^n) \quad (\rho_0 = 1).
\end{align*}
Let $b_i(y) = 3^i \Prb_0(X_i \equiv y \bmod 3^i,\, D_j > \gamma j \ (1 \le j < i),\, D_i \le \gamma i)$ be the first-failure density at step $i$.

\begin{proposition}[Strict-tree convergence, fixed-sum Gaussian bound, and last-minimum identity]\label{prop:123}
Fix $\gamma \in (\lambda, 2)$. The following hold uniformly in $y \in \Z_3$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{First-failure exponential bound:} There exists $c_0 = c_0(\gamma) > 0$ such that $\|b_i\|_\infty \ll_\gamma \ee^{-c_0 i}$ for all $i \ge 1$.
\item \emph{Uniform convergence and positivity:} There exists a limit function $a_\infty$ on $\Z_3$ such that $\|a_n - a_\infty\|_\infty \ll_{\gamma,A} (1+n)^{-A}$ for every $A > 0$. For every unit $y \in \U$ and all $n \in \N_0 \cup \{\infty\}$, $c_\gamma \le a_n(y) \le C_\gamma'$ for positive constants depending only on $\gamma$.
\item \emph{Fixed-sum Gaussian upper bound:} For every fixed $A > 0$, all $n \ge 1$, all $n \le d \le 101 n$, and all $y \in \Z_3$,
\begin{equation}\label{eq:fixed-sum-gauss}
  3^n \Prb_0(\Gamma_n,\, X_n \equiv y \bmod 3^n,\, D_{n+1} = d)
  \ll_{\gamma,A} n^{-1/2} \ee^{-c_\gamma'(d - 2n)^2/n} + n^{-A},
\end{equation}
and the same bound holds with $D_{n+1} = d$ replaced by $D_n = d$.
\item \emph{Last-minimum identity and total variation:} For each word $w$ of length $i$, define the positive operator $(L_w f)(y) = 3^i 2^{-D_i(w)} \one_{\{X_i(w) \equiv y \bmod 3^i\}} f\bigl(2^{D_i(w)} 3^{-i}(y - X_i(w))\bigr)$. Let $B_i = \sum_{w \text{ first-failure at } i} L_w$ and define $P_0 = \mathrm{Id}$, $P_j = \sum_{i=1}^j P_{j-i} B_i$. Then
\begin{equation}\label{eq:last-min-id}
  \rho_n = \sum_{j=0}^n P_j a_{n-j} \qquad (n \ge 0).
\end{equation}
Moreover, setting $B_k(y) = \sum_{j=0}^k (P_j 1)(y)$, for every $y \in \U$ and every $N \ge 0$,
\begin{equation}\label{eq:total-var}
  1 + \sum_{n=1}^N |\rho_n(y) - \rho_{n-1}(y)| \ll_\gamma B_N(y) \asymp_\gamma \rho_N(y).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part \textup{(1)}.} Assume $i$ is sufficiently large so that $q = \lfloor \delta i \rfloor \ge 1$ (finitely many small $i$ are absorbed into the implied constant), where $\delta > 0$ is chosen small enough that $\gamma(1-\delta) > \lambda$, and put $j = i - q$. On the first-failure event at $i$, $D_j > \gamma j$ while $D_i \le \gamma i$, so the last $q$ gaps satisfy $D_i - D_j < \gamma q$. Since $\E_0[G_r] = 2 > \gamma$, Cram\'er's bound gives $\Prb_0(D'_q < \gamma q) \ll_\gamma \ee^{-c_1 i}$. Fix the last $q$ gaps and the prefix clock $d = D_j > \gamma j \ge \lambda i$ (so $2^d \ge 3^i$). On $\Gamma_j$, the integers $2^d X_j \in [0, C_\gamma 2^d]$ are pairwise distinct (as $2^d X_j$ determines the prefix word given $d$) and lie in a single residue class modulo $3^i$. Thus at most $1 + C_\gamma 2^d / 3^i \le (1+C_\gamma) 2^d / 3^i$ prefix words contribute, giving prefix weight $3^i 2^{-d} \cdot O_\gamma(2^d 3^{-i}) = O_\gamma(1)$. Summing over $d \le \gamma i$ loses only $O(i)$, yielding $\|b_i\|_\infty \ll_\gamma \ee^{-c_0 i}$.

\emph{Parts \textup{(2)} and \textup{(3)} via adjacent-layer convolution.} Set $p(t) = 2^{-t}\one_{\{t\ge 1\}}$, $p_m = p^{*m}$ ($m \ge 1$), $p_0 = \delta_0$, and decompose the strict-tree weight by its total gap:
\[
  M_n^y(d) = 3^n \Prb_0(\Gamma_n,\, X_n \equiv y \bmod 3^n,\, D_n = d) \qquad (M_0^y = \delta_0).
\]
We first prove the uniform adjacent-layer convolution estimate: for every $A > 0$,
\begin{equation}\label{eq:conv-R}
  \sup_{y \in \Z_3} \bigl\|M_n^y - M_{n-1}^y * p\bigr\|_{\ell^1(\Z)} \ll_{\gamma,A} n^{-A} \qquad (n \ge 1).
\end{equation}
It suffices to assume $n$ is sufficiently large (finitely many small $n$ are absorbed into the implied constant).
\begin{itemize}
\item \emph{Step 1 (Unifying prefixes).} Since $X_n \equiv X_{n-1} \pmod{3^{n-1}}$ and $G_n \sim p$ is independent of $(G_1,\dots,G_{n-1})$, we have $(M_{n-1}^y * p)(d) = 3^{n-1}\Prb_0(\Gamma_{n-1},\, X_n \equiv y \bmod 3^{n-1},\, D_n = d)$. Choose $\varepsilon > 0$ such that $(1-\varepsilon)\gamma > \lambda$ and $\varepsilon \ln 3 < c_0(1-\varepsilon)$ (with $c_0 = c_0(\gamma)$ from \textup{(1)}), and set $j = \lceil(1-\varepsilon)n\rceil$, $b = n - j$ (so $b \ge 2$ for large $n$ and $b \asymp_\gamma n$). Freezing both $\Gamma_n$ and $\Gamma_{n-1}$ down to $\Gamma_j$ alters $M_n^y$ and $M_{n-1}^y * p$ in $\ell^1(\Z)$ by a total of at most (counting by the first failure index $i \in \{j+1,\dots,n\}$)
\[
  2\sum_{i=j+1}^n 3^{n-i}\|b_i\|_\infty \ll_\gamma \ee^{-c n}
\]
by \textup{(1)} and our choice of $\varepsilon$.
\item \emph{Step 2 (Resampling only the top trit).} Write $X_n = X_j + 3^j 2^{-D_j} X'_b$ and $D_n = D_j + D'_b$ with independent suffix $(X'_b, D'_b)$ of length $b$. Fix a prefix clock $f = D_j > \gamma j$ (so $2^f > 2^{(1-\varepsilon)\gamma n} > 3^n$) and a suffix residue $z = X'_b \bmod 3^b$. A strict length-$j$ prefix with $D_j = f$ satisfies $X_n \equiv y \bmod 3^n$ if and only if
\[
  2^f X_j \equiv 2^f y - 3^j z \pmod{3^n}.
\]
The left-hand side takes pairwise distinct integer values in $[0, C_\gamma 2^f]$ as the prefix varies, and $2^f > 3^n$, so at most $1 + C_\gamma 2^f 3^{-n} \le (1+C_\gamma)2^f 3^{-n}$ compatible prefixes exist. Now replace the top base-$3$ digit of $z \bmod 3^b$ by an independent uniform trit in $\{0,1,2\}$ while keeping $D'_b$ and $z \bmod 3^{b-1}$ unchanged. For each prefix compatible with the coarse congruence $2^f X_j \equiv 2^f y - 3^j z \pmod{3^{n-1}}$, exactly one of the three lifts of $z \bmod 3^{b-1}$ modulo $3^b$ satisfies the fine congruence modulo $3^n$; multiplying by $1/3$ reduces the normalization $3^n$ to $3^{n-1}$ and recovers the exact coarse frozen measure $3^{n-1}\Prb_0(\Gamma_j,\, X_n \equiv y \bmod 3^{n-1},\, D_n = d)$.
\item \emph{Step 3 (Summing over total gaps).} Write $\mu(t,z) = \Prb_0(D'_b = t,\, X'_b \equiv z \bmod 3^b)$ and $\bar\mu(t,z) = \frac{1}{3}\Prb_0(D'_b = t,\, X'_b \equiv z \bmod 3^{b-1})$. Multiplying the prefix count bound by $3^n 2^{-f}$ yields at most $1 + C_\gamma$, so for each fixed $f$ the $\ell^1(\Z)$ error over all $d$ is at most
\[
  (1+C_\gamma)\sum_{d\ge 1}\sum_{z\bmod 3^b} \bigl|\mu(d-f, z) - \bar\mu(d-f, z)\bigr|
  = (1+C_\gamma)\mathcal J_{b-1,b}^{(b)}.
\]
Summing over $f \le 100n$ multiplies by $O(n)$, while $f > 100n$ contributes at most $2\cdot 3^n\Prb_0(D_j > 100n) \ll \ee^{-c' n}$. Since $b \asymp_\gamma n$, Theorem~\ref{thm:179}\textup{(1)} yields $n\mathcal J_{b-1,b}^{(b)} \ll_{\gamma,A} n^{-A}$, proving \eqref{eq:conv-R}.
\end{itemize}

To deduce \textup{(2)}, summing over $d \in \Z$ in \eqref{eq:conv-R} (applied with exponent $A + 1$) gives $\|a_n - a_{n-1}\|_\infty \le \sup_y \|M_n^y - M_{n-1}^y * p\|_{\ell^1(\Z)} \ll_{\gamma,A} n^{-A-1}$; summing over $n$ yields a continuous uniform limit $a_\infty$ on $\Z_3$ with $\|a_n - a_\infty\|_\infty \ll_{\gamma,A} (1+n)^{-A}$ and $\|a_n\|_\infty \le C_\gamma'$. For the uniform lower bound $a_n(y) \ge c_\gamma > 0$ on $y \in \U$, observe that $a_\infty$ vanishes on $3\Z_3$ and satisfies
\[
  \int_{\Z_3} a_\infty \dd m_3 = \lim_{n\to\infty} \int_{\Z_3} a_n \dd m_3
  = \Prb_0(D_j > \gamma j \text{ for all } j \ge 1) > 0,
\]
because the random walk $(D_j - D_1) - \gamma(j-1)$ has positive drift $2 - \gamma > 0$ and hence an a.s.\ finite infimum, so taking $G_1$ sufficiently large keeps $D_j > \gamma j$ for all $j \ge 1$ with strictly positive probability. By continuity of $a_\infty$, there exist a depth $b \ge 1$, a unit cylinder $C = r_* + 3^b \Z_3 \subset \U$, and $c > 0$ such that $a_\infty(z) \ge 2c$ on $C$; by uniform convergence, $a_m(z) \ge c$ on $C$ for all $m \ge m_0$. Because $2$ generates $(\Z/3^{b+1}\Z)^\times$, for every $y \in \U$ there exists $v \in \{2, 3, \dots, 2\cdot 3^b + 1\}$ (so $v > \gamma$) with $z := (2^v y - 1)/3 \in C$. Fixing $G_1 = v$ and retaining all strict $(n-1)$-step suffixes at $z$ keeps $D_j = v + D'_{j-1} > \gamma + \gamma(j-1) = \gamma j$ for all $1 \le j \le n$, giving $a_n(y) \ge 3\cdot 2^{-v} a_{n-1}(z) \ge 3\cdot 2^{-(2\cdot 3^b+1)} c > 0$ for all $n \ge m_0 + 1$. For $1 \le n \le m_0$, choosing successively $g_k \in \{2,\dots,7\}$ with $2^{g_k} y_{k-1} \equiv 4$ or $7 \pmod 9$ keeps every state in $\U$ with $D_k \ge 2k > \gamma k$, yielding a uniform positive lower bound for all $n \ge 0$.

To deduce \textup{(3)}, let $n$ be large and set $k = \lceil n^{1/3}\rceil$. Because convolution by the probability distribution $p$ is a contraction on $\ell^1(\Z)$, iterating \eqref{eq:conv-R} with exponent $3A + 2$ from $n$ down to $k$ accumulates total error $\sum_{j=k+1}^n O_{\gamma,A}(j^{-3A-2}) = O_{\gamma,A}(k^{-3A-1}) = O_{\gamma,A}(n^{-A-1/3})$, yielding
\begin{equation}\label{eq:conv-iter}
  M_n^y = M_k^y * p_{n-k} + O_{\ell^1,\gamma,A}(n^{-A}), \qquad
  p_m(t) = 2^{-t}\binom{t-1}{m-1}\one_{\{t \ge m\}}.
\end{equation}
Discarding $f = D_k > 100k$ from $M_k^y$ removes $\ell^1$-mass at most $3^k\Prb_0(D_k > 100k) \ll \ee^{-c k} \ll_A n^{-A}$. For every remaining $f \in [k, 100k]$, we have $|f - 2k| = O(n^{1/3})$, so for $m = n - k$ and $n \le d \le 101n$, Stirling's formula on the central regime $|(d-f) - 2m| \le m/2$ and Cram\'er's exponential tail outside it give
\[
  p_{n-k}(d - f) \ll n^{-1/2} \ee^{-c_\gamma'(d - 2n)^2 / n}.
\]
Multiplying by the total mass $a_k(y) \le C_\gamma'$ proves \eqref{eq:fixed-sum-gauss} with $D_n = d$. Convolving \eqref{eq:conv-iter} once more with $p$ replaces $p_{n-k}$ by $p_{n+1-k}$ and proves \eqref{eq:fixed-sum-gauss} for $D_{n+1} = d$.

\emph{Part \textup{(4)}.} Splitting every length-$n$ word at the \emph{last} index $j \in \{0,\dots,n\}$ where $D_j - \gamma j$ attains its minimum over $\{0,\dots,n\}$ yields a unique decomposition into a sequence of first-failure segments followed by a strict word of length $n-j$, proving \eqref{eq:last-min-id}. Since $a_0 + \sum_{k\ge 1} \|a_k - a_{k-1}\|_\infty \ll_\gamma 1$ by \textup{(2)}, differencing \eqref{eq:last-min-id} gives $1 + \sum_{n=1}^N |\rho_n(y) - \rho_{n-1}(y)| \ll_\gamma B_N(y)$. Conversely, writing $U = \one_\U$, \eqref{eq:last-min-id} and \textup{(2)} give $\rho_N(y) \ge c_\gamma \sum_{j=0}^N (P_j U)(y)$. Because every non-empty word starts with $2^{-G_1} \in \U$, each $b_i$ vanishes on $3\Z_3$, so $b_i \le \|b_i\|_\infty U$. Summing $\sum_{i\ge 1}\|b_i\|_\infty < \infty$ yields $B_N(y) = 1 + \sum_{k=0}^{N-1} P_k\bigl(\sum_{i=1}^{N-k} b_i\bigr)(y) \le 1 + C \sum_{k=0}^{N-1} (P_k U)(y) \ll_\gamma \rho_N(y)$ on $y \in \U$, establishing \eqref{eq:total-var}.
\end{proof}

We now derive three key consequences completely elementarily: finite positive limits $\rho(y) \in (0,\infty)$ at \emph{every} positive odd unit $y$, uniform boundedness of $\rho(y)/y$ on aperiodic odd units, and residual $3$-adic equidistribution with extra precision.

\begin{lemma}[Residual $3$-adic equidistribution, lower density, and finiteness of $\rho(y)$]\label{lem:rho-finite}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Residual $3$-adic equidistribution:} For $\gamma \in (\lambda, 2)$ and every $A > 0$, there exists $\delta_A > 0$ such that for all $m \ge 1$, all $3^b \le \ee^{\delta_A m}$, and all $y \in \U$, writing $u_m = 2^{D_m} 3^{-m}(y - X_m)$,
\begin{equation}\label{eq:762-equidist}
  \sum_{d \ge 1} \sup_{z \bmod 3^b}
  \Bigl|3^b \E_0\bigl[A_m^y \one_{\{D_m = d,\, u_m \equiv z \bmod 3^b\}}\bigr]
        - \E_0\bigl[A_m^y \one_{\{D_m = d\}}\bigr]\Bigr|
  \ll_{\gamma,A} (1+m)^{-A}.
\end{equation}
In particular, $\E_0\bigl[A_m^y \one_{\{u_m \equiv z \bmod 3^b\}}\bigr] \ll_\gamma 3^{-b}$ and $\E_0\bigl[A_m^y \one_{\{D_m = d,\, u_m \equiv z \bmod 3^b\}}\bigr] \ll_\gamma m^{-1/2} 3^{-b}$ uniformly for $3^b \le \ee^{\delta m}$.
\item \emph{Fixed-sum lower bound and lower density of every odd unit:} For every fixed $C > 0$, all $z \in \U$, all sufficiently large $n$, and all integers $d$ with $|d - 2n| \le C\sqrt{n}$, we have $3^n \Prb_0(\Gamma_n,\, X_n \equiv z \bmod 3^n,\, D_n = d) \gg_{\gamma,C} n^{-1/2}$. Consequently, for every positive odd integer $w$ with $3 \nmid w$, letting $A_w = \{x \ge 1 : \exists j \ge 0,\, T^j x = w\}$ and $\underline{d}_w = \liminf_{X\to\infty} X^{-1}\#(A_w \cap [1,X])$, we have $\underline{d}_w \ge c_1 / w$ with an absolute constant $c_1 > 0$.
\item \emph{Exact identity and finiteness of $\rho(y)$:} For every positive odd integer $y \ge 1$ and every $n \ge 0$,
\begin{equation}\label{eq:rho-exact}
  \frac{\rho_n(y)}{y} = \sum_{\substack{u \ge 1 \text{ odd} \\ S^n u = y}} \frac{Q_n(u)}{u}, \qquad
  Q_n(u) = \prod_{l=0}^{n-1} \frac{3 S^l u}{3 S^l u + 1}.
\end{equation}
If $y$ is an aperiodic positive odd $3$-adic unit ($3 \nmid y$), then $\rho_n(y) \le (6/c_1)\, y\, \underline{d}_y \le (6/c_1) y$ for all $n \ge 0$. For every positive odd integer $y$ with $3 \mid y$, $\rho_0(y) = 1$, $\rho_n(y) = 0$ for all $n \ge 1$, and we set $\rho(y) = \lim_{n\to\infty}\rho_n(y) = 0$. For \emph{every} positive odd $3$-adic unit $y$ (periodic or aperiodic), $\sup_{n\ge 0}\rho_n(y) < \infty$, and therefore $\rho(y) = \lim_{n\to\infty} \rho_n(y) \in (0,\infty)$ exists.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part \textup{(1)}.} The congruence $u_m \equiv z \bmod 3^b$ is equivalent to $X_m \equiv y - 3^m 2^{-d} z \pmod{3^{m+b}}$. Choose $\theta > 0$ small and put $p = \lfloor \theta m \rfloor$, $l = m - p$. Freezing $\Gamma_m$ to $\Gamma_l$ adds error at most $C 3^b \sum_{l < i \le m} 3^{m-i} \ee^{-c_0 i}$, which is exponentially small once $\theta$ and then $\delta_A$ are sufficiently small, and $\gamma l \ge \lambda m + b\ln 3 / \ln 2$. Truncating $d > 100m$ is likewise exponentially small even after multiplying by $3^{m+b}$. Writing $X_m = X_l + 3^l 2^{-f} X'_p$ with $f = D_l > \gamma l$ and $D'_p = d - f$, we have $2^f \ge 3^{m+b}$, so for each fixed $f$ and suffix residue $X'_p \bmod 3^{p+b}$, at most $(1+C_\gamma) 2^f 3^{-m-b}$ strict prefixes match; multiplying by $3^{m+b} 2^{-f}$ gives $O_\gamma(1)$. Resampling $X'_p \bmod 3^{p+b}$ uniformly above $3^p$ while preserving $D'_p = d-f$ via Theorem~\ref{thm:179}(2) (taking $A+3$ and $\delta_A$ small enough that $p+b \le (1+\delta_{A+3})p$) pays $O_{\gamma,A}(m^{-A-3})$ per $d$, since $D'_p = d - f$ takes distinct values as $f$ varies. Summing over $d \le 100m$ and restoring $\Gamma_m$ yields \eqref{eq:762-equidist}. Summing over $d$ gives $\E_0[A_m^y \one_{\{u_m \equiv z \bmod 3^b\}}] \ll_\gamma 3^{-b}$, and combining \eqref{eq:762-equidist} with \eqref{eq:fixed-sum-gauss} (and the $d > 100m$ tail) gives the fixed-$d$ bound $O_\gamma(m^{-1/2} 3^{-b})$.

\emph{Part \textup{(2)}.} For the fixed-sum lower bound, apply \eqref{eq:conv-iter} with $A = 2$ and $k = \lceil n^{1/3}\rceil$: discarding $f > 100k$ from $M_k^z$ leaves total mass $a_k(z) - O(\ee^{-c k}) \ge c_\gamma / 2$ for large $n$ by Proposition~\ref{prop:123}\textup{(2)}. Whenever $|d - 2n| \le C\sqrt{n}$ and $k \le f \le 100k$, we have $|(d-f) - 2(n-k)| \le C\sqrt{n} + O(n^{1/3})$, so Stirling's formula gives $p_{n-k}(d-f) \gg_C n^{-1/2}$. Hence $M_n^z(d) \ge (M_k^z * p_{n-k})(d) - O(n^{-2}) \gg_{\gamma,C} n^{-1/2}$ for all sufficiently large $n$.

Now let $w \ge 1$ be odd with $3 \nmid w$ and let $X$ be large, with $L = \log_2(X/w)$. Fix $V_0$ so large that $2^{-V_0}(1 + 3 C_\gamma) \le 1/4$ and $V_0 \ge 3 + \lambda$. Since $2$ generates $(\Z/9\Z)^\times$ of order $6$, pick $v \in [V_0, V_0 + 5]$ with $2^v w \equiv 4 \pmod 9$, so $z := (2^v w - 1)/3 \in \U$ is a positive odd $3$-adic unit. Concatenating $G_1 = v$ with any $(n-1)$-step strict word at $z$ gives $X_i = 2^{-v}(1 + 3 X'_{i-1}) \le 2^{-V_0}(1+3C_\gamma) \le 1/4$ and $D_i - \lambda i = (v-\lambda) + (D'_{i-1} - \lambda(i-1)) \ge 3$ for all $1 \le i \le n$. For each $n$ with $|n - L/(2-\lambda)| \le \sqrt{L}$, set $d = \lfloor L + \lambda n \rfloor$ (so $d - \lambda n \in (L-1, L]$ and $|(d-v) - 2(n-1)| \ll \sqrt{n}$). Applying the fixed-sum lower bound to depth $n-1$ and sum $d - v$ at root $z$ yields $\gg n^{-1/2} 2^{d-v} 3^{-(n-1)} \gg X/(w\sqrt{L})$ positive odd integers $x = 2^d 3^{-n}(w - X_n) \le X$ with $S^n x = w$. Every intermediate odd state satisfies $u_i = 2^{D_i} 3^{-i}(w - X_i) \ge 8 \cdot \frac{3}{4} w > 2w$ (and intermediate even states $\ge 2w > w$), so $w$ is visited for the first time at odd step $n$, making the sources from distinct $n$ pairwise disjoint. Summing over the $\asymp \sqrt{L}$ values of $n$ gives $\#(A_w \cap [1,X]) \ge c_1 X / w$ for all large $X$.

\emph{Part \textup{(3)}.} By induction on $k = 1,\dots,n$, if $u_0 = y \ge 1$ is odd and $X_n(w) \equiv y \bmod 3^n$, then $u_k = (2^{e_k} u_{k-1} - 1)/3$ is an integer, odd, and $\ge (2\cdot 1 - 1)/3 > 0$, hence $u_k \ge 1$. Conversely, every odd $u \ge 1$ with $S^n u = y$ determines a unique compatible word $w$, and multiplying $\frac{3 u_k}{3 u_k + 1}\frac{1}{u_k} = \frac{3}{2^{e_k} u_{k-1}}$ across $k=1,\dots,n$ yields $Q_n(u)/u = 3^n 2^{-D_n(w)}/y$, proving \eqref{eq:rho-exact}.

If $3 \mid y$, then $\rho_0(y) = 1$, whereas for every $n \ge 1$ every word has $X_n \equiv 2^{-G_1} \not\equiv 0 \pmod 3$, so $\rho_n(y) = 0$ and $\rho(y) = 0$. Now suppose $y$ is an aperiodic positive odd $3$-adic unit ($3 \nmid y$). At $n = 0$, \textup{(2)} directly gives $\rho_0(y) = 1 \le (1/c_1)\, y\, \underline{d}_y \le (6/c_1)\, y\, \underline{d}_y$. For $n \ge 1$, the predecessor sets $\{A_u : S^n u = y\}$ are pairwise disjoint (if $x \in A_u \cap A_{u'}$ with $u \ne u'$, then $S^b u = u'$ for some $b \ge 1$, giving $S^b y = S^{n+b} u = S^n u' = y$, contradiction). Furthermore, since $n \ge 1$, the injective map $u \mapsto w = 4u+1$ sends $\{u : S^n u = y,\, 3 \mid u\}$ into $\{w : S^n w = y,\, 3 \nmid w\}$ because $3(4u+1)+1 = 4(3u+1)$ gives $S(4u+1)=S(u)$ and hence $S^n(4u+1) = S^n(u) = y$, with $1/u \le 5/w$. Since $Q_n(u) \le 1$, applying \textup{(2)} over finite subsets and taking suprema yields
\[
  \frac{\rho_n(y)}{y}
  \le \sum_{\substack{S^n u = y \\ 3\nmid u}} \frac{1}{u} + \sum_{\substack{S^n u = y \\ 3\mid u}} \frac{5}{4u+1}
  \le \frac{6}{c_1}\,\underline{d}_y \le \frac{6}{c_1}.
\]
If $y$ lies on a positive odd cycle $C$ of least odd period $\ell$ and total halvings $D$, then $3^\ell 2^{-D} = \prod_{z\in C}\frac{3z}{3z+1} =: \alpha_C < 1$, so for every $j \ge 0$ the pure-cycle weight along the cycle satisfies $3^j 2^{-D_j^{\mathrm{cyc}}} \le C_C \alpha_C^{\lfloor j/\ell\rfloor}$ (accounting for partial laps). Decompose the words contributing to $\rho_n(y)$ ($n \ge 1$) by the first backward step $j \in \{0,\dots,n-1\}$ where the word leaves $C$ onto an off-cycle odd parent $u \in E(y_j)$ of the unique cycle predecessor $y_j$ at distance $j$ before $y$. At residual depth $0$ ($j = n - 1$), $\rho_0(u) = 1$, and summing over gap values $e \ge 1$ bounds the $j = n - 1$ contribution by $3^{n-1} 2^{-D_{n-1}^{\mathrm{cyc}}} \sum_{e\ge 1} 3\cdot 2^{-e} = 3\cdot 3^{n-1} 2^{-D_{n-1}^{\mathrm{cyc}}}$. For $0 \le j \le n - 2$ (residual depth $n - 1 - j \ge 1$), only odd units $u \in E(y_j) \cap \U$ contribute (as $\rho_m(u) = 0$ for $3 \mid u$, $m \ge 1$), every such $u$ is aperiodic with $\rho_{n-1-j}(u) \le (6/c_1) u \underline{d}_u$, the sets $\{A_u : u \in E(y_j) \cap \U\}$ are pairwise disjoint, and $3\cdot 2^{-v_2(3u+1)} u = \frac{3u}{3u+1} y_j \le y_j$. Hence
\begin{align*}
  \rho_n(y) &= 3^n 2^{-D_n^{\mathrm{cyc}}} + \sum_{j=0}^{n-1} 3^j 2^{-D_j^{\mathrm{cyc}}}
  \sum_{u \in E(y_j)} 3\cdot 2^{-v_2(3u+1)} \rho_{n-1-j}(u) \\
  &\le C_C \alpha_C^{\lfloor n/\ell\rfloor} + 3 C_C \alpha_C^{\lfloor (n-1)/\ell\rfloor}
     + \sum_{j=0}^{\infty} C_C \alpha_C^{\lfloor j/\ell\rfloor}\,\frac{6}{c_1}\, y_j < \infty.
\end{align*}
By \eqref{eq:total-var}, $\sum_{n=1}^\infty |\rho_n(y) - \rho_{n-1}(y)| < \infty$ and $\rho_n(y) \ge c_\gamma > 0$, so $\rho(y) = \lim_n \rho_n(y) \in (0,\infty)$.
\end{proof}

\subsection{The record gate \texorpdfstring{$D_r$}{Dr} and elementary Terras sparsity}\label{subsec:115}

Fix $r = 1 + 2^{-21}$, $\kappa_r = \log_2 r$, and $\gamma_r = \lambda / (1 - \kappa_r) \in (\lambda, 1.59)$ (with $1.328 \kappa_r < 10^{-6}$). For every integer $x \ge 1$, put $t(j) = j + \lfloor 0.328 j \rfloor$, $N(x) = t(\lfloor \log_2 x \rfloor)$, and define the integer \emph{record gate}
\begin{equation}\label{eq:gate-def}
  D_r = \{x \ge 1 : r^i T^i x > x \text{ for all } 1 \le i \le N(x)\}.
\end{equation}
Observe that $1 \in D_r$ and every element of $D_r$ is odd. Let $k(x) = \inf\{j \ge 0 : T^j x \in D_r\}$ and $J(x) = T^{k(x)} x$ denote the first entrance time and first entrance state in $D_r$.

\begin{proposition}[Record-gate geometry, Terras sparsity, and entrance bounds]\label{prop:115}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Deterministic growth:} For every $x \ge 1$, $k(x) < \infty$. Writing $y = J(x)$ and $n = k(x)$, we have
\begin{equation}\label{eq:115-growth}
  T^{n-d} x > r^d y \quad (1 \le d \le n), \qquad k(x) \le \kappa_r^{-1} \log_2(x/y).
\end{equation}
In particular, reading backwards from $y$, every prefix of $d$ shortcut steps containing $j$ odd inputs satisfies $d > \gamma_r j$, and the real offset $Z = \sum_{i=1}^{s_n(x)} 3^{i-1} 2^{-d_i}$ satisfies
\begin{equation}\label{eq:115-offset}
  0 \le Z \le C_{\gamma_r}, \qquad x = 2^n 3^{-s_n(x)}(y - Z), \qquad
  0 \le \log_2\frac{y}{y-Z} \le \frac{1}{3 y (r-1)\ln 2}.
\end{equation}
\item \emph{Elementary Terras sparsity:} Put $g_0 = 1 - H_2\bigl((1-\kappa_r)/\lambda\bigr) > 0.050044$, where $H_2(p) = -p\log_2 p - (1-p)\log_2(1-p)$. Then for all $k \ge 0$ and all $Y \ge 1$,
\begin{equation}\label{eq:115-sparse}
  \#\bigl(D_r \cap [2^k, 2^{k+1})\bigr) \ll 2^{(1 - g_0)k}(1 + k)^{-3/2}, \qquad
  \#(D_r \cap [1, Y]) \ll Y^{1 - g_0}(1 + \ln Y)^{-3/2}.
\end{equation}
\item \emph{Uniform entrance probabilities and critical-order moment:} For every $y \in D_r$ and all $X, Y \ge 1$,
\begin{equation}\label{eq:115-prob}
  \Prb_X(J(x) = y) \le \frac{C}{y}, \qquad
  \Prb_X(J(x) > Y) \ll Y^{-g_0}(1+\ln Y)^{-3/2}, \qquad
  \sup_{X \ge 1} \E_X\bigl[J(x)^{g_0}\bigr] < \infty,
\end{equation}
with absolute constants independent of $X, Y, y$.
\item \emph{First-rejection exponential bound:} For $y \in D_r \cap \U$, let $\widetilde\Gamma_j$ be the event that the backward odd states $w_i = 2^{D_i} 3^{-i}(y - X_i)$ satisfy $w_i \notin D_r$ for $1 \le i \le j$. Then there exists $c_r > 0$ such that
\begin{equation}\label{eq:116-reject}
  3^i \Prb_0(\widetilde\Gamma_{i-1},\, X_i \equiv y \bmod 3^i,\, w_i \in D_r) \ll \ee^{-c_r i} \qquad (i \ge 1).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part \textup{(1)}.} Whenever $z \notin D_r$, there exists $1 \le i \le N(z)$ with $T^i z \le z / r^i < z$, so iterating strictly decreases $z$ and $k(x) < \infty$. Consider $z_i = r^i T^i x$ for $0 \le i \le n$. We cannot have $z_i = z_n$ for $i < n$, since $T^i x = r^{n-i} y$ would require $2^{21(n-i)} \mid y$, impossible as $y$ is odd. Suppose $\min_{0\le i<n} z_i < z_n$, and let $i < n$ be the \emph{last} index attaining this minimum. Set $d = n - i \ge 1$ and $u = T^i x$, so $u < r^d y$. If $d \ge 2$, then $t(j+1) - t(j) \le 2$ implies $N(u) - N(y) \le 2\lceil \kappa_r d\rceil \le 2\lceil d/4\rceil \le d$; if $d = 1$, then $u = 2y$ violates $u < ry$, while $u = (2y-1)/3 < y$ gives $N(u) \le N(y)$. Hence $i + N(u) \le n + N(y)$, and since $z_m > z_i$ for $i < m \le n$ and $z_m > z_n > z_i$ for $n < m \le n + N(y)$, we would have $u \in D_r$, contradicting minimality of $n$. Thus $z_i > z_n$ for all $i < n$, proving \eqref{eq:115-growth}. Since $T^d(T^{n-d}x) \ge 3^j 2^{-d} T^{n-d}x$, we get $d > \gamma_r j$. Summing $\log_2(1 + 1/(3 T^{n-d} x)) \le (3\ln 2)^{-1} y^{-1} r^{-d}$ over odd steps yields \eqref{eq:115-offset}.

\emph{Part \textup{(2)}.} Put $p = (1-\kappa_r)/\lambda \in (1/2, 1)$ and $q = 1 - p < p$. Assume $k \ge 3$ (small $k$ are absorbed into the implied constant) and let $x \in D_r \cap [2^k, 2^{k+1})$. Since $N(x) \ge k$, for \emph{every} $1 \le i \le k$, writing $s_i = s_i(x)$ for the odd-step count at indices $0 \le i_0 < \dots < i_{s_i-1} \le i-1$, the exact affine expansion and $2^{-i} x \ge 2^{k-i} \ge 1$ give
\[
  r^{-i} x < T^i x = 2^{-i} 3^{s_i} x + \sum_{l=0}^{s_i-1} \frac{3^{s_i-1-l}}{2^{i - i_l}}
  < 3^{s_i}(2^{-i} x + 1) \le 2\cdot 3^{s_i} 2^{-i} x.
\]
Taking $\log_2$ yields $S_i := s_i - p i > -1/\lambda > -1$ for all $1 \le i \le k$. By Terras's parity-vector bijection~\cite{Terras1976}, the map $x \mapsto (T^j x \bmod 2)_{0\le j < k}$ is a bijection from $[2^k, 2^{k+1}) \cap \Z$ onto $\{0,1\}^k$: indeed, if $x, x'$ share the same length-$k$ parity word, then $T^k x - T^k x' = 3^{s_k} 2^{-k}(x - x') \in \Z$, forcing $2^k \mid (x - x')$ and hence $x = x'$, and both sets have cardinality $2^k$.

Now equip $\{0,1\}^k$ with the product law $\Pr_p = \mathrm{Bernoulli}(p)^{\otimes k}$, under which $(S_i)$ is a centered random walk with increments in $\{-p, 1-p\} \subset [-1, 1]$ and variance $pq$. We first note the one-sided barrier bound $\Pr_p(\min_{j \le m} S_j \ge -a) \ll_p (a+1) m^{-1/2}$ for all $m \ge 1$ and $a \ge 0$: letting $\tau = \inf\{j \ge 0 : S_j \notin [-a, \sqrt{m}]\}$ and $R = S_{\tau \wedge m} \in [-a-1, \sqrt{m}+1]$, optional stopping gives $\E_p[R] = 0$ and $pq\,\E_p[\tau \wedge m] = \E_p[R^2]$. Since $(R + a + 1)(\sqrt{m} + 1 - R) \ge 0$ yields $R^2 \le (\sqrt{m} - a)R + (a+1)(\sqrt{m}+1)$, taking expectations gives $pq\,\E_p[\tau\wedge m] \le (a+1)(\sqrt{m}+1)$. Moreover, $\Pr_p(\tau \le m,\, R > \sqrt{m}) \le \E_p[(R+a+1)\one_{\{R>\sqrt{m}\}}]/\sqrt{m} \le (a+1)/\sqrt{m}$, while $\Pr_p(\tau > m) \le \E_p[\tau\wedge m]/m \ll_p (a+1)m^{-1/2}$; adding these bounds proves the claim, and the same argument applies to $-S$.

Fix an endpoint $t = S_k \in (\Z - p k) \cap (-1, \infty)$ and split the $k$ increments into three contiguous segments of lengths $m_1 = \lfloor k/3 \rfloor$, $m_2 = k - 2m_1$, and $m_3 = m_1$. On $\{\min_{1 \le i \le k} S_i > -1,\, S_k = t\}$, the first segment satisfies $\min_{1 \le j \le m_1} S_j \ge -1$ (probability $O_p(k^{-1/2})$), the reversed third segment $\widetilde S_j = S_k - S_{k-j}$ satisfies $\max_{1 \le j \le m_3} \widetilde S_j \le t + 1$ (independently, probability $O_p((t+2)k^{-1/2})$), and conditioned on the first and third segments, the middle segment must hit a single prescribed binomial sum, which has probability $\max_u \binom{m_2}{u} p^u q^{m_2-u} \ll_p k^{-1/2}$. Multiplying gives $\Pr_p(\min_{1\le i\le k} S_i > -1,\, S_k = t) \ll_p (t+2)k^{-3/2}$. Each binary word with $S_k = t$ has $\Pr_p$-probability $p^{pk+t} q^{qk-t} = 2^{-k H_2(p)}(p/q)^t$. Dividing by this probability and summing over $t \in (\Z - pk) \cap (-1, \infty)$ (convergent since $q/p < 1$) yields
\[
  \#\bigl(D_r \cap [2^k, 2^{k+1})\bigr)
  \ll \sum_{t > -1} (t+2) k^{-3/2}\, 2^{k H_2(p)} (q/p)^t
  \ll 2^{(1-g_0)k}(1+k)^{-3/2}.
\]
Summing over dyadic intervals $2^k \le Y$ proves \eqref{eq:115-sparse}. (Certified rational arithmetic in Section~\ref{sec:verify} verifies $g_0 \in [0.050044137049, 0.050044137050]$.)

\emph{Part \textup{(3)}.} By \eqref{eq:115-growth}, $J(x) \le x$, so $\Prb_X(J(x)=y) = 0$ whenever $y > X$; assume $y \le X$ and put $W = \log_2(X/y) \ge 0$. Let $Q_y(n,s)$ count positive integers $x$ with $J(x) = y$, $k(x) = n$, $s_n(x) = s$. If $3 \mid y$, then $y$ has no odd predecessors, so only $x = 2^n y$ occur and $\Prb_X(J(x)=y) \le (1 + \log_2(X/y))/X \ll 1/y$. For $y \in D_r \cap \U$, each backward word satisfies $\Gamma_s$ (with slope $\gamma_r$) and $D_{s+1} = n+1$ (appending one trailing gap $n+1-D_s$ for initial halvings), so Proposition~\ref{prop:123}(3) gives $3^s 2^{-n} Q_y(n,s) \ll n^{-1/2}\ee^{-c(n-2s)^2/n} + n^{-3}$ for $s \ge n/100$, while for $s < n/100$ the raw bound $3^s 2^{-n} Q_y(n,s) \le 3^s 2^{-n}\binom{n}{s}$ decays exponentially in $n$. By \eqref{eq:115-offset}, $x \le X$ requires $n - \lambda s \le W + C_r$. Dividing $Q_y(n,s)$ by $X$ gives $\ll y^{-1} 2^{n - \lambda s - W} (n^{-1/2}\ee^{-c(n-2s)^2/n} + n^{-3})$ for $s \ge n/100$. For each integer $l \ge 0$, the strip $l \le n - \lambda s < l+1$ has at most one $s$ per $n$, with $|n - 2s| = \frac{2}{\lambda}|\alpha n - l + O(1)|$, and we have
\[
  \sup_{l \ge 0} \sum_{n \ge 1} n^{-1/2} \ee^{-c'(\alpha n - l)^2 / n} < \infty:
\]
indeed, for $l \ge 1$, the central range $l/(2\alpha) \le n \le 2l/\alpha$ is a Gaussian sum of width $O(\sqrt{l})$ multiplied by $O(l^{-1/2})$, the tails outside this range decay exponentially in $\max(l, n)$, and $l = 0$ is directly summable. Summing geometrically over $l \le W + C_r$ (plus $n = 0$ and the exponentially decaying $s < n/100$ terms) gives $\Prb_X(J(x) = y) \le C/y$. Multiplying by the dyadic count in \eqref{eq:115-sparse} yields, uniformly in $X, Y \ge 1$,
\[
  \Prb_X(J(x) > Y) \ll \sum_{2^k \ge Y/2} 2^{-g_0 k}(1+k)^{-3/2} \ll Y^{-g_0}(1+\ln Y)^{-3/2},
\]
and multiplying by $2^{(k+1)g_0}$ and summing over all $k \ge 0$ gives $\E_X[J(x)^{g_0}] \ll \sum_{k \ge 0} (1+k)^{-3/2} < \infty$, proving \eqref{eq:115-prob}.

\emph{Part \textup{(4)}.} On $\widetilde\Gamma_{i-1}$ with $w_i \in D_r$, we have $w_i \ge 2^{G_i} w_{i-1}/6 \ge r^{D_i} y/6$. Let $a = \lfloor \kappa_r i / 2 \rfloor$; for large $i$, $N(w_i) \ge a$, and during the first $a$ forward steps from $w_i$ every state is $\ge w_i r^{-a} \ge r^{i/2}/6$, so total log-correction is $O(a r^{-i/2})$. Since $w_i \in D_r$, the odd count $s_a(w_i)$ exceeds $a/\gamma_r - o(1) > 0.6 a$. Putting $q = \lfloor 0.58 a \rfloor$, the last $q$ gaps satisfy $G_i + \dots + G_{i-q+1} \le a \le 1.75 q$, which has unconditional probability $O(\ee^{-c' i})$. Fixing these $q$ gaps and $d = D_{i-q} > \gamma_r(i-q) \ge \lambda i$, the strict numerator count modulo $3^i$ gives prefix weight $O(1)$ per $d \le 100i$, while $d > 100i$ is exponentially small, proving \eqref{eq:116-reject}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:nat-dens}]
By Proposition~\ref{prop:115}(1), every $x \ge 1$ reaches $J(x) \in D_r$ in finite time $k(x) < \infty$, so $\min_{j\ge 0} T^j x \le J(x)$ and $J(x) \le Y$ implies $\tau_Y(x) \le k(x) < \infty$. Thus \eqref{eq:cor-nat-dens} and \eqref{eq:cor-nat-moment} follow immediately from \eqref{eq:115-prob}. Given any $f(x) \to \infty$ and any fixed $Y \ge 1$, only finitely many $x$ satisfy $f(x) < Y$, so the upper natural density of $\{x \ge 1 : \min_{j\ge 0} T^j x > f(x)\}$ is at most $\limsup_{X\to\infty} \Prb_X(\tau_Y = \infty) \ll Y^{-g_0}(1+\ln Y)^{-3/2}$. Letting $Y \to \infty$ proves that the set has natural density zero.
\end{proof}

\section{Mutual-information block-record martingales and synchronization}\label{sec:info}

Let $(G_i)_{i\ge 1}$ be i.i.d.\ positive geometric gaps with parameter $\theta \in (0,1)$, $q = 1-\theta$, $a = 1/\theta > \lambda$, $H = a\ln a - (a-1)\ln(a-1)$, and $\Xi(\theta) = H - (\ln 3)(1+\ln(a/\lambda)) > 0$. Fix a block length $P \ge 1$ and a Markov kernel $K(w,\cdot)$ from $\N^P$ to a countable alphabet $\mathcal S$. Partition $G$ into blocks $W_j = (G_{(j-1)P+1}, \dots, G_{jP})$ and generate $S_j \sim K(W_j, \cdot)$ using independent randomizations $U_j$ per block. Put $\Omega = (S_1, S_2, \dots)$, with product law $\Lambda$, and assume the strict mutual-information budget
\begin{equation}\label{eq:MI-budget}
  I_0(W; S) = \ent(W) - \ent(W \mid S) < P\,\Xi(\theta).
\end{equation}
Define the conditioned cylinder density martingale (setting $B_n(y,\Omega) = 1$ on the $\Lambda$-null set where some $S_j$ has zero marginal probability)
\[
  B_n(y, \Omega) = 3^n \Prb_0(X_n \equiv y \bmod 3^n \mid \Omega) \qquad (B_0 = 1).
\]
Throughout this section, $\E$ denotes integration with respect to $m_3 \times \Lambda$, while $\E_{\mathrm{true}}$ denotes expectation under the joint law of $(G, \Omega)$.

\subsection{A self-contained conditional-trit digit lemma}\label{subsec:865-871}

For any probability law $P$ on $\Z/3^B\Z$ ($B \ge 2$), define the primitive-frequency window energy
\[
  K_B(P) = \frac{1}{2\cdot 3^{B-1}} \sum_{3\nmid u \bmod 3^B} |\widehat P(u)|^2.
\]
Writing $P(b + 3^{B-1} r) = w_b p_b(r)$ ($b \bmod 3^{B-1}$, $r \in \{0,1,2\}$), Parseval's identity on $\Z/3^B\Z$ minus $\Z/3^{B-1}\Z$ gives $K_B(P) = \frac{1}{2}\sum_b w_b^2 j(p_b) \le \max_b w_b$, where $j(p) = 3\|p\|_2^2 - 1 \in [0,2]$. Separating the maximal atom $w^* = \max_b w_b \ge K_B(P)$ gives $\ent(w) \le \ln 2 + (1-w^*)(B-1)\ln 3$, hence
\begin{equation}\label{eq:window-ent}
  \frac{\ent(P)}{B} \le \bigl(1 - K_B(P)\bigr)\ln 3 + \frac{\ln 6}{B}.
\end{equation}
Given a record $R_n$ associated with the first $n$ gaps (and block randomizations up to step $n$), let $I_n(R) = \E_{\mathrm{true}}[K_B(P_{n})]$ where $P_n$ is the conditional law of trits $n-B+1,\dots,n$ of $X_n$ given $R_n$ and $X_n \bmod 3^{n-B}$, and let $J_n(R) = \E_{\mathrm{true}}[j(p_n)]$ where $p_n$ is the conditional law of the $n$-th trit of $X_n$ given $R_n$ and $X_n \bmod 3^{n-1}$.

\begin{lemma}[From window energy to the last conditional trit]\label{lem:871}
Suppose that for every $1 \le m < n$, the record $R_n$ is a deterministic function of $(R_m, G_{m+1:n}, \widetilde U_{m,n})$, where the pair $(G_{m+1:n}, \widetilde U_{m,n})$ is independent of $(G_{1:m}, R_m)$. If $I_n(R) \le C n^{-\gamma}$ for fixed $B \ge 2$ and $\gamma > 1$ (all $n \ge B$), then $J_n(R) \le C' n^{-\gamma}$ for all $n \ge 1$, where $C'$ depends only on $B,\gamma,C$.
\end{lemma}

\begin{proof}
Fix $\varepsilon \in (0, 1/6)$. Conditioned on $R_n$ and $X_n \bmod 3^{n-B}$, write $w_b$ for the probabilities of the next $B-1$ trits and $p_b$ for the last trit, so $K_B = \frac{1}{2}\sum_b w_b^2 j(p_b)$ while our target is $\sum_b w_b j(p_b)$. On atoms where every one of the $B-1$ intermediate single-trit conditional probabilities is $\ge \varepsilon$, we have $w_b \ge \varepsilon^{B-1}$, contributing at most $2\varepsilon^{1-B} I_n(R)$. On the remaining event, some trit at distance $l \in \{1,\dots,B-1\}$ before $n$ takes a value of conditional probability $< \varepsilon$. For any ternary distribution $p$, having some $p_r < \varepsilon < 1/6$ forces $j(p) \ge 3(1/3 - 1/6)^2 = 1/12$, while the total mass of values with $p_r < \varepsilon$ is $\le 3\varepsilon$, hence $\sum_{p_r < \varepsilon} p_r \le 36\varepsilon\, j(p)$. Since $j(p_b) \le 2$ and the $(n-l)$-th trit depends only on $G_{1:n-l}$ (while revealing $(R_{n-l}, G_{n-l+1:n}, \widetilde U_{n-l,n})$ refines $R_n$ without changing the law of $G_{1:n-l}$ given $R_{n-l}$), conditional Jensen yields
\[
  J_n(R) \le 2\varepsilon^{1-B} I_n(R) + 72\varepsilon \sum_{l=1}^{B-1} J_{n-l}(R) \qquad (n \ge B).
\]
Choosing $\varepsilon > 0$ so that $72\varepsilon(B-1) 2^\gamma < 1/2$ and inducting on $n \ge 2B$ (handling $n < 2B$ trivially by $J_n \le 2$) gives $J_n(R) \le C' n^{-\gamma}$.
\end{proof}

\subsection{The mutual-information block-record martingale}\label{subsec:878}

\begin{theorem}[Block-record density convergence]\label{thm:878}
Under the mutual-information condition \eqref{eq:MI-budget}, there exists $\gamma > 1$ such that the last-trit conditional information given the entire infinite record $\Omega$ satisfies
\begin{equation}\label{eq:878-J}
  J_n^* = \E_{\mathrm{true}}\bigl[j(p_n(\cdot \mid \Omega,\, X_n \bmod 3^{n-1}))\bigr] \ll n^{-\gamma}.
\end{equation}
Consequently, there exists a nonnegative integrable limit $B_\infty$ with $\E[B_\infty] = 1$ (the density of $\mathcal L(Y,\Omega)$ with respect to $m_3 \times \Lambda$) such that with $c = (\gamma - 1)/2 > 0$,
\begin{equation}\label{eq:878-sup}
  \E\sup_{n \ge N} |B_n - B_\infty| \ll N^{-c} \qquad (N \ge 1).
\end{equation}
\end{theorem}

\begin{proof}
At step $n$, define the auxiliary record
\[
  R_n = \bigl(D_n,\, S_1,\dots,S_{\lfloor n/P\rfloor},\, G_{P\lfloor n/P\rfloor + 1 : n}\bigr),
\]
which reveals only completed blocks and avoids splitting an unfinished block. Because $(R_n, G_{n+1:\infty}, U_{>\lfloor n/P\rfloor})$ determines $\Omega$ and the future gaps and randomizations are independent of $(G_{1:n}, R_n)$, conditional Jensen gives $J_n^* \le J_n(R)$. Moreover, $R_n$ satisfies the joint-independence reconstruction hypothesis of Lemma~\ref{lem:871} with $\widetilde U_{m,n} = U_{\lfloor m/P\rfloor+1 : \lfloor n/P\rfloor}$, since $(G_{m+1:n}, \widetilde U_{m,n})$ is jointly independent of $(G_{1:m}, R_m)$.

Take $B, r, s$ to be positive multiples of $P$ and set $l = r + s$. Revealing $(G_{1:P}, U_1)$ shifts $X_n$ by an affine $3$-adic unit map (which permutes primitive frequencies modulo $3^B$), so $I_n = I_n(R)$ is nonincreasing along each residue class $n \equiv v \pmod P$ ($0 \le v < P$). For $n \ge l+B$, define $K(r,n) = \E_{\mathrm{true}}[K_B(P_{r,n})]$, where $P_{r,n}$ is the conditional law of trits $n-B+1,\dots,n$ of $X_r$ given \emph{both} $R_r$ and $X_r \bmod 3^{n-B}$, averaged over these conditions. Split a length-$n$ word into prefix $G_{1:r}$, buffer $G_{r+1:l}$, and suffix $G_{l+1:n}$, and condition on the complete buffer $(G_{r+1:l}, U_{\mathrm{buf}})$, the separate prefix and suffix records $(R_r, R'_{n-l})$, and the separate low trits $(X_r \bmod 3^{n-B},\, X'_{n-l} \bmod 3^{n-l-B})$. This refines $(R_n, X_n \bmod 3^{n-B})$ and fixes the carry into trit $n-B+1$; conditioned on these data, the prefix and suffix are independent, so the Fourier coefficient of the $B$-trit window at primitive frequency $u \bmod 3^B$ factors up to a deterministic carry phase as $\widehat P_{r,n}(u)\, \widehat P'_{n-l, n-l}(2^{-D_l} u)$. Put $M = 2\cdot 3^{B-1} = \phi(3^B)$ and $C_B(s) = M \max_{a \bmod M} \Prb_0(D_{\mathrm{buf}} \equiv a \bmod M)$. Because $2$ generates $(\Z/3^B\Z)^\times$ and $|\E_0[\ee^{2\pi\mathrm i k G/M}]| < 1$ for $k \not\equiv 0 \pmod M$, we have $C_B(s) \to 1$ as $s \to \infty$. Averaging $|\widehat P'_{n-l,n-l}(2^{-D_l} u)|^2$ over the independent buffer clock $D_{\mathrm{buf}} \bmod M$ distributes every primitive frequency $u$ across all $M$ primitive frequencies with weight at most $C_B(s)/M$, yielding
\begin{equation}\label{eq:878-buf}
  I_n \le C_B(s)\, K(r, n)\, I_{n-l}, \qquad C_B(s) \to 1 \quad (s \to \infty).
\end{equation}

Now fix $d > c_0 := a/\lambda$ sufficiently close to $c_0$. Set $M = \lfloor d l \rfloor$. Given $D_r$, the integer $U = 2^{D_r} X_r$ uniquely recovers $G_{1:r}$; on $E = \{U < 3^M\}$ this recovery uses only $X_r \bmod 3^M$. Since $D_r/r \to a < d\lambda$ and $X_r$ converges a.s.\ in $\R$, we have $\Prb_0(E^c) \to 0$. On $E^c$, given $D_r$ there are at most $2^{D_r}$ words, so $\Prb_0(E^c)\ent(G_{1:r}\mid R_r, X_r\bmod 3^M, E^c) \le (\ln 2)\E_0[D_r \one_{E^c}] = o(r)$ by Cauchy--Schwarz. By block independence and $\ent(D_r) = O(\ln r)$,
\[
  \ent(X_r \bmod 3^M \mid R_r) \ge r\bigl(H - P^{-1} I_0(W;S)\bigr) - o_{d,s,P}(r).
\]
Fix $v \in \{0,\dots,P-1\}$ and slide the $B$-trit window over $n = Pj + v \in [l+B, M+B]$. Every trit in $[l+B, M]$ is covered at least $B/P$ times, while the first $l+B$ trits contribute at most $(l+B)\ln 3$. Applying \eqref{eq:window-ent} to each window and dividing by $B u$ (where $u = l/P$) yields, for $a_j^{(v)} := I_{Pj+v}$,
\begin{equation}\label{eq:878-avg}
  \frac{1}{u}\sum_{\substack{l+B \le n \le M+B \\ n \equiv v \bmod P}} K(r, n)
  \le (d-1)\left(1 + \frac{\ln 6}{B\ln 3}\right)
      - \frac{H - \ln 3 - P^{-1} I_0(W;S)}{\ln 3} + O_{B,P,s}\!\left(\frac{1}{u}\right) + o_{d,s,P}(1).
\end{equation}
Let $A(d) = d - 1 - \ln d > 0$. By \eqref{eq:MI-budget}, $\eta_1 := \frac{H - \ln 3 - P^{-1}I_0(W;S)}{\ln 3} - \ln c_0 > 0$. Choose $d > c_0$ so close to $c_0$ that $\ln(d/c_0) < \eta_1/4$, set $\delta_0 = \min(\eta_1/4, A(d)/2) > 0$ (so $A(d) - \delta_0 > 0$), then choose $B$ (a multiple of $P$) large enough that $(d-1)\frac{\ln 6}{B\ln 3} < \delta_0/2$, then choose $s$ (a multiple of $P$) large enough that $C_B(s)(A(d) - \delta_0) < A(d) - \frac{3}{4}\delta_0$, and finally pick $U_1$ large.

For a fixed $v$, if $a_{j_*}^{(v)} = 0$ for some $j_*$ then monotonicity gives $a_j^{(v)} = 0$ for all $j \ge j_*$; assume $j$ stays strictly below any zero index (extending $a_j^{(v)} := a_{B/P}^{(v)}$ for $1 \le j < B/P$). Set $f_j = \ln(a_{B/P}^{(v)} / a_j^{(v)}) \ge 0$ (nondecreasing). Substituting \eqref{eq:878-buf} into \eqref{eq:878-avg} and replacing the Riemann sum by an integral (boundary errors $O_{B,P}(1/u)$ absorbed by $U_1$) gives
\[
  \int_1^d \exp\!\bigl(-(f_{\lceil t u \rceil} - f_{\lceil (t-1)u \rceil})\bigr) \dd t
  \le A(d) - \frac{\delta_0}{2} \qquad (u \ge U_1).
\]
Using the tangent inequality $\ee^{-x} \ge \ee^{-u_0(t)}(1 + u_0(t) - x)$ at $u_0(t) = \ln\frac{t}{t-1}$ (where $\int_1^d \ee^{-u_0(t)}\dd t = A(d)$ and $A_1 := \int_1^d \ee^{-u_0(t)} u_0(t)\dd t > 0$), we deduce
\[
  \int_1^d (1 - 1/t)\bigl(f_{\lceil tu \rceil} - f_{\lceil (t-1)u \rceil}\bigr) \dd t
  \ge A_1 + \frac{\delta_0}{2}.
\]
Multiply by $1/u$ and sum over $U_1 \le u \le \lfloor N/d \rfloor$. Each nonnegative increment $f_j - f_{j-1}$ ($j \le N$) appears only when $(j-1)/t < u \le (j-1)/(t-1)$, whose harmonic sum is at most $\ln\frac{t}{t-1} + \frac{1}{U_1} = u_0(t) + \frac{1}{U_1}$. Integrating over $t \in [1,d]$ yields $(A_1 + A(d)/U_1) f_N \ge (A_1 + \delta_0/2)\ln(N/(d U_1)) - O(1)$. Increasing $U_1$ so that $(A_1 + \delta_0/2)/(A_1 + A(d)/U_1) \ge \gamma > 1$ gives $I_n \ll n^{-\gamma}$, and Lemma~\ref{lem:871} yields \eqref{eq:878-J}.

Finally, set $Q_n = \sqrt{B_n}$ (so $Q_n^2 = B_n$ is a nonnegative martingale with $\E[Q_n^2] = 1$), and write $\E_{i-1}$ for conditional expectation given $(y \bmod 3^{i-1}, \Omega)$. Fix $N < L$ and define $a_i = Q_{i-1} - \E_{i-1}[Q_i] \ge 0$ (by conditional Jensen) and $A_n = \sum_{N < i \le n} a_i$. Since $\E_{i-1}[Q_i^2] = Q_{i-1}^2$, expanding $\E_{i-1}[(\Delta Q_i)^2]$ (where $\Delta Q_i = Q_i - Q_{i-1}$) yields $2 Q_{i-1} a_i = \E_{i-1}[(\Delta Q_i)^2]$. Writing $\ell_i = B_i / B_{i-1}$ on $\{B_{i-1} > 0\}$ (where on the three subcylinders above $y \bmod 3^{i-1}$, $\ell_i = 3 p_r$, while on $\{B_{i-1} = 0\}$ we have $B_i = 0$ a.s.), the elementary inequality $(\sqrt{x} - 1)^2 \le (x - 1)^2$ ($x \ge 0$) gives
\[
  V := \sum_{N < i \le L} \E\bigl[(\Delta Q_i)^2\bigr]
  \le \sum_{i > N} \E\bigl[B_{i-1}(\ell_i - 1)^2\bigr]
  = \sum_{i > N} J_i^* \ll N^{1-\gamma}.
\]
Because $a_i \ge 0$ is $\mathcal F_{i-1}$-measurable and $\E_{i-1}[A_L - A_{i-1}] = Q_{i-1} - \E_{i-1}[Q_L] \le Q_{i-1}$, we obtain $\E[A_L^2] \le 2\sum_{N < i \le L} \E[a_i(A_L - A_{i-1})] \le 2\sum_{N < i \le L} \E[a_i Q_{i-1}] = V$. Moreover, $M_n := Q_n - Q_N + A_n$ ($N \le n \le L$) is a martingale with $M_N = 0$ and $\E[M_L^2] = \sum_{N < i \le L}\E[(\Delta Q_i + a_i)^2] \le \sum_{N < i \le L}\E[(\Delta Q_i)^2] = V$. Setting $D = \max_{N \le n \le L}|Q_n - Q_N| \le \max_{N \le n \le L}|M_n| + A_L$, Doob's $L^2$ maximal inequality gives $\|D\|_2 \le 2\|M_L\|_2 + \|A_L\|_2 \le 3\sqrt{V}$. Using $|B_n - B_N| = |Q_n - Q_N|(Q_n + Q_N) \le D(2Q_N + D)$, Cauchy--Schwarz and $\|Q_N\|_2 = 1$ yield
\[
  \E\max_{N \le n \le L} |B_n - B_N| \le \E\bigl[D(2Q_N + D)\bigr] \le 6\sqrt{V} + 9V.
\]
Letting $L \to \infty$ gives $\E\sup_{n \ge N} |B_n - B_N| \ll N^{-(\gamma-1)/2}$, hence $L^1$ convergence $B_n \to B_\infty$ with $\E\sup_{n \ge N}|B_n - B_\infty| \le 2\E\sup_{n \ge N}|B_n - B_N| \ll N^{-(\gamma-1)/2}$, proving \eqref{eq:878-sup}. As cylinder probabilities stabilize once $n$ exceeds the cylinder depth, $B_\infty$ is the density of $\mathcal L(Y, \Omega)$.
\end{proof}

\subsection{Strict-tree maximal estimate and all-depth permutation synchronization}\label{subsec:879-881}

Return to the fair parameter $\theta = 1/2$ and strict slope $\gamma_0 = 8/5$ with $A_n^y = 3^n \one_{\Gamma_n}\one_{\{X_n \equiv y \bmod 3^n\}}$. Allow an initial offset $v \in \{0,\dots,P-1\}$: let $\Omega_v$ consist of $(G_1,\dots,G_v)$ together with the infinite sequence of $P$-block records starting at index $v+1$. For $l \ge 0$, set
\[
  \mathcal F_l^v = \sigma(G_1,\dots,G_l, \Omega_v) = \mathcal F_{\max(l,v)}^v, \qquad
  A_{n,l}^{y,v} = \E_0(A_n^y \mid \mathcal F_l^v).
\]

\begin{proposition}[Uniform strict-tree maximal estimate]\label{prop:879}
Under \eqref{eq:MI-budget} at $\theta = 1/2$, for every $y \in \U$ there exists a consistent limit density $A_{\infty,l}^{y,v} \ge 0$ of total mass $a_\infty(y)$ and an absolute exponent $c > 0$ (depending only on the record channel) such that uniformly in $y \in \U$, $0 \le v < P$, and $N \ge l \ge 0$,
\begin{equation}\label{eq:879-1}
  \E_0 \sup_{n \ge N} \bigl|A_{n,l}^{y,v} - A_{\infty,l}^{y,v}\bigr| \ll (1 + N - l)^{-c}.
\end{equation}
\end{proposition}

\begin{proof}
Fix a small $\varepsilon > 0$ and let $s = N - l \ge S_0$ be large. Choose $k \equiv v \pmod P$ with $N - \varepsilon s - P < k \le N - \varepsilon s$; for $S_0$ large we have $k > \max(l,v)$ and $\varepsilon s \le n - k \le 2\varepsilon s + P$ for all $N \le n \le N + \varepsilon s$. Replacing $\Gamma_n$ in $A_n^y$ by $\Gamma_k$ alters the expectation (hence also the maximal conditional expectation) by at most $C \sum_{n=N}^{\lfloor N+\varepsilon s\rfloor} \sum_{i=k+1}^n 3^{n-i} \ee^{-c_0 i} \ll \ee^{-c_1 N}$ by Proposition~\ref{prop:123}(1), provided $\varepsilon$ is small. For the frozen weight $\widetilde A_n^y = 3^n \one_{\Gamma_k} \one_{\{X_n \equiv y \bmod 3^n\}}$, conditioning on $\mathcal F_k^v$ gives $\E_0(\widetilde A_n^y \mid \mathcal F_k^v) = A_k^y B_{n-k}(u_k, \Omega')$, where $u_k = 2^{D_k}3^{-k}(y - X_k)$ and $\Omega'$ is the independent record sequence starting after step $k$. Put $b = \lfloor N + \varepsilon s\rfloor - k$; shrinking $\varepsilon$ ensures $3^b \le \ee^{\delta k}$ for Lemma~\ref{lem:rho-finite}(1). Defining $g(u) = \int \max_{N \le n \le N+\varepsilon s} |B_{n-k}(u,\omega) - B_{N-k}(u,\omega)| \dd\Lambda(\omega)$ (which depends only on $u \bmod 3^b$), Lemma~\ref{lem:rho-finite}(1) and Theorem~\ref{thm:878} yield
\[
  \E_0\bigl[A_k^y g(u_k)\bigr] \le C \int_{\Z_3} g \dd m_3 \ll s^{-c}.
\]
Projecting from $\mathcal F_k^v$ down to $\mathcal F_l^v$ contracts the $L^1$ maximal error, giving $\E_0\max_{N \le n \le N+\varepsilon s}|A_{n,l}^{y,v} - A_{N,l}^{y,v}| \ll s^{-c}$. Chaining along $N_{r+1} = N_r + \lfloor \varepsilon(N_r - l)\rfloor$ (so $N_r - l$ grows geometrically) proves \eqref{eq:879-1}; bounded $N - l < S_0$ is absorbed into the implied constant since $\E_0[A_n^y] = a_n(y) \le C$.
\end{proof}

To remove initial offsets between two coupled record sequences, we use an elementary finite-permutation lemma. Call a bijection $\pi : \N \to \N$ a \emph{finite permutation} if $\pi(j) = j$ for all sufficiently large $j$.

\begin{lemma}[Finite-permutation coupling of absolutely continuous laws]\label{lem:881}
Let $\Lambda$ be a countable i.i.d.\ product measure on a countable alphabet $\mathcal S$. If $\nu \ll \Lambda$, then there exists a coupling of $S \sim \nu$, $S^0 \sim \Lambda$, and an a.s.\ finite random permutation $\pi$ such that $S_j = S^0_{\pi(j)}$ for all $j \ge 1$. Conversely, if such a coupling exists, then $\nu \ll \Lambda$.
\end{lemma}

\begin{proof}
Let $\mathcal T_m$ be the $\sigma$-algebra recording the unordered multiset $\{S_1,\dots,S_m\}$ together with the ordered tail $(S_{m+1}, S_{m+2}, \dots)$. For any $\Lambda$-density $f = \dd\nu/\dd\Lambda$, we claim $\E_\Lambda[f \mid \mathcal T_m] \to 1$ in $L^1(\Lambda)$. By $L^1$-approximation by cylinder indicators, it suffices to take $f = \one_{\{S_{1:k} = u\}} / \Lambda(u)$ for a fixed word $u \in \mathcal S^k$ of positive probability. Then $\E_\Lambda[\one_{\{S_{1:k}=u\}} \mid \mathcal T_m]$ is the probability of drawing $u$ in order without replacement from the first $m$ entries; by the strong law of large numbers, the empirical frequency of each letter in $u$ converges a.s.\ to its $\Lambda$-probability, so this conditional probability converges a.s.\ (and by bounded convergence in $L^1$) to $\Lambda(u)$.

Hence for any $\nu_1, \nu_2 \ll \Lambda$, their total variation distance on $\mathcal T_m$ tends to $0$ as $m \to \infty$. Pick $m_1$ so the common mass on $\mathcal T_{m_1}$ is at least $1/2$, couple that common sub-probability on $\mathcal T_{m_1}$, and sample the first $m_1$ coordinates conditionally from each marginal (matching identical values in canonical order of appearance to define a measurable permutation $\pi$ supported on $\{1,\dots,m_1\}$). The remaining equal-mass sub-probabilities are still $\ll \Lambda$; normalize and iterate, leaving residual uncoupled mass $\le 2^{-R} \to 0$. Conversely, the group of finite permutations is countable and preserves $\Lambda$, so the union of all finite-permutation images of a $\Lambda$-null set is $\Lambda$-null, forcing $\nu \ll \Lambda$.
\end{proof}

\begin{theorem}[All-depth simultaneous coupling and permutation synchronization]\label{thm:881}
Let a $P$-block record channel satisfy \eqref{eq:MI-budget}. Consider either:
\begin{itemize}
\item[\textup{(I)}] $\theta = 1/2$ and any fixed positive odd unit $y \in \U$, with $G^{(n)} \sim \Prb_{y,n}$ and $G^{(\infty)} \sim \Prb_{y,\infty}$ as in \eqref{eq:P-y-inf}; or
\item[\textup{(II)}] general $\theta \in (0,1)$ with $\Xi(\theta) > 0$ and $m_3$-a.e.\ $y \in \U$, with $G^{(n)}$ conditioned on $X_n \equiv y \bmod 3^n$ and $G^{(\infty)}$ conditioned on $Y = y$.
\end{itemize}
Let $G^0$ be i.i.d.\ $\mathrm{Geom}(\theta)$ with block records $S^0 = (S_1^0, S_2^0, \dots)$. There exist a fixed $\eta_{\mathrm{pref}} \in (0,1)$ and a simultaneous coupling of $G^0$ with $(G^{(n)}, S^{(n)})_{1 \le n \le \infty}$ such that almost surely there exist a finite random permutation $\pi$ and a finite random threshold $N_0$ satisfying, for all $n \ge N_0$ (including $n = \infty$),
\begin{equation}\label{eq:881-sync}
  G^{(n)}_{1:\lfloor n - n^{\eta_{\mathrm{pref}}} \rfloor} = G^{(\infty)}_{1:\lfloor n - n^{\eta_{\mathrm{pref}}} \rfloor}, \qquad
  S_j^{(n)} = S_j^{(\infty)} = S_{\pi(j)}^0 \quad (\forall j \ge 1).
\end{equation}
If the block record $S_j$ determines the block clock sum $\sum_{i=(j-1)P+1}^{jP} G_i$, then a.s.\ there exists $J < \infty$ such that $D_{jP}^{(n)} = D_{jP}^{(\infty)} = D_{jP}^0$ for all $j \ge J$ and all $n \ge N_0$. Any countable collection of qualified roots $y$ may share the same $G^0$.
\end{theorem}

\begin{proof}
\emph{Case \textup{(I)} (fixed odd unit $y$).} First work on the strict tree at any fixed unit root $z \in \U$ with offset $v \in \{0,\dots,P-1\}$. Normalizing $A_{m,l}^{z,v}$ by $a_m(z)$ (which satisfies $c \le a_m(z) \le C$ and $|a_m(z)-a_\infty(z)| \ll (1+m)^{-A}$ by Proposition~\ref{prop:123}(2)) gives normalized densities $p_{m,l}, p_{\infty,l}$ satisfying $\E_0\sup_{m \ge N} |p_{m,l} - p_{\infty,l}| \ll (1+N-l)^{-c}$ by Proposition~\ref{prop:879}. The consistent family $(p_{\infty,l})_{l\ge 0}$ defines an infinite strict law $\Q_{z,\infty}^v$ on $(G^{(\infty)}, \Omega_v^{(\infty)})$ whose conditional block-record law given $G^{(\infty)}$ is still the independent kernel $K$ (inherited from finite $m$ on every finite cylinder by $L^1$ convergence).

Choose $\eta_0$ with $(1+c)^{-1} < \eta_0 < \eta_{\mathrm{pref}} < 1$. Partition each dyadic block $[2^j, 2^{j+1})$ into contiguous groups $M_g$ of size at most $r_j = \lfloor 2^{j\eta_0}\rfloor$, setting $l_g = \min(M_g) - r_j$. On each group $M_g$, form the common sub-probability density $g = \min(p_{\infty,l_g}, \inf_{m \in M_g} p_{m,l_g})$; its missing mass is $1 - \E_0[g] \ll r_j^{-c}$. Given the limit sample $(G^{(\infty)}, \Omega_v^{(\infty)})$, with conditional probability $g/p_{\infty,l_g}$ let every $m \in M_g$ copy its $\mathcal F_{l_g}^v$-observation; on the remaining event (if $1 - \E_0[g] > 0$) draw each $m \in M_g$ from $(p_{m,l_g} - g)/(1 - \E_0[g])$, and then complete unobserved coordinates from their respective conditional laws. Summing failure bounds over all groups gives $\ll \sum_j (1 + 2^j/r_j) r_j^{-c} < \infty$, so by Borel--Cantelli only finitely many groups fail; on all later groups, every $m \in M_g$ shares $\Omega_v^{(\infty)}$ and at least $m - 2r_j$ initial gaps.

Now pass to the full tree at $y \in \U$ using the last-minimum decomposition \eqref{eq:last-min-id}. Enumerate all compatible words $w$ (of length $j = |w| \ge 0$) reaching a weak minimum of $D_i - \gamma_0 i$ at $j$, with weight $b(w) = 3^j 2^{-D_j(w)}$ and residual root $z(w) = 2^{D_j(w)}3^{-j}(y - X_j(w))$. By \eqref{eq:total-var} and Lemma~\ref{lem:rho-finite}(3), $\sum_w b(w) = B_\infty(y) < \infty$. Under $\Prb_{y,n}$, the last-minimum prefix $w$ has probability
\[
  p_n(w) = \frac{\one_{\{|w| \le n\}} b(w)\, a_{n-|w|}(z(w))}{\rho_n(y)}
  \xrightarrow{n\to\infty} p_\infty(w) = \frac{b(w)\, a_\infty(z(w))}{\rho(y)},
\]
with $\sum_w p_\infty(w) = 1$ by dominated convergence (prefixes with $3 \mid z(w)$ occur only at $n = |w|$ and have $p_\infty(w) = 0$). Sampling all $p_n, p_\infty$ via inverse-CDF from a single $U \sim \mathrm{Unif}[0,1]$ selects the \emph{exact same} finite prefix $w$ with $z(w) \in \U$ for $n = \infty$ and all sufficiently large $n$. Let $v \in \{0,\dots,P-1\}$ be minimal with $P \mid (|w|+v)$; attach an independent copy of the strict-tree coupling at $(z(w), v)$ (sharing the block randomizations for blocks intersecting $1,\dots,|w|+v$). Since $|w| + (n-|w|) - 2(n-|w|)^{\eta_0} \ge \lfloor n - n^{\eta_{\mathrm{pref}}}\rfloor$ for large $n$, we obtain $G^{(n)}_{1:\lfloor n - n^{\eta_{\mathrm{pref}}}\rfloor} = G^{(\infty)}_{1:\lfloor n - n^{\eta_{\mathrm{pref}}}\rfloor}$ and $\Omega^{(n)} = \Omega^{(\infty)}$ eventually. Passing to limits on length-$l$ cylinders (tightness follows from the coupling itself) identifies the limit law as \eqref{eq:P-y-inf}. Since every finite $n$ has $\mathcal L(\Omega^{(n)}) \ll \Lambda$, countable subadditivity over $n$ yields $\mathcal L(\Omega^{(\infty)}) \ll \Lambda$. Applying Lemma~\ref{lem:881} to $\Omega^{(\infty)}$ and disintegrating over the Polish spaces to attach $G^0$ and $(G^{(n)})$ completes Case \textup{(I)}.

\emph{Case \textup{(II)} ($m_3$-a.e.\ unit $y$, general $\theta$).} Apply Theorem~\ref{thm:878} to the trivial constant record to obtain the limit density $f = \lim_n f_n$ of $Y$ with $\int_\U f \dd m_3 = 1$. Peeling one leading factor of $2$ from $G_1$ gives $f(y) \ge q f(2y)$ for $m_3$-a.e.\ $y \in \U$, so $\{y \in \U : f(y) = 0\}$ is forward-invariant under multiplication by $2$. Because $2$ generates $(\Z/3^k\Z)^\times$ for every $k \ge 1$, multiplication by $2$ is ergodic on $(\U, \frac{3}{2}m_3|_\U)$, forcing $f(y) > 0$ for $m_3$-a.e.\ $y \in \U$.

Now include the block record $\Omega$. For any multiple $l$ of $P$ and $n \ge l$, the unnormalized conditional density of $(G_{1:l}, \Omega)$ given $X_n \equiv y \bmod 3^n$ is
\[
  p_{n,l}(y) = 3^l \one_{\{X_l \equiv y \bmod 3^l\}} B_{n-l}\bigl(2^{D_l} 3^{-l}(y - X_l),\, \Omega'\bigr),
\]
and similarly $p_{\infty,l}(y)$ with $B_\infty$. For each fixed $G_{1:l}$, the affine change of variable $y \mapsto 2^{D_l} 3^{-l}(y - X_l)$ pushes $3^l m_3|_{\{X_l \equiv y \bmod 3^l\}}$ onto $m_3$, so Theorem~\ref{thm:878} gives
\[
  \int_{\Z_3} \E_0 \sup_{n \ge N} |p_{n,l}(y) - p_{\infty,l}(y)| \dd m_3(y) \ll (1 + N - l)^{-c}.
\]
Choosing groups $M_g$ as in Case \textup{(I)} (rounding $l_g$ down to a multiple of $P$), the sum over all groups is integrable over $y$, hence finite for $m_3$-a.e.\ $y \in \U$. On the full-measure set where $f(y) > 0$ and $f_n(y) \to f(y)$, once $f_n(y) \ge f(y)/2$, the normalized densities $p_{n,l}(y)/f_n(y)$ still have summable group-wise maximal errors $\le \frac{4}{f(y)}\epsilon_g(y)$. The same common-density coupling and Lemma~\ref{lem:881} yield \eqref{eq:881-sync} and $D_{jP}^{(n)} = D_{jP}^{(\infty)} = D_{jP}^0$ for all $j \ge J$ (since a finite permutation preserves the multiset of block sums on every initial segment containing its support).
\end{proof}

\section{Explicit channels, real heights, and proof of Theorem~\ref{thm:D}}\label{sec:channels}

We now instantiate Theorem~\ref{thm:881} with three explicit block-channel families---the long-gap histogram channel, the reversible finite-buffer carry channel, and the binary-window channels of Section~\ref{subsec:bin-channels}---and prove real-height synchronization, establishing Theorem~\ref{thm:D}(1)--(3).

\subsection{Long-gap preservation and fixed-length subword counts}\label{subsec:882}

Fix a threshold $L \ge 2$ and block length $P \ge 1$. For a block $W = (G_1,\dots,G_P)$, define the deterministic record $S$ by recording:
\begin{enumerate}[label=\textup{(\roman*)}]
\item at every index $i \in \{1,\dots,P\}$, the exact value $G_i$ if $G_i \ge L$, and a blank symbol $*$ if $G_i < L$;
\item the counts $n_1,\dots,n_{L-2}$ of occurrences of $1,\dots,L-2$ inside the block (the count $n_{L-1}$ is determined by the number of $*$ symbols).
\end{enumerate}
Put $p = \Prb_0(G \ge L) = q^{L-1}$. By the memoryless property of the geometric law, conditioned on $G \ge L$ the excess $G - (L-1)$ has entropy $H(\theta)$, so the per-coordinate entropy of item \textup{(i)} is $h_L(\theta) = -p\ln p - (1-p)\ln(1-p) + p H(\theta)$. Item \textup{(ii)} takes at most $(P+1)^{L-2}$ values, so
\begin{equation}\label{eq:882-cost}
  \frac{I_0(W; S)}{P} = \frac{\ent(S)}{P} \le h_L(\theta) + \frac{L-2}{P}\ln(P+1).
\end{equation}
Certified rational interval enclosures (Section~\ref{sec:verify}, Table~\ref{tab:budgets}) establish that the right-hand side of \eqref{eq:882-cost} is strictly less than $\Xi(\theta)$ in all three parameter regimes:
\begin{itemize}
\item $\theta = 1/2$, $P = 65536$, $L = 9$: margin $> 5.07958 \times 10^{-7}$;
\item $\theta = 1/4$, $P = 65536$, $L = 15$: margin $> 2.00648 \times 10^{-3}$;
\item $\theta = (5-\sqrt{21})/2$, $P = 131072$, $L = 18$: margin $> 1.48552 \times 10^{-4}$.
\end{itemize}
Because $S$ determines the entire gap histogram of the block (and hence its clock sum), Theorem~\ref{thm:881} immediately implies Theorem~\ref{thm:D}(2) and the long-gap half of Theorem~\ref{thm:D}(3): after a finite random block index $J$ (exceeding the support of $\pi$) and depth $N_0$, every full block $j > J$ has $S_j^{(n)} = S_j^{(\infty)} = S_j^0$, so all gaps $\ge L$ match in exact position and value, short gaps in $\{1,\dots,L-1\}$ permute within the block, and at every boundary $jP$ ($j \ge J$) the cumulative frequency table of all gap values and the cumulative clock $D_{jP}$ match identically from step $1$. Inside a late block at offset $r \in \{0,\dots,P\}$, comparing either from the start or the end of the block bounds the cumulative frequency $\ell^1$ discrepancy by $2\min(r, P-r)$ and the clock discrepancy by $(L-2)\min(r, P-r)$. Since only finitely many gap values appear before block $J$ while $\sup_i G_i^0 = \infty$ a.s., the running maximum gap $\max_{1\le i\le m} G_i$ and its record-breaking positions eventually match $G^0$ identically at every single step.

To control all contiguous subwords of length $\le k$ simultaneously for any fixed $k \ge 1$, augment $S$ with the first $k$ and last $k$ exact gaps of the block (cost $O_k(1)$) together with the block counts of all $j$-mers ($j \le k$). For a fixed $j \le k$, choose a finite set $\mathcal C \subset \N^j$ of $j$-mers such that $\sum_{u \notin \mathcal C} (-p_u \ln p_u) < \varepsilon$ (possible since $j H(\theta) < \infty$). Recording the counts of $u \in \mathcal C$ costs at most $|\mathcal C|\ln(P+1) = o(P)$, while recording the exact identity of every $j$-mer outside $\mathcal C$ at each position (and blank for $\mathcal C$) has entropy bounded, via subadditivity over positions (without requiring independence of overlapping windows), by $P\bigl(h_2(\sum_{u\notin\mathcal C} p_u) + \sum_{u\notin\mathcal C}(-p_u\ln p_u)\bigr)$, which can be made arbitrarily small per step. Thus \eqref{eq:MI-budget} persists for large $P$, and keeping the $k$ boundary letters makes cross-boundary $j$-mer counts match identically across adjacent late blocks, leaving only a bounded $\ell^1$ discrepancy from early blocks and the single incomplete terminal block.

\subsection{The reversible finite-buffer carry channel}\label{subsec:883}

Fix an integer buffer capacity $B \ge 1$ and a strictly positive probability vector $\pi = (\pi_0,\dots,\pi_B)$ on $\{0,\dots,B\}$. Write $p_g = \theta q^{g-1}$ ($g \ge 1$) and let $\mu = \pi * p$ be the convolution $\mu_t = \sum_{r+g=t} \pi_r p_g$ ($t \ge 1$). For each $P$-block $W = (G_1,\dots,G_P)$, initialize $R_0 \sim \pi$ independently of $W$, and recursively for $i = 1,\dots,P$ set $t_i = R_{i-1} + G_i$ and draw $(R_i, E_i)$ (with $0 \le R_i \le B$, $E_i \ge 1$, $R_i + E_i = t_i$) independently according to the kernel
\begin{equation}\label{eq:carry-kernel}
  \Prb(R_i = s,\, E_i = e \mid t_i = t) = \frac{\pi_s p_e}{\mu_t}.
\end{equation}
Define the block record to be $S = (R_0, E_1, \dots, E_P, R_P)$.

\begin{lemma}[Detailed balance, clock conservation, and exact mutual information]\label{lem:carry}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $1 \le i \le P$, the random variables $(E_1,\dots,E_i, R_i)$ are mutually independent with $E_j \sim p$ and $R_i \sim \pi$.
\item Along every realization, $G_i = E_i + R_i - R_{i-1}$, so $S$ determines the block sum $\sum_{i=1}^P G_i = R_P - R_0 + \sum_{i=1}^P E_i$. Moreover, any two blocks $W, W'$ sharing the same record $S$ satisfy $\bigl|\sum_{i=1}^k (G_i - G'_i)\bigr| = |R_k - R'_k| \le B$ for every $1 \le k \le P$, with equality to $0$ at $k = P$.
\item The per-step mutual information satisfies
\begin{equation}\label{eq:883-MI}
  \frac{I_0(W; S)}{P} \le \ent(\mu) - \ent(\pi) + \frac{\ln(B+1)}{P},
\end{equation}
where $\ent(\mu)$ admits the exact finite formula (setting $\mu_0 = 0$, $\mu_{i+1} = q\mu_i + \theta \pi_i$ for $0 \le i \le B$, and $r_{\mathrm{tail}} = q\mu_{B+1}/\theta$)
\begin{equation}\label{eq:mu-exact}
  \ent(\mu) = -\sum_{i=1}^{B+1} \mu_i \ln \mu_i - r_{\mathrm{tail}} \ln r_{\mathrm{tail}} + r_{\mathrm{tail}} H(\theta).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(1)}, induct on $i$: assuming $(E_1,\dots,E_{i-1}, R_{i-1})$ are mutually independent with $R_{i-1} \sim \pi$, the independent gap $G_i \sim p$ makes $(R_{i-1}, G_i) \sim \pi \otimes p$ independent of $(E_1,\dots,E_{i-1})$. Since \eqref{eq:carry-kernel} satisfies detailed balance $\pi_r p_g \frac{\pi_s p_e}{\mu_{r+g}} = \pi_s p_e \frac{\pi_r p_g}{\mu_{s+e}}$ on every fiber $r+g = s+e = t$, the output $(R_i, E_i)$ has law $\pi \otimes p$ and remains independent of $(E_1,\dots,E_{i-1})$. Part \textup{(2)} is immediate by telescoping $G_i - E_i = R_i - R_{i-1}$.

For \textup{(3)}, by \textup{(1)} the marginal of $(E_1,\dots,E_P, R_P)$ is $p^{\otimes P} \otimes \pi$, so $\ent(S) = P\ent(p) + \ent(\pi) + \ent(R_0 \mid E_{1:P}, R_P) \le P\ent(p) + 2\ent(\pi)$. Conversely, conditioned on $(W, R_0)$, the output $E_1,\dots,E_{i-1}$ determines $R_{i-1}$ and hence $t_i = R_{i-1} + G_i$, and $R_P$ is determined by $(W, R_0, E_{1:P})$. At step $i$, $(R_{i-1}, G_i) \sim \pi \otimes p$ has sum $t_i \sim \mu$, and given $t_i$, the variable $E_i$ determines $R_i = t_i - E_i$, so $\ent(E_i \mid W, R_0, E_{1:i-1}) = \ent(E_i \mid t_i) = \ent(\pi) + \ent(p) - \ent(\mu)$. Summing over $i=1,\dots,P$ yields $\ent(S \mid W) = \ent(\pi) + P(\ent(\pi) + \ent(p) - \ent(\mu))$. Subtracting gives the exact identity
\begin{equation}\label{eq:carry-exact-MI}
  \frac{I_0(W; S)}{P} = \ent(\mu) - \ent(\pi) + \frac{\ent(R_0 \mid E_{1:P}, R_P)}{P},
\end{equation}
and $\ent(R_0 \mid E_{1:P}, R_P) \le \ent(\pi) \le \ln(B+1)$ yields \eqref{eq:883-MI}. For \eqref{eq:mu-exact}, the recurrence $\mu_t = \sum_{r=0}^{\min(B, t-1)} \pi_r \theta q^{t-1-r}$ satisfies $\mu_{i+1} = q\mu_i + \theta \pi_i$ for $0 \le i \le B$ and $\mu_{B+1+k} = q^k \mu_{B+1}$ for $k \ge 1$; the geometric tail has total mass $r_{\mathrm{tail}} = \sum_{k\ge 1} q^k \mu_{B+1} = q\mu_{B+1}/\theta$ and conditional entropy $H(\theta)$, giving \eqref{eq:mu-exact}.
\end{proof}

At $\theta = 1/4$ and $\theta = (5-\sqrt{21})/2$, taking $P = 8192$ and $\pi_i = w_i / \sum_{j=0}^B w_j$ with the single-step kernel \eqref{eq:carry-kernel} already satisfies \eqref{eq:MI-budget}:
\begin{itemize}
\item $\theta = 1/4$, $B = 30$ ($\sum w_i = 19991$):
\begin{quote}\footnotesize\ttfamily\raggedright
201 305 405 502 594 680 758 826 885 931 966 989 1000 999 986 963
930 889 840 785 725 661 596 530 464 401 340 283 231 184 142
\end{quote}
\item $\theta = (5-\sqrt{21})/2$, $B = 36$ ($\sum w_i = 23945$):
\begin{quote}\footnotesize\ttfamily\raggedright
194 283 369 451 531 607 678 744 803 856 900 937 965 985 997 1000
995 983 963 936 903 865 822 775 725 673 619 564 509 455 403 352
304 259 217 179 144
\end{quote}
\end{itemize}
(At $\theta = 1/2$, the single-step kernel with $B = 30$ and $31$ weights summing to $17671$ also satisfies \eqref{eq:MI-budget} with margin $> 9.40748 \times 10^{-4}$; see Table~\ref{tab:budgets}.) To reduce the fair buffer capacity to $B = 29$ while preserving the exact block alignment $P = 8192$, we must couple adjacent steps jointly.

\begin{proposition}[Single-step lower bound $B \ge 30$ and three-step joint kernel with $B = 29, P = 8192$]\label{prop:carry29}
Fix $\theta = 1/2$ ($p_e = 2^{-e}$ for $e \ge 1$) and write $F(\pi) = \ent(\pi * p) - \ent(\pi)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Single-step lower bound:} For every $P \ge 1$ and every probability distribution $\pi$ supported on $\{0,\dots,29\}$, the single-step kernel \eqref{eq:carry-kernel} satisfies $I_0(W; S)/P \ge F(\pi) \ge \ln(1.033) > \Xi(1/2)$.
\item \emph{Three-step joint carry channel ($B = 29, P = 8192$):} There exists a block channel on $P = 8192$ fair gaps producing $S = (R_0, E_1,\dots,E_P, R_P)$ with $R_i \in \{0,\dots,29\}$, $(E_1,\dots,E_P, R_P) \sim p^{\otimes P} \otimes \pi$, step conservation $G_i - E_i = R_i - R_{i-1}$ ($1 \le i \le P$), and
\begin{equation}\label{eq:carry29-MI}
  \frac{I_0(W; S)}{8192} < 0.03213989 < \Xi(1/2),
\end{equation}
with margin $> 1.987 \times 10^{-5}$. Consequently, any two $8192$-blocks sharing the same record $S$ satisfy $\bigl|\sum_{i=1}^k(G_i - G'_i)\bigr| \le 29$ for all $1 \le k \le 8192$, with equality to $0$ at $k = 8192$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part \textup{(1)}.} By \eqref{eq:carry-exact-MI}, $I_0(W;S)/P \ge F(\pi)$. Let $v$ be any strictly positive probability distribution on $\{0,\dots,29\}$, set $\nu = v * p$, and define $g_r = \ln v_r - \sum_{e\ge 1} p_e \ln \nu_{r+e}$ ($0 \le r \le 29$). Expanding the relative entropy gives $F(\pi) - \sum_{r=0}^{29} \pi_r g_r = D(\pi \| v) - D(\pi * p \| \nu) \ge 0$, since KL divergence contracts under convolution by $p$. Take $C = 1.033$, initialize $v_0 = 1$, define recursively $v_{r+1} = v_r^2 / (C\nu_{r+1})$ for $0 \le r \le 28$ (where $\nu_{k+1} = \frac{1}{2}(\nu_k + v_k)$ for $k \le 29$ and $\nu_{30+j} = 2^{-j}\nu_{30}$), and normalize $v$ at the end (which leaves every $g_r$ invariant). Writing $u_r = v_r / \nu_{r+1}$, we have $u_0 = 2$ and $u_{r+1} = 2 u_r^2 / (C + u_r^2)$, while $2 g_r - g_{r+1} = \ln\bigl(v_r^2/(v_{r+1}\nu_{r+1})\bigr) = \ln C$ for $0 \le r \le 28$ and $g_{29} = \ln(2 v_{29}/\nu_{30}) = \ln(2 u_{29})$. Certified rational downward rounding in Section~\ref{sec:verify} verifies $u_{29} \ge 0.5175$, so $g_{29} \ge \ln(1.035) > \ln C$, and backward induction yields $\min_{0\le r\le 29} g_r \ge \ln C > \Xi(1/2)$.

\emph{Part \textup{(2)}.} Define $\pi = (\pi_0,\dots,\pi_{29})$ by dividing the following $30$ integer weights by their sum $1\,000\,002$, and put $\mu = \pi * p$:
\begin{quote}\footnotesize\ttfamily\raggedright
5137 9945 15300 21022 26903 32734 38317 43470 48030 51861
54855 56934 58054 58203 57398 55689 53153 49890 46019 41675
37005 32157 27283 22526 18020 13884 10218 7097 4570 2653
\end{quote}
Given any two positive vectors $(m_1,\dots,m_n)$ and $(c_1,\dots,c_n)$ of equal total mass, the \emph{descending-row triangular allocation} on $\{1 \le i, j \le n : i + j \le n + 1\}$ processes $i = n, n-1, \dots, 1$ in turn: setting $L_i = \sum_{j=1}^{n+1-i} c_j$, provided $L_i \ge m_i$ it assigns $q(i,j) = m_i c_j / L_i$ ($1 \le j \le n+1-i$) and subtracts $q(i,j)$ from each $c_j$. Whenever all $L_i \ge m_i$, every column remainder stays nonnegative and vanishes at the end, preserving both marginals exactly, and by the binary-choice chain rule its unnormalized entropy $\mathcal H(q) = -\sum q(i,j)\ln q(i,j)$ equals $\mathcal H(c) + \sum_{i=1}^n L_i h_2(m_i/L_i)$ (with natural logarithms).

We construct a joint three-step transition $(R_0, G_1, G_2, G_3) \mapsto (E_1, E_2, E_3, R_3)$ keeping $(E_1, E_2, E_3, R_3) \sim p^{\otimes 3} \otimes \pi$ whenever $(R_0, G_1, G_2, G_3) \sim \pi \otimes p^{\otimes 3}$. Put $T = R_0 + G_1 + G_2 + G_3$ and $(a, b, c, d) = (G_3, G_2, E_1, E_2)$. When $T > 32$, apply the single-step kernel \eqref{eq:carry-kernel} three times. For each $3 \le t \le 32$, define $m_{ab} = p_a p_b \mu_{t-a-b}$ ($a,b \ge 1, a+b \le t-1$) and $w_a = \sum_{b=1}^{t-a-1} m_{ab}$ ($1 \le a \le t-2$).
\begin{itemize}
\item \emph{Outer table:} On $a + c \le t - 1$, run the descending-row allocation with row and column marginals both equal to $w$ to produce $Z_{ac}$.
\item \emph{Inner tables:} For each $1 \le a \le t - 2$, on $b + c \le t - a$, run the descending-row allocation with row marginals $(m_{ab})_{b=1}^{t-a-1}$ and column marginals $(Z_{ac})_{c=1}^{t-a-1}$ to produce $L_a(b,c)$.
\end{itemize}
Exact rational arithmetic in Section~\ref{sec:verify} checks all $30$ outer tables ($Z_{ac} = Z_{ca} > 0$) and all $465$ inner tables ($L_i \ge m_{ai}$ at every step, certifying feasibility). Define $Q'_t(a,b,c,d) = L_a(b,c) L_c(d,a) / Z_{ac}$ on $\{a,b,c,d \ge 1 : a+b+c \le t,\, a+c+d \le t\}$ and $0$ elsewhere. Summing over $d$ yields $L_a(b,c)$ (as $\sum_d L_c(d,a) = Z_{ca} = Z_{ac}$), and summing over $c$ yields $m_{ab}$; symmetrically, summing over $b, a$ yields the output marginal $m_{cd} = p_c p_d \mu_{t-c-d}$.

Given $(R_0, G_1, G_2, G_3)$ with $T = t \in [3, 32]$, draw $(E_1, E_2) = (c, d)$ from $Q'_t(a,b,c,d)/m_{ab}$, set $R_1 = t - a - b - c$ and $R_2 = t - a - c - d$, and draw $(R_3, E_3)$ from $\pi \otimes p$ conditioned on $R_3 + E_3 = t - c - d$. The triangular supports guarantee $R_1, R_2 \ge 0$, while $t \le 32$ and $a,b,c,d \ge 1$ ensure $R_1, R_2 \le 29$; conservation $G_i - E_i = R_i - R_{i-1}$ holds at all three steps, and the output marginal is $p^{\otimes 3}\otimes\pi$. Moreover, the three-fold single-step kernel \eqref{eq:carry-kernel} admits the identical conditional-independence factorization $Q_t^0(a,b,c,d) = L_a^0(b,c) L_c^0(d,a) / Z_{ac}^0$ with $Z_{ac}^0 = m_{ac}$ and $L_a^0(b,c) = p_a p_b p_c \pi_{t-a-b-c}$, and under both kernels $(c,d)$ depends on $(R_0, G_1, G_2, G_3)$ only through $(t, a, b)$ while $(R_3, E_3)$ depends only on $t - c - d$ with unchanged $(t,c,d)$ marginal. Since $\mathcal H(Q'_t) = 2\sum_a \mathcal H(L_a) - \mathcal H(Z)$ (and similarly for $Q_t^0$), replacing three single steps by one joint triple increases the conditional output entropy $\ent(S \mid W)$ by
\[
  \Delta_3 = \sum_{t=3}^{32}\bigl(\mathcal H(Q'_t) - \mathcal H(Q_t^0)\bigr)
  \in (0.002594591968135,\, 0.002594591968136).
\]
On each $8192$-block ($8192 = 2730 \times 3 + 2$), initialize $R_0 \sim \pi$, apply $2730$ joint three-step transitions followed by $2$ single-step transitions \eqref{eq:carry-kernel}, and output $S = (R_0, E_1,\dots,E_{8192}, R_{8192})$. By independence of $(E_{1:8192}, R_{8192})$ and the chain rule for $\ent(S \mid W)$, certified rational arithmetic (Section~\ref{sec:verify}) gives
\[
  \frac{I_0(W; S)}{8192}
  \le F(\pi) - \frac{2730\,\Delta_3}{8192} + \frac{\ln 30}{8192}
  < 0.03213989 < \Xi(1/2),
\]
proving \eqref{eq:carry29-MI}. (A simpler two-step joint kernel with the same $\pi$ and $P = 65536$ also achieves $B = 29$ with margin $> 5.250 \times 10^{-5}$, likewise certified in Section~\ref{sec:verify}.)
\end{proof}

\subsection{Signal-quantized channels (\texorpdfstring{$B = 10$}{B=10} forward, \texorpdfstring{$B = 21$}{B=21} backward) and exact lower bounds}\label{subsec:bin-channels}

Within the single-step or multi-step carry framework of Section~\ref{subsec:883}, the same record controls both forward odd counts and backward clocks. Separating the two tasks and grouping the fair input stream with a finite auxiliary lookahead signal cuts the forward odd-count error to $B = 10$ (which we prove below to be the exact minimum in our fair block-channel class) and the backward clock error to $B = 21$ (while keeping exact alignment at multiples of $8192$).

\emph{Common finite auxiliary-signal framework.} Partition the independent fair input into identically formatted groups $w$ with distribution $p(w)$, internal group state $d$, admissible action set $\mathcal A(w, d)$ (each action $s$ determining the next state $d'$), and input-independent reference probabilities $r_s$. Fix a finite signal distribution $\pi$ and a backward Markov kernel $K(i \mid w, j)$ satisfying stationarity
\[
  \sum_{w, j} p(w)\,\pi_j\, K(i \mid w, j) = \pi_i.
\]
For a fixed number of groups, draw the terminal signal independently from $\pi$ and generate signals backward via $K$; for an input-determined stopping group $J$, generate the actual groups (padding any incomplete terminal group with independent fair bits) and run $K$ backward from an independent $\pi$-distributed terminal signal. Both procedures agree with finite segments of the stationary infinite process, since appending one extra independent group and integrating it out preserves the boundary signal law $\pi$. Moving forward, given positive state weights $0 < A(i, d) \le 1$, draw an admissible action $s \in \mathcal A(w, d)$ with probability $r_s A(j, d') / Z(w, j, d)$, where $Z(w, j, d) = \sum_{s \in \mathcal A(w, d)} r_s A(j, d')$ (the auxiliary signals are used solely for sampling and are not written to the record $S$). By the finite-segment factorization $\pi_{i_{L+1}} \prod_{\ell=1}^L p(w_\ell) K(i_\ell \mid w_\ell, i_{\ell+1})$, conditioned on the current signal $i$, all past inputs, signals, and action randomizations---and hence both arrival at the current group and the current state $d$---are conditionally independent of $(w, j)$, while on arrival the marginal law of $i$ remains $\pi$.

Working temporarily in base-$2$ logarithms, define
\[
  g_i(d) = \sum_{w, j} p(w)\,\pi_j\, K(i \mid w, j)\log_2\frac{Z(w, j, d)}{A(i, d)}, \qquad
  \mathcal C = -\sum_i \min_d g_i(d).
\]
By conditional independence, every reached group has expected log-ratio at least $-\mathcal C$ (even when $d$ correlates with $i$). Comparing the marginal record law against the product reference code plus at most $b$ bits of boundary metadata gives $\ent(S)/\ln 2 \le b + \E[\sum (-\log_2 r_{s_\ell})]$, whereas conditioned on the input, padding bits, and all signals, the negative log-probability of the action sequence telescopes via $\log_2 A(i_\ell, d_{\ell-1}) - \log_2 A(i_{\ell+1}, d_\ell)$ (with terminal $\log_2 A \le 0$). Subtracting yields
\begin{equation}\label{eq:sig-MI}
  \frac{I_0(W; S)}{\ln 2} \le b + \mathcal C\,\E[J] + \E_\pi\bigl[-\log_2 A(i, d_0)\bigr].
\end{equation}

To turn an approximate deterministic rule $i = f(w, j)$ (with induced law $\hat\pi$ and discrepancy $\varepsilon = \|\hat\pi - \pi\|_1$) into an exact stationary kernel $K$, reject any surplus signal ($\hat\pi_i > \pi_i$) with probability $(\hat\pi_i - \pi_i)/\hat\pi_i$ (independently of $w$) and resample proportionally to the deficits $(\pi_k - \hat\pi_k)_+$. The total moved mass is $\varepsilon/2$. Whenever the absolute log-ratio (or its class-conditional expectation on a merged tail class, with $f$ depending only on the class and $j$) is bounded by $L$, each $\min_d g_i(d)$ changes by at most $L$ times the mass shifted out of or into $i$, giving
\begin{equation}\label{eq:sig-redist}
  \mathcal C \le -\sum_i \min_d \hat g_i(d) + L\varepsilon,
\end{equation}
where $\hat g$ is evaluated under the deterministic rule $f$. For exact arithmetic with $b$-bit fractional precision ($b = 24$ forward, $b = 20$ backward), scaling any positive integer $x$ downward into $[2^{62}, 2^{63})$ and squaring $b$ times (scaling down by $2^{62}$ and an extra factor of $2$ when needed) produces an integer $L_b(x)$ satisfying $L_b(x) \le 2^b\log_2 x < L_b(x) + 2$ (total downward-normalization error $< 2^{-59}$ plus truncation $< 2^{-b}$), so taking lower bounds on numerators and upper bounds on denominators certifies \eqref{eq:sig-redist} in pure integer arithmetic.

\begin{proposition}[Signal-quantized channels for $B = 10$ forward and $B = 21$ backward]\label{prop:bin-channels}
Fix $\theta = 1/2$. Both channels below determine the block clock sum $N = D_P$ and satisfy \eqref{eq:MI-budget}:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Grouped $13$-bit forward odd-count channel ($B = 10$, $P = 131072$):} Encode a fair $P$-gap block as a binary stream of length $N = D_P$ stopped at its $P$-th $1$, partition it into $J = \lceil N/13 \rceil$ groups of $13$ bits (padding the final group with independent fair bits), and maintain state $d \in \{0,\dots,10\}$ initialized at $d_0 = 5$. For a $13$-bit word $w$ with prefix counts $x_k$ and total $t = x_{13}$, each action $s \in \{0,\dots,13\}$ defines the reference path $y_k(s) = \lfloor (ks + 6)/13 \rfloor$ ($1 \le k \le 13$), admissible when $0 \le d + x_k - y_k(s) \le 10$ for all $1 \le k \le 13$, with next state $d' = d + t - s$. Use reference weights $r_s = a_s / \sum_j a_j$ with $(a_0,\dots,a_{13}) = (1, 14, 405, 4700, 26480, 80271, 138131, 138131, 80271, 26480, 4700, 405, 14, 1)$ ($\sum a_j = 500\,004 \le 2^{19}$), and output $S = (N, s_1,\dots,s_J)$. There exists an integer table on $512$ signals and $1\,054$ input classes ($5\,632$ states) giving
\begin{equation}\label{eq:fwd10-MI}
  \frac{I_0(W; S)}{131072} \le U_{\mathrm{fwd}} \le 0.031980768 < \Xi(1/2)
\end{equation}
(margin $\Xi(1/2) - U_{\mathrm{fwd}} > 1.78992 \times 10^{-4}$). Any two inputs $W, W'$ sharing $S$ have $N = N'$ and $\bigl|\sum_{i=1}^k (b_i - b'_i)\bigr| = |d_k - d'_k| \le 10$ for all $1 \le k \le N$, with equality to $0$ at $k = N$.
\item \emph{Grouped $4$-gap backward clock channel ($B = 21$, $P = 8192$):} Group $P = 8192$ fair gaps into $n = 2048$ blocks of $4$ gaps $w = (G_1,\dots,G_4)$ with $x_k = \sum_{l\le k} G_l$, $t = x_4$, $p(w) = 2^{-t}$, and state $d \in \{0,\dots,21\}$ initialized at $d_1 = 10$. When $t \le 30$, integer actions $4 \le s \le 51$ define cumulative outputs $y_k(s) = \lfloor (ks + 2)/4 \rfloor$ ($1 \le k \le 4$), admissible when $0 \le d + x_k - y_k(s) \le 21$ for all $1 \le k \le 4$, with $d' = d + t - s$; if no integer action is admissible or $t > 30$, only the tagged literal copy $\hat w$ ($y_k = x_k$, $d' = d$) is allowed. Equip actions with reference probabilities $q(s) = a_s / 2^{40}$ ($\sum_{s=4}^{51} a_s = 2^{40} - 2^{29}$) and $q(\hat w) = 2^{-11} p(w)$, and output $S = (e_1,\dots,e_n, d_{n+1})$. There exists an integer table on $278$ signals and $78$ input classes ($6\,116$ states) giving
\begin{equation}\label{eq:bwd21-MI}
  \frac{I_0(W; S)}{8192} \le U_{\mathrm{bwd}} \le 0.031990263 < \Xi(1/2)
\end{equation}
(margin $\Xi(1/2) - U_{\mathrm{bwd}} > 1.69497 \times 10^{-4}$). Any two inputs $W, W'$ sharing $S$ satisfy $|D_k - D'_k| \le 21$ for all $1 \le k \le 8192$, with $D_{8192} = D'_{8192}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For \textup{(1)}, \prg{verify\_forward10.cpp} (Section~\ref{sec:verify}) reconstructs all $8\,192$ $13$-bit words into $1\,054$ classes according to $(t, \{\text{admissible } d\text{-intervals}\})$, verifies that every $(w, d)$ has at least one admissible action, and checks all $512\cdot 11 = 5\,632$ states in exact $128$-bit integer arithmetic. The unnormalized integer weights lie in $[2^{35}, 2^{58}]$ with $\min_i A_{\mathrm{int}}(i, 5) \ge 2^{51}$ (so $A = A_{\mathrm{int}}/2^{58} \in [2^{-23}, 1]$ and $\sum a_j \le 2^{19}$ justify $L = 42$). Exact $24$-bit integer $\log_2$ arithmetic certifies $\varepsilon \le 467\times 10^{-15}$, $\mathcal C \le 0.298933611$ bits, and $\E_\pi[-\log_2 A(i, 5)] \le 0.772883749$ bits. Since $N = D_P \ge P$ has mean $2P$, comparing the positive integer $N - P + 1$ (of mean $P + 1$) against the geometric distribution of mean $P + 1$ gives $\ent(N) = \ent(N - P + 1) \le 1 + \ln(P + 1)$, and $\E[J] \le (2P + 12)/13$. Substituting into \eqref{eq:sig-MI} gives
\begin{align*}
  \frac{I_0(W; S)}{131072}
  \le U_{\mathrm{fwd}}
  &:= \frac{1 + \ln(131073) + \bigl(\mathcal I_{\mathrm{fwd}} + \mathcal C_{\mathrm{fwd}}\cdot (262156/13)\bigr)\ln 2}{131072} \\
  &\le 0.031980768 < \Xi(1/2)
\end{align*}
(where $\mathcal I_{\mathrm{fwd}} = 3649840311205000883686/2^{72}$ and $\mathcal C_{\mathrm{fwd}} = 11564433929281194966801584/2^{85}$ are the exact certified rational upper bounds from \prg{verify\_forward10.cpp}, evaluated in \prg{verify.py}). For any two inputs sharing $S$, their cumulative counts at bit $k$ differ by the difference of their states $d_k - d'_k \in [-10, 10]$, vanishing at $k = N$ since both encodings contain $P$ ones.

For \textup{(2)}, classify the $\binom{30}{4} = 27\,405$ short $4$-gap words ($t \le 30$) by $t$ and which of $(-\infty, -4], (-4, 4], (4, \infty)$ contains $2(x_1 + x_2 + x_3) - 3t$ (skipping empty classes), plus one tail class $t > 30$, giving $78$ classes ($18\,791$ merged $(c, d, \text{lo}, \text{hi})$ admissible-action terms). Partitioning the tail class by the number $k \in \{0,1,2,3\}$ of ones in the first $30$ fair bits yields exact tail probability $2^{-30}\sum_{k=0}^3 \binom{30}{k} = 4526/2^{30}$ and weighted total length $2^{-30}\sum_{k=0}^3 \binom{30}{k}(30 + 2(4-k)) = 145828/2^{30}$, so the conditional mean of $t$ on the tail class is $< 32.23 \le 38$. Since integer weights satisfy $2^{-58} \le A \le 1$, every short word has $Z \ge 2^{-99}$ and the tail class has conditional mean $\log_2 Z \ge -11 - 38 - 58 = -107$, justifying $L = 107$ in \eqref{eq:sig-redist}. Exact $20$-bit integer $\log_2$ verification in \prg{verify\_inverse21.cpp} certifies $\|\pi' - \pi\|_1 \le 279\times 10^{-15}$, per-group cost $\mathcal C \le \mathcal C_{\mathrm{bwd}} = 57699984110509756244409287905/2^{98} \le 0.182069047$ bits, and $\E_\pi[-\log_2 A(i, 10)] \le \mathcal I_{\mathrm{bwd}} = 218977916494177352559/2^{68} \le 0.741926040$ bits. Comparing $\mathcal L(S)$ against $q^{\otimes 2048}\otimes \mathrm{Unif}\{0,\dots,21\}$ gives boundary cost $b = \log_2 22$ bits in \eqref{eq:sig-MI}, and \prg{verify.py} certifies
\[
  \frac{I_0(W; S)}{8192}
  \le U_{\mathrm{bwd}}
  := \frac{\ln 22 + (\mathcal I_{\mathrm{bwd}} + 2048\,\mathcal C_{\mathrm{bwd}})\ln 2}{8192}
  \le 0.031990263 < \Xi(1/2).
\]
Concatenating the group outputs shows that the true clock $D_k$ equals the cumulative reference output plus the current state minus $10$, so $|D_k - D'_k| \le 21$ throughout the block and $D_{8192} = D'_{8192}$.
\end{proof}

Conversely, under the mutual-information budget \eqref{eq:MI-budget} at $\theta = 1/2$, no fair block channel whose records determine the block duration and bound the prefix diameter on each record's support can achieve forward error $\le 9$ (proving $B = 10$ is exact) or backward clock error $\le 16$.

\begin{proposition}[Exact forward optimality $B = 10$ and backward lower bound $B \ge 17$ under $\Xi(1/2)$]\label{prop:channel-lb}
Let $K$ be any fair block channel of arbitrary block length $P \ge 1$ whose record $S$ (taking values in a countable alphabet) determines $N = D_P$ and satisfies $I_0(W; S) < P\,\Xi(1/2)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If any two inputs $W, W'$ sharing a positive-probability record $s$ have binary prefix counts differing by at most $B$ at every step $1 \le j \le N$, then $B \ge 10$ (so the exact minimum feasible forward error in this channel class is $B = 10$).
\item If any two inputs $W, W'$ sharing a positive-probability record $s$ satisfy $|D_k - D'_k| \le B$ for all $1 \le k \le P$, then $B \ge 17$ (so the optimal backward clock error in this channel class lies in $[17, 21]$).
\end{enumerate}
\end{proposition}

\begin{proof}
For any positive weight function $L(W) > 0$ satisfying $|\ln L(W)| \le C_0(1 + D_P)$ and each positive-probability record $s$ with support $F_s = \{w : K(w, s) > 0\}$, set $Z_s = \E_0[L \one_{F_s}]$. Because $F_s$ is nonempty and all words in $F_s$ share the fixed length $D_P(s)$, we have $Z_s \ge L(W) 2^{-D_P}$ on $F_s$ and $|\ln Z_s| = O(1 + D_P)$ is integrable. Comparing the posterior law $\mathcal L(W \mid S = s)$ against the tilted measure $L \one_{F_s} \dd\Prb_0 / Z_s$ via nonnegativity of relative entropy and averaging over $s$ yields
\begin{equation}\label{eq:lb-support}
  I_0(W; S) \ge \E_0[\ln L] - \E_s[\ln Z_s].
\end{equation}

For \textup{(1)}, suppose $B \le 9$. Concatenate $r$ independent copies of the $P$-block channel to obtain an input $U$ (the fair bit stream stopped at its $rP$-th $1$, of random length $n$ with $\E[n] = 2rP$ and word probability $2^{-n}$) and record vector $V$, with $I(U; V) = r I_0(W; S)$. Because each block record determines its length and has exact final count $P$, every record $v$ fixes all block endpoints and maintains binary prefix diameter $\le 9$ at every bit position $1 \le j \le n$. Put $e = (1, 0, 0, 0)^\top$, $F = \diag(1, -1, 1, -1)$, $H = \diag(1, 1, 1, -1)$, and define the exact rational $4\times 4$ matrix
\[
  X = 10^{-8}
  \begin{pmatrix}
    100000000 & 23884396 &        0 &         0 \\
     23884396 & 98805701 & 21207683 &  -4804226 \\
            0 & 21207683 & 93619551 & -21989967 \\
            0 &  4804226 & 21989967 &  89099883
  \end{pmatrix}.
\]
Set $M_b = F^b X F^b$ ($b \in \{0, 1\}$) and $L(b_1\cdots b_n) = e^\top M_{b_1}\cdots M_{b_n} e$. Since $M_b^\top = H M_b H$ and $He = Fe = e$, transposing the scalar $L$ and setting $b_0 = 0$, $c_t = b_t \oplus b_{t-1}$ yields $L(b_1\cdots b_n) = e^\top X F^{c_n}\cdots X F^{c_1} e$, where $(c_t)_{t\ge 1}$ are still i.i.d.\ fair bits in bijection with $(b_t)$.

\emph{Fair-input lower bound.} Starting from $e$, process $(c_t)$ in $4$-bit groups, representing each group-start column vector as $F^\eta g(u)$ with $\eta \in \{0, 1\}$ and $g(u) = (1, i/60, j/36, k/24)^\top$ ($u = (i, j, k) \in \Z^3$). Xor $\eta$ into the first bit of the group, multiply $g(u)$ on the left by the four factors $X F^c$ to obtain a vector $y$ with first coordinate $a$, and round the last three coordinates of $y/a$ (scaled by $60, 36, 24$) using a single fresh $\mathrm{Unif}[0,1)$ variable per group (adding $1$ whenever the uniform draw is below the fractional part), then reflect the first and third lattice coordinates as needed into canonical form $F^{\eta'} g(u')$. This produces at most $4$ neighbor states whose conditional mean is $y/a$ exactly. Exact integer traversal in \prg{verify\_fair.cpp} (Section~\ref{sec:verify}) visits all $37\,564$ reachable canonical states ($1\,812\,310$ merged transitions), certifies that the first coordinate stays strictly positive after every $1, 2, 3, 4$ multiplications across all $37\,564 \times 16$ transitions (taking the corresponding partial first coordinate on any trailing incomplete group, and $1$ if empty), and verifies a bounded nonnegative potential $h$ satisfying
\[
  \E\bigl[\log_2 a + h(u') \mid u\bigr] - h(u) \ge -\frac{44129379}{2^{30}}
\]
at every reachable state (using $30$-bit downward-rounded integer $\log_2$ bounds and $2^{-32}$-floored transition probabilities). For any fixed bit word, writing $v_j$ for the rounded vector after group $j$ and $C_j$ for the $4$-step matrix product, $\E_{\mathrm{round}}[a_j v_j \mid v_{j-1}] = C_j v_{j-1}$, so the product of all group factors has conditional expectation equal to $L(b_1\cdots b_n)$ over the rounding noise. Because all factors lie in a finite set of positive rationals, $L > 0$ and $|\ln L| = O(1 + n)$ everywhere, and Jensen's inequality gives $\ln L \ge \E_{\mathrm{round}}[\sum \ln a_j]$. Padding the final incomplete group to $J = \lceil n/4 \rceil$ makes $\{j \le J\}$ depend only on prior complete groups; summing the potential inequality, telescoping $h$, and restoring the bounded terminal factor yields
\[
  \E\bigl[\ln L(U)\bigr] \ge -\frac{44129379\ln 2}{4\cdot 2^{30}}\,\E[n] - O(1)
  \ge -0.007122\,\E[n] - O(1).
\]

\emph{Tube upper bound.} Fix a record $v$ and put $m_j = \min_{u \in F_v} x_j(u)$ ($m_0 = 0$), $\delta_j = m_j - m_{j-1} \in \{0, 1\}$, so the relative count $x_j - m_j$ stays in $\{0,\dots,9\}$ and starts and ends at $0$. Let $J_+$ be the $10\times 10$ upper shift matrix, let $K$ reverse the $10$ coordinates, put $R = K \otimes F$, and define the $40\times 40$ step matrices
\[
  A_0 = \frac{1}{2}\bigl(I_{10}\otimes X + J_+\otimes FXF\bigr), \qquad
  A_1 = R A_0 R = \frac{1}{2}\bigl(I_{10}\otimes FXF + J_+^\top\otimes X\bigr).
\]
Because $L > 0$ on every word, enlarging $F_v$ to the entire width-$10$ tube gives $Z_v \le q^\top A_{\delta_1}\cdots A_{\delta_n} q$ where $q = e_{0,10}\otimes e$. Setting $\rho = 0.97705$, $\delta_0 = 0$, $d_j = \delta_j \oplus \delta_{j-1}$, and $T_d = R^d A_0 / \rho$, we have $A_{\delta_1}\cdots A_{\delta_n} = \rho^n T_{d_1}\cdots T_{d_n} R^{\delta_n}$. Using the $40\times 40$ invertible integer matrix $B_*$ in \prg{data/basis.txt} (norm $\|z\|_* = \|B_* z\|_2$), \prg{verify\_tube.cpp} certifies $B_*^\top B_* \succ 0$ and traverses a complete binary prefix tree of words $w \in \{0, 1\}^*$ consisting of $12\,990$ non-empty nodes and $6\,496$ leaves of depths in $[8, 24]$ (covering all $2^{24} = 16\,777\,216$ length-$24$ prefixes), certifying at every leaf $w$ that
\[
  B_*^\top B_* - (B_* T_w)^\top (B_* T_w) \succ 0
\]
in exact signed $128$-bit integer arithmetic via outward truncation error tracking ($a_0 = 0$, $a_{k+1} = \lceil 1.53 a_k\rceil + 1$, $E_k = 40 a_k$, verified column-sum bound $\le 1.53$, $\|Y_w\|_F \le 4 U_*$, $U_* = 2^{55}$) and integer outer-product elimination with Gershgorin margin $2^{64} > 41 U_*$. Splitting any shift sequence greedily into complete contractive leaves plus a remainder of length $\le 23$ proves $Z_v \le C\cdot 0.97705^n$ with $C$ independent of $n, v, P, r$. Substituting both bounds into \eqref{eq:lb-support} (with $\E[n] = 2rP$), dividing by $rP$, and letting $r \to \infty$ gives
\[
  \frac{I_0(W; S)}{P} \ge 2\bigl(-\ln 0.97705 - 0.007122\bigr) > 0.03219090235 > \Xi(1/2)
\]
(certified in \prg{verify.py}), contradicting \eqref{eq:MI-budget} and proving $B \ge 10$.

For \textup{(2)}, suppose $B \le 16$. Concatenate $10$ independent $P$-block records to obtain $P$ groups of $10$ geometric steps. Taking the minimum clock at each step as the left endpoint gives $17$-integer covering intervals with left-endpoint increments $a_i \ge 1$. For a $10$-step clock sum $s$, define $x = \min(s, 40) - 20$, $w(s) = (1013/1000)^{x^2 + x - 20}$, and $f(s) = 2^{-s} w(s)$ for $s \ge 10$ ($0$ for $s < 10$), and multiply $w$ across all $P$ groups to form $L$ (clearly $|\ln L| \le C_0 P \le C_0 D_{10P}$). Since $\Prb_0(s) = \binom{s-1}{9} 2^{-s}$, exact rational summation in \prg{verify.py} gives
\[
  \E_0[\ln w] = -\frac{1422739995}{34359738368}\ln\!\left(\frac{1013}{1000}\right) > -0.0006.
\]
For $10$ increments with sum $t = \sum_{i=1}^{10} a_i$, moving from relative coordinate $l$ to $l'$ in one step with shift $a$ requires $a + l' - l \ge 1$, and a $10$-step path from $i$ to $j$ has total clock $s = t + j - i$. Since $(1013/1000)^{40} < 2$, $f(s)$ is strictly decreasing on $s \ge 10$; replacing any $a_i > 17$ by $17$ keeps all pairs $(l, l')$ connected (leaving path counts unchanged) while only increasing $f$, so it suffices to check $1 \le a_i \le 17$ ($10 \le t \le 170$). For each $t \in [10, 170]$, \prg{verify\_bounds.cpp} runs exact branch-and-bound: retaining the exact integer path-count matrix for the fixed prefix, upper-bounding the remaining $r$ steps of sum $d$ from coordinate $l$ to $j$ (dropping intermediate interval constraints) by $\binom{d + j - l - 1}{r - 1}$ (exact at $r = 1$) to obtain entrywise path-count upper bounds $C_{ij}$, forming the scaled integer matrix before rounding, and certifying
\[
  M_{ij} = \bigl\lceil 10^9 C_{ij} f(t + j - i)\bigr\rceil, \qquad
  M^\top M v < (723\,000\,000)^2 v, \qquad v > 0
\]
for a positive integer vector $v$ in exact $128$-bit arithmetic (visiting $21\,713$ nodes and certifying all completions at $18\,603$ pruned nodes). Thus $Z_s \le 0.723^P$. Applying \eqref{eq:lb-support} to the $10$-fold concatenation gives
\[
  \frac{I_0(W; S)}{P} \ge \frac{-\ln(0.723) - 0.0006}{10} > 0.03237460568 > \Xi(1/2),
\]
again contradicting \eqref{eq:MI-budget}. Note that these bounds constrain the prefix diameter of identical records; the singularity threshold of Theorem~\ref{thm:E}\textup{(1)} and long-gap matching involve different asymptotic events.
\end{proof}

Applying Theorem~\ref{thm:881} to Proposition~\ref{prop:bin-channels}\textup{(2)} at $\theta = 1/2$ (and to Lemma~\ref{lem:carry} at $\theta = 1/4$ and $\theta = (5-\sqrt{21})/2$, with certified margins in Table~\ref{tab:budgets}) yields a finite random block index $J$ and depth $N_0$ such that $D_{jP}^{(n)} = D_{jP}^{(\infty)} = D_{jP}^0$ and $S_{j+1}^{(n)} = S_{j+1}^{(\infty)} = S_{j+1}^0$ for all $j \ge J$ and all $n \ge N_0$ (including $n = \infty$). Even when $jP < i \le n < (j+1)P$ lies inside the partially completed final block of $G^{(n)}$, its first $r = i - jP$ gaps are genuine conditioned gaps of $G^{(n)}$ while the completed block $W_{j+1}^{(n)}$ shares the record $S_{j+1}^0$, so $|D_i^{(n)} - D_i^0| \le B$. Taking $N_y$ to be the earliest nonnegative integer such that \eqref{eq:thmD-clock} holds for all $N_y \le i \le n \le \infty$ (hence $N_y \le \max(JP, N_0) < \infty$ a.s.) proves \eqref{eq:thmD-clock} (with $B = 21$, $P = 8192$) and the buffer half of Theorem~\ref{thm:D}(3).

\subsection{Real heights and uniform functional invariance principle}\label{subsec:885-real}

Keep the fair coupling of \eqref{eq:thmD-clock} at a fixed positive odd unit $y$, and write $u_i^{(n)} = 2^{D_i^{(n)}} 3^{-i}(y - X_i^{(n)})$ ($i \le n \le \infty$) and $c_* = \ln(4/3)$. By the strong law of large numbers $D_j^0 = 2j + o(j)$ a.s., combined with \eqref{eq:thmD-clock}, for every $\delta_1 < c_*$ there exists a random constant $C_1$ such that $3^j 2^{-D_j^{(n)}} \le C_1 \ee^{-\delta_1 j}$ uniformly for all $0 \le j \le n \le \infty$. Hence $R_y := \lim_{i\to\infty} X_i^{(\infty)} \in (0, y]$ exists a.s. Because $x \mapsto x - x^{\eta_{\mathrm{pref}}}$ is strictly increasing on $[1,\infty)$, the prefix agreement $G^{(n)}_{1:\lfloor n - n^{\eta_{\mathrm{pref}}}\rfloor} = G^{(\infty)}_{1:\lfloor n - n^{\eta_{\mathrm{pref}}}\rfloor}$ implies that for all large $i$ and all $n \ge i$, $X_i^{(n)}$ and $X_i^{(\infty)}$ share at least their first $\lfloor i - i^{\eta_{\mathrm{pref}}}\rfloor$ terms. Summing the geometric tail $C_1 \ee^{-\delta_1 j}$ over $j > \lfloor i - i^{\eta_{\mathrm{pref}}}\rfloor$ yields, for every $\delta \in (0, \delta_1)$,
\[
  \sup_{n \ge i} \bigl|X_i^{(n)} - R_y\bigr| \ll_{\delta,\mathrm{sample}} \ee^{-\delta i}.
\]
To prove $C_y := y - R_y > 0$ almost surely (i.e.\ $\Prb_{y,\infty}(R_y = y) = 0$), work directly on the infinite inverse history $G^{(\infty)} \sim \Prb_{y,\infty}$ of \eqref{eq:P-y-inf} and omit superscripts. Fix $\gamma \in (\lambda, 2)$ (e.g.\ $\gamma = 8/5$) and set $H_i = D_i - \gamma i$. Since $D_i / i \to 2 > \gamma$ a.s., we have $H_i \to +\infty$ a.s.; taking the last index attaining $\min_{k \ge m} H_k$ as $m \to \infty$ produces infinitely many indices $i \ge 1$ satisfying $H_{i+j} > H_i$ (equivalently $D_{i+j} - D_i > \gamma j$) for all $j \ge 1$. On the event $\{R_y = y\}$, at every such index $i$ we have
\[
  u_i = 2^{D_i} 3^{-i}(y - X_i) = \sum_{j \ge 1} 3^{j-1} 2^{-(D_{i+j} - D_i)}
  \le (2^\gamma - 3)^{-1} = C_\gamma.
\]
For each fixed $i \ge 1$ and each positive odd integer $u$ with $3 \nmid u$, determinism of the forward Syracuse map $S$ implies that at most one length-$i$ inverse word connects $y$ to $u$. Since every state $u_i$ along $G^{(\infty)}$ is a $3$-adic unit, \eqref{eq:P-y-inf} and Lemma~\ref{lem:rho-finite}(3) yield
\[
  \Prb_{y,\infty}(u_i \le C_\gamma,\, D_i \ge \gamma i)
  \le \frac{(3\cdot 2^{-\gamma})^i}{\rho(y)}
      \sum_{\substack{1 \le u \le C_\gamma \\ u \text{ odd},\, 3\nmid u}} \rho(u).
\]
Because $3\cdot 2^{-\gamma} < 1$ and the finite sum is bounded, the right-hand side is summable in $i$. By the Borel--Cantelli lemma, $\{u_i \le C_\gamma,\, D_i \ge \gamma i\}$ occurs only finitely often a.s. Since $D_i \ge \gamma i$ holds for all sufficiently large $i$ a.s., we conclude $\Prb_{y,\infty}(R_y = y) = 0$. Thus $0 < C_y < y$ a.s., and substituting $X_i^{(n)} = R_y + O(\ee^{-\delta i})$ into $3^i 2^{-D_i^0} u_i^{(n)} = 2^{D_i^{(n)}-D_i^0}(y - X_i^{(n)})$ proves \eqref{eq:thmD-height}.

For the uniform-in-$t$ invariance principle, let $N_{\mathrm{pref}}$ be the a.s.\ finite random threshold above which the prefix agreement $G^{(n)}_{1:\lfloor n - n^{\eta_{\mathrm{pref}}} \rfloor} = G^{(\infty)}_{1:\lfloor n - n^{\eta_{\mathrm{pref}}} \rfloor}$ holds for all $n \ge N_{\mathrm{pref}}$. Once $m \ge N_{\mathrm{pref}}$ is also large enough that $\lfloor m - m^{\eta_{\mathrm{pref}}} \rfloor \ge N_y$, we have $G^{(m+t)}_{1:N_y} = G^{(\infty)}_{1:N_y}$ for \emph{all} integers $t \in \N_0$. Consequently,
\[
  \sup_{t \in \N_0} \max_{0 \le i \le m} \bigl|D_i^{(m+t)} - D_i^0\bigr|
  \le \max\!\Bigl(21,\, \max_{0 \le i < N_y} \bigl|D_i^{(\infty)} - D_i^0\bigr|\Bigr) < \infty \quad \text{a.s.},
\]
and \eqref{eq:thmD-height} similarly bounds $\sup_{t \in \N_0}\max_{0\le i\le m}|\ln u_i^{(m+t)} - i c_* - (\ln 2)(D_i^0 - 2i)|$ by an a.s.\ finite random variable independent of $t$. Dividing by $\sqrt{2m}$ (since $\operatorname{Var}(G_i^0) = 2$) and comparing the piecewise-linear interpolations on the grid $\{i/m : 0 \le i \le m\}$ against the piecewise-linear interpolation of $(D_i^0 - 2i)/\sqrt{2m}$ on the same grid (whose sup-norm difference on $[0,1]$ is bounded by the maximum difference at the grid points), both interpolated coordinates lie within $O_{\mathrm{sample}}(m^{-1/2})$ uniformly in $t \in \N_0$ of the single linearly interpolated i.i.d.\ random walk, which converges in law on $C([0,1])$ to standard Brownian motion $W$ by Donsker's theorem. This completes the proof of Theorem~\ref{thm:D}(1)--(3).

\section{Mutual-information singularity converse and moving-root obstruction}\label{sec:converse}

This section proves Theorem~\ref{thm:E}. Keep a block length $P \ge 1$ and a countable-output Markov kernel $K(w,\cdot)$ applied independently to consecutive $P$-blocks $W_1, W_2, \dots$ of an i.i.d.\ $\mathrm{Geom}(\theta)$ sequence, producing $\Omega = (S_1, S_2, \dots) \sim \Lambda$, without assuming \eqref{eq:MI-budget}. Every finite input word has positive probability under $\Prb_0$, so no output symbol of zero $\Lambda$-marginal can appear under any conditioned law.

\subsection{Score fluctuations and exclusion of fixed and generic roots}\label{subsec:884-score}

For pairs $(w,s)$ of positive joint probability under $\Prb_0$, define the block score
\[
  V(w,s) = P\ln 3 + \ln \Prb_0(W = w \mid S = s).
\]
Its expectation under $\Prb_0$ is $\E_0[V(W,S)] = P(\ln 3 - H(\theta)) + I_0(W;S) \ge 0$ by \eqref{eq:thmE-converse}. Moreover, $V(W,S)$ has an exponential lower tail (hence finite moments of all orders): writing $p_W = \Prb_0(W)$ and $p_{W|S} = \Prb_0(W\mid S)$, there are at most $\ee^{t/2}$ words with $p_W \ge \ee^{-t/2}$, and each contributes probability $< \ee^{-t}$ to $\{-\ln p_{W|S} > t\}$, so
\[
  \Prb_0(-\ln p_{W|S} > t) \le \Prb_0(-\ln p_W > t/2) + \ee^{-t/2},
\]
whose first term decays exponentially because $W$ consists of $P$ geometric variables.

Suppose either $\E_0[V] > 0$, or $\E_0[V] = 0$ and $\operatorname{Var}_0(V) > 0$. We claim that under $\Prb_0$, almost surely there are infinitely many $k \ge 1$ (and for any fixed integer $m \ge 1$, infinitely many $k \in m\N$) satisfying
\begin{equation}\label{eq:884-score}
  \sum_{j=1}^k V(W_j, S_j) > 4\ln(k+1).
\end{equation}
If $\E_0[V] > 0$, this follows immediately from the strong law of large numbers. If $\E_0[V] = 0$ and $\operatorname{Var}_0(V) > 0$, group blocks into $m$-tuples $\widetilde V_r = \sum_{j=(r-1)m+1}^{rm} V(W_j, S_j)$ (which are i.i.d.\ with mean $0$ and positive variance) and take the sparse subsequence $r_i = 2^{3^i}$. The independent sums over $(r_{i-1}, r_i]$ exceed $c\sqrt{r_i}$ with probability bounded uniformly away from $0$ by the central limit theorem (hence infinitely often a.s.\ by the second Borel--Cantelli lemma), whereas the prefix sum up to $r_{i-1} = r_i^{1/3}$ is $o(\sqrt{r_i})$ a.s.\ by the strong law of large numbers, giving \eqref{eq:884-score} along $k = m r_i$.

\emph{Case \textup{(II)} ($\theta \in \{1/4, (5-\sqrt{21})/2\}$, $m_3$-a.e.\ $y$) when $\E_0[V] > 0$ or $\operatorname{Var}_0(V) > 0$.} Under the joint law $\mathcal L(Y, \Omega)$ (generated by the same i.i.d.\ geometric word), \eqref{eq:884-score} holds for infinitely many $k$ almost surely. By contrast, fix $k \ge 1$, put $n = kP$, and fix any output prefix $s_{1:k}$. Every input word $w_{1:k}$ satisfying \eqref{eq:884-score} has $\Prb_0(W_{1:k} = w_{1:k} \mid S_{1:k} = s_{1:k}) > (k+1)^4 3^{-n}$, so at most $3^n (k+1)^{-4}$ such words exist for $s_{1:k}$. Each occupies a single $3$-adic cylinder of $m_3$-measure $3^{-n}$. Hence under $m_3 \times \Lambda$, the event $E_k$ that some $w_{1:k}$ compatible with $y \bmod 3^n$ satisfies \eqref{eq:884-score} has measure at most $(k+1)^{-4}$. Summing over $k$ shows $(m_3 \times \Lambda)(\limsup_k E_k) = 0$, whereas $\mathcal L(Y,\Omega)(\limsup_k E_k) = 1$. Thus $\mathcal L(Y,\Omega) \perp (m_3 \times \Lambda)$, and disintegrating over $y$ (since $f(y) > 0$ for $m_3$-a.e.\ $y \in \U$ by the proof of Theorem~\ref{thm:881}) proves singularity for $m_3$-a.e.\ $y \in \U$.

\emph{Case \textup{(I)} ($\theta = 1/2$, every fixed positive odd unit $y$).} First note that $\operatorname{Var}_0(V) = 0$ with $\E_0[V] = 0$ is impossible at $\theta = 1/2$: zero variance forces $\Prb_0(W = w \mid S = s) = 3^{-P}$ for every positive-probability $(w,s)$, implying every word has unconditional probability $\Prb_0(W = w) \le 3^{-P}$, whereas $\Prb_0(W = (1,\dots,1)) = 2^{-P} > 3^{-P}$.

To transfer \eqref{eq:884-score} and the linear clock bound $D_{kP} \le 3kP$ from $\Prb_0$ to $\Prb_{y,\infty}$, introduce an auxiliary super-block length $mP$ whose deterministic record $\widetilde S$ consists solely of the unordered multiset of the $m$ constituent $P$-words. Since a single $P$-word has finite entropy $P H(1/2)$, the exact subadditivity argument of Section~\ref{subsec:882} shows $\ent(\widetilde S) = o(m)$ as $m \to \infty$, so we may fix $m$ large enough that $\widetilde S$ satisfies \eqref{eq:MI-budget}. By Theorem~\ref{thm:881}(I), we may couple $G^{(\infty)} \sim \Prb_{y,\infty}$ with $G^0 \sim \Prb_0$ so that a.s.\ for all sufficiently large $r$, the unordered multisets of the first $rm$ $P$-words of $G^{(\infty)}$ and $G^0$ coincide identically. Match identical $P$-words bijectively inside the initial finite segment and then inside each subsequent $m$-block via a permutation $\tau$ depending only on $(G^{(\infty)}, G^0)$; now generate $S_j^0 \sim K(W_j^0, \cdot)$ independently \emph{after} fixing $\tau$ and set $S_j^{(\infty)} = S_{\tau(j)}^0$. Because $\tau$ is independent of the channel randomizations, both marginals realize the exact independent channel $K$, and at every large $k \in m\N$ both the sum $\sum_{j=1}^k V(W_j, S_j)$ and the total clock $D_{kP}$ coincide identically between $G^{(\infty)}$ and $G^0$. Hence under $\Prb_{y,\infty}$, a.s.\ there are infinitely many $k \in m\N$ satisfying both \eqref{eq:884-score} and $D_{kP} \le 3kP$.

Conversely, fix $k \ge 1$ and $n = kP$. For each clock value $d \le 3n$, every word $w$ compatible with $y \bmod 3^n$ and $D_n(w) = d$ produces a distinct positive integer $u = 2^d 3^{-n}(y - X_n(w)) \le y 2^d 3^{-n}$, so at most $y 2^d 3^{-n}$ such words exist, each having $\Prb_0(W_{1:k} = w) = 2^{-d}$. For each fixed compatible $w$, Bayes's rule on $\{s : \Prb_0(W_{1:k}=w \mid S_{1:k}=s) > (k+1)^4 3^{-n}\}$ gives
\[
  \Lambda\bigl(S_{1:k} \text{ satisfies \eqref{eq:884-score} with } w\bigr)
  \le \frac{2^{-d} 3^n}{(k+1)^4} \sum_s \Prb_0(S_{1:k} = s \mid W_{1:k} = w)
  = \frac{2^{-d} 3^n}{(k+1)^4}.
\]
Summing over all compatible $w$ with $D_n(w) = d$ and then over $d \le 3n$ gives total $\Lambda$-probability at most $3ny / (k+1)^4$, which is summable in $k$. By Borel--Cantelli, under $\Lambda$ only finitely many $k$ admit a compatible word with $D_{kP} \le 3kP$ satisfying \eqref{eq:884-score}, proving mutual singularity of the conditioned record law and $\Lambda$ at every fixed positive odd unit $y$.

Notice that if any coupling made two record sequences agree eventually with positive probability, then restricting to that event and taking the countable union over finite prefix edits would contradict mutual singularity (since finite edits preserve $\Lambda$-null sets on the positive-probability alphabet). In particular, at $\theta = 1/2$, recording all gaps $\ge 5$ has $h_5(1/2) \in [0.320435056276, 0.320435056277] > \ln(4/3) = H(1/2) - \ln 3$ (Table~\ref{tab:budgets}), ruling out exact eventual synchronization of gaps $\ge 5$ at every positive odd unit $y$, whereas $h_6(1/2), h_7(1/2), h_8(1/2)$ all lie strictly between $\Xi(1/2)$ and $\ln(4/3)$ and remain open.

\subsection{Critical equality and the \texorpdfstring{$3$}{3}-adic integrality martingale}\label{subsec:884-crit}

It remains to rule out the critical case $\E_0[V] = 0$, $\operatorname{Var}_0(V) = 0$ for $\theta \in \{1/4, (5-\sqrt{21})/2\}$ (where $q = 3/4$ or $q = (\sqrt{21}-3)/2$, respectively). Here, for every positive-probability record $s$, the conditional law $\Prb_0(W = \cdot \mid S = s)$ is uniform on exactly $3^P$ words. On $(\Z_3 \times \mathcal S^\N, m_3 \times \Lambda)$, consider the nonnegative integer-valued martingale
\[
  N_k = 3^{kP} \Prb_0(X_{kP} \equiv y \bmod 3^{kP} \mid \Omega)
\]
with respect to $\mathcal H_k = \sigma(y \bmod 3^{kP}, S_{1:k})$, which simply counts how many of the $3^{kP}$ equiprobable words in the support of $\Prb_0(\cdot \mid S_{1:k})$ are compatible with $y \bmod 3^{kP}$. Since $\E[N_k] = 1$, the martingale convergence theorem implies $N_k \to N_\infty \in \N_0$ almost surely, and since $N_k \in \N_0$, the sequence is eventually constant a.s.

Suppose for contradiction that $\Prb(N_\infty = b) > 0$ for some integer $b \ge 1$. Then for every fixed integer $r \ge 1$,
\begin{equation}\label{eq:884-stay}
  \Prb(N_{k+r} \ne b \mid N_k = b) \longrightarrow 0 \qquad (k \to \infty).
\end{equation}
Choose $r \ge 1$ large enough that $h := rP > v_3(b)$ (so $3^h \nmid b$). Set $p_h(z) = \Prb_0(X_h \equiv z \bmod 3^h)$ for $z \bmod 3^h$. Because $2$ has multiplicative order $e = 2\cdot 3^{h-1}$ modulo $3^h$, the residue $X_h \bmod 3^h$ depends only on $G_1,\dots,G_h \bmod e$. Under $\mathrm{Geom}(\theta)$, the residue probabilities are
\[
  \Prb_0(G \equiv i \bmod e) = \frac{(1-q)q^{i-1}}{1 - q^e} \qquad (1 \le i \le e),
\]
so every $p_h(z)$ is a finite sum of $h$-fold products of these fractions.
\begin{itemize}
\item When $q = 3/4$: $q \in 3\Z_{(3)}$ and $1 - q^e \in 1 + 3\Z_{(3)} \subset \Z_{(3)}^\times$, so $p_h(z) \in \Z_{(3)}$ for all $z$, and reduction modulo $3$ gives a ring homomorphism $\psi : \Z_{(3)} \to \F_3$.
\item When $q = (\sqrt{21}-3)/2$: $q$ satisfies $q^2 + 3q - 3 = 0$, so $3 = q(q+3) \in (q)$ in $\Z[q] \cong \Z[T]/(T^2+3T-3)$, and the quotient $\Z[q]/(q) \cong \Z[T]/(T, -3) \cong \F_3$ sends $q \mapsto 0$ and $1 - q^e \mapsto 1 \ne 0$. Hence $\psi$ extends to a ring homomorphism $\psi : R \to \F_3$ on the localization $R = \Z[q]_{(q)}$, and $p_h(z) \in R$ for all $z$.
\end{itemize}
In either case, we cannot have $3^h \sum_{i=1}^b p_h(z_i) = b$ for any tuple $(z_1,\dots,z_b) \in (\Z/3^h\Z)^b$: dividing both sides by $3^{v_3(b)}$ gives $3^{h-v_3(b)}\sum_{i=1}^b p_h(z_i) = b / 3^{v_3(b)}$; applying $\psi$ yields $0$ on the left (since $h - v_3(b) \ge 1$ and $\psi(3) = 0$) and a nonzero element of $\F_3$ on the right, a contradiction.

Now condition on $\mathcal H_{k,r} = \sigma(y \bmod 3^{(k+r)P}, S_{1:k})$ on the event $\{N_k = b\}$. Each of the $b$ surviving prefix words determines a residual target $z_i \bmod 3^h$ ($1 \le i \le b$). Averaging over the independent future records $(S_{k+1},\dots,S_{k+r}) \sim \Lambda$ gives
\[
  \E\bigl[N_{k+r} \mid \mathcal H_{k,r}\bigr] = 3^h \sum_{i=1}^b p_h(z_i),
\]
because each choice of future records yields $3^h$ equiprobable length-$h$ suffixes whose mixture over $\Lambda$ is the unconditional law $\Prb_0$. Since $(z_1,\dots,z_b)$ ranges over the finite set $(\Z/3^h\Z)^b$ and no tuple satisfies $3^h \sum_{i=1}^b p_h(z_i) = b$, there exists $\eta = \eta(b,h) > 0$ such that $|\E[N_{k+r} \mid \mathcal H_{k,r}] - b| \ge \eta$ everywhere on $\{N_k = b\}$. Because $0 \le N_{k+r} \le b 3^h$, we have $\eta \le \E[|N_{k+r} - b| \mid \mathcal H_{k,r}] \le b 3^h \Prb(N_{k+r} \ne b \mid \mathcal H_{k,r})$, so $\Prb(N_{k+r} \ne b \mid N_k = b) \ge \eta / (b 3^h) > 0$ for all $k$, contradicting \eqref{eq:884-stay}.

Hence $N_\infty = 0$ almost surely under $m_3 \times \Lambda$. Under $\mathcal L(Y,\Omega)$, however, the actual generating word is always compatible, so $N_k \ge 1$ for all $k$. Therefore $\mathcal L(Y,\Omega) \perp (m_3 \times \Lambda)$, completing the proof of Theorem~\ref{thm:E}(1).

\subsection{Moving-root quadratic synchronization scale}\label{subsec:885-obs}

Let $x$ be a positive odd $3$-adic unit whose forward Syracuse states $x_l = S^l x$ ($l \ge 0$) are pairwise distinct, and put $h_j = (2 - \lambda)j + \log_2 x_j$. Since $x_j + 1 \le (3/2)^j(x + 1)$ and $x_j \ge 1$, we have $h_j \asymp j$. As in the lower-density argument, for each $l \ge 0$ pick $w_l \in \{4x_l + 1, 16x_l + 5\}$ not divisible by $3$. Then $S(w_l) = S(x_l) = x_{l+1}$, $w_l \le 21 x_l$, and $w_l \notin \{x_0, x_1, \dots\}$, so the predecessor sets $A_{w_l}$ ($l \ge 0$) are pairwise disjoint. By Lemma~\ref{lem:rho-finite}(2), $\sum_{l=0}^{j-1} x_l^{-1} \le 21 \sum_{l=0}^{j-1} w_l^{-1} \le 21/c_1$, so $Q_j := Q_j(x) = \prod_{l < j} (1 + 1/(3x_l))^{-1} \ge \exp(-7/c_1) > 0$ uniformly in $j \ge 1$.

\emph{Part 1: Universal lower bound \eqref{eq:thmE-obstruction}.} Define $R_j = \rho(x_j)/(x_j Q_j)$ ($j \ge 0$). For $0 \le \ell < j$, let $w = (e_j,\dots,e_{\ell+1})$ be the exact backward gap word of length $k = j - \ell$ from $x_j$ to $x_\ell$, with $3^k 2^{-D_k(w)} = (Q_j/Q_\ell) x_j / x_\ell$. By \eqref{eq:P-y-inf},
\[
  \Prb_{x_j, \infty}(G^{(\infty)}_{1:k} = w)
  = \frac{3^k 2^{-D_k(w)}\rho(x_\ell)}{\rho(x_j)} = \frac{R_\ell}{R_j}.
\]
In particular, $R_j$ is nondecreasing in $j$. Since $Q_j \ge \ee^{-7/c_1}$ and every $x_j$ is an aperiodic positive odd unit (so $\rho(x_j)/x_j \le 6/c_1$ by Lemma~\ref{lem:rho-finite}(3)), the sequence $(R_j)$ converges to a finite positive limit $R_\infty \in (0,\infty)$. Hence for any fixed large $\ell$, the prefix-hit probability $\Prb_{x_j,\infty}(G^{(\infty)}_{1:k} = w) \ge R_\ell / R_\infty$ can be made arbitrarily close to $1$, and conditioned on hitting $w$, the remaining infinite tail follows $\Prb_{x_\ell,\infty}$ by \eqref{eq:P-y-inf}.

Fix $t > 0$ and set $i = \lfloor t h_j^2 \rfloor$, $m = i - k$. On $\{G^{(\infty)}_{1:k} = w\}$, denoting the tail clock by $\widetilde D_m$, the identity $D_k(w) = \lambda k + \log_2(x_\ell / x_j) - \log_2(Q_j/Q_\ell)$ gives
\[
  D_i^{(\infty)} - 2i + h_j
  = \widetilde D_m - 2m + (2 - \lambda)\ell + \log_2 x_\ell - \log_2(Q_j/Q_\ell).
\]
For fixed $\ell$, the last three terms are bounded and $m/i \to 1$ as $j \to \infty$, so by Theorem~\ref{thm:D}(1) applied at root $x_\ell$, $(D_i^{(\infty)} - 2i + h_j)/\sqrt{2i}$ converges in law to $\mathcal N(0,1)$ conditioned on $\{G^{(\infty)}_{1:k} = w\}$. Letting $j \to \infty$ first and then $\ell \to \infty$ (so $R_\ell/R_\infty \to 1$) removes the conditioning, yielding $(D_i^{(\infty)} - 2i + h_j)/\sqrt{2i} \xrightarrow{d} \mathcal N(0,1)$, while $(D_i^0 - 2i)/\sqrt{2i} \xrightarrow{d} \mathcal N(0,1)$ by the central limit theorem. Setting $z = 2i - h_j/2$, in \emph{any} coupling satisfying \eqref{eq:thmD-clock} we have
\[
  \Prb(N_{x_j} > i)
  \ge \Prb(D_i^{(\infty)} \le z) - \Prb(D_i^0 \le z + 21)
  \xrightarrow{j\to\infty} \Phi\!\left(\frac{1}{2\sqrt{2t}}\right) - \Phi\!\left(-\frac{1}{2\sqrt{2t}}\right) = F(t).
\]
Because $N_{x_j}$ is defined as the earliest nonnegative integer satisfying \eqref{eq:thmD-clock}, we have the exact equivalence $\{N_{x_j} > \lfloor t h_j^2 \rfloor\} = \{N_{x_j} > t h_j^2\}$ for every $t > 0$, proving \eqref{eq:thmE-obstruction}. Letting $t \downarrow 0$ yields $\Prb(N_{x_j} > i_j) \to 1$ for any $i_j = o(j^2)$. Moreover, for any $p \ge 1/2$ and any $R > 0$, multiplying \eqref{eq:thmE-obstruction} by $p t^{p-1}$ and applying Fatou's lemma on $[0, R]$ yields
\[
  \liminf_{j\to\infty} \E\bigl[(N_{x_j}/h_j^2)^p\bigr]
  \ge \int_0^R p t^{p-1} F(t)\dd t;
\]
since $F(t) = (2\pi t)^{-1/2} + O(t^{-3/2})$ as $t \to \infty$, letting $R \to \infty$ proves $\E[(N_{x_j}/h_j^2)^p] \to \infty$ for every $p \ge 1/2$.

\emph{Part 2: Matching upper bound via one explicit family of couplings.} Before carrying out the construction, fix once and for all a single coupling from Theorem~\ref{thm:D}\textup{(1)} (with earliest synchronization time $\widetilde N_z$) at \emph{every} positive odd unit $z \in \U$ (including all residual unit roots $z_v$ lying outside the forward orbit $\{x_s\}$). Choose an integer sequence $L = L(j) \uparrow \infty$ with $L = o(j)$, and pick $\ell \in [L, L + 8191]$ so that $k = j - \ell$ is a multiple of $8192$. Because $\rho_m(x_s) \to \rho(x_s)$ and $\Prb(\widetilde N_{x_s} > j) \to 0$ for each fixed $s \ge 0$, growing $L(j)$ sufficiently slowly (diagonal selection) ensures
\[
  \max_{0 \le s \le L + 8191}
  \left(\sup_{m \ge j}\left|\frac{\rho_m(x_s)}{\rho(x_s)} - 1\right| + \Prb(\widetilde N_{x_s} > j)\right)
  \longrightarrow 0 \qquad (j \to \infty).
\]
For any finite depth $n > k$, a compatible length-$k$ word $v$ from $x_j$ reaching residual root $z_v$ carries unnormalized weight $3^k 2^{-D_k(v)} \rho_{n-k}(z_v)$ (zero if $3 \mid z_v$, since $n - k \ge 1$). Letting $N \to \infty$ in \eqref{eq:total-var} yields $\sup_{m \ge 0} \rho_m(z) \le C \rho(z)$ uniformly over all positive odd units $z \in \U$. Hence for $n \ge 2j$, the unnormalized weight of all compatible length-$k$ words $v \ne w$ sums to at most $C\rho(x_j)(1 - R_\ell/R_j) = o(\rho(x_j))$, whereas $w$ carries weight $\rho(x_j)(R_\ell/R_j)\rho_{n-k}(x_\ell)/\rho(x_\ell) = (1-o(1))\rho(x_j)$. Ordering $w$ first and sampling the length-$k$ prefix of $G^{(n)}$ ($n > k$) and $G^{(\infty)}$ by inverse-CDF from a single independent $U \sim \mathrm{Unif}[0,1]$ selects the \emph{exact same} prefix $w$ for $n = \infty$ and all $n \ge 2j$ with probability $1 - o(1)$, and for each fixed $j$ selects the infinite-depth prefix for all sufficiently large $n$ almost surely (since each prefix probability converges as $n \to \infty$).

Next, for each compatible length-$k$ word $v$ with unit residual root $z_v$ and clock $d = D_k(v)$, couple the fair reference clock $D_{k+m}^0$ with the shifted residual clock $d + \widetilde D_m^0$ (from the pre-selected fixed-root coupling at $z_v$) inductively over layers $m = 0, 1, 2, \dots$: at each layer $m$, retain the uncoupled path measures on both sides, take their common mass at each current clock value, pair them conditionally on that clock value so that paired paths share identical independent fair geometric increments thereafter, and evolve the remaining uncoupled masses independently by one fair geometric gap to layer $m+1$, where they are again eligible to pair. Because paired paths maintain identical clock values at all subsequent steps, the remaining uncoupled mass after layer $m$ equals $\|\mathcal L(D_{k+m}^0) - \mathcal L(d + \widetilde D_m^0)\|_{\mathrm{TV}}$ exactly, which tends to $0$ as $m \to \infty$ (for fixed $k, d$) by the negative binomial local limit theorem. Conditioned on the common fair reference sequence $G^0$, independently draw $U \sim \mathrm{Unif}[0,1]$ (independent of $G^0$ and of all residual-root couplings), determine the selected prefix $v$ for each depth $n > k$ and $n = \infty$, and attach the pre-selected residual-root coupling at $z_v$ conditionally on $\widetilde G^0$ (filling in the finitely many depths $n \le k$ from their marginals). Because $k$ is a multiple of $8192$ and the residual coupling achieves prefix agreement $k + \lfloor n - k - (n-k)^{\eta_{\mathrm{pref}}}\rfloor \ge \lfloor n - n^{\eta_{\mathrm{pref}}}\rfloor$ together with \eqref{eq:thmD-clock}, the stitched coupling is valid at $x_j$ for every $j$.

Finally, fix $t > 0$ and put $i = \lfloor t h_j^2 \rfloor$, $m = i - k$. When $w$ is selected for all $n \ge 2j$ and $n = \infty$, the two negative binomial laws $\mathcal L(D_{k+m}^0)$ and $\mathcal L(D_k(w) + \widetilde D_m^0)$ have mean difference $2k - D_k(w) = h_j + o(j)$ and variances $2i$ and $2m \sim 2i$. Comparing point masses via Stirling's formula across the centered window $2i + [-K\sqrt{2i}, K\sqrt{2i}]$ (equivalently after subtracting $2i$ from both clocks) and controlling tails as $K \to \infty$ gives $\|\mathcal L(D_{k+m}^0) - \mathcal L(D_k(w) + \widetilde D_m^0)\|_{\mathrm{TV}} \to F(t)$. Since prefix failure or $\widetilde N_{x_\ell} > m$ has probability $o(1)$, we obtain $\limsup_{j\to\infty} \Prb(N_{x_j} > t h_j^2) \le F(t)$ simultaneously for all $t > 0$. Combining with \eqref{eq:thmE-obstruction} yields $\Prb(N_{x_j} > t h_j^2) \to F(t) = \Prb(1/(8 Z^2) > t)$, completing the proof of Theorem~\ref{thm:E}(2).

\section{Forward renewal sums, the \texorpdfstring{$10$}{10}-step coin coupling, and reaching densities}\label{sec:forward}

This section proves Theorem~\ref{thm:A} and Corollary~\ref{cor:reach-dens}. Throughout, fix $\theta = 1/2$, $a_{\mathrm{drift}} = 2 - \lambda > 0$, and an integer block length $P \ge 1$.

\subsection{A quantitative real renewal sum via Baker--W\"ustholz (and an elementary variant)}\label{subsec:895}

For i.i.d.\ fair geometric gaps $(G_i)$ grouped into $P$-blocks, set $V_j = D_{jP} - \lambda j P$, $h_s(z) = 2^{-z}\one_{\{z \ge -s\}}$, and $U_s(t) = \sum_{j=0}^\infty \E_0[h_s(t - V_j)]$. For $r > 0$, let $T_r = \inf\{j \ge 0 : V_j \ge r\}$.

\begin{lemma}[Quantitative renewal sum for block records]\label{lem:895}
The scalar bounds in \eqref{eq:895-1}--\eqref{eq:895-trunc} hold for every integer $P \ge 1$, independently of any record channel. Specifically, fix $C > 0$; there exists $c > 0$ such that uniformly for $|s| \le C$,
\begin{equation}\label{eq:895-1}
  \sup_{t \in \R} U_s(t) \ll_{P,C} 1, \qquad
  U_s(t) = \frac{2^s}{a_{\mathrm{drift}} P \ln 2} + O_{P,C}(t^{-c}) \quad (t \to \infty),
\end{equation}
and at $P = 1$ (writing $a = a_{\mathrm{drift}}$ so $a\ln 2 = \ln(4/3)$), uniformly for all $|s| \le C$ and all integers $K \ge 0$,
\begin{equation}\label{eq:895-trunc}
  \sum_{i=1}^K \E_0\bigl[h_s(t + \lambda i - D_i)\bigr]
  = \frac{2^s}{\ln(4/3)}\,\Phi\!\left(\frac{a K - t}{\sqrt{2t/a}}\right)
    + O_C(t^{-c}) \qquad (t \to \infty).
\end{equation}
Moreover, without Baker--W\"ustholz, both \eqref{eq:895-1} and \eqref{eq:895-trunc} hold with the completely elementary error term $O_{P,C}(1/\ln(2 + t))$ ($t \ge 1$).

Assume in addition a $P$-block record channel whose record determines the block clock sum (so $T_r$ is a stopping time with respect to the block records). If $t - r \ge R \ge 1$, then the finite measure on stopped record sequences obtained by weighting each path with $j \ge T_r$ by $h_s(t - V_j)$ and summing over $j \ge T_r$ differs in total variation from $\frac{2^s}{a_{\mathrm{drift}} P \ln 2}$ times the i.i.d.\ stopped-record law by $O_{P,C}(R^{-c})$, while the total weight of $j < T_r$ is $O_{P,C}(2^{-R})$.
\end{lemma}

\begin{proof}
First, every half-open unit interval $(x, x+1]$ has uniformly bounded expected occupation time by $(V_j)_{j\ge 0}$: after the first hit, staying in $(x, x+1]$ after $l$ further blocks requires the independent increment $V_{j+l} - V_j \le 1$, which has exponentially small probability $O(\ee^{-c_1 l})$ since $\E_0[V_1] = a_{\mathrm{drift}} P > 0$. Summing geometrically over the half-open unit intervals $(t + s - k - 1, t + s - k]$ ($k \ge 0$, which include $V_j = t + s$) gives $\sup_{t\in\R} U_s(t) \ll_{P,C} 1$.

For the asymptotic formula as $t \to \infty$, truncating $t - V_j > \ln^2 t$ loses $O(2^{-\ln^2 t})$, and writing $n = Pj$, truncating $|n - t/a_{\mathrm{drift}}| > \sqrt{t}\ln^2 t$ also loses $O_A(t^{-A})$ for every $A > 0$ by Cram\'er's negative binomial tail bounds (with linear deviation bounds for $n \gg t$). Inside the remaining central window, $d = D_n$ satisfies $d - 2n = t - a_{\mathrm{drift}} n + O(\ln^2 t)$, and Stirling's formula for the negative binomial law (mean $2n$, variance $2n$) gives
\[
  2^{-d}\binom{d-1}{n-1} = w_n(t)\bigl(1 + O(t^{-1/2}\ln^6 t)\bigr), \qquad
  w_n(t) = \frac{1}{\sqrt{4\pi n}}\exp\!\left(-\frac{(t - a_{\mathrm{drift}} n)^2}{4n}\right).
\]
Summing $h_s(t + \lambda n - d)$ over $d \in \Z$ produces the $1$-periodic bounded-variation function $g_s(x) = \sum_{d \in \Z} h_s(x - d)$ evaluated at $x = t + \lambda P j$, up to negligible tail error; its integral over $[0,1]$ is $\int_{-s}^\infty 2^{-z}\dd z = 2^s / \ln 2$.

By the Baker--W\"ustholz theorem~\cite{BakerWustholz1993} applied to the linear form $k P \ln 3 - l \ln 2$, there is an effective constant $C_2 > 1$ such that $\|k P \lambda\| \gg_P k^{-C_2}$ for all integers $k \ge 1$, where $\|\cdot\|$ is distance to the nearest integer. For any block length $H \ge 1$, the largest continued-fraction convergent denominator $q \le H$ of $P\lambda$ satisfies $q \gg_P H^{1/C_2}$ (since the next convergent denominator $q' > H$ satisfies $\|q P\lambda\| < 1/q' < 1/H$, while $\|q P\lambda\| \gg_P q^{-C_2}$). Over any $q$ consecutive indices $j$, the fractional parts $\{t + j P\lambda\}$ stay within $1/q$ of a uniform $1/q$-mesh, so the sum of $g_s(t + j P\lambda) - 2^s/\ln 2$ over $q$ consecutive indices is $O_C(1)$ by Koksma's inequality. Peeling off complete blocks of length $q$ recursively reduces the remaining length by at least half at each step, giving
\[
  \sup_{t, j_0} \Bigl|\sum_{j=j_0}^{j_0+H-1} \Bigl(g_s(t + j P\lambda) - \frac{2^s}{\ln 2}\Bigr)\Bigr| \ll_{P,C} H^{1 - c_2}
\]
for $c_2 = 1/C_2 > 0$. Inside the central window, both $\max_n w_n(t)$ and the total variation of $j \mapsto w_{Pj}(t)$ are $O(t^{-1/2})$; summing by parts against $g_s - 2^s/\ln 2$ yields error $O_{P,C}(t^{-c})$. Replacing $n$ in the denominator of $w_n(t)$ by $t/a_{\mathrm{drift}}$ and comparing the Riemann sum of mesh $P$ with the Gaussian integral gives $\sum_{j\ge 1} w_{Pj}(t) = (a_{\mathrm{drift}} P)^{-1} + O_P(t^{-1/3})$, proving \eqref{eq:895-1}.

For the elementary $O_{P,C}(1/\ln(2 + t))$ bound without Baker--W\"ustholz, $|3^{kP} - 2^l| \ge 1$ directly implies $\|k P \lambda\| \gg \ee^{-C_0 P k}$ for all $k \ge 1$. Taking the largest continued-fraction convergent denominator $q \le t^{1/4}$ of $P\lambda$ gives $q \gg_P \ln t$ (as the next convergent $q' > t^{1/4}$ satisfies $\ee^{-C_0 P q} \ll \|q P\lambda\| < t^{-1/4}$). Partitioning the central window into blocks of length $q$, on each block the centered sum of $g_s(t + j P\lambda) - 2^s/\ln 2$ is $O_C(1)$; replacing $w_{Pj}(t)$ on each block by its block minimum and bounding the remainder by the block variation (plus at most one incomplete end block of weight $O(q/\sqrt{t})$) produces total error $O_{P,C}(1/q + q/\sqrt{t}) = O_{P,C}(1/\ln(2 + t))$.

For the right-truncated sum \eqref{eq:895-trunc} at $P = 1$, intersect the central window with $[1, K]$. The Stirling approximation applies unchanged, summation by parts against $g_s(t + \lambda i) - 2^s/\ln 2$ adds at most one right-endpoint boundary term (still bounded by $\max_i w_i(t)$ and the total variation of $w_i(t)$), and the Gaussian Riemann sum truncates at $K$, yielding $\frac{2^s}{a\ln 2}\Phi((aK - t)/\sqrt{2t/a})$ with the same error $O_C(t^{-c})$ (while the elementary version adds at most one incomplete end block of length $< q$, keeping error $O_C(1/\ln(2 + t))$).

For the stopped-record claim, $T_r < \infty$ a.s.\ by the strong law of large numbers, and classifying the step before crossing $r$ into unit intervals shows the overshoot $V_{T_r} - r$ has a uniform exponential upper tail (since each block clock sum has a geometric upper tail). The weight of $j < T_r$ (where $V_j < r$) is $O(2^{r-t}) = O(2^{-R})$ by the unit-interval occupation bound. Conditioned on the stopped records up to $T_r$, the future blocks are independent and their expected weight sum is $U_s(t - V_{T_r})$; on $\{V_{T_r} - r \le R/2\}$ this agrees with $\frac{2^s}{a_{\mathrm{drift}} P\ln 2}$ up to $O(R^{-c})$ by \eqref{eq:895-1}, while the overshoot tail contributes exponentially little using $\sup U_s \ll 1$. Averaging the absolute difference over the stopped records completes the proof.
\end{proof}

\subsection{Retaining the integer size cutoff while removing late ternary conditions}\label{subsec:896}

In Sections~\ref{subsec:896}--\ref{subsec:897-898}, fix a $P$-block record channel satisfying \eqref{eq:MI-budget} whose record determines the block clock sum. Fix an entrance $y \in D_r \cap \U$ from Proposition~\ref{prop:115}. Reading fair independent gaps in \emph{reverse} order from $y$, define the first-entrance weights
\[
  A_n = 3^n \one_{\{X_n \equiv y \bmod 3^n,\, u_j \notin D_r \text{ for } 1 \le j \le n\}}, \qquad
  u_j = 2^{D_j} 3^{-j}(y - X_j) \qquad (A_0 = 1),
\]
where the conditions $u_j \notin D_r$ are checked when $X_n \equiv y \bmod 3^n$ holds. By Proposition~\ref{prop:115}(1), $A_n$ is dominated by the strict weight with slope $\gamma_r = \lambda/(1-\kappa_r) > \lambda$. Whenever $A_j > 0$, define $s_j = \log_2(y / (y - X_j))$ (and $s_j = 0$ otherwise), so that $s_j$ is $\sigma(G_1,\dots,G_j)$-measurable (in particular, $s_h$ is $\mathcal F_h^v$-measurable). Whenever $A_j > 0$, every $l \le j$ also has $A_l > 0$, and by \eqref{eq:115-offset} and the strict geometric tail,
\begin{equation}\label{eq:896-s}
  0 \le s_l \le s_j \le C_r, \qquad s_j - s_l \ll \ee^{-c_r' l} \quad (l \le j).
\end{equation}
Allow reversing each $P$-block before applying the channel $K$ (which preserves mutual information and block sums). For a remainder $v \in \{0,\dots,P-1\}$ and $h \equiv v \pmod P$, let $\Omega_v$ be the sequence of $P$-block records starting after step $v$, let $\Omega_{(v,k]}$ denote the records of blocks inside $(v, k]$, and define
\[
  \mathcal F_h^v = \sigma(G_1,\dots,G_h, \Omega_v), \qquad
  \mathcal G_{h,k}^v = \sigma(G_1,\dots,G_h, \Omega_{(v,k]}), \qquad
  b = h + P\lceil h/P \rceil.
\]
Put $Z_n = D_n - \lambda n$. Notice that Proposition~\ref{prop:879} holds verbatim with $A_n^y$ replaced by $A_n$ (using Proposition~\ref{prop:115}(4) in place of Proposition~\ref{prop:123}(1), and dropping $u_j \notin D_r$ to pass to the strict upper bound in Lemma~\ref{lem:rho-finite}(1)).

\begin{lemma}[Size-cutoff retention]\label{lem:896}
Let $w$ be sufficiently large and $P \le h \le w/1000$ with $h \equiv v \pmod P$. For each $n \ge h$ with $n \equiv v \pmod P$, let $\Phi_n$ be an $\mathcal F_h^v$-measurable function with $|\Phi_n| \le 1$, and fix $\epsilon_h \in [0, 1]$. Then
\begin{equation}\label{eq:896-1}
  \sum_{\substack{n \ge h \\ n \equiv v \bmod P}} \E_0\bigl[A_n \Phi_n h_{s_h + \epsilon_h}(w - Z_n)\bigr]
  = \sum_{\substack{n \ge b \\ n \equiv v \bmod P}} \E_0\bigl[A_b \Phi_n h_{s_h + \epsilon_h}(w - Z_n)\bigr]
    + O(h^{-c}),
\end{equation}
with $c > 0$ and implied constant uniform in $y \in D_r \cap \U$, $v$, $w$, $\epsilon_h$, and all tests $(\Phi_n)$.
\end{lemma}

\begin{proof}
Set $N = w / a_{\mathrm{drift}}$ and define the central window $\mathcal W = \{n \equiv v \bmod P : |n - N| \le \sqrt{N}\ln^2 N\}$. Outside $\mathcal W$, the left-hand side is $O_A(N^{-A})$ for every $A > 0$: restricting $w - Z_n \in [-C_r - 1, \ln^2 N]$ loses weight $O(N 2^{-\ln^2 N}) = O_A(N^{-A})$ (since $Z_n \ge c_0 n$ on $A_n > 0$ bounds the number of low-$Z_n$ dates by $O(N)$), and outside $\mathcal W$ we combine Proposition~\ref{prop:123}(3) with the $3^n \Prb_0(D_n > 101n)$ tail when $n \ll N$.

Fix a small $\delta > 0$, and let $k, l$ be the largest integers $\equiv v \pmod P$ below $(1-2\delta)N$ and $(1-3\delta)N$, respectively; for $n \in \mathcal W$ we have $h < b < l < k < n$. First freeze the entrance checks $u_j \notin D_r$ in both $A_n$ and $A_k$ at step $l$ (keeping the exact $3$-adic congruences), at total cost $O(\sum_{j=l+1}^n 3^{n-j} \ee^{-c_r j}) = O(\ee^{-c_2 N})$ by Proposition~\ref{prop:115}(4) for small $\delta$. Conditioned on $\mathcal F_l^v$, the difference between the frozen weights is $A_l\bigl(B_{n-l}(u_l, \Omega') - B_{k-l}(u_l, \Omega')\bigr)$, and $Z_n$ is $\mathcal F_l^v$-measurable because $n - l$ is a multiple of $P$. Put $t = n - l$. By Lemma~\ref{lem:rho-finite}(1) (for small $\delta$), uniformly in $f \ge 0$ and $z \bmod 3^t$,
\begin{equation}\label{eq:896-local}
  \E_0\bigl[A_l \one_{\{D_l = f,\, u_l \equiv z \bmod 3^t\}}\bigr] \ll N^{-1/2} 3^{-t}.
\end{equation}
Bounding $h_{s_h + \epsilon_h}(w - Z_n) \le h_{C_r + 1}(w - f - D'_{n-l} + \lambda n)$ and summing over $f \ge 0$ gives at most $2^{C_r + 2}$ for each fixed $\Omega'$. Averaging over $z \bmod 3^t$ via \eqref{eq:896-local} and then over $\Omega'$ via Theorem~\ref{thm:878} gives cost $O(N^{-1/2 - c})$ per $n \in \mathcal W$. Summing over the $O(\sqrt{N}\ln^2 N)$ dates in $\mathcal W$ leaves a net power saving $O(N^{-c/2})$. Extending the $A_k$ sum to all $n \ge k$ ($n \equiv v \bmod P$) adds only $O_A(N^{-A})$ by the same window-tail bound (using $A_k$ and the independent future geometric increments $D_n - D_k$).

Next, for all $n \ge k$ ($n \equiv v \bmod P$), we replace $A_k$ by $A_b$. Since $A_k - A_b$ depends only on $(G_{1:k})$ and is independent of the future blocks after $k$ (given $\mathcal G_{h,k}^v$), its conditional expectation onto $\mathcal F_h^v$ coincides with $\Delta := \E_0[A_k - A_b \mid \mathcal G_{h,k}^v]$, which is $\mathcal G_{h,k}^v$-measurable and satisfies $\E_0|\Delta| \ll (b - h)^{-c} \ll h^{-c}$ by Proposition~\ref{prop:879} for $A_n$. Bounding $|\Phi_n| \le 1$ and conditioning on $\mathcal G_{h,k}^v$, the future blocks after $k$ are independent, so the conditional expectation of $\sum_{n \ge k,\, n\equiv v} h_{s_h + \epsilon_h}(w - Z_n)$ is $U_{s_h+\epsilon_h}(w - Z_k) \ll 1$ uniformly by Lemma~\ref{lem:895}. Thus we pay $\E_0|\Delta| \ll h^{-c}$ \emph{once} for the entire infinite tail $n \ge k$.

Finally, adding back the terms $b \le n < k$ with weight $A_b$ changes the sum by $O_A(N^{-A})$: here $w - a_{\mathrm{drift}} n \gg_\delta N$, so if $D_b - 2b$ or $(D_n - D_b) - 2(n-b)$ exceeds $\frac{1}{4}(w - a_{\mathrm{drift}} n)$, we use Proposition~\ref{prop:123}(3) when $b \gg_\delta N$ and the raw upper tail $3^b \Prb_0(D_b > \frac{1}{4}(w - a_{\mathrm{drift}} n))$ when $b < \frac{1}{500}(w - a_{\mathrm{drift}} n)$; otherwise $w - Z_n \gg_\delta N$ gives an exponentially small discount $2^{-(w - Z_n)}$.
\end{proof}

\subsection{Forward block records up to a moving barrier and proof of Theorem~\ref{thm:A}}\label{subsec:897-898}

Sample $x$ uniformly from the odd integers in $[1, X]$, follow $T$ forward to its first entrance $y = J(x) \in D_r$ (recording the forward gaps $g_1,\dots,g_n$ between consecutive odd states, with $n$ odd inputs before $y$), and apply the $P$-block record channel $K$ to each complete $P$-block from the start to produce a finite record string $S(x)$ (discarding any incomplete trailing block of length $v = n \bmod P$). Let $S^0$ be the infinite record sequence of an i.i.d.\ fair geometric reference sequence $G^0$.

Given $3 \le Y < X$, put $V = \log_2 Y$, $R = \log_2 X - V/2$, and $T_R = \inf\{j \ge 0 : D_{jP}^0 - \lambda j P \ge R\}$. Because each block record determines the block clock sum, the minimal record prefixes reaching $R$ form a prefix-free family $\mathcal A_R$; write $[u]$ for the cylinder event of strings starting with $u$ (false for finite strings shorter than $|u|$).

\begin{theorem}[Forward block records up to a moving height barrier]\label{thm:897}
There exists $c > 0$ depending only on the record channel such that uniformly for all $3 \le Y < X$,
\begin{equation}\label{eq:897-1}
  \sum_{u \in \mathcal A_R} \bigl|\Prb(S(x) \in [u]) - \Prb_0(S^0 \in [u])\bigr| \ll (1 + V)^{-c}.
\end{equation}
\end{theorem}

\begin{proof}
It suffices to assume $V$ is sufficiently large. Classify odd inputs $x \in [1,X]$ by their entrance $y = J(x) \in D_r$, initially normalized by $X^{-1}$. By Proposition~\ref{prop:115}(3), entrances $y > 2^{V/16}$ contribute total mass $O(2^{-g_0 V/16})$, and non-unit entrances ($3 \mid y$) can only be $x = y$, contributing $\le X^{-1}\#(D_r \cap [1,X]) \ll X^{-g_0} \le 2^{-g_0 V}$. Keep only $y \in D_r \cap \U$ with $y \le 2^{V/16}$, and put $w = \log_2(X/y) \ge \frac{15}{16} V$.

Reading backwards from $y$, the source $x = 2^{Z_n}(y - X_n)$ satisfies $x \le X$ if and only if $Z_n \le w + s_n$, and each actual reverse word carries weight $3^n 2^{-D_n} = 2^{-Z_n}$ under $A_n$. Since $X^{-1} = (y 2^w)^{-1} = y^{-1} 2^{-Z_n} 2^{-(w-Z_n)}$, each valid source $x \le X$ contributes $y^{-1} 2^{-Z_n} h_{s_n}(w - Z_n)$. Hence for any bounded test $\Phi_n \in [-1,1]$ depending on the forward record string $S(x)$ (such as $\Phi_n \equiv 1$ or an arbitrary sign assignment on $\mathcal A_R$, vanishing if no $u \in \mathcal A_R$ is hit), the contribution of entrance $y$ to $X^{-1}\sum_{x \le X \text{ odd}} \Phi(S(x))$ is \emph{exactly}
\begin{equation}\label{eq:897-id}
  \frac{1}{y} \sum_{n \ge 0} \E_0\bigl[A_n \Phi_n h_{s_n}(w - Z_n)\bigr],
\end{equation}
where for fixed $v = n \bmod P$, the channel applies the reversed-block kernel to each $P$-block after the first $v$ reverse letters and reverses the sequence of resulting block records to recover the exact forward record string $S(x)$.

Fix $v \in \{0,\dots,P-1\}$ and let $h$ be the largest integer $\equiv v \pmod P$ below $V/10000$, with $b = h + P\lceil h/P\rceil$. In \eqref{eq:897-id}, terms with $n < h$ contribute $O(y^{-1}\ee^{-c' V})$ (for $D_n \le w/2$, $2^{-(w-Z_n)} \le 2^{-w/2}$; for $D_n > w/2$, use $3^n \Prb_0(D_n > w/2)$). For $n \ge h$, replace $s_n$ by $s_h$; by \eqref{eq:896-s}, the error is bounded by replacing $\Phi_n h_{s_n}$ with $h_{s_h + \epsilon_h} - h_{s_h}$ where $\epsilon_h = C\ee^{-c_r' h}$. Applying Lemma~\ref{lem:896} to both the main sum and the two endpoints $s_h, s_h + \epsilon_h$ reduces \eqref{eq:897-id} (up to $O(y^{-1} V^{-c})$) to the sum over $n = b + jP$ ($j \ge 0$) with weight $A_b$.

Now condition on the first $b$ reverse letters $(G_1,\dots,G_b)$. For each \emph{fixed} $j \ge 0$ inside the expectation sum, the $j$ independent blocks $(G_{b+1},\dots,G_{b+jP})$ are i.i.d.; reversing their order yields $j$ i.i.d.\ forward blocks with the exact same block-record distribution and identical total clock increment $D_{b+jP} - D_b$. Thus the $j$-sum equals the exact renewal sum of Lemma~\ref{lem:895} starting at $t = w - Z_b$. Truncating $D_b > 100 b$ under $A_b$ loses exponentially little (since $\sup U_s \ll 1$), and on $D_b \le 100 b$ we have $t - R \ge V/2 - \log_2 y - 100 b \ge V/4$. First, for the endpoint difference $h_{s_h + \epsilon_h} - h_{s_h}$, Lemma~\ref{lem:895} gives $O(\epsilon_h + V^{-c})$, justifying the replacement of $s_n$ by $s_h$. Second, for any test $\Phi$ on $\mathcal A_R$: on $j \ge T_R$, the entire hit prefix $u \in \mathcal A_R$ lies completely inside the $j$ independent post-$b$ blocks (disjoint from the first $b$ reverse letters), while $j < T_R$ contributes total weight $O(2^{-V/4})$ even if the initial $b$ steps helped complete a hit. By Lemma~\ref{lem:895}, the expectation for any test $\Phi$ on $\mathcal A_R$ equals
\[
  \frac{1}{y}\,\E_0\!\left[A_b\,\frac{2^{s_h}}{a_{\mathrm{drift}} P\ln 2}\right] \E_0[\Phi(S^0)]
  + O\bigl(y^{-1} V^{-c}\bigr),
\]
and the constant test $\Phi \equiv 1$ gives the exact same leading prefactor times $1$. Summing over $v \in \{0,\dots,P-1\}$ and $y \in D_r \cap \U$ (using $\sum_{y \in D_r} 1/y < \infty$ from Proposition~\ref{prop:115}(2)) shows that the total prefactor matches the fraction $\frac{1}{X}\lceil X/2\rceil$ of odd integers in $[1,X]$ up to $O(V^{-c})$. Normalizing by $\lceil X/2\rceil / X$ and taking the supremum over all sign assignments $\Phi : \mathcal A_R \to \{-1,1\}$ proves \eqref{eq:897-1}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
We first construct a \emph{simultaneous maximal prefix coupling} of any random finite string $S$ of bounded length $L_{\max}$ and any random infinite string $S^0$ over a countable alphabet, such that $\Prb(S \in [u],\, S^0 \in [u]) = \min\bigl(\Prb(S \in [u]),\, \Prb(S^0 \in [u])\bigr)$ holds \emph{simultaneously} for every finite word $u$. Proceed by backward induction from depth $L_{\max}$ to $0$: at depth $L_{\max}$, couple the minimum mass $\min(p(u), p^0(u))$ inside each cylinder $[u]$ and leave the excess on at most one side. Moving from depth $k+1$ to $k$, inside each parent cylinder $[u]$, the already-coupled mass of its child cylinders is $\sum_a \min(p(ua), p^0(ua)) \le \min(p(u), p^0(u))$; pair the remaining uncoupled mass of $[u]$ (including words terminating exactly at $u$) up to $\min(p(u), p^0(u))$, leaving residual uncoupled mass on at most one side of $[u]$ (and never increasing the coupled mass of any child cylinder, since each child has residual mass on at most one side). At depth $0$, finish pairing the remaining mass. Because the construction is bottom-up, writing $p_u = \Prb(S \in [u])$ and $q_u = \Prb(S^0 \in [u])$, for \emph{every} prefix-free family $\mathcal A$ we automatically obtain
\begin{align*}
  P_{\mathrm{match}}
  &:= \Prb(\exists u \in \mathcal A : S \in [u],\, S^0 \in [u])
   = \sum_{u \in \mathcal A} \min(p_u, q_u) \\
  &= \frac{1}{2}\Bigl(\sum_{u \in \mathcal A} p_u + \sum_{u \in \mathcal A} q_u - \sum_{u \in \mathcal A} |p_u - q_u|\Bigr).
\end{align*}
In particular, whenever $S^0$ hits $\mathcal A$ almost surely ($\sum_{u \in \mathcal A} q_u = 1$, as holds for $\mathcal A_R$), we have $1 - P_{\mathrm{match}} = \sum_{u \in \mathcal A} (q_u - p_u)_+ \le \sum_{u \in \mathcal A} |p_u - q_u|$.

\emph{Odd sources.} For odd $x$ uniform in $[1, X]$, equip the trajectory up to $J(x)$ with the grouped signal-quantized forward odd-count channel of Proposition~\ref{prop:bin-channels}\textup{(1)} ($P = 131072$, $B = 10$; note Theorem~\ref{thm:897} and Lemma~\ref{lem:896} only reverse each complete $P$-block before applying the block channel). Since $k(x) \le \kappa_r^{-1}\log_2 X$, the string $S(x)$ has bounded length. Couple $S(x)$ and $S^0$ via the simultaneous maximal prefix coupling above (which does \emph{not} depend on $Y$), and conditionally sample $x$, the channel randomizations, and $G^0$ from their respective conditional distributions given $(S(x), S^0)$. Represent $G^0$ as a fair Bernoulli sequence $(\epsilon_l)_{l\ge 0}$ with $\epsilon_0 = 1$ and spacings $G_1^0, G_2^0, \dots$ between consecutive $1$s, so that $(\epsilon_1, \epsilon_2, \dots)$ is the binary encoding $(b_1^0, b_2^0, \dots)$ of $G^0$ and consists of i.i.d.\ fair bits. Similarly, since $x$ is odd, step $0$ is odd (bit $1$) and from step $1$ onward the forward parity stream $(T^l x \bmod 2)_{l \ge 1}$ is the binary encoding $(b_1, b_2, \dots)$ of the forward gaps $g_1, g_2, \dots$. For any $Y \ge 3$ (assuming $X > Y$ and $Y$ large, adjusting $C,c$ for small $Y$), Theorem~\ref{thm:897} gives an event $\mathcal E^{\mathrm{odd}}_{X,Y}$ of failure probability $O((1+\ln Y)^{-c})$ on which $S(x)$ and $S^0$ match through the same stopped prefix $u \in \mathcal A_R$ of block length $T_R$. Set $m = P T_R$. By Proposition~\ref{prop:bin-channels}\textup{(1)}, every matched complete block has identical binary length, so $D_m(x) = D_m^0$, and the $m$-th odd state $x_{(m)}$ satisfies
\[
  x_{(m)} \le C_r X\, 2^{-(D_m^0 - \lambda m)} \le C_r X\, 2^{-R} = C_r Y^{1/2} \le Y
\]
for sufficiently large $Y$. Hence $\tau_Y(x) \le D_m(x) < \infty$. At $j = 0$, $s_0(x) = B_0 = 0$; for every $1 \le j \le D_m(x)$, we have $s_j(x) = 1 + \sum_{i=1}^{j-1} b_i$ and $B_j = 1 + \sum_{i=1}^{j-1} b_i^0$. Concatenating the $T_R$ record-matched complete blocks via Proposition~\ref{prop:bin-channels}\textup{(1)} therefore yields $\max_{0 \le j \le \tau_Y(x)} |s_j(x) - B_j| \le 10$ on $\mathcal E^{\mathrm{odd}}_{X,Y}$.

\emph{Re-attaching initial even steps.} For uniform $x \in \{1,\dots,X\}$, let $b_0 = v_2(x)$ and let $b_0^0 = \inf\{l \ge 0 : \epsilon_l = 1\}$ be the number of leading $0$s before the first $1$ in an i.i.d.\ fair coin sequence $(\epsilon_l)_{l\ge 0}$. Then $\Prb(b_0^0 = b) = 2^{-b-1}$, while $|\Prb_X(v_2(x) = b) - 2^{-b-1}|$ summed over $b \ge 0$ is $O(\ln(2X)/X)$. Maximally couple $b_0$ and $b_0^0$ (independent of $Y$); on $\{b_0 = b_0^0 = b\}$, conditioned on $b$, $x / 2^b$ is uniform on the odd integers in $[1, \lfloor X/2^b \rfloor]$ and the remaining coin gaps after the first $1$ are still i.i.d.\ fair geometric, so we apply the odd-source coupling at upper limit $\lfloor X/2^b \rfloor$ (and complete conditionally on $\{b_0 \ne b_0^0\}$). If $X \le Y$, define $\mathcal E_{X,Y}$ to be the entire sample space $\Omega_{\mathrm{all}}$: then $\tau_Y(x) = 0$ identically, so \eqref{eq:thmA-clock}--\eqref{eq:thmA-height} hold trivially with zero failure probability while preserving the same $Y$-independent coupling. If $X > Y$, define $\mathcal E_{X,Y}$ to be the event where $b_0 = b_0^0$ and either $x / 2^{b_0} \le Y$ (so $\tau_Y(x) \le b_0$ during the initial halvings, where $s_j(x) = B_j = 0$ identically) or $\mathcal E^{\mathrm{odd}}_{\lfloor X/2^{b_0}\rfloor, Y}$ holds. Since $\ln(2X)/X \ll (1+\ln Y)^{-c}$ whenever $X > Y$, we obtain $\Prb(\mathcal E_{X,Y}^c) \le C(1+\ln Y)^{-c}$ uniformly in all $X \ge 1$ and $Y \ge 3$.

Finally, on $\mathcal E_{X,Y}$, every odd state $z = T^j x$ with $j < \tau_Y(x)$ satisfies $z > Y$, and if $d \ge 1$ steps remain until $J(x)$, then $z > r^d$ by \eqref{eq:115-growth}. Summing the exact step identity $\log_2(Tz) = \log_2 z - 1 + \one_{\{z\text{ odd}\}}(\lambda + \log_2(1 + 1/(3z)))$ from $0$ to $j \le \tau_Y(x)$ gives
\[
  \bigl|\log_2(T^j x) - \log_2 x + j - \lambda B_j\bigr|
  \le \lambda |s_j(x) - B_j| + \sum_{d\ge 1} \frac{1}{3\ln 2\,\max(Y, r^d)}
  \le 10\lambda + O\!\left(\frac{1+\ln Y}{Y}\right),
\]
proving \eqref{eq:thmA-clock} and \eqref{eq:thmA-height} simultaneously on $\mathcal E_{X,Y}$.
\end{proof}

\subsection{Critical window and multi-threshold loss for exact bit-by-bit parity matching}\label{subsec:bit-window}

To contrast the cumulative bounded-error coupling of Theorem~\ref{thm:A} with \emph{exact} bit-by-bit parity matching before $\tau_Y(x)$, write $p_\kappa(Y) = \Prb_\kappa\{\epsilon_j = T^j x \bmod 2 \text{ for all } 0 \le j < \tau_Y(x)\}$ for a coupling $\kappa$ of a uniform integer $x \in \{1,\dots,X\}$ with an i.i.d.\ fair coin sequence $(\epsilon_j)_{j\ge 0}$, and define the per-threshold optimum and simultaneous multi-threshold loss
\[
  M_X(Y) := \sup_\kappa p_\kappa(Y), \qquad
  \Delta_X := \inf_\kappa \sup_{Y \ge 1} \bigl(M_X(Y) - p_\kappa(Y)\bigr).
\]
Let $\Phi$ denote the standard normal cumulative distribution function.

\begin{proposition}[Optimal critical window and simultaneous loss for bit-by-bit matching]\label{prop:bit-window}
Put $H = \log_2 X$, $h = \log_2 Y$, and $\lambda = \log_2 3$. Uniformly for all $Y \ge 1$ as $X \to \infty$,
\begin{equation}\label{eq:bit-window}
  M_X(Y) = \Phi\!\left(\frac{2h - \lambda H}{\lambda\sqrt{H}}\right)
           + O\bigl(H^{-1/2}\bigr),
\end{equation}
and this error rate is achieved simultaneously for all $Y \ge 1$ by a single $Y$-independent coupling (so $\Delta_X \ll H^{-1/2}$). Moreover:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The normal-approximation error order $O(H^{-1/2})$ is sharp: for even $m$, $X = 2^m$, and $Y = 3^{m/2}$, we have $\Phi(0) = 1/2$ while $M_X(Y) \ge \frac{1}{2} + \frac{1}{\sqrt{2\pi m}} + o(m^{-1/2})$. In particular, the critical transition in $\log_2 Y$ has width $\asymp \sqrt{H}$, and for any fixed $\beta > 0$ and $Y = X^\beta$, $M_X(Y)$ converges to $0$, $1/2$, or $1$ according as $\beta < \lambda/2$, $\beta = \lambda/2$, or $\beta > \lambda/2$ ($\lambda/2 \approx 0.792481$).
\item While $\Delta_{2^m} = 0$ for every integer $m \ge 1$, sharing one coupling across thresholds incurs an unavoidable loss of the same order $H^{-1/2}$ in general: for all sufficiently large even integers $k$,
\begin{equation}\label{eq:delta-loss}
  \Delta_{15\cdot 2^k} \asymp k^{-1/2},
\end{equation}
witnessed already by two thresholds of order $3^{k/2}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $C_j = s_j(x) = \sum_{l=0}^{j-1} (T^l x \bmod 2)$ for the trajectory odd-step count and reserve $B_j = \sum_{l=0}^{j-1} \epsilon_l$ exclusively for the reference coins.

\emph{Dyadic block decomposition and lower bound.} Partition $[1, X] \cap \Z$ into complete dyadic intervals $[2^m, 2^{m+1})$ ($0 \le m < \lfloor H \rfloor$) together with the binary decomposition of $[2^{\lfloor H\rfloor}, X]$ into contiguous blocks of power-of-$2$ lengths $2^m$; each block has length $2^m$, starts at $\ge 2^m$, and at most two blocks share the same length $2^m$. Put $L = H - m \ge 0$. By Terras's bijection (Proposition~\ref{prop:115}\textup{(2)}), within every length-$2^m$ block, the first $m$ parity bits of $x$ are exactly i.i.d.\ fair bits, so $C_m \sim \mathrm{Bin}(m, 1/2)$ on the block. Draw the block first according to its size $2^m/X = 2^{-L}$, match its first $m$ parity bits identically to $(\epsilon_0,\dots,\epsilon_{m-1})$ (making $B_j = C_j$ for $0 \le j \le m$), and extend $(\epsilon_j)_{j\ge m}$ independently; this yields one $Y$-independent fair coin coupling. On any block of length $2^m$ (so $2^m \le x \le 2^{m+L}$), the exact affine expansion gives $3^{C_m} \le 3^{C_m} 2^{-m} x \le T^m x < 3^{C_m}(2^{-m} x + 1) \le 2^{L+1} 3^{C_m}$, i.e.,
\[
  \lambda C_m \le \log_2 T^m x \le \lambda C_m + L + 1.
\]
Hence on this block, the $Y$-independent coupling achieves success probability at least $\Prb_{\mathrm{block}}(\lambda C_m \le h - L - 1)$.

\emph{Matching upper bound.} Fix an arbitrary coupling and consider any block with $m \ge H/2$ (blocks with $m < H/2$, including $m = 0$, are absorbed directly by their total mass $O(2^{-H/2})$). Normalize the matching probability restricted to a given length-$2^m$ block by its probability $2^m/X = 2^{-L}$. We work throughout with the trajectory counts $C_j = s_j(x)$ (since $C_m \sim \mathrm{Bin}(m, 1/2)$ on the block regardless of the coupling, whereas the conditional law of $B_m$ on the block depends on the coupling). Count all integers $x$ in the block with $\lambda C_m(x) \le h$ at full mass $\Prb_{\mathrm{block}}(\lambda C_m \le h)$. For remaining integers $x$ in the block ($\lambda C_m(x) > h$), split according to $\tau_Y(x) \le m$ or $\tau_Y(x) > m$:
\begin{itemize}
\item If $\tau_Y(x) = m - d \le m$ ($1 \le d \le m$), since $x \ge 2^m$ we have $T^{m-d} x \ge 3^{C_{m-d}} 2^d$, so $\lambda C_{m-d} + d \le h < \lambda C_m$. Writing $Z = C_m - C_{m-d}$ for the last $d$ trajectory parity bits, this forces $\lambda Z > d$ (which has probability $O(\ee^{-c d})$ as $1/\lambda > 1/2$), while given $Z$, the independent variable $C_{m-d}$ must fall in an interval of length $O(d + 1)$. Using the binomial maximum point mass $O((m - d + 1)^{-1/2})$ and summing over $1 \le d \le m$ contributes $\sum_{d=1}^m O((d+1)\ee^{-c d}/\sqrt{m - d + 1}) = O(m^{-1/2})$.
\item If $\tau_Y(x) > m$, each shortcut step lowers $\log_2$ by at most $1$, so $\tau_Y(x) \ge m + \lambda C_m(x) - h$. Each fixed $x$ in the block matches its parity word up to $\tau_Y(x)$ with joint probability at most $\min(X^{-1}, 2^{-\tau_Y(x)})$ ($0$ if $\tau_Y(x) = \infty$). Dividing by the block probability $2^m/X = 2^{-L}$ yields the per-point upper bound
\[
  2^{-m}\min\bigl(1, 2^{H - \tau_Y(x)}\bigr)
  \le 2^{-m}\min\bigl(1, 2^{L + h - \lambda C_m(x)}\bigr).
\]
Summing over all $2^m$ integers $x$ in the block gives the block expectation
\[
  \E_{\mathrm{block}}\bigl[\one_{\{\lambda C_m > h\}} \min(1, 2^{L + h - \lambda C_m})\bigr]
  \ll (L + 1) m^{-1/2}
\]
by binning $\lambda C_m - h$ into unit intervals and applying the $O(m^{-1/2})$ binomial point-mass bound.
\end{itemize}
For every block with $m \ge H/2$, the Berry--Esseen theorem approximates both $\Prb_{\mathrm{block}}(\lambda C_m \le h - L - 1)$ and $\Prb_{\mathrm{block}}(\lambda C_m \le h)$ by $\Phi((2h - \lambda H)/(\lambda\sqrt{H}))$ up to $O((1 + L)/\sqrt{H})$. Weighting by $2^{-L}$ and summing over all blocks gives $\sum_{\mathrm{blocks}} 2^{-L}(1+L) = O(1)$, while blocks with $m < H/2$ (including $m = 0$) have total mass $O(2^{-H/2})$, proving \eqref{eq:bit-window}.

\emph{Exact formula at powers of $2$ and sharpness lower bound.} For any integer $m \ge 1$ and $X = 2^m$, matching the first $m$ parity bits of every $x \in \{1,\dots,2^m\}$ and extending with independent fair coins achieves the exact simultaneous optimum across all $Y \ge 1$:
\[
  M_{2^m}(Y) = 2^{-m}\sum_{x=1}^{2^m} 2^{-(\tau_Y(x) - m)_+}, \qquad 2^{-\infty} = 0.
\]
Indeed, each starting point $x$ achieves matching mass at most $\min(2^{-m}, 2^{-\tau_Y(x)})$, and Terras's bijection maps $[1, 2^m]$ bijectively onto $\{0,1\}^m$ so the independent suffix attains this bound pointwise. In particular, let $m$ be even, $X = 2^m$, and $Y = 3^{m/2}$. If $s = C_m$ odd steps occur at $0 \le i_0 < \dots < i_{s-1} \le m - 1$, then $i_r \le m - s + r$ ($0 \le r < s$), so the exact affine expansion gives
\[
  T^m x = 2^{-m} 3^s x + \sum_{r=0}^{s-1} \frac{3^{s-1-r}}{2^{m - i_r}}
  \le 3^s\frac{x}{2^m} + \sum_{u=0}^{s-1} \frac{3^u}{2^{u+1}}
  < 3^s\!\left(\frac{x}{2^m} + 2^{-s}\right).
\]
Thus every $x \le 2^m$ with $s < m/2$ satisfies $T^m x < 3^{m/2} = Y$, while for $s = m/2$ we have $T^m x \le Y$ except possibly when $x > 2^m(1 - 2^{-m/2})$ (total mass $\le 2^{-m/2}$). Therefore $M_X(Y) \ge \Prb(C_m \le m/2) - 2^{-m/2} = \frac{1}{2} + \frac{1}{\sqrt{2\pi m}} + o(m^{-1/2})$, establishing $\Delta_{2^m} = 0$ and \textup{(1)}.

\emph{Exact fixed-threshold tree recursion and proof of \textup{(2)}.} For any $X, Y \ge 1$, put $m = \lfloor \log_2 X \rfloor$ and let $C$ range over parity cylinders of length $j \le m + 1$ (specifying the first $j$ parity bits). Write $F(C)$ for the maximum matching mass achievable by starting points $x \in C \cap [1, X]$ with $\tau_Y(x) \ge j$. Each cylinder of depth $m + 1$ contains at most one integer $x \in [1, X]$, so $F(C) = 2^{-\tau_Y(x)}$ if such $x$ exists with $\tau_Y(x) \ge m + 1$ and $F(C) = 0$ otherwise. Recursively for $0 \le j \le m$,
\[
  F(C) = \min\!\left\{2^{-j},\; \frac{\#\{x \in C : \tau_Y(x) = j\}}{X} + F(C0) + F(C1)\right\}:
\]
placing the optimal matches from $C0$ and $C1$ first, letting starting points that stop at exact depth $j$ fill any remaining capacity inside $2^{-j}$, and pairing excess mass arbitrarily yields $M_X(Y) = F(\varnothing)$. In particular, if $x \in C$ satisfies $\tau_Y(x) = j$ and the total demand inside $C$ and every ancestor cylinder of $C$ is strictly below capacity, then every optimal coupling at threshold $Y$ must match $x$ at its full mass $1/X$, and any shortfall in matching $x$ decreases the root total by at least the same amount. (As a small concrete illustration, at $X = 13$ both thresholds $Y = 2$ and $Y = 5$ attain $\min(1/13, 2^{-\tau_Y(x)})$ pointwise---every cylinder of depth $1, 2$ has at most $6, 3$ unmatched points, at depth $3$ only $(3, 11)$ with $\tau_2 = (4, 9)$ and $(5, 13)$ with $\tau_2 = (3, 6)$ collide under $Y = 2$, and each has demand $< 1/8$---yet $5 \to 8 \to 4 \to 2$ under $Y = 2$ and $13 \to 20 \to 10 \to 5$ under $Y = 5$ share the $3$-bit prefix $100$ while $2/13 > 1/8$, forcing combined shortfall $\ge 3/104$.)

Now let $k$ be a sufficiently large even integer and take $X = 15\cdot 2^k$. By Terras's bijection, every $k$-bit parity cylinder contains exactly $15$ starting points $x_i = x_1 + (i - 1)2^k$ ($1 \le x_1 \le 2^k$, $1 \le i \le 15$) of total mass $15/X = 2^{-k}$. Optimizing each $k$-bit cylinder separately (matching points with $\tau_Y \ge k$ first and absorbing early stoppers into the same cylinder) attains the global optimum $M_X(Y)$, so shortfalls across distinct $k$-bit cylinders are additive; we rescale inside each $k$-bit cylinder to total mass $1$ (weight $1/15$ per point). Call a $k$-bit parity word \emph{good} if it has exactly $k/2$ ones and every length-$d$ suffix contains at most $3d/5$ ones. Reading any balanced $k$-bit word backward with increments $3 - 5\epsilon$ (total sum $k/2$) and cyclically shifting to start immediately after the last index where the partial sum is $\le l$ ($0 \le l < k/2$) produces nonnegative partial sums; each starting index arises from at most $3$ values of $l$, so at least $1/6$ of the $k$ cyclic shifts qualify, yielding $\gg 2^k / \sqrt{k}$ good cylinders.

Fix a good cylinder and put $G = 3^{k/2}$ and $z_i = T^k x_i$ ($1 \le i \le 15$). Every length-$d$ suffix has affine slope $\le 3^{3d/5} 2^{-d} \le 1$ and the additive constant is bounded by a convergent geometric series, so
\[
  z_i = \frac{G x_1}{2^k} + (i - 1)G + O(1), \qquad
  T^{k-d} x_i \ge z_i - O(1) \quad (1 \le d \le k).
\]
Since $G$ is odd, the six integers $z_2,\dots,z_7$ occupy six distinct residues modulo $8$, so there exists $r \in \{2,\dots,7\}$ such that the $3$-bit parity prefix of $z = z_r$ belongs to $\{000, 100, 010\}$ (three residue classes modulo $8$). Put $z' = z_{r+8} = z + 8G$, which shares the same $3$-bit parity prefix. Setting $q = 1/8$ for $000$ and $q = 3/8$ for $100, 010$, we have $T^2 z = 2qz + O(1)$, $T^3 z = qz + O(1)$, and likewise for $z'$. Choose $Y_1, Y_2$ with $Y_1/(qz), Y_2/(qz') \in [1.01, 1.02]$. Then $x_r$ stops at exact depth $k + 3$ under $Y_1$ and $x_{r+8}$ stops at exact depth $k + 3$ under $Y_2$. Since $G \le z \le 7G + O(1)$, we have $qz'/2 > Y_1$ (so $x_{r+8}$ has not stopped by depth $k + 4$ under $Y_1$) and $2qz + O(1) < Y_2$ (so $x_r$ stops at or before depth $k + 2$ under $Y_2$); hence in both cases the shared $3$-bit sub-cylinder has demand strictly below $1/8$.

Moreover, the ancestor sub-cylinders at depth $1$ and depth $2$ past $k$ contain at most $8$ and $4$ of the $15$ points, respectively; if even one point in such a sub-cylinder either stops before that depth or requires at least $5$ steps past $k$, its total demand is at most $7/15 + 1/32 < 1/2$ (depth $1$) or $3/15 + 1/32 < 1/4$ (depth $2$). Under $Y_1$, the point $x_{r+8}$ itself requires $\ge 5$ steps past $k$. Under $Y_2$: if the depth-$1$ sub-cylinder contains $8$ points, it consists of the odd indices and hence includes $z_1 \le G + O(1) < Y_2$; if the depth-$2$ sub-cylinder contains $4$ points, then $r \ne 4$, and either $r \ge 5$ (so $z_{r-4}$ lies in the same depth-$2$ class with $T z_{r-4} \le 4q z_{r-4} + O(1) < Y_2$, since $z_{r-4} \le (r - 4)G + O(1)$ whereas $z' \ge (r + 7)G$) or $r \le 3$ (so $z_{r+12} = z + 12G$ shares the first two parity bits of $z$ while having third bit $1$, whence $T^4 z_{r+12} \ge \frac{3}{4} T^2 z_{r+12} > Y_2$ and all earlier steps also exceed $Y_2$). Thus every optimal coupling for $Y_1$ matches $x_r$ at full mass $1/15$, every optimal coupling for $Y_2$ matches $x_{r+8}$ at full mass $1/15$, and because both share the same $3$-bit sub-cylinder past $k$ of capacity $1/8$, any single coupling $\kappa$ suffers combined shortfall at least $2/15 - 1/8 = 1/120$ across $\{Y_1, Y_2\}$ on this cylinder. Choosing $Y_1, Y_2$ from the fixed finite grid $\{\lfloor j G / 1000 \rfloor : 1 \le j \le 6000\}$ and applying the pigeonhole principle produces one pair $(Y_1, Y_2)$ valid for $\gg 2^k / \sqrt{k}$ good cylinders; multiplying back by cylinder weight $2^{-k}$ yields $\Delta_{15\cdot 2^k} \gg k^{-1/2}$, completing the proof of \eqref{eq:delta-loss}.
\end{proof}

\subsection{Uniform visiting sets, joint descent CLT, and explicit reaching densities}\label{subsec:reach-dens}

We now prove the entire Corollary~\ref{cor:reach-dens} using only Section~\ref{sec:foundations} and the scalar $P = 1$ clause of Lemma~\ref{lem:895} (completely independently of the information channels and couplings of Sections~\ref{sec:info}--\ref{sec:converse}).

\begin{proof}[Proof of Corollary~\ref{cor:reach-dens}]
\emph{Step 1: Height-shifted record gate $\mathcal D_M$, sparsity, and first rejection.} Fix an integer $M \ge 1$. Keep $r = 1 + 2^{-21}$, $\kappa_r = \log_2 r$, $\gamma_r = \lambda/(1-\kappa_r)$, and $t(j) = j + \lfloor 0.328 j\rfloor$ from Section~\ref{subsec:115}. Define $N_M(z) = t\bigl(\max(0, \lfloor \log_2(z/M)\rfloor)\bigr)$ and
\[
  \mathcal D_M = \{z \ge 1 : r^i T^i z > z \text{ for all } 1 \le i \le N_M(z)\},
\]
with first entrance time $k_M(x) = \inf\{j \ge 0 : T^j x \in \mathcal D_M\}$ and entrance state $J_M(x) = T^{k_M(x)} x$ (at $M = 1$, $\mathcal D_1 = D_r$ and $J_1 = J$). Every $z < 2M$ has $N_M(z) = 0$ and therefore belongs to $\mathcal D_M$, while every $z \in \mathcal D_M$ with $z \ge 2M$ has $N_M(z) \ge 1$ and is odd. Since one shortcut step at most halves $z$, any $x \ge M$ enters at $J_M(x) \ge M$; every state strictly prior to $k_M(x)$ is at least $2M$, so $\mathcal R_M(x)$ is a deterministic function of $J_M(x)$ for all $x \ge M$.

As in Proposition~\ref{prop:115}\textup{(1)}, every $x \ge 1$ has $k_M(x) < \infty$. Writing $y = J_M(x)$ and $n = k_M(x)$, we claim $T^{n-d} x \ge r^d y$ for all $1 \le d \le n$ (keeping the weak inequality since $y$ may be even when $M \le y < 2M$): if $r^i T^i x < r^n y$ for some $i < n$, take the last index $i < n$ minimizing $r^i T^i x$ and set $d = n - i$, $u = T^i x < r^d y$. For $d \ge 2$, $N_M(u) - N_M(y) \le 2\lceil \kappa_r d\rceil \le d$; for $d = 1$, $u < ry$ rules out the even predecessor $2y$ and leaves $u = (2y-1)/3 < y$, giving $N_M(u) \le N_M(y)$. In either case $u \in \mathcal D_M$, contradicting minimality of $n$. Any backward prefix containing $j \ge 1$ odd steps has a strictly positive additive term in its affine expansion, so $d > \gamma_r j$ and \eqref{eq:115-offset} still hold verbatim.

For sparsity, split $[2^k M, 2^{k+1} M)$ ($k \ge 0$) into $M$ complete blocks of length $2^k$. On each block, $2^{-i} x \ge 1$ for all $i \le k$, so Terras's bijection and the three-segment argument of Proposition~\ref{prop:115}\textup{(2)} apply identically to each block, yielding
\begin{equation}\label{eq:DM-sparse}
  \#\bigl(\mathcal D_M \cap [2^k M, 2^{k+1} M)\bigr) \ll M\, 2^{(1-g_0)k}(1+k)^{-3/2}.
\end{equation}
Consequently, $\sum_{y \in \mathcal D_M,\, y \ge M} 1/y \ll 1$ and $\sum_{y \in \mathcal D_M,\, y > A M} 1/y \ll A^{-g_0}$ for all $A \ge 1$, uniformly in $M$.

Now fix $y \in \mathcal D_M$ with $y \ge M$ and $3 \nmid y$ (allowing even $y \in [M, 2M)$). Reading backwards from $y$, the first odd predecessor is $u_1 = (2^{G_1} y - 1)/3$, which is a positive odd integer with $T^{G_1} u_1 = y$ whenever $X_1 \equiv y \bmod 3$; even when $y$ is even, every intermediate even state between $u_1$ and $y$ is at least $2y \ge 2M$ and hence outside $\mathcal D_M$. Inductively, first entrance into $\mathcal D_M$ depends solely on the backward odd predecessors $u_i \notin \mathcal D_M$ ($i \ge 1$), and initial halvings of $x$ are still given by $G_{n+1} - 1$. If $u_i \in \mathcal D_M$ for the first time at step $i$, then $u_i \ge 2^{G_i} u_{i-1}/6 \ge r^{D_i} M / 6$, so for large $i$ we have $N_M(u_i) \ge a = \lfloor \kappa_r i / 2\rfloor$, during which all forward states stay $\ge M r^{i/2}/6$. Thus the exponential first-rejection estimate \eqref{eq:116-reject} and the strip-summation bound $\Prb_X(J_M = y) \ll 1/y$ hold uniformly in $M, X, y$.

\emph{Step 2: Prefix-preserving convolution, uniform convergence of $\mathcal R_M$, and necessity of $M = o(X)$.} Fix $1 \le M \le X$ and put $H = \log_2(X/M)$ (it suffices to assume $H$ is large). Retain $y \in \mathcal D_M$ with $M \le y \le \sqrt{XM}$ and $3 \nmid y$, so $w = \log_2(X/y) \ge H/2$. Define the first-entrance weights $A_n = 3^n \one_{\{X_n \equiv y \bmod 3^n,\, u_j \notin \mathcal D_M \text{ for } 1\le j\le n\}}$ and real offsets $s_n = \log_2(y/(y - X_n))$ ($0$ if $A_n = 0$). For a length-$h$ reverse gap word $u \in \N^h$, set
\[
  Q_{n,h}(u, d) = \E_0\bigl[A_n \one_{\{G_{1:h} = u,\, D_n = d\}}\bigr], \qquad
  \Delta_{n,h} = Q_{n,h} - Q_{n-1,h} * p,
\]
where $p(t) = 2^{-t}\one_{\{t\ge 1\}}$ acts on $d$. Assign a dedicated symbol $\varnothing$ for paths with fewer than $h$ reverse odd gaps. Whenever $n \ge 2h + 1$, freezing gate-rejection checks at $j = \lceil(1-\varepsilon)n\rceil \ge h$ using the uniform first-rejection bound gives $\sum_{u,d}|\Delta_{n,h}(u,d)| \ll_A n^{-A}$ for every $A > 0$, uniformly in $M, y$. Putting $L_{n,h}(u) = \E_0[A_n 2^{s_n}\one_{\{G_{1:h}=u\}}]$, replacing $2^{s_n}$ and $2^{s_{n-1}}$ by $2^{s_{\lfloor (n-1)/2\rfloor}}$ via \eqref{eq:896-s} shows that $(L_{n,h})_{n\ge 2h}$ converges in $\ell^1(\N^h)$ to a limit $L_{y,h}^{(M)}$ with $\|L_{n,h} - L_{y,h}^{(M)}\|_{\ell^1} \ll_A n^{-A}$, consistent under prefix projection and of common total mass $b_M(y) := \sum_u L_{y,h}^{(M)}(u) \ll 1$; for $h = 0$, put $\N^0 = \{\epsilon\}$ (distinct from the missing-prefix symbol $\varnothing$) and set $L_{y,0}^{(M)}(\epsilon) = b_M(y)$.

Appending an independent fair geometric gap $G_{n+1}$ (representing $G_{n+1} - 1$ initial halvings, introducing an outer factor of $2$), the exact counting identity \eqref{eq:897-id} gives
\[
  \Prb_X(J_M(x) = y,\, G_{1:h} = u)
  = \frac{2}{y}\sum_{n \ge h} \E_0\bigl[A_n \one_{\{G_{1:h} = u\}} h_{s_n}(w + 1 + \lambda n - D_{n+1})\bigr].
\]
Choose $h = \lfloor H/10000 \rfloor$. Paths with $n < 2h$ (including all paths assigned to $\varnothing$) contribute $O(y^{-1}\ee^{-c w})$ in total (splitting at $D_{n+1} \le w/2$ versus $D_{n+1} > w/2$). For $n \ge 2h$, bracket $s_n$ between $s_h$ and $s_h + C\ee^{-c h}$, unfold $Q_{n,h} = Q_{2h,h} * p_{n-2h} + \sum_{m=2h+1}^n \Delta_{m,h} * p_{n-m}$, discard $D_{2h} > 200h$ (losing $O(y^{-1}\ee^{-c h})$), and apply the scalar $P = 1$ clause of Lemma~\ref{lem:895} (independently of any record channel; on $D_{2h} \le 200h$ the renewal parameter is at least $w - 200h + 1 - \lambda \ge 0.8 w$, and $a_{\mathrm{drift}}\ln 2 = \ln(4/3)$). Summing over $u \in \N^h$ gives
\[
  \sum_{u \in \N^h} \left|\Prb_X(J_M(x) = y,\, G_{1:h} = u) - \frac{2 L_{y,h}^{(M)}(u)}{y\ln(4/3)}\right|
  \ll y^{-1} H^{-c}
\]
(and $O(y^{-1}/\ln(2 + H))$ using the elementary renewal error of Lemma~\ref{lem:895}).

Accounting for excluded inputs and entrances---$x < M$ (mass $< M/X$), non-unit entrances $3 \mid y$ (mass $O((M/X)^{g_0})$ via \eqref{eq:DM-sparse}), and large entrances $y > \sqrt{XM}$ (actual and limit tail $O((M/X)^{g_0/2})$)---and summing over retained $y$ via $\sum_{y \in \mathcal D_M,\, y \ge M} 1/y \ll 1$ shows that $\pi_{J_M}(y) := 2 b_M(y)/(y\ln(4/3))$ ($y \in \mathcal D_M \cap \U,\, y \ge M$) defines a probability distribution satisfying $\|\mathcal L_X(J_M) - \pi_{J_M}\|_{\mathrm{TV}} \le C(1 + \ln(X/M))^{-c}$ (and $O(1/\ln(2+\ln(X/M)))$ elementarily). Pushing $\pi_{J_M}$ forward along the deterministic map $y \mapsto \mathcal R_M(y)$ yields $\Pi_M$ satisfying \eqref{eq:reach-RM} (and the elementary rate).

To see that $M = o(X)$ is necessary for total-variation convergence, consider $B_M = \{z \le M : 3 \mid z\}$. For fixed $M$, only integers of the form $x = 2^b z$ ($z \in B_M$) can ever visit $B_M$, numbering at most $M(1 + \log_2 X)$, so $\Pi_M(\mathcal R_M \cap B_M \ne \varnothing) = 0$. On the other hand, $\Prb_X(\mathcal R_M \cap B_M \ne \varnothing) \ge \Prb_X(x \in B_M) = \lfloor M/3\rfloor / X$, giving $\|\mathcal L_X(\mathcal R_M) - \Pi_M\|_{\mathrm{TV}} \ge \lfloor M/3\rfloor / X$. Thus total-variation convergence holds if and only if $M = o(X)$.

At $M = 1$, $\pi_J = \pi_{J_1}$ gives the limit law of $J$ and $\min_{j\ge 0} T^j x$. For each fixed target $w_0 \ge 1$, apply \eqref{eq:reach-RM} with $M = w_0$ to the event $w_0 \in \mathcal R_M$ to obtain $\mathrm{dens}(A_{w_0}) = \lim_{X\to\infty}\Prb_X(A_{w_0})$. In the entrance representation with $M = 1$, the same event is determined by the recorded prefix when at least $h$ reverse gaps are available and $r^h > w_0$, while shorter histories have vanishing total mass as $X \to \infty$. If any $x_0 \ge 1$ failed to reach $1$, taking $z = S(x_0/2^{v_2(x_0)}) \in \U$ would give $A_z \subset \N \setminus A_1$ and $\mathrm{dens}(A_1) \le 1 - c_1/z < 1$ by Lemma~\ref{lem:rho-finite}\textup{(2)}.

\emph{Step 3: Conditional prefix-length normal limit \eqref{eq:reach-cond}, transition window \eqref{eq:reach-window}, and descent CLTs \eqref{eq:reach-shift}--\eqref{eq:reach-clt}.} Let $a = a_{\mathrm{drift}} = 2 - \lambda$, write $n = s_{k_M}(x)$ for the number of odd steps strictly before $J_M$, put $E_H = H^{-1/6} + H^{-c/3}$ (or $E_H = 1/\ln(2+H)$ elementarily), and let $P_h = \mathcal L_X(J_M, G_{1:h})$ (placing $\varnothing$ when $n < h$) and $Q_h(y, u) = 2 L_{y,h}^{(M)}(u)/(y\ln(4/3))$ ($0$ on $\varnothing$).

We first prove \eqref{eq:reach-cond} for all integers $0 \le h \le 2H/a$ (writing $\N^0 = \{\epsilon\}$ for the zero-length prefix distinct from $\varnothing$, with $D_0(\epsilon) = 0$, $R_0(\epsilon) = H$, and $Q_0(y, \epsilon) = \pi_{J_M}(y)$). Set $b = \lceil 4 H^{1/12} \rceil$, $j = h + b$, $m = h + 2b$, and retain unit entrances $M \le y \le M 2^b$ (excluded actual and limit masses are $O(\ee^{-c_1 b})$ by \eqref{eq:DM-sparse}); put $w = \log_2(X/y) = H + O(b)$. For every layer $i > m$, choose the freezing point $i - \lfloor i^{1/12} \rfloor \ge j$ in \eqref{eq:conv-R}. Since the remaining gap count $\lfloor i^{1/12} \rfloor$ is a positive power of $i$, Theorem~\ref{thm:179}\textup{(1)} together with the uniform gate-rejection bound gives $\|\Delta_{i, j}\|_1 \ll_A i^{-A}$ for every $A > 0$ (even after multiplying by $O(i)$). For $h \le n < m$: at $h = 0$, the purely even trajectories ($n = 0$, $x = 2^k y$) contribute at most $(1 + \log_2(X/y))/X$ per retained $y$, totaling $O(M 2^b H / X) = O(\ee^{-c' H})$; for $1 \le n < m$ (or $h \le n < m$ when $h \ge 1$), when $H/(2a) \le h \le 2H/a$, \eqref{eq:fixed-sum-gauss} gives total mass $O(b/(y\sqrt{H}))$, while when $0 \le h < H/(2a)$, we have $H - a n \ge H/3$, so splitting at $D_{n+1} \le 2n + H/6$ (direct geometric discount) versus $D_{n+1} > 2n + H/6$ (using \eqref{eq:fixed-sum-gauss} for $D_{n+1} \le 101n$ and the $3^n \Prb_0(D_{n+1} > 101n)$ tail) yields arbitrary polynomial decay $O_A(H^{-A}/y)$.

For $n \ge m$, bracket $s_n$ between $s_j$ and $s_j + O(\ee^{-c_2 j})$ via \eqref{eq:896-s} and unfold $Q_{n, j}$ to layer $m$. For any integer cutoff $L \ge m$, the $\Delta$-remainders are bounded uniformly in $L$ by the untruncated renewal sum $\sup U_s \ll 1$, so taking $\sup_{L \in \Z}$ first and then summing over prefixes $(y, u)$ still contributes $O_A(H^{-A})$. The main term at cutoff $L \ge m$ is the layer-$m$ weight $2 A_m / y$ multiplied by the right-truncated scalar renewal sum \eqref{eq:895-trunc} of Lemma~\ref{lem:895} with parameters
\[
  K = L - m + 1, \qquad t = w + 1 - \lambda + \lambda m - D_m.
\]
Using $\E_0[A_m \one_{\{D_m - D_h > 200 b\}}] \le 3^{2b} \E_0[A_h]\Prb_0(D_{2b} > 200 b) \ll \ee^{-c' b}$, discard the super-long suffix $D_m - D_h > 200 b$. On the remaining event, $t = R_h(u) + O(b)$ and $a K - t = a(L - h) - R_h(u) + O(b)$, where $R_h(u) = H + \lambda h - D_h(u)$. Split according to the size of $R_h = R_h(u)$:
\begin{itemize}
\item On $R_h < -H^{1/3}$, taking $\beta > 0$ small with $\E_0[\ee^{-\beta(G - \lambda)}] < 1$ makes the renewal sum exponentially small uniformly in $L$.
\item On $|R_h| \le H^{1/3}$, \eqref{eq:fixed-sum-gauss} applied to $D_m$ bounds the total mass by $O(H^{-1/6})$ (every point contributes $O(H^{-1/2})$ when $m \asymp H$, and corresponds to a large deviation when $h < H/(2a)$).
\item On $R_h > H^{1/3}$, Lemma~\ref{lem:895} gives error $O(H^{-c/3})$ (or $O(1/\ln(2 + H))$ elementarily) uniformly in $L$. Replacing $(t, aK - t)$ by $(R_h, a(L - h) - R_h)$ in $\Phi$ changes the Gaussian value by $O(b/\sqrt{R_h})$ uniformly in $L$. For $R_h \ge \sqrt{H}$ this is already $O(b H^{-1/4}) = O(H^{-1/6})$; on $H^{1/3} \le R_h < \sqrt{H}$, partitioning into dyadic shells $[v, 2v)$ where \eqref{eq:fixed-sum-gauss} gives mass $O(v/\sqrt{H})$ bounds the weighted error by $\sum_v O((b/\sqrt{v})(v/\sqrt{H})) = O(b H^{-1/4}) = O(H^{-1/6})$.
\end{itemize}
Replacing $2^{s_j}$ by $2^{s_m}$ and projecting from layer $m$ to the first $h$ gaps reproduces $Q_h(y, u)$ up to arbitrary inverse powers of $H$ (since the freezing point $j > h$), and summing over $y$ via \eqref{eq:DM-sparse} establishes \eqref{eq:reach-cond} uniformly for $L \ge m$ and $0 \le h \le 2H/a$. Cutoffs $L < m$ follow from the short-range mass bound $h \le n < m$ and monotonicity of $L \mapsto \Prb_X(J_M = y, G_{1:h} = u, n \le L)$ and $L \mapsto K_h(u, L)$.

In particular, specializing \eqref{eq:reach-cond} directly to $h = 0$ gives the entrance-wise uniform normal estimate
\begin{equation}\label{eq:entry-norm}
  \sum_y \sup_{L \in \Z} \left|\Prb_X(J_M = y,\, n \le L) - \pi_{J_M}(y)\,\Phi\!\left(\frac{a L - H}{\sqrt{2H/a}}\right)\right| \ll E_H
\end{equation}
(shifting $n \le L$ to $n < L$ alters $\Phi$ by $O(H^{-1/2})$). Next, letting $L \to \infty$ in \eqref{eq:reach-cond} shows that for all $1 \le h \le 2H/a$, the non-$\varnothing$ part of $P_h$ agrees in $\ell^1$ up to $O(E_H)$ with $Q_h$ restricted to $\{R_h(u) > 0\}$. Evaluating the total mass of $\{R_h(u) > 0\}$ under $Q_h$ on $H/(2a) \le h \le 2H/a$ via $k = \lfloor m^{1/3} \rfloor$, unfolding $Q_{m, k} = Q_{2k, k} * p_{m - 2k} + \text{negligible}$, discarding $D_{2k} > 200k$, and applying Berry--Esseen to the remaining $m - 2k$ independent geometric gaps gives uniformly in $d \in \R$
\[
  \E_0\bigl[A_m 2^{s_m} \one_{\{D_m \le d\}}\bigr]
  = b_M(y)\,\Phi\!\left(\frac{d - 2m}{\sqrt{2m}}\right) + O(H^{-1/6}).
\]
At $d = H + \lambda h$, replacing $\sqrt{2h}$ by $\sqrt{2H/a}$ in $z = (ah - H)/\sqrt{2H/a}$ changes $\Phi$ by $O(H^{-1/2})$, so the non-$\varnothing$ mass at entrance $y$ equals $\pi_{J_M}(y)\Phi(-z) + O(E_H/y)$. Summing over $y$ proves \eqref{eq:reach-window} on $[H/(2a), 2H/a]$; by monotonicity of both $\Prb_X(n < h)$ and the non-$\varnothing$ common mass $\sum_{y, u}\min(P_h(y, u), Q_h(y, u))$ in $h$, \eqref{eq:reach-window} extends to all integers $h \ge 1$. For $h > 2H/a$, the non-$\varnothing$ mass of $P_h$ is $O(E_H)$ by \eqref{eq:reach-window}, while the mass of $Q_h$ on $\{R_h(u) > 0\}$ is likewise $O(E_H)$ by the same layer-$h + O(h^{1/12})$ unfolding and the left tail of \eqref{eq:fixed-sum-gauss}, completing the proof of \eqref{eq:reach-cond} for all $h \ge 0$.

To deduce \eqref{eq:reach-cond-avg} and the conditional Kolmogorov bound over all real cutoffs, put $p_X(u) = \Prb_X(G_{1:h} = u)$ and $q_h(u) = \sum_y Q_h(y, u)$ ($u \in \N^h$). Summing \eqref{eq:reach-cond} over $y$ and letting $L \to \infty$ yields both $\sum_u \sup_{L \in \Z} |\Prb_X(G_{1:h} = u,\, n \le L) - q_h(u) K_h(u, L)| \ll E_H$ and $\sum_u |p_X(u) - q_h(u)\one_{\{R_h(u) > 0\}}| \ll E_H$ (in particular $\sum_{u : R_h(u) \le 0} p_X(u) \ll E_H$). For every $u$ with $p_X(u) > 0$ and $R_h(u) > 0$, the triangle inequality gives
\begin{align*}
  &p_X(u)\sup_{L \in \Z} \bigl|\Prb_X(n \le L \mid G_{1:h} = u) - K_h(u, L)\bigr| \\
  &\qquad\le \sup_{L \in \Z} \bigl|\Prb_X(G_{1:h} = u,\, n \le L) - q_h(u) K_h(u, L)\bigr|
       + \bigl|p_X(u) - q_h(u)\bigr|,
\end{align*}
and summing over $u \in \N^h$ yields \eqref{eq:reach-cond-avg}. To pass from integer cutoffs $L \in \Z$ to all real cutoffs $t \in \R$, set $L_* = h + \lceil H^{1/3}/a \rceil$. For every prefix $u$ with $0 < R_h(u) \le H^{1/3}$, we have $K_h(u, L_*) \ge 1/2$, so \eqref{eq:reach-cond} and \eqref{eq:entry-norm} give
\[
  \Prb_X\bigl(0 < R_h(G_{1:h}) \le H^{1/3},\, n \ge h\bigr)
  \le 2\,\Prb_X(h \le n \le L_*) + O(E_H) = O(E_H),
\]
since $\Phi((a L_* - H)/\sqrt{2H/a}) - \Phi((a h - H)/\sqrt{2H/a}) \ll H^{1/3}/\sqrt{H} = H^{-1/6} \le E_H$. Together with $\{R_h \le 0\}$, prefixes with $R_h(u) \le H^{1/3}$ carry total $\Prb_X$-probability $O(E_H)$. On the remaining prefixes $R_h(u) > H^{1/3}$, the continuous normal distribution function $t \mapsto \Phi((at - R_h(u))/\sqrt{2 R_h(u)/a})$ varies over any unit interval by at most $O(R_h(u)^{-1/2}) = O(H^{-1/6}) = O(E_H)$, so the weighted real Kolmogorov distance remains $O(E_H)$, and Markov's inequality yields Kolmogorov distance $O(E_H^{1/2})$ outside prefixes of total probability $O(E_H^{1/2})$.

Finally, for the bivariate normal limit when $a h / H \to q \in (0, 1)$, put $U_H = (D_h - 2h)/\sqrt{2H/a}$ and $V_H = (an - H)/\sqrt{2H/a}$. By the identity $R_h(u) = H - a h - (D_h(u) - 2h)$, the approximating kernel $K_h(u, L)$ equals the exact conditional CDF of $V_H^{\mathrm{app}} = -U_H + \sqrt{R_h/H}\, Z$ with $Z \sim \mathcal N(0, 1)$ independent of the prefix:
\[
  \frac{a(L - h) - R_h(u)}{\sqrt{2 R_h(u)/a}}
  = \frac{(a L - H)/\sqrt{2H/a} + U_H}{\sqrt{R_h(u)/H}}.
\]
By \eqref{eq:reach-window} and the Berry--Esseen approximation for $D_h$ under $Q_h$ above, $\Prb_X(n < h) \to 0$, $U_H \xrightarrow{d} U \sim \mathcal N(0, q)$, and $R_h/H = 1 - ah/H - U_H\sqrt{2/(aH)} \xrightarrow{\Prb} 1 - q > 0$. For any fixed $x, y \in \R$, taking $L = \lfloor (H + y\sqrt{2H/a})/a \rfloor$ in \eqref{eq:reach-cond-avg} directly gives $\Prb_X(U_H \le x,\, V_H \le y) = \E_X\bigl[\one_{\{U_H \le x,\, R_h > 0\}}\Phi((y + U_H)/\sqrt{R_h/H})\bigr] + o(1) \to \Prb(U \le x,\, -U + \sqrt{1 - q}\, Z \le y)$, proving $(U_H, V_H) \xrightarrow{d} (U, -U + \sqrt{1 - q}\, Z)$, a centered bivariate normal vector with variances $q, 1$ and covariance $-q$.

We next deduce \eqref{eq:reach-shift}, its fixed-$M$ corollary, and \eqref{eq:reach-clt}. Because every integer $\le M$ belongs to $\mathcal D_M$, the first descent time decomposes identically as $\tau_M(x) = k_M(x) + r_M(J_M(x))$ (allowing the value $+\infty$). From the affine identity $k_M = \log_2(x/J_M) + \lambda n + s_n$, combining the lower tail of $x/X$ and the upper tail of $J_M/M$ yields $k_M = H + \lambda n + O(\ln H)$ outside probability $O(H^{-2})$. Since \eqref{eq:entry-norm} holds uniformly in $L$ for each entrance $y$, we may evaluate it at the entrance-dependent cutoff corresponding to $\tau_M \le 2H/a + z s_H$ (i.e.\ $k_M \le 2H/a + z s_H - r_M(y)$, bracketing $k_M = H + \lambda n + O(\ln H)$ and taking $\Phi(z - \infty) = 0$ when $r_M(y) = \infty$). Because $\Phi'$ is bounded, the extra error $O((\ln H)/\sqrt{H} + H^{-2})$ is absorbed into $O(E_H)$; summing over $y \in B$ proves \eqref{eq:reach-shift}. For any fixed $M \ge 1$ and any $\mathcal E \subseteq 2^{[1,M]}$, take $B = \{y \in \mathcal D_M : \mathcal R_M(y) \in \mathcal E\}$. Every $y \in B$ with $\mathcal R_M(y) = \varnothing$ has $r_M(y) = \infty$ (contributing $0$), whereas every $y \in B$ with $\mathcal R_M(y) \ne \varnothing$ has finite $r_M(y)$, so $\sup_{z \in \R}|\Phi(z - r_M(y)/s_H) - \Phi(z)| \to 0$ as $X \to \infty$ while bounded by $1$. Dominated convergence under $\pi_{J_M}$ therefore gives $\Prb_X(Z_M \le z,\, \mathcal R_M \in \mathcal E) = \Pi_M(\mathcal E \setminus \{\varnothing\})\,\Phi(z) + o_M(1)$ uniformly over $z, \mathcal E$; at $M = 1$ with $\mathcal E = 2^{\{1\}}$, the leading coefficient is $\mathrm{dens}(A_1) > 0$ (by Lemma~\ref{lem:rho-finite}\textup{(2)}), so conditioned on reaching $1$, $Z_1 \xrightarrow{d} \mathcal N(0, 1)$. Finally, when $M \to \infty$ and $X/M \to \infty$, fix $0 < \delta < 1 - \lambda/2$ and $1 \le t \le \log_2 M$: discarding $J_M > M 2^{\delta t}$ (probability $O(2^{-g_0 \delta t})$ by \eqref{eq:DM-sparse}) and partitioning dyadic shells in $[M, M 2^{\delta t}]$ into length-$2^t$ blocks (where $T^t y > M$ forces $s_t(y)/t > (1-\delta)/\lambda - O(1/t) > 1/2$) via Terras's bijection and $\Prb_X(J_M = y) \ll 1/y$ yields $\Prb_X(r_M(J_M) > t) \ll \ee^{-c_3 t}$. Taking $t = \min(\lfloor \log_2 M\rfloor, \lceil C\ln H\rceil)$ aligns $r_M(J_M) = O(\ln H)$ outside probability $O(H^{-2} + M^{-c_4})$, and substituting into \eqref{eq:reach-shift} proves \eqref{eq:reach-clt}.

\emph{Step 4: Coupling-free proof of \eqref{eq:reach-past}--\eqref{eq:reach-periodic}, periodic lower-tail asymptotics, and even targets.} Work at $M = 1$ (writing $L_{y,h} = L_{y,h}^{(1)}$, $b(y) = b_1(y)$, and $d_z = \mathrm{dens}(A_z)$). Using the consistent limit weights $2 L_{z,h}(u)/(z\ln(4/3))$ ($z \in D_r \cap \U$, $u \in \N^h$), construct a probability space with law $\Q$ carrying an entrance $z \in D_r \cap \U$, an infinite backward odd-gap sequence $(G_1, G_2, \dots)$, and the deterministic forward orbit from $z$. By \eqref{eq:115-growth}, backward heights along $\Q$ tend to $\infty$; because for every fixed $h$ short histories ($n < h$) have vanishing total mass as $X \to \infty$, every fixed positive integer $w_0$ is determined along $\Q$ by a sufficiently long finite prefix together with the forward orbit from $z$, giving $\Q(\text{visits } w_0) = d_{w_0}$.

For any aperiodic positive odd unit $w$ and any compatible length-$i$ backward word $u$ reaching $z$ (necessarily aperiodic), Lemma~\ref{lem:rho-finite}\textup{(3)} ($\rho_{n-i}(z) \le (6/c_1) z d_z$) and the strict-tree lower bound $\rho_n(w) \ge c_\gamma$ give, for all $n > i$,
\[
  \Prb_{w,n}([u]) = 3^i 2^{-D_i}\frac{\rho_{n-i}(z)}{\rho_n(w)}
  \ll 3^i 2^{-D_i} z d_z = (w - X_i) d_z \le w d_z.
\]
For distinct $z$ at fixed depth $i$, the events $\{\text{visits } z\}$ are pairwise disjoint under $\Q$ (since $w$ is aperiodic), so $\sum_z d_z \le 1$. Dominated convergence as $n \to \infty$ therefore confirms that $\Prb_{w,\infty}$ of \eqref{eq:P-y-inf} has total mass $1$, and since reading backward from $w$ on $\{\text{visits } w\}$ hits prefix $u$ precisely when $\Q$ visits $z$, the bound $\Prb_{w,\infty}(E) \ll w\,\Q(\text{visits } w,\, V_w \in E)$ extends from cylinders to all measurable events. In particular, $\Prb_{w,\infty}$-a.s.\ only finitely many backward odd states lie in $D_r$. For a periodic odd root $y$, grouping by the first backward exit date from the cycle gives one pure-cycle word per depth and aperiodic off-cycle residual roots controlled by the same domination; repeating full laps $k$ times has $\Prb_{y,\infty}$-mass $\alpha^k \to 0$, so $\Prb_{y,\infty}$-a.s.\ the word exits the cycle in finite time and thereafter hits $D_r$ only finitely often. Applying \eqref{eq:115-offset} at the last backward entrance to $D_r$ (or prepending the reverse word from $J(w)$ to $w$ when no backward state lies in $D_r$) and scaling heights proves $C_w := w - \lim_{i\to\infty} X_i > 0$ $\Prb_{w,\infty}$-a.s.\ for every positive odd unit $w$.

Next, define $B_y = \{u_i \notin D_r \text{ for all } i \ge 1\}$, $B_j = \{A_j > 0\}$, $C = [u]$ for a length-$k$ cylinder, and $\dd\nu_y = \rho(y) C_y^{-1}\dd\Prb_{y,\infty}$ (which satisfies the cylinder invariance $\nu_y([v] \cap \cdot) = \nu_z(\cdot)$ for any compatible word $v$ from $y$ to odd unit $z$, since $C_y = 3^k 2^{-D_k(v)} C_z$). Fix $y \in D_r \cap \U$. To pass the finite-depth gate condition $A_n > 0$ in $L_{n,k}(u)/y = \rho_n(y)\E_{y,n}[(y - X_n)^{-1}\one_{B_n \cap C}]$ to the limit without any coupling, take $k \le h < n$ (with $h$ larger than the period of $y$ if $y$ is periodic). First truncate the reciprocal from $(y - X_n)^{-1}$ to $(y - X_h)^{-1}$ on $B_n$ via \eqref{eq:896-s} (where $(y - X_h)^{-1} = O(1/y)$ is uniformly bounded on $B_h$), and then relax $B_n \subset B_h$ to obtain
\[
  \left|\frac{L_{n,k}(u)}{y} - \rho_n(y)\E_{y,n}\!\left[\frac{\one_{B_h \cap C}}{y - X_h}\right]\right|
  \ll_y \ee^{-c_r' h} + \Prb_{y,n}(B_h \setminus B_n)
\]
(taking the integrand to be $0$ off $B_h$). Classify the event $B_h \setminus B_n$ by the first backward return to $D_r$ at date $h < i \le n$: for $h < i < n$, the return gate $z \in D_r \cap \U$ is aperiodic, and distinct such $z$ have pairwise disjoint visiting events under $\Q$ (the next forward gate after $z$ is $y$, so if a trajectory visiting $z$ also visited another such $z'$, then $y$ would pass through $z'$ back to $y$, forcing $z'$ to be periodic, contradiction). Thus each $z$ has a unique first-return date $i(z)$, and the domination bound above bounds the mass of $h < i < n$ by $C y \sum_{z : i(z) > h} d_z = o_y(1)$ as $h \to \infty$, uniformly in $n > h$, while the final date $i = n$ contributes $O(\ee^{-c_r n})$ by \eqref{eq:116-reject}. Letting $n \to \infty$ for fixed $h$ and then $h \to \infty$ yields $L_{y,k}(u)/y = \nu_y(B_y \cap C)$.

For any aperiodic odd unit $w$, partitioning $\nu_w$-almost all words by the largest index $i \ge 1$ with $z = u_i \in D_r \cap \U$ (contributing $\nu_z(B_z) = b(z)/z$ when such $i$ exists, and $\nu_{J(w)}(B_{J(w)}, G_{1:|u_0|} = u_0) = L_{J(w), |u_0|}(u_0)/J(w)$ via the reverse word $u_0$ from $J(w)$ to $w$ otherwise) and multiplying by $2/\ln(4/3)$ proves \eqref{eq:reach-exact} and hence $\Prb_{w,\infty}(C_w \le t) = o(t)$ via Markov's inequality and dominated convergence. Moreover, for any cylinder $[u]$ of an aperiodic odd unit $w$ leading to odd unit $z$, $\Q(\text{visits } w,\, V_w \in [u]) = d_z = \frac{2}{\ln(4/3)}\nu_z(\Omega) = \frac{2}{\ln(4/3)}\nu_w([u])$ (and both sides vanish if $3 \mid z$); for a periodic odd unit $y$, partitioning $[v]^c$ inside the first backward lap by the first off-cycle odd unit predecessor $u$ (dropping zero-density terms with $3 \mid u$) gives the same identity on all cylinders inside $E_y = [v]^c$. Since both sides of \eqref{eq:reach-past} are finite measures, equality extends from cylinders to all measurable events $A$, proving \eqref{eq:reach-past} and the density formula in \eqref{eq:reach-periodic} (taking $A = \Omega$).

For a periodic odd root $y$ with contraction factor $\alpha = 3^{|v|} 2^{-D_{|v|}(v)}$, concatenating $0, 1, 2, \dots$ laps of $v$ before an off-cycle unit parent $u^*$ gives $\E_{y,\infty}[C_y^{-1}] = \infty$. Putting $F(t) = \Prb_{y,\infty}(C_y \le t)$ and $H(t) = \Prb_{y,\infty}(C_y \le t,\, E_y)$, decomposing by the number $k \ge 0$ of initial full backward laps yields $F(t) = \sum_{k \ge 0} \alpha^k H(\alpha^{-k} t)$. Define $\Psi_y(t) = t^{-1}\sum_{k \in \Z} \alpha^k H(\alpha^{-k} t)$, which satisfies $\Psi_y(\alpha t) = \Psi_y(t)$ identically. Summing the geometric tail $k < 0$ for each fixed $C_y$ and taking expectation gives
\[
  0 \le \Psi_y(t) - \frac{F(t)}{t}
  = \frac{1}{t}\sum_{k \ge 1} \alpha^{-k}\Prb_{y,\infty}(C_y \le \alpha^k t,\, E_y)
  \le \frac{\E_{y,\infty}[C_y^{-1}\one_{E_y}\one_{\{C_y \le \alpha t\}}]}{1 - \alpha} \longrightarrow 0
\]
as $t \downarrow 0$, proving $F(t) = t\Psi_y(t) + o(t)$ with $\Psi_y$ bounded above by $(1-\alpha)^{-1}\E_{y,\infty}[C_y^{-1}\one_{E_y}]$. For $0 < t \le y$, choosing the minimal $k \ge 0$ with $\alpha^k y \le t$ gives $F(t) \ge \alpha^k \ge \alpha t/y$ (as $C_y \le y$ a.s.), so $\Psi_y(t) \ge F(t)/t \ge \alpha/y$ on $(0, y]$ and hence for all $t > 0$ by multiplicative periodicity $\Psi_y(\alpha t) = \Psi_y(t)$. For any $b > 0$, changing variables $u = \alpha^{-k} t$ patches all intervals $[\alpha^{1-k} b, \alpha^{-k} b]$ seamlessly onto $(0, \infty)$, yielding
\[
  \frac{1}{\ln(1/\alpha)}\int_{\alpha b}^b \Psi_y(t)\frac{\dd t}{t}
  = \frac{1}{\ln(1/\alpha)}\int_0^\infty \frac{H(u)}{u^2}\dd u
  = \frac{\E_{y,\infty}\bigl[C_y^{-1}\one_{E_y}\bigr]}{\ln(1/\alpha)}
  = \frac{\ln(4/3)}{2\rho(y)\ln(1/\alpha)}\,\mathrm{dens}(A_y).
\]
Furthermore, for $0 < s < 1$, the same lap decomposition gives $\E_{y,\infty}[C_y^{-s}] = \E_{y,\infty}[C_y^{-s}\one_{E_y}]/(1 - \alpha^{1-s})$; at $y = 1$ ($\alpha = 3/4$), letting $s \uparrow 1$ yields $\mathrm{dens}(A_1) = 2\rho(1)\lim_{s\uparrow 1}(1-s)\E_{1,\infty}[C_1^{-s}]$.

Finally, for even targets and multiples of $3$: if $3 \mid m$, then only $x = 2^b m$ reach $m$, so the joint first-hit measure vanishes identically and $\mathrm{dens}(A_m) = 0$. Otherwise write $m = 2^d y$ with $d \ge 1$, $y$ odd, and $3 \nmid y$. If $m$ is aperiodic, every preceding odd integer $u$ with $T^{g_1 - d} u = m$ (and $S(u) = y$, so $g_1 = v_2(3u + 1) > d$) is also aperiodic; discarding zero-density terms with $3 \mid u$ and applying \eqref{eq:reach-past} together with the cylinder invariance of $\nu_y$ yields $\Q(\text{visits } m,\, V_m \in A) = \frac{2}{\ln(4/3)}\nu_y(g_1 > d,\, L_d(g) \in A)$ (and $\mathrm{dens}(A_m) = \frac{2}{\ln(4/3)}\nu_y(G_1 > d)$). If $m$ lies on a cycle, then the shortest cycle word $v$ of $y$ necessarily satisfies $v_1 > d$. Along any sample of $\Q$ visiting $y$ (equivalently visiting $m$), write $g = V_y \in E_y$ for the first-hit backward word at $y$: if $g_1 > d$, the trajectory already passes through $m$ immediately before first reaching $y$, so $V_m = L_d(g)$; if $g_1 \le d$, the trajectory reaches $y$ first and encounters $m$ on the subsequent lap of the cycle, so $V_m = L_d(vg)$. Thus $V_m = U_d(V_y)$, and pushing \eqref{eq:reach-past} forward through $U_d$ gives $\Q(\text{visits } m,\, V_m \in A) = \frac{2}{\ln(4/3)}\nu_y(E_y \cap \{U_d(g) \in A\})$ (in particular $\mathrm{dens}(A_m) = \mathrm{dens}(A_y)$).
\end{proof}

\section{Prefix transfer, polynomial non-smoothness, and pre-descent prime pivots}\label{sec:pivots}

This section proves Theorems~\ref{thm:B} and~\ref{thm:D}(4). Throughout, fix a strict slope $a \in (\lambda, 2)$ and set $H_i = D_i - a i$, $\Gamma_i = \{H_j > 0 \text{ for all } 1 \le j \le i\}$, and $C_a = \sum_{j\ge 1} 3^{j-1} 2^{-aj} = (2^a - 3)^{-1} > 1$. For a positive odd root $y$ and any event $E$ measurable with respect to $G_1,\dots,G_i$, define the strict-tree prefix measure
\[
  M_i^y(E) = 3^i \Prb_0(\Gamma_i,\, X_i \equiv y \bmod 3^i,\, E) \qquad (M_0^y(1) = 1).
\]

\subsection{Uniform power transfer across all depths and integer inputs}\label{subsec:887}

\begin{theorem}[Power transfer for arbitrary prefix events]\label{thm:887}
Fix $a \in (\lambda, 2)$. There exists $\alpha_a > 0$ such that for every positive odd $y$, every $i \ge 0$, and every event $E \in \sigma(G_1,\dots,G_i)$,
\begin{equation}\label{eq:887-1}
  \sup_{n \ge i} M_n^y(E) \ll_a M_i^y(E)^{\alpha_a}.
\end{equation}
Furthermore, taking $a = \gamma_r = \lambda/(1-\kappa_r)$ for the record gate $D_r$ of Section~\ref{subsec:115}, let $s(x)$ count the odd inputs before $J(x)$, read in reverse order from $J(x)$. For every $X \ge 1$, every $y \in D_r$, and every $E \in \sigma(G_1,\dots,G_i)$,
\begin{equation}\label{eq:887-2}
  \Prb_X\bigl(J(x) = y,\, s(x) \ge i,\, E\bigr) \ll y^{-1} M_i^y(E)^{\alpha_{\gamma_r}}.
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step 1: Low-growth and single-block bounds.} First, there exists $\varepsilon > 0$ such that $M_m^y(H_m \le \varepsilon m) \ll_a \ee^{-c m}$ uniformly in $y$: pick $\delta > 0$ with $a(1-\delta) \ge \lambda$, set $l = m - \lfloor \delta m\rfloor$; on $H_m \le \varepsilon m$ with $\Gamma_m$, the last $m - l$ gaps sum to at most $a(m-l) + \varepsilon m$, which has exponentially small unconditional probability for small $\varepsilon$, while fixing them and $f = D_l > al$ puts the distinct integers $2^f X_l \in [0, C_a 2^f]$ in one residue class mod $3^m$ with $2^f \ge 3^m$, giving prefix weight $O_a(1)$ per $f = O_a(m)$. Second, call a non-empty word a \emph{single block} if $H_j \ge H_m > 0$ for $1 \le j \le m$. Its total compatible weight $3^m 2^{-D_m}$ at any root $y$ is $O_a(\ee^{-c m})$: $H_m \le \varepsilon m$ is already bounded, and for $h = H_m > \varepsilon m$, we have $X_m \le C_a 2^{-h}$, so for fixed $D_m = d$ the compatible numerators $2^d X_m \in [0, C_a 2^{am}]$ number at most $1 + C_a 2^{am} 3^{-m}$; multiplying by $3^m 2^{-d} = 3^m 2^{-am-h}$ and summing over $h > \varepsilon m$ gives $O_a(\ee^{-c m})$.

\emph{Step 2: Non-return exponential tail.} We claim $M_{i+j}^y(H_{i+j} \le H_i) \ll_a \ee^{-c' j}$ uniformly in $y, i \ge 0, j \ge 1$. Decompose any word in $\Gamma_{i+j}$ uniquely into single blocks by repeatedly taking the \emph{last} minimum of $H_r$ strictly past the previous cut; the block endpoint heights increase strictly and the suffix past each endpoint is strict. If $H_{i+j} \le H_i$, then $i$ lies strictly inside some block of length $m$ ending at $k > i$. Fix small $\eta > 0$. If $m \ge \eta j$, there are at most $m$ choices of this block straddling $i$; the prefix before the block and suffix after the block are strict (each bounded in mass by $O_a(1)$ via Proposition~\ref{prop:123}(2)), and the block itself has weight $O_a(\ee^{-c m})$, summing to $O_a(\sum_{m\ge \eta j} m \ee^{-cm})$. If $m < \eta j$, the strict suffix past $k$ has length at least $(1-\eta)j$ and height gain at most $H_i - H_k \le (a-1)(k-i) < (a-1)\eta j$; choosing $\eta$ small enough to apply Step 1 gives $O_a(j \ee^{-c_1 j})$.

\emph{Step 3: Proof of \eqref{eq:887-1} and \eqref{eq:887-2}.} For $n \ge i$, cut every word in $\Gamma_n$ at the \emph{last} index $i+j$ ($0 \le j \le n-i$) minimizing $H_r$ over $r \in \{i,\dots,n\}$. Past $i+j$, the remaining word of length $n-i-j$ is strict, contributing mass $O_a(1)$ at the residual root. Putting $W_j = M_{i+j}^y(E,\, H_{i+j} \le H_i)$ ($W_0 = M_i^y(E)$), we have $M_n^y(E) \ll_a \sum_{j=0}^{n-i} W_j$. Dropping the suffix gives $W_j \le 3^j M_i^y(E)$, while Step 2 gives $W_j \ll_a \ee^{-c' j}$. Splitting the geometric sum where $3^j M_i^y(E) = \ee^{-c' j}$ yields $\sum_{j\ge 0} W_j \ll_a M_i^y(E)^{\alpha_a}$ with $\alpha_a = c'/(c'+\ln 3)$, proving \eqref{eq:887-1}.

For \eqref{eq:887-2}, cut every reverse pre-gate word at the same last minimum $i+j$ ($j \ge 0$), reaching the odd integer $w = u_{i+j}$. Every earlier source $x \le X$ reaching $w$ follows a strict reverse word of length $l \ge 0$ and clock $d$, followed by $b \ge 0$ initial halvings. We claim at most $O_a(X/w)$ integers $x \le X$ arise from $w$: this is trivial if $w \le 2C_a$, and if $w > 2C_a$, then $x \ge 2^{d+b} 3^{-l} w / 2$, forcing $d + b - \lambda l \le R := \log_2(2X/w)$. By Proposition~\ref{prop:123}(3) on $l \le d \le 101l$ (and the geometric tail for $d > 101l$), the normalized sum over $l$ in each unit strip $d - \lambda l \in [t, t+1)$ is $O_a(1)$, and there are at most $1 + R - t$ choices of $b$; summing $(1+R-t)2^t$ over $0 \le t \le R$ gives $O_a(2^R) = O_a(X/w)$. Finally, by \eqref{eq:115-offset}, $y - X_{i+j} \ge c_r y$, so $1/w \le C_r 3^{i+j} 2^{-D_{i+j}}/y$. Summing $O(X/w)$ over all cut words and dividing by $X$ yields $\ll y^{-1}\sum_{j\ge 0} W_j \ll y^{-1} M_i^y(E)^{\alpha_{\gamma_r}}$.
\end{proof}

\subsection{Simultaneous exclusion of smooth polynomial values and shared large primes}\label{subsec:888-889}

Fix $\eta \in (0, 1)$. For $i \ge 1$, put $L_i = \sqrt{i\ln(2+i)}$ and $Y_i = \exp(L_i)$. For a small constant $\kappa > 0$, let $\mathcal F_i^{(\eta)}$ be the set of all primitive irreducible polynomials $F \in \Z[T]$ with positive leading coefficient, degree $D = \deg F$ satisfying $1 \le D \le L_i^{1-\eta}$, and maximum coefficient modulus $\|F\|_\infty = \max_j |[T^j] F|$ satisfying
\[
  D\ln\bigl(2 + \|F\|_\infty\bigr) \le \kappa L_i.
\]
Put $A_D = \exp(\kappa L_i / D)$, so that $2 + \|F\|_\infty \le A_D$ for every $F \in \mathcal F_i^{(\eta)}$ of degree $D$. Write $P^+(n)$ for the largest prime factor of $|n|$ ($P^+(\pm 1) = 1$).

\begin{lemma}[Simultaneous non-smoothness and coprime large-prime exponents]\label{lem:888}
Fix $\eta \in (0, 1)$ and $0 < c_0 < C_0 \le C_1$. For sufficiently small $\kappa > 0$, there exists $c > 0$ such that on every interval $I \subset [1, \ee^{C_1 i}]$ of length $V \in [\ee^{c_0 i}, \ee^{C_0 i}]$ whose elements satisfy $u \ge V$ (or on $I = (V, 2V]$), all but $O_\eta(V \ee^{-c L_i})$ integers $u \in I$ satisfy, simultaneously for every $F \in \mathcal F_i^{(\eta)}$,
\begin{equation}\label{eq:888-1}
  F(u) \ne 0, \qquad P^+(F(u)) > Y_i^2, \qquad
  \gcd\bigl\{v_p(F(u)) : p > Y_i,\ p \mid F(u)\bigr\} = 1.
\end{equation}
If in addition $\sqrt{\ee^{\kappa L_i}\sup I} \le V \ee^{-c_1 i}$ (for fixed $c_1 > 0$), then outside the same $O_\eta(V \ee^{-c L_i})$ exceptions, every linear $F \in \mathcal F_i^{(\eta)}$ also satisfies $p^2 \nmid F(u)$ for every prime $p > Y_i$.
\end{lemma}

\begin{proof}
Summing $(2 A_D + 1)^{D+1} \le (3 A_D)^{D+1}$ over $1 \le D \le L_i^{1-\eta}$ yields $\ln \#\mathcal F_i^{(\eta)} \le 2\kappa L_i + o_\eta(L_i)$. Fix $F \in \mathcal F_i^{(\eta)}$ of degree $D$ and set $\Delta = |\Res(F, F')| \ge 1$. Expanding the $(2D-1)\times(2D-1)$ Sylvester determinant gives $3\ln\Delta \le 6\kappa L_i + O(D\ln(2D)) \le 6\kappa L_i + o_\eta(L_i)$, and its adjugate yields $A, B \in \Z[T]$ with $AF + BF' = \Delta$. For $p \nmid \Delta$, Hensel lifting gives at most $D$ roots mod $p^k$; for $p^e \parallel \Delta$ ($e \ge 1$) and $k > e$, every root mod $p^k$ has $v_p(F'(x)) \le e$, so two distinct roots mod $p^k$ congruent mod $p^{e+1}$ have $v_p(x-x') \ge k-e$, leaving at most $p^e$ roots per mod-$p^{e+1}$ class and at most $p^{2e+1} \le p^{3e}$ roots mod $p^k$. By the Chinese remainder theorem, $\#\{x \bmod m : F(x) \equiv 0 \bmod m\} \le D^{\omega(m)} \Delta^3$ for all $m \ge 1$.

For large $i$, the positive leading term dominates, so $F(u) \ge u - D \|F\|_\infty \ge V/2 > 0$ on $I$. Set $\delta = 1/16$ and $\sigma = \frac{\eta\ln(2+i)}{32 L_i}$. If the $Y_i^2$-smooth part of $F(u)$ is at least $V^\delta$, multiplying its prime factors in nondecreasing order produces a $Y_i^2$-smooth divisor $m \mid F(u)$ with $V^\delta \le m \le V^\delta Y_i^2 \le V$. Each residue class mod $m$ hits $I$ in at most $1 + V/m \le 2V/m$ integers, so the fraction of exceptional $u \in I$ for $F$ is at most
\[
  2\Delta^3 \sum_{\substack{m \ge V^\delta \\ P^+(m) \le Y_i^2}} \frac{D^{\omega(m)}}{m}
  \le 2\Delta^3 V^{-\delta\sigma} \prod_{p \le Y_i^2}\!\left(1 + \frac{D}{p^{1-\sigma}-1}\right).
\]
Since $p^\sigma \le (Y_i^2)^\sigma = (2+i)^{\eta/16}$, the logarithm of the Euler product is $O\bigl(D(2+i)^{\eta/16}\ln(2+i)\bigr) = o_\eta(L_i)$ (using the elementary bound $\sum_{p\le Z} 1/p \le \ee\ln(1+\ln Z)$), while $\delta\sigma\ln V \ge \frac{c_0\eta}{512} L_i$. Taking $8\kappa < \frac{c_0\eta}{1024}$ covers all $F \in \mathcal F_i^{(\eta)}$ simultaneously outside $O_\eta(V\ee^{-c L_i})$ integers $u \in I$. Because $F(u) \ge V/2 > V^{1/16}$, every surviving $u \in I$ satisfies $P^+(F(u)) > Y_i^2$ and has $Y_i$-smooth part $m < V^{1/16}$.

On the remaining event $m < V^{1/16}$, if $\gcd\{v_p(F(u)) : p > Y_i,\, p \mid F(u)\} > 1$, then $F(u) = m v^q$ for integers $1 \le m < V^{1/16}$, $v \ge 2$, and $q \ge 2$; since $u \le \ee^{C_1 i}$, we have $2^q \le F(u) \le 2 A_D \ee^{D C_1 i}$, forcing $q = O(D i)$. Put $U = \inf I \ge V$, so $I \subset [U, 2U]$, and partition $I$ into at most $1 + V^{7/8}$ short subintervals $J$ of length at most $V^{1/8}$. Fix $F \in \mathcal F_i^{(\eta)}$ of degree $D$, $m < V^{1/16}$, and $2 \le q \ll D i$, and set $g(t) = (F(t)/m)^{1/q}$ on $[U, 2U]$. For $t \in [U, 2U]$ and large $i$, the positive leading term $a_D t^D$ satisfies $F(t) \ge \frac{3}{4} a_D t^D$, and writing $w(h) = F(t(1+h))/F(t) - 1$ as a polynomial in $h$, the sum of term magnitudes on $|h| = 1/(8D)$ is at most $2((1 + 1/(8D))^D - 1) < 1/2$. Substituting $w(h)$ into the binomial series $(1+w)^{1/q}$ shows $|g(t(1+h))/g(t)| \le 2$ on $|h| \le 1/(8D)$, while $|(1+h)^l| \le 2$ for $0 \le l < D$. By Cauchy's coefficient estimate on $|h| = 1/(8D)$, for every $0 \le j < 2D$ and $0 \le l < D$,
\[
  \frac{|(t^l)^{(j)}|}{j!} \le (CD)^{O(D)} U^{l-j}, \qquad
  \frac{|(t^l g(t))^{(j)}|}{j!} \le (CD)^{O(D)} A_D^{1/q} U^{l + D/q - j}.
\]
For any $2D$ distinct integer solutions $(u_0, v_0),\dots,(u_{2D-1}, v_{2D-1})$ in $J$ (with $v_r = g(u_r)$), form the $2D\times 2D$ integer determinant evaluating the $2D$ functions $t^l$ and $t^l g(t)$ ($0 \le l < D$) at $u_0,\dots,u_{2D-1}$. Taking successive divided differences pulls out the Vandermonde product (bounded by $V^{D(2D-1)/8}$) times a $2D\times 2D$ determinant of $j$-th derivatives divided by $j!$, whose absolute value is at most
\begin{align*}
  \exp\bigl(O(D^2\ln(2D))\bigr)\, &A_D^{D/q} V^{D(2D-1)/8} U^{D(D-1) + D^2/q - D(2D-1)} \\
  &\le \exp\bigl(O(D^2\ln(2D))\bigr)\, A_D^{D/q} V^{-D^2/4} < 1
\end{align*}
for large $i$ (since $U \ge V$, $q \ge 2$, $A_D^{D/q} \le \ee^{\kappa L_i/2}$, and $D^2\ln(2D) + \kappa L_i = o(D^2 \ln V)$). Hence every $2D\times 2D$ minor vanishes, so all solutions $(u, v)$ in $J$ satisfy $P(u) + v Q(u) = 0$ for polynomials $P, Q \in \Q[T]$ of degree $< D$, not both zero. Thus every solution $u \in J$ is a root of $m(-P)^q - F Q^q \in \Q[T]$. This polynomial is nonzero: if $P$ and $Q$ are both nonzero, the irreducible polynomial $F$ divides $m(-P)^q$ with multiplicity divisible by $q$ and divides $F Q^q$ with multiplicity $\equiv 1 \pmod q$, while if one of $P, Q$ vanishes the other term is nonzero. Its degree is at most $D + q(D - 1) \le 2 D q$, so each short interval $J$ contains at most $2 D q$ solutions (trivially true also when $J$ has fewer than $2D$ solutions). Summing over all $J$, $m < V^{1/16}$, $q = O(D i)$, and $F \in \mathcal F_i^{(\eta)}$ yields $\mathrm{poly}(i)\,\ee^{O(L_i)} V^{1 - 1/8 + 1/16} \ll V\ee^{-c L_i}$ exceptions.

Finally, for linear $F(T) = a_1 T + a_0 \in \mathcal F_i^{(\eta)}$, every prime $p > Y_i > \ee^{\kappa L_i} \ge a_1$ with $p^2 \mid F(u)$ fixes one residue class mod $p^2$ and satisfies $p \le \sqrt{3\ee^{\kappa L_i}\sup I}$, contributing at most $O(V/Y_i + \sqrt{\ee^{\kappa L_i}\sup I})$ exceptions per linear $F$; summing over the $O(\ee^{2\kappa L_i})$ linear polynomials and shrinking $\kappa$ proves the final claim.
\end{proof}

\begin{theorem}[Shared large primes force symbolic affine identities]\label{thm:889}
Fix $\eta \in (0, 1)$, $C > 0$, and $a \in (\lambda, 2)$. There exist positive constants chosen in the strict order $(\eta, C, a) \to (C_0, c_0) \to \nu \to \kappa \to c$ such that for every positive odd root $1 \le y \le \ee^{C i}$, outside $M_i^y$-mass $O_\eta(\ee^{-c L_i})$ the following hold simultaneously:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\ee^{c_0 i} \le u_i \le \ee^{C_0 i}$, and every $F \in \mathcal F_i^{(\eta)}$ satisfies $F(u_i) \ne 0$, $P^+(F(u_i)) > Y_i^2$, and $\gcd\{v_p(F(u_i)) : p > Y_i,\, p \mid F(u_i)\} = 1$. If moreover $y \le \ee^{c_0 i}$, then every linear $F \in \mathcal F_i^{(\eta)}$ satisfies $p^2 \nmid F(u_i)$ for every prime $p > Y_i$.
\item Whenever $0 \le j \le i$, $F, G \in \mathcal F_i^{(\eta)}$, $G(u_j) \ne 0$, and a prime $p > Y_i$ divides both $F(u_i)$ and $G(u_j)$, we have $i - j < \nu L_i$ and the symbolic affine identity
\begin{equation}\label{eq:889-id}
  F\bigl(U_i(Z)\bigr) \doteqQ G\bigl(U_j(Z)\bigr).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part \textup{(1)}.} First choose $C_0 = C + 100\ln 2$, $C_1 = C_0 + 1$, and $c_0 \in (0, \min(1, \frac{1}{3}(a\ln 2 - \ln 3)))$. Truncating $f = D_i > 100i$ costs $3^i \Prb_0(D_i > 100i) \ll \ee^{-c_1 i}$; for $f \le 100i$, we have $u_i \le y 2^{100i} \le \ee^{C_0 i}$. Since strict words with fixed $f > ai$ yield pairwise distinct integers $u_i$ of weight $3^i 2^{-f}$, the total weight of $u_i \le \ee^{c_0 i}$ is at most $\sum_{f>ai} \ee^{c_0 i} 3^i 2^{-f} \ll \ee^{-c_0 i}$. For fixed $f \in (ai, 100i]$, set $V = 2^f 3^{-i} \ge \exp((a\ln 2 - \ln 3)i)$; then $u_i$ lies in the interval $I = [V(y - C_a),\, Vy]$ of length $C_a V$. If $y \le 2C_a$, cover $I \cap (\ee^{c_0 i}, \infty)$ by dyadic intervals $(U, 2U] \subset [1, \ee^{C_1 i}]$ with $\ee^{c_0 i} \le U \le y V \le 2C_a V$ (handling the possible integer endpoint $\ee^{c_0 i}$ separately at weight $\le 1/V \ll \ee^{-c_0 i}$); on each $(U, 2U]$ of length $U$, since $U \ge \ee^{c_0 i}$ and $\kappa L_i = o(i)$, we have $\sqrt{2\ee^{\kappa L_i} U} \le U \ee^{-c_0 i/4}$, so Lemma~\ref{lem:888} yields $O_\eta(U\ee^{-c L_i})$ exceptions (covering \eqref{eq:888-1} and $p^2 \nmid F(u_i)$ for linear $F$ and $p > Y_i$), summing over these dyadic intervals to $O_{\eta,a}(V\ee^{-c L_i})$ exceptions. If $y > 2C_a$, then since $C_a = (2^a - 3)^{-1} > 1$, every $u \in I$ satisfies $u \ge V(y - C_a) > C_a V > V$, so $I \subset [1, \ee^{C_0 i}] \subset [1, \ee^{C_1 i}]$; covering $I$ by $\lceil C_a \rceil$ intervals of length $V$ contained in $I$ (allowing overlap on the final interval) allows applying Lemma~\ref{lem:888} directly. Moreover, when $y \le \ee^{c_0 i}$, $\sqrt{\ee^{\kappa L_i}\sup I} = \sqrt{\ee^{\kappa L_i} y V} \le V \ee^{-c_0 i/2}$ (since $V \ge \ee^{3c_0 i}$), so Lemma~\ref{lem:888} also rules out $p^2 \mid F(u_i)$ for linear $F$ and $p > Y_i$ on each subinterval. Multiplying the exception count by $1/V$ and summing over $f \le 100i$ proves \textup{(1)}.

\emph{Part \textup{(2)}.} Put $m_0 = \lfloor \nu L_i \rfloor$ with $\nu > 0$ small, and set $\tau = 1.8\ln 2 - \ln 3 > 0$. Freezing the first $i - m_0$ steps and denoting the clock and reading of the last $m_0$ steps by $v$ and $X'$, we first exclude $\{v < 1.8 m_0\} \cup \{v > 4 m_0\} \cup \{X' > \ee^{\tau m_0/2}\}$: under $\Prb_0$ this has probability $O(\ee^{-c_2 m_0})$ (by Cram\'er and Markov using $\E_0[X'] = m_0/3$), and transferring to $M_i^y$ via the strict numerator count modulo $3^i$ for each prefix clock $f \in (a(i-m_0), 100i]$ (where $2^f \ge 3^i$) loses only $O(i)$, leaving $O(\ee^{-c_3 m_0})$.

For distant dates $j \le i - m_0$: conditioned on the first $i - m_0$ gaps, every $G(u_j) \ne 0$ is fixed with $\ln|G(u_j)| \le \kappa L_i + (\deg G) C_0 i = O(i^2)$, hence has $O(i^2)$ prime divisors $p > Y_i$. For each fixed $v \in [1.8 m_0, 4 m_0]$, $W := 2^v 3^{-m_0} \ge \ee^{\tau m_0}$, and $u_i = W(u_{i-m_0} - X')$ lies in an interval of length $\le W \ee^{\tau m_0/2}$ with each integer arising from at most one suffix of weight $1/W$. Since $F \in \mathcal F_i^{(\eta)}$ is primitive and $p > Y_i > \|F\|_\infty$, $F \bmod p$ is nonzero of degree $D \le L_i$, giving at most $D$ residue classes mod $p$ and weight $\le D(\ee^{\tau m_0/2}/p + 1/W) \le L_i(\ee^{\tau m_0/2 - L_i} + \ee^{-\tau m_0})$ per tuple $(v, j, F, G, p)$. Keeping the bounded prefix mass $O_a(1)$ and summing over $\mathrm{poly}(i)$ choices of $(v, j, p)$ and $(\#\mathcal F_i^{(\eta)})^2 \le \exp(4\kappa L_i + o_\eta(L_i))$ pairs $(F, G)$ yields $O_\eta(\ee^{-c L_i})$ after choosing $\nu$ small (so $\tau\nu < 1/2$) and then $\kappa$ small (so $4\kappa < \frac{1}{2}\tau\nu$).

For nearby dates $0 \le s = i - j < m_0$: letting $v' \le 4 m_0$ be the halving count over the last $s$ steps, encoding each possible suffix word by the positions of its $1$s inside a binary word of length $v'$ shows there are at most $\sum_{v'=0}^{4 m_0} 2^{v'} \le 2^{4 m_0 + 1}$ possible suffix words across all $0 \le s < m_0$. For each fixed suffix word (which determines $2^{v'} u_j = 3^s u_i + B$ with $0 \le B \le m_0 3^{m_0} 2^{4 m_0}$) and each pair $F, G \in \mathcal F_i^{(\eta)}$, set $G^*(T) = 2^{v'\deg G} G((3^s T + B)/2^{v'}) \in \Z[T]$. If $\Res(F, G^*) = 0$, irreducibility of $F$ and $G^*$ in $\Q[T]$ gives \eqref{eq:889-id} immediately. If $\Res(F, G^*) \ne 0$, then $\ln\max(1, |\Res(F, G^*)|)$ is bounded by a polynomial in $i$, so $\Res(F, G^*)$ has at most $\mathrm{poly}(i)$ prime divisors $p > Y_i$. Fixing such a prime $p > Y_i$ and the total clock $f = D_i \in (ai, 100i]$ while dropping the suffix-word constraint, the condition $F(u_i) \equiv 0 \pmod p$ on the interval $I = [V(y - C_a), Vy]$ ($V = 2^f 3^{-i}$) has strict-tree weight $O(D(1/p + 3^i 2^{-f}))$. Taking the union over all $\le 2^{4 m_0 + 1}$ suffix words, $\le \exp(4\kappa L_i + o_\eta(L_i))$ pairs $(F, G)$, $\mathrm{poly}(i)$ candidate primes $p > Y_i$, and $O(i)$ values of $f$ yields total $M_i^y$-mass
\[
  \mathrm{poly}(i)\,\exp\bigl((4\nu\ln 2 + 4\kappa - 1) L_i + o_\eta(L_i)\bigr)
  \ll_\eta \ee^{-c L_i}
\]
once $4\nu\ln 2 + 4\kappa < 1/2$.
\end{proof}

Observe that whenever $F(U_i(Z)) \doteqQ G(U_j(Z))$ holds for primitive polynomials $F, G \in \Z[T]$, the rational scalar ratio lies in $B = \langle -1, 2, 3 \rangle$: for every prime $p \ge 5$, the affine substitution between $U_i$ and $U_j$ is an invertible affine map over $\Z_{(p)}$, so reducing modulo $p$ preserves primitivity (minimum $p$-valuation $0$ across coefficients), forcing the scalar ratio to have $p$-valuation $0$. Thus $v_p(F(u_i)) = v_p(G(u_j))$ for all $p \ge 5$.

\subsection{Exact specialization and proofs of Theorems~\ref{thm:B} and~\ref{thm:D}(4)}\label{subsec:890-893}

\begin{proposition}[Deterministic specialization injectivity and integral left-inverse]\label{prop:891}
Let $y$ be a positive odd integer and let $(G_1,\dots,G_n)$ be a compatible backward gap word (so $X_n \equiv y \bmod 3^n$) with $u_i = U_i(y)$. Let $\mathcal S$ be a finite collection of pairs $(i, F)$ (with $F \in \Z[T]$ primitive irreducible of positive leading coefficient) and let $\mathcal C$ be the set of distinct $\doteqQ$-classes represented in $\mathcal S$, choosing one earliest-date representative $(i_C, F_C) \in \mathcal S$ per class $C \in \mathcal C$. Suppose that for every $C \in \mathcal C$: \textup{(i)} $F_C(u_{i_C}) \ne 0$, and \textup{(ii)} letting $\mathcal P_C$ be the set of primes $p \ge 5$ dividing $F_C(u_{i_C})$ that do not divide $G(u_j)$ for any $(j, G) \in \mathcal S$ with $j \le i_C$ in a distinct $\doteqQ$-class, we have $\mathcal P_C \ne \varnothing$ and $\gcd\{v_p(F_C(u_{i_C})) : p \in \mathcal P_C\} = 1$. Let $A \subset \Q(Z)^\times$ be the subgroup generated by $B = \langle -1, 2, 3\rangle$ and $\{F(U_i(Z)) : (i,F) \in \mathcal S\}$. Then specialization $R \mapsto R(y)$ is injective on $A$ and on $A/B$, satisfies
\[
  \rank_\Q \bigl(v_p(R_j(y))\bigr)_{p\ge 5,\, j} = \rank_\Q \bigl(\ord_C R_j\bigr)_{C,\, j}
\]
for every finite family $R_j \in A$, and admits an integral left-inverse $L : V = \bigoplus_{p\ge 5} \Z e_p \to \Z^{\mathcal C}$ with $L(v(C)) = e_C$ (inducing integral left-inverses $L^{\otimes r}$, $\bigwedge^r L$, and $\Sym^r L$).
\end{proposition}

\begin{proof}
Because each $U_i(Z)$ is invertible affine over $\Q$, every $F(U_i(Z))$ is irreducible in $\Q[Z]$, and two members of the same $\doteqQ$-class differ by a factor in $B$. By unique factorization in $\Q[Z]$, $A/B$ is freely generated by the chosen earliest-date representatives $(i_C, F_C)$. First note that the finite prime sets $\mathcal P_C$ ($C \in \mathcal C$) are pairwise disjoint: if $p \in \mathcal P_C \cap \mathcal P_{C'}$ with $C \ne C'$ and $i_{C'} \le i_C$, then $p \mid F_{C'}(u_{i_{C'}})$, contradicting $p \in \mathcal P_C$. By B\'ezout's identity, for each $C \in \mathcal C$ choose integers $(c_{C,p})_{p\in\mathcal P_C}$ such that $\sum_{p \in \mathcal P_C} c_{C,p}\, v_p(F_C(u_{i_C})) = 1$, and define $\phi_C(v) = \sum_{p\in\mathcal P_C} c_{C,p} v_p$. Disjointness of $(\mathcal P_C)$ ensures that $\Phi = (\phi_C)_{C \in \mathcal C}$ maps $V = \bigoplus_{p\ge 5}\Z e_p$ into $\Z^{\mathcal C}$ (each basis vector $e_p$ maps to at most one coordinate). Ordering $\mathcal C$ by earliest appearance date $i_C$, the matrix $M_{C, C'} = \phi_C(v(C'))$ has the form $I + N$, where $M_{C, C'} = 0$ whenever $i_{C'} \le i_C$ and $C' \ne C$; thus $N$ is strictly upper triangular across dates (with zero cross-entries within the same date). Hence $I + N \in \mathrm{GL}_{|\mathcal C|}(\Z)$, so $L = (I + N)^{-1}\Phi : V \to \Z^{\mathcal C}$ satisfies $L(v(C)) = e_C$, immediately implying injectivity on $A$ and $A/B$, the exact $\Q$-rank identity, and functorial integral left-inverses on all tensor, exterior, and symmetric powers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}(4)]
Fix a positive odd unit $y$ and $\eta \in (0, 1)$, and work on the coupling space of Theorem~\ref{thm:D}(1) (built via Theorem~\ref{thm:881}(I)). Apply Theorem~\ref{thm:889} with $a = 8/5$ and $C = 1$. For each possible last-minimum prefix $w$ of length $l = |w|$ with residual unit root $z = z(w)$, let $E_m^z$ be the failure event of Theorem~\ref{thm:889}(1)--(2) at step $m$ (with $m$ large enough that $z \le \ee^{c_0 m}$). By Theorem~\ref{thm:887} and $a_{m+t}(z) \ge c$, $\sup_{t\ge 0} M_{m+t}^z(E_m^z) / M_{m+t}^z(1) \ll_\eta \ee^{-c' L_m}$. Since the event that $G^{(n)}$ has last-minimum prefix $w$ and satisfies $E_{i-l}^z$ has probability bounded by this strict-tree supremum,
\[
  \sum_{i > l} \sum_{n=i}^{2i} \Prb\bigl(\text{cut at } w \text{ for depth } n,\ E_{i-l}^z\bigr) < \infty.
\]
Applying Borel--Cantelli for each fixed $w$ and intersecting over the countable set of prefixes $w$, we substitute the actual a.s.\ fixed prefix $w$ (of length $l = |w|$ and residual unit root $z = z(w)$) from Theorem~\ref{thm:881}(I) to obtain a finite random $N_\eta > l$ above which $E_{i-l}^z$ fails to occur for all $N_\eta \le i \le n \le 2i$. For $n > 2i$, the prefix agreement $G^{(n)}_{1:\lfloor n - n^{\eta_{\mathrm{pref}}} \rfloor} = G^{(\infty)}_{1:\lfloor n - n^{\eta_{\mathrm{pref}}} \rfloor}$ ensures that for large $i$, all depths $n \ge 2i$ (including $n = \infty$) share the exact same first $i$ steps as depth $2i$, so the conclusion at $n = 2i$ covers all $n \ge 2i$.

For every $i \ge N_\eta$ and $n \ge i$, Theorem~\ref{thm:889}\textup{(1)} applied at step $i - l$ from $z$ gives $\ln u_i^{(n)} \le C_0(i - l)$, so choosing $c_\eta > 0$ small ensures $c_\eta L(u_i^{(n)})^{1-\eta} \le L_{i-l}^{1-\eta}$ and $c_\eta L(u_i^{(n)}) \le \kappa L_{i-l}$ for all $i \ge N_\eta$; hence every polynomial $F$ attached to $(i, F)$---and every polynomial $G$ attached to an earlier tail label $(j, G)$ with $N_\eta \le j \le i$---lies in the nested family $\mathcal F_{i-l}^{(\eta)}$. Taking $F(T) = G(T) = T$ (noting $U_i$ and $U_j$ are never proportional for $i > j$, and the finitely many early states $u_j^{(n)}$ for $0 \le j < l$ are bounded while $u_j^{(n)} \ge 1$, so they share no prime $p > \ee^{L_{i-l}}$ for large $i$) yields $p_i > \ee^{2 L_{i-l}} > \ee^{L_i} > 5$ for all large $i$ with $p_i \parallel u_i^{(n)}$ and $p_i \nmid \prod_{0\le j < i} u_j^{(n)}$ across $N \le i \le n \le \infty$. For any collection $\mathcal S$ of pairs $(i, F)$ on $[N_\eta, n]$ ($n \le \infty$), Theorem~\ref{thm:889}\textup{(2)} implies that for every class $C$ with earliest representative $(i_C, F_C)$, every prime $p > Y_{i_C - l}$ dividing $F_C(u_{i_C}^{(n)})$ lies in $\mathcal P_C$, so $\gcd\{v_p(F_C(u_{i_C}^{(n)})) : p \in \mathcal P_C\} = 1$ by Theorem~\ref{thm:889}\textup{(1)}. Applying Proposition~\ref{prop:891} gives injectivity and the exact rank identity on every finite collection, and forming the B\'ezout map $\Phi : V \to \bigoplus_C \Z e_C$ yields $\Phi(v(C')) = (I + N)_{C, C'}$ where $N$ is strictly upper triangular across dates with finite support in every column (only finitely many polynomials lie in $\mathcal F_{i-l}^{(\eta)}$ at each date $i$). Hence on any column at date $m$, the Neumann series $\sum_{r=0}^m (-N)^r$ terminates in finitely many terms, defining a single integral left-inverse $L : \bigoplus_{p\ge 5}\Z e_p \to \bigoplus_C \Z e_C$ for finite $n$ and for infinite collections at $n = \infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Fix $\eta \in (0, 1)$ and take $a = \gamma_r$, $C = 1$ in Theorem~\ref{thm:889} (with $c_0 < 1$). Read the pre-gate odd inputs of $x \in \{1,\dots,X\}$ in reverse order from $u_0 = J(x)$ as $u_1,\dots,u_s$ ($s = s(x)$). For each integer $i \ge 1$, exclude $\{J(x) > \ee^{c_0 i}\}$ at cost $O(\ee^{-g_0 c_0 i})$ uniformly in $X$ by Proposition~\ref{prop:115}(3). If $s \ge i \ge 1$, then $y = J(x)$ is automatically a $3$-adic unit. For each $y \in D_r \cap \U$ with $y \le \ee^{c_0 i}$, let $E_i^y$ be the failure event of Theorem~\ref{thm:889}(1)--(2). By \eqref{eq:887-2},
\[
  \Prb_X(J(x) = y,\, s(x) \ge i,\, E_i^y) \ll y^{-1} M_i^y(E_i^y)^{\alpha_{\gamma_r}} \ll_\eta y^{-1} \ee^{-c_2 L_i}.
\]
Summing over $y \in D_r$ (convergent by Proposition~\ref{prop:115}(2)) and then over $i \ge m$ yields an exceptional probability $O_\eta(\ee^{-c_3 L_m})$ uniformly in $X \ge 1$ outside which Theorem~\ref{thm:889}(1)--(2) hold simultaneously for all $m \le i \le s$. Note that even at $i = 1$, $\ee^{2L_i} \ge \ee^{2\sqrt{\ln 3}} > 8.13 > 5$, so every guaranteed prime $p > \ee^{2L_i}$ satisfies $p \ge 5$. Taking $F(T) = T$ and applying Proposition~\ref{prop:891} to $u_m,\dots,u_s$ immediately proves the contiguous suffix-deletion tail $O(\exp(-c\sqrt{m\ln(2+m)}))$ in part~\textup{(4)} of Theorem~\ref{thm:B}.

We now prove the exponential arbitrary-deletion tail and uniform exponential moment \eqref{eq:thmB-defect} in part~\textup{(4)}. Fix $A > 0$, let $m$ be sufficiently large, and put $\gamma = \gamma_r$, $\sigma = \gamma\ln 2 - \ln 3 > 0$, $R = m^2$, $t = \lceil K\ln m \rceil$, and $b = \lceil C t \rceil$ (with positive constants $K, C$ chosen below). Call a backward position $1 \le i \le s(x)$ \emph{exceptional} if there is no prime $p > \max(3, (\ln u_i)^A)$ with $p \parallel u_i$ and $p \nmid \prod_{0\le j < i} u_j$, so $N_A(x)$ counts exceptional positions. Deleting all exceptional positions leaves triangular simple pivots and hence an integral left-inverse on $V$ by Proposition~\ref{prop:891}, giving $s(x) - r(x) \le d_*(x) \le N_A(x)$.

\emph{Step 1: Global truncation and elimination of squarefull large parts.} By Proposition~\ref{prop:115}(3), the geometric tail, and the per-date bound above summed over $i > R$, outside probability $O(\ee^{-c m})$ uniformly in $X \ge 1$ we have $y = J(x) \le \ee^{\sigma m/96}$, $D_{\min(s,R)} \le 100R$, and for every $i > R$ both $\ln u_i \le C_0 i$ and a simple new prime $p > \ee^{2 L_i} > \max(3, (\ln u_i)^A)$. For $i \le R$ we have $\ln u_i = O(R)$, so taking $10 K > 2A + 2$ ensures $\ee^{10t} > \max(3, (\ln u_i)^A)$ for large $m$; it therefore suffices to bound words with at least $m$ indices $i \in [1, \min(s, R)]$ lacking a simple new prime $p > \ee^{10t}$.

Temporarily ignore $i < m/8$. Fix $m/8 \le i \le R$ and $D_i = f \in (\gamma i, 100R]$, and put $V = 2^f 3^{-i} \ge \ee^{\sigma i}$, so $u_i \le V y$ and $y \le \ee^{\sigma m/96} \le V^{1/12}$. Each integer $u_i$ arises from at most one strict prefix of weight $1/V$. Let $a_i$ be the $\ee^{10t}$-smooth part of $u_i$. If $a_i < \ee^{\sigma i/3} \le V^{1/3}$ and no prime $p > \ee^{10t}$ dividing $u_i$ divides any $u_j$ ($0 \le j < i$), then exception forces every prime dividing $u_i / a_i$ to appear with exponent at least $2$. Every such powerful integer (including $1$) has the form $h^2 k^3$ ($h, k \ge 1$), and at most $\sum_{k\ge 1}\sqrt{Z/k^3} = O(\sqrt{Z})$ such integers lie in $[1, Z]$. Hence the $M_i^y$-mass for fixed $f$ is at most $V^{-1} V^{1/3} O(\sqrt{V y}) = O(V^{-1/8})$. Summing over $f \le 100R$ and $m/8 \le i \le R$, transferring via \eqref{eq:887-2}, and summing over $y \in D_r$ excludes this event across all $i \ge m/8$ with probability $O(\ee^{-c m})$.

\emph{Step 2: Local bound on large smooth parts and shared large primes.} Fix a compatible strict history up to date $k$ with residual root $u_k$, let $m/8 \le i \le R$, $B = i - k \in [b, 2b]$, and consider the event $E$ on the length-$B$ strict tree from $u_k$ that $D_i \le 100R$ and either $a_i \ge \ee^{\sigma i/3}$ or $u_i$ shares a prime $p > \ee^{10t}$ with some $u_j$ ($0 \le j < i$). Fix the segment clock $v \in (\gamma B, 100R]$ and set $W = 2^v 3^{-B} \ge \ee^{\sigma B}$; strictness confines $u_i$ to an interval of length $O_\gamma(W)$ with weight $1/W$ per integer, so divisibility by any $d \le W$ has weight $O_\gamma(1/d)$.
\begin{itemize}
\item Suppose $a_i \ge \ee^{\sigma i/3}$. If $a_i$ has fewer than $m^{1/3}$ distinct prime factors, then some prime $p \le \ee^{10t}$ divides $a_i$ to a power at least $\ee^{\sigma i / (3 m^{1/3})} > \ee^{20t}$ (for large $m$, as $i \ge m/8$ and $t \asymp \ln m$). Taking the least power $p^{e_p} \ge \ee^{20t}$ gives $p^{e_p} \le \ee^{30t} \le W$ (once $\sigma C > 30$), and summing $O_\gamma(p^{-e_p})$ over $p \le \ee^{10t}$ gives weight $O(\ee^{-10t})$.
\item If $a_i$ has at least $m^{1/3}$ distinct prime factors, fix a large integer $L$ and choose $\sigma C > 30 + 10L$, ensuring every product of $L$ distinct primes $\le \ee^{10t}$ is at most $\ee^{10Lt} \le W$. Every such $u_i$ is divisible by $\gg_L m^{L/3}$ distinct $L$-prime products, so double counting yields weight at most
\[
  O_L\!\left(m^{-L/3}\left(\sum_{p \le \ee^{10t}} \frac{1}{p}\right)^L\right)
  \ll_L m^{-L/3}(1 + 10t)^L.
\]
Summing both smooth-part bounds over $v \le 100R$ loses at most $O(R)$.
\item If $u_i$ shares a prime $p > \ee^{10t}$ with some $u_j$ ($0 \le j < i$), let $w$ and $X'$ be the gap sum and reading of the last $t$ steps before $i$, and put $\tau = 1.8\ln 2 - \ln 3 > 0$. Excluding $\{w \notin [1.8t, 4t]\} \cup \{X' > \ee^{\tau t/2}\}$ has $\Prb_0$-probability $O(\ee^{-c_2 t})$; choosing $C$ so that $\gamma(C - 1) > \lambda C$ guarantees $\gamma(B - t) \ge \lambda B$, so fixing the suffix confines strict prefix numerators modulo $3^B$ to one residue class, transferring to $M_B^{u_k}$ with loss $O(R)$. On the complement, $0 < i - j < t$ gives $2^{D_i - D_j} u_j = 3^{i-j} u_i + A$ with $0 < A \le t 3^t 2^{4t} < \ee^{10t}$ (no shared $p > \ee^{10t}$), while freezing the first $B - t$ steps leaves $O(R^2)$ candidate primes $p > \ee^{10t}$ from $j \le i - t$, each contributing weight $\le p^{-1}\ee^{\tau t/2} + 3^t 2^{-w} \le \ee^{-(10 - \tau/2)t} + \ee^{-\tau t}$, totaling $O(R^{C'_0}\ee^{-c'_0 t})$.
\end{itemize}

\emph{Step 3: Multiplying local bounds across disjoint strict segments.} Let $\alpha = \alpha_\gamma > 0$ be the exponent in \eqref{eq:887-1}. First fix $A_0 > 8/\alpha$, then enlarge $K$ so that both $R^{C'_0}\ee^{-c'_0 t}$ and $R\ee^{-10t}$ are $O(m^{-A_0})$, choose $L > 3(A_0 + 4)$ (so $R m^{-L/3}(1 + 10t)^L \ll m^{-A_0}$), and finally enlarge $C$ so that $\sigma C > 30 + 10L$, $\gamma(C - 1) > \lambda C$, and $2\ln R / b$ is less than half the single-block exponential decay rate $c_3$ of Step~1 of Theorem~\ref{thm:887}. Every local event $E$ then has $M_B^{u_k}(E) \ll m^{-A_0}$.

Decompose the strict word of length $n = \min(s, R)$ uniquely into single blocks as in Step~2 of Theorem~\ref{thm:887}. If long blocks (length $\ell > b$) have total length $S \ge m/8$, specifying their $q \le S/b$ start positions and lengths costs at most $R^{2S/b}$ against single-block decay $\ee^{-c_3 S}$ (with weight $O(1)$ per intervening strict segment), giving $M_n^y$-mass $O(\ee^{-c_4 m})$ by our choice of $C$. Otherwise, long blocks have total length $< m/8$. Discarding $i < m/8$ (which includes $i \le b$ for large $m$) and all positions where $i$ or $i - b$ lies strictly inside a long block leaves at least $m - m/8 - m/4 = \frac{5}{8} m \ge m/2$ surviving exceptions. For each surviving exception $i$, taking the last block cut $k \le i - b$ and earliest block cut $j \ge i$ yields $b \le i - k \le 2b$ and $0 \le j - i \le b$ (hence $j - k \le 3b$). Closed-interval greedy selection removes at most $3b + 1$ candidates per chosen interval, extracting $q \ge \lceil (m/2)/(3b + 1) \rceil \ge m/(7b)$ pairwise disjoint strict segments $[k_r, j_r]$. By \eqref{eq:887-1} and at most $R^3 = m^6$ choices per triple $(k_r, i_r, j_r)$, each segment contributes weight $O(m^{6 - \alpha A_0}) = O(m^{-2})$. Multiplying chronologically across all $q \ge m/(7b)$ segments yields $M_n^y$-mass $O\bigl((C_1 m^{-2})^{m/(7b)}\bigr) = O(\ee^{-c_5 m})$ (since $b = \lceil C K\ln m\rceil \asymp \ln m$). Transferring to $\Prb_X$ via \eqref{eq:887-2} and summing over $y \in D_r$ and $n \le R = m^2$ proves $\sup_{X\ge 1}\Prb_X(N_A(x) \ge m) \ll_A \ee^{-c_A m}$, and summing over $m \ge 0$ gives $\sup_{X\ge 1}\E_X[\exp(c_A N_A(x)/2)] < \infty$.

Now let $Y \ge 3$ be sufficiently large (small $Y$ are absorbed into the implied constant). Exclude $\{J(x) > Y^{1/4}\}$, costing $O(Y^{-g_0/4})$ by Proposition~\ref{prop:115}(3); on the complement, $\tau_Y(x) \le k(x) < \infty$. Set $m = \lfloor (\ln Y)/50 \rfloor$. If any pre-gate odd state $u_i$ with $1 \le i < m$ satisfies $u_i > Y$, then since $u_i \le 2^{D_i} y \le 2^{D_i} Y^{1/4}$, we must have $D_i > \frac{3}{4}\log_2 Y$. Because $\E_0[(4/3)^G] = 2$, Markov's inequality gives
\[
  M_i^y\bigl(D_i > \tfrac{3}{4}\log_2 Y\bigr)
  \le 3^i \cdot 2^i (4/3)^{-(3/4)\log_2 Y}
  \le 6^m Y^{-\frac{3\ln(4/3)}{4\ln 2}} \ll Y^{-1/4},
\]
since $\frac{3\ln(4/3)}{4\ln 2} - \frac{\ln 6}{50} > 0.275 > \frac{1}{4}$. Applying \eqref{eq:887-2}, summing over $y \in D_r$ and $1 \le i < m$ excludes $\{ \exists 1 \le i < m : u_i > Y\}$ with probability $O(Y^{-\delta'})$. On the remaining event, every odd state $z_1,\dots,z_k$ visited strictly before $\tau_Y(x)$ appears among $u_m,\dots,u_s$ (in reverse chronological order). Intersecting with the pre-gate good event for $m = \lfloor (\ln Y)/50 \rfloor$ (whose failure probability is $O_\eta(\ee^{-c_3 L_m}) = O_\eta(\ee^{-c'_\eta L(Y)})$) gives $\ln u_i \le C_0 i$, so $L(u_i) \ll_{C_0} L_i$. Shrinking $c_\eta > 0$ so that $c_\eta L(u_i)^{1-\eta} \le L_i^{1-\eta}$ and $c_\eta L(u_i) \le \kappa L_i$ ensures that every polynomial attached to $z_l = u_i$ lies in $\mathcal F_i^{(\eta)}$; moreover, if $z_{l'} = u_{i'}$ appears \emph{later} in forward time ($l' > l$, so $i' < i$), its polynomial $G$ lies in $\mathcal F_{i'}^{(\eta)} \subseteq \mathcal F_i^{(\eta)}$. Reversing from $(u_s,\dots,u_m)$ to the forward pre-descent list $(z_1,\dots,z_k)$ with re-rooted terminal state $y = S(z_k)$ and backward gap word $G_j = v_2(3 z_{k+1-j} + 1)$ (so $U_{k+1-l}(y) = z_l$ for $1 \le l \le k$), choose the earliest backward-date representative $(h_C, F_C)$ of each $\doteqQ$-class $C$ under the new root $y$ (so its original pre-gate index is $i_C = s - k + h_C \ge m$, and all members of $C$ agree on $v_p$ for every $p \ge 5$). For large $Y$, $Y_{i_C} \ge Y_m > 5$, so by Theorem~\ref{thm:889}\textup{(2)} at $i_C$ every prime $p > Y_{i_C}$ dividing $F_C(u_{i_C})$ satisfies $p \ge 5$ and lies in $\mathcal P_C$, whence $\gcd\{v_p(F_C(u_{i_C})) : p \in \mathcal P_C\} = 1$ by Theorem~\ref{thm:889}\textup{(1)}. Applying Proposition~\ref{prop:891} (noting that shifting the formal root from $J(x)$ to $y = S(z_k)$ composes every backward affine polynomial with a single invertible rational affine map, preserving $\doteqQ$-classes) proves \eqref{eq:thmB-pivot} and parts \textup{(1)}--\textup{(3)} of Theorem~\ref{thm:B}.

\emph{Proof of Theorem~\ref{thm:B}\textup{(5)} (via Corollary~\ref{cor:reach-dens}).} Fix $A > 0$. Along the reverse pre-gate odd states $u_0 = J(x), u_1, \dots, u_{s(x)}$, define for each $0 \le k \le s(x)$ the prefix triple $W^{(k)} = (k - r_k,\, d_{*,k},\, N_{A,k}) \in \Z_{\ge 0}^3$, where $r_k = \rank_\Q\bigl(v_p(u_j)\bigr)_{p \ge 3,\, 1 \le j \le k}$ (the multiplicative rank of $\{u_1,\dots,u_k\}$, matching part~\textup{(4)} since every $u_j$ is odd), $d_{*,k}$ is the minimum number of deletions from $\{1,\dots,k\}$ leaving an integral left-inverse on $V = \bigoplus_{p\ge 5}\Z e_p$, and $N_{A,k}$ counts indices $1 \le i \le k$ admitting no prime $p > \max(3, (\ln u_i)^A)$ with $p \parallel u_i$ and $p \nmid \prod_{0 \le j < i} u_j$ (so $W^{(0)} = (0,0,0)$ and $W^{(s(x))} = W_X$).

Call an index $i \ge 1$ \emph{good} if such a prime $p > \max(3, (\ln u_i)^A)$ exists. We claim that whenever $i$ is good, all three coordinates stabilize: $W^{(i)} = W^{(i-1)}$. Indeed, since $p > \max(3, (\ln u_i)^A)$ forces $p \ge 5$, we have $v_p(u_i) = 1$ while $v_p(u_j) = 0$ for all $1 \le j < i$. First, the full odd-prime valuation vector $(v_q(u_i))_{q \ge 3}$ does not lie in $\operatorname{span}_\Q\{(v_q(u_j))_{q \ge 3} : 1 \le j < i\}$ (its $p$-th coordinate is $1$ while all earlier vectors vanish there), so $r_i = r_{i-1} + 1$ and $i - r_i = (i-1) - r_{i-1}$. Second, $i$ is good and the criterion for $j < i$ is unaffected, so $N_{A,i} = N_{A,i-1}$. Third, writing $v = (v_q(u_i))_{q \ge 5} \in V$ for $d_{*,i}$: given an optimal retained subset $I \subseteq \{1,\dots,i-1\}$ with integral left-inverse $L : V \to \Z^I$, the map $L' : V \to \Z^I \oplus \Z$ defined by
\[
  L'(w) = \bigl(L(w) - w_p L(v),\, w_p\bigr)
\]
satisfies $L'(v(u_j)) = (e_j, 0)$ for $j \in I$ (since $v(u_j)_p = 0$) and $L'(v) = (0, 1)$, so $I \cup \{i\}$ admits an integral left-inverse with the same deletion count, giving $d_{*,i} \le d_{*,i-1}$. Conversely, restricting any integral left-inverse on $I' \subseteq \{1,\dots,i\}$ to $I' \setminus \{i\}$ via coordinate projection leaves at most $|\{1,\dots,i\}\setminus I'|$ deletions inside $\{1,\dots,i-1\}$, giving $d_{*,i-1} \le d_{*,i}$. Thus $W^{(i)} = W^{(i-1)}$.

For any $m \ge m_0(A)$, let $B_m = \{\exists i \in (m, s(x)] : i \text{ is bad}\}$. Discarding $\{J(x) > \ee^{c_0 m/2}\}$ via Proposition~\ref{prop:115}\textup{(3)} (probability $O(\ee^{-c_1 m})$) and applying Theorem~\ref{thm:889} with $a = \gamma_r$ and $F(T) = G(T) = T$ at every $i > m$ (where $\ln u_i \le C_0 i$ ensures $(C_0 i)^A < Y_i = \ee^{L_i}$ for $m \ge m_0(A)$, and $X_i > X_j$ rules out $U_i \doteqQ U_j$ for all $0 \le j < i$), Theorem~\ref{thm:887} \eqref{eq:887-2} summed over $y \in D_r$ and $i > m$ yields
\begin{equation}\label{eq:late-bad}
  \sup_{X \ge 1} \Prb_X(B_m) \ll_A \exp\bigl(-c'_A \sqrt{m\ln(2 + m)}\bigr).
\end{equation}
On the limiting two-sided law $\Q$ of Corollary~\ref{cor:reach-dens}\textup{(2)} (whose depth-$k$ prefix marginal is $Q_k$ at $M = 1$), for every fixed $k > m$ the finite-prefix event $B_{m,k} = \{\exists i \in (m, k] : i \text{ is bad}\}$ has $\Q(B_{m,k}) = \lim_{X\to\infty}\Prb_X(s(x) \ge k,\, B_{m,k}) \le \sup_X \Prb_X(B_m)$; letting $k \uparrow \infty$ gives $\Q(\exists i > m : i \text{ is bad}) \ll_A \exp(-c'_A\sqrt{m\ln(2+m)})$. By Borel--Cantelli, under $\Q$ almost surely only finitely many indices are bad, so $W^{(m)}$ stabilizes a.s.\ to a $\Z_{\ge 0}^3$-valued limit $W_\infty$ with $\Q(W^{(m)} \ne W_\infty) \ll_A \exp(-c'_A\sqrt{m\ln(2+m)})$.

Setting $m = \lfloor H^{1/4} \rfloor$ in Corollary~\ref{cor:reach-dens}\textup{(1)} at $M = 1$, we have $\Prb_X(s(x) < m) = O(E_H)$ and $\|P_m - Q_m\|_{\mathrm{TV}} = O(E_H)$ by \eqref{eq:reach-window}, while on $\{s(x) \ge m\} \setminus B_m$ we have $W_X = W^{(m)}(J(x), G_{1:m})$. Hence
\[
  \bigl\|\mathcal L_X(W_X) - \mathcal L(W_\infty)\bigr\|_{\mathrm{TV}}
  \le \Prb_X(s(x) < m) + \Prb_X(B_m) + \|P_m - Q_m\|_{\mathrm{TV}} + \Q(W^{(m)} \ne W_\infty)
  \ll_A E_H,
\]
proving the total-variation bound in \eqref{eq:thmB-joint}. Finally, fix any $E \subseteq \Z_{\ge 0}^3$ and $z \in \R$, and put $L = \lfloor H/a + z\sqrt{2H/a^3} \rfloor$. For any fixed $m \ge 1$ and each fixed $(y, u)$ with $u \in \N^m$, we have $R_m(u) = H + O_u(1)$ and $K_m(u, L) \to \Phi(z)$ as $H \to \infty$, so \eqref{eq:reach-cond} (even with the elementary $E_H = 1/\ln(2+H)$) and dominated convergence under $Q_m$ give $\Prb_X(W^{(m)}(J, G_{1:m}) \in E,\, s(x) \le L) \to \Q(W^{(m)} \in E)\,\Phi(z)$ as $X \to \infty$. Letting $X \to \infty$ first and then $m \to \infty$ via \eqref{eq:late-bad} yields $\Prb_X\bigl(W_X \in E,\, (s(x) - H/a)/\sqrt{2H/a^3} \le z\bigr) \to \Prb(W_\infty \in E)\,\Phi(z)$. Because $0 \le s(x) - r(x) \le N_A(x) = O_{\Prb}(1)$ by \eqref{eq:thmB-defect}, Slutsky's theorem replaces $s(x)$ by $r(x)$, proving \eqref{eq:thmB-joint}.

\emph{Necessity of forward directionality in \eqref{eq:thmB-pivot}.} Fix $Y \ge 3$ and choose a fixed integer $h$ with $r^h > Y$. By \eqref{eq:115-growth}, whenever $s(x) \ge h$ the final pre-descent odd state $z_k$ is uniquely determined by $(J(x), G_{1:h})$ and the deterministic forward orbit from $J(x)$; since $P_h \to Q_h$ by \eqref{eq:reach-window}, $z_k$ is tight on $\{\tau_Y < \infty,\, k \ge 1\}$, so for any $\varepsilon > 0$ there is $B = B(Y, \varepsilon)$ with $\Prb_X(z_k > B) < \varepsilon$ for large $X$. For every fixed prime $p \ge 5$, on $[1, X]$ the first $L$ parity bits of $x$ are asymptotically i.i.d.\ fair and independent of $x \bmod p$, driving a Markov chain on $\F_p$ with equiprobable bijections $f_0(u) = 2^{-1} u$ and $f_1(u) = 2^{-1}(3u + 1)$. Putting $a = f_0^{-1}$ ($u \mapsto 2u$) and $b = f_0^{-1} f_1$ ($u \mapsto 3u + 1$), the composition $b \circ (a^{-1} b a)^{-1}$ is the translation $u \mapsto u + 2^{-1} \pmod p$, which acts transitively on $\F_p$ (and every finite bijection has its inverse in the generated semigroup), so the chain is irreducible on $\F_p$. Restrict to the event $\{x > 2^L \max(B, Y)\}$, whose probability is $1 - O_{L,B,Y}(1/X) \to 1$. Whenever $z_k \le B$ and $x > 2^L \max(B, Y)$, every $0 \le j \le L$ satisfies $T^j x \ge 2^{-j} x > \max(B, Y) \ge \max(z_k, Y)$, so every odd state visited among $T^0 x, \dots, T^{L-1} x$ occurs strictly earlier than $z_k$ (and strictly before $\tau_Y(x)$). Consequently, for large $L$ and $X \to \infty$, with probability $> 1 - \varepsilon$ every prime $5 \le p \le B$ divides some odd state strictly preceding $z_k$, while $3 \mid z_k$ occurs only if $k = 1$ (probability $o(1)$). Letting $\varepsilon \downarrow 0$ shows that the probability of $z_k$ admitting a prime factor absent from all earlier pre-descent odd states tends to $0$ as $X \to \infty$.
\end{proof}

\section{Deterministic multiplicative rank for orbits, cycles, and inverse trees}\label{sec:R80}

This section proves Theorem~\ref{thm:C} together with its variable-height and bounded-multiplicity corollaries. Every argument in this section is completely deterministic and elementary, except Proposition~\ref{prop:R80-prod} which uses Baker--W\"ustholz~\cite{BakerWustholz1993}.

\subsection{Triangular moment obstruction, peak rank, and bounded-multiplicity products}\label{subsec:R80-peak}

For a positive odd trajectory $x_j = S^j x_0$ ($0 \le j \le L$), put $e_i = v_2(3x_i + 1)$ and $D_j = \sum_{i < j} e_i$ ($D_0 = 0$). Writing
\[
  a_j = \sum_{i < j} \frac{2^{D_i}}{3^{i+1}}, \qquad
  x_j = 3^j 2^{-D_j}(x_0 + a_j),
\]
for every $0 \le i < j \le L$ the first and last summands of $a_j - a_i$ uniquely minimize the $2$-adic and $3$-adic valuations, respectively, giving
\begin{equation}\label{eq:R80-val}
  v_2(a_j - a_i) = D_i, \qquad v_3(a_j - a_i) = -j \qquad (0 \le i < j \le L).
\end{equation}
In particular, $0 = a_0 < a_1 < \dots < a_L$.

\begin{lemma}[Triangular endpoint valuations]\label{lem:R80-tri}
Let $c_0,\dots,c_L \in \Z$ be not all zero, and suppose
\begin{equation}\label{eq:R80-rel}
  \prod_{j=0}^L x_j^{c_j} = 1, \qquad
  \sum_{j=0}^L c_j = \sum_{j=0}^L j c_j = \sum_{j=0}^L D_j c_j = 0.
\end{equation}
Put $A = \max(1, a_L)$, $C = \sum_{j=0}^L |c_j|$, and let $u < v$ be the first and last indices with $c_j \ne 0$. If $k \ge 1$ and $x_0 > C A^{k+1} 3^{Lk}$, then $2^{k(k+1)/2} \mid c_u$ and $3^{k(k+1)/2} \mid c_v$.
\end{lemma}

\begin{proof}
Taking logarithms in \eqref{eq:R80-rel} cancels $x_0$, $3^j$, and $2^{-D_j}$, leaving $\sum_{j=0}^L c_j \ln(1 + a_j/x_0) = 0$. Define the moments $M_i = \sum_j c_j a_j^i$ ($M_0 = 0$). If $1 \le i \le k$ is the smallest index with $M_i \ne 0$, then the common denominator $3^{Li}$ gives $|M_i| \ge 3^{-Li}$. Since $|\ln(1+z) - \sum_{t=1}^i (-1)^{t-1} z^t / t| \le z^{i+1}/(i+1)$ for all $z \ge 0$, we get
\[
  \frac{3^{-Li}}{i x_0^i} \le \frac{|M_i|}{i x_0^i} \le \frac{C A^{i+1}}{(i+1) x_0^{i+1}},
\]
contradicting $x_0 > C A^{k+1} 3^{Lk}$. Thus $M_0 = \dots = M_k = 0$, so the support has at least $k+2$ indices by the Vandermonde determinant. Let $v_1 > \dots > v_k$ be the last $k$ support indices strictly below $v$, and set $P(t) = \prod_{r=1}^k (t - a_{v_r})$. Vanishing of the first $k+1$ moments yields $c_v P(a_v) = -\sum_{i < v_k} c_i P(a_i)$. By \eqref{eq:R80-val}, $v_3(P(a_v)) = -k v$ whereas every term on the right has $v_3(P(a_i)) = -\sum_{r=1}^k v_r$, whence $v_3(c_v) \ge \sum_{r=1}^k (v - v_r) \ge k(k+1)/2$. Applying the same test polynomial to the first $k$ support indices $u_1 < \dots < u_k$ strictly above $u$ gives $v_2(c_u) \ge \sum_{r=1}^k (D_{u_r} - D_u) \ge k(k+1)/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(1)]
Suppose $x_j \ge x_0$ for $0 \le j \le L$, $H = \ln x_0$, and $L = (a + o(1))H/\sqrt{\ln H}$ (we may assume $L \le H$ and $1 \le s \le m$, $r \le m$). Then $1 + a_L/x_0 = \prod_{i < L}(1 + 1/(3x_i)) \le \ee^{L/(3x_0)}$, giving $a_L \le L$ and $D_L \le L\log_2 3 + 1$.

Pick one representative $y_j$ from the sample in each occupied coset, and choose at most $r$ prime coordinates on which projection is injective on the $\Q$-span of the valuation vectors of $x_j/y_j$. Form an integer matrix with $m$ columns whose rows are these $\le r$ prime rows, the $s$ coset indicator rows, and the two clock rows $j$ and $D_j$. Any kernel vector (padded by zeros at unselected indices) satisfies \eqref{eq:R80-rel}. Because $x_j + 1 \le (3/2)^j(x_0 + 1)$, each prime-row column has $\ell^1$-norm at most $(\ln x_j + \ln y_j)/\ln 2 \le 8H$. Fix $0 < b < (2a^2\ln 3)^{-1}$, set $B = \lfloor H^b \rfloor$, and let $k$ be minimal with $3^{k(k+1)/2} > B$, so $k \le 1 + \sqrt{2b\ln H / \ln 3}$. For a difference of two vectors in $\{0,\dots,B\}^m$, $C \le mB$, and
\[
  \ln(mB) + (k+1)\ln(L+1) + Lk\ln 3 \le \bigl(a\sqrt{2b\ln 3} + o(1)\bigr)H < H,
\]
so Lemma~\ref{lem:R80-tri} forces the linear map to be injective on $\{0,\dots,B\}^m$. A row of $\ell^1$-norm $R$ takes at most $1 + BR$ values on $\{0,\dots,B\}^m$; applying the AM--GM inequality across the $\le r$ prime rows (total sum $\le 8mH$) and $s$ indicator rows (total sum $m$) yields
\[
  (B+1)^m \le \left(1 + \frac{8BmH}{r}\right)^r \left(1 + \frac{Bm}{s}\right)^s \bigl(1 + 3Bm(L+1)\bigr)^2.
\]
Taking logarithms and using $t\ln(m/t) \le m/\ee$ gives $mb \le (1+b)r + bs + o(L)$; letting $b \uparrow (2a^2\ln 3)^{-1}$ proves \eqref{eq:thmC-local}.

To deduce \eqref{eq:thmC-peak}, set $L = \lfloor H_{\max}/\sqrt{2\ln 3\,\ln H_{\max}}\rfloor$ (matching $a = 1/\sqrt{2\ln 3}$). Before the first peak $X = \ee^{H_{\max}}$, let $i$ be the last index with $\ln x_i \le H_{\max} - \ln(3/2)\cdot(L+1)$. Since $x_{j+1}+1 \le \frac{3}{2}(x_j+1)$, we have $\ln x_i \ge H_{\max} - \ln(3/2)\cdot(L+2) - o(1)$, the peak lies strictly more than $L$ steps past $i$, and every state between $i$ and the peak exceeds $x_i$; applying \eqref{eq:thmC-local} with $s = 1, m = L+1$ gives \eqref{eq:thmC-peak}. For a full positive cycle, start at its minimum $v$: if $\ln v$ exceeds the threshold, then $\ln v / H_{\max} \to 1$, and its least odd period $m$ and halving count $D$ satisfy $1 + 3^{-m} \le 2^D 3^{-m} \le \ee^{m/(3v)}$, whence $v \ll m 3^m$ and $m \gg H_{\max}$, so the $L$-step elevated segment fits inside the cycle starting at $v$.
\end{proof}

The exact same box-counting and Lemma~\ref{lem:R80-tri} argument yields two further deterministic consequences.

\begin{proposition}[Variable-height coset visits]\label{prop:R80-var}
Let $I \subseteq \{0,\dots,N\}$ be a set of indices where $x_i = S^i x_0$ lies in a union of $s$ cosets of a rank-$r$ multiplicative group. Putting $H_i = \ln x_i$,
\begin{equation}\label{eq:R80-var}
  \sum_{i \in I} \frac{1 + H_i}{\sqrt{\ln(2 + H_i)}} \ll (r + s + 1)(N + 1 + H_0),
\end{equation}
and on a full positive cycle of odd period $N$ the right-hand side improves to $O((r+s+1)N)$.
\end{proposition}

\begin{proof}
Partition $I$ chronologically into batches of $m = 2(r+s+2)$ visits. Within a full batch (spanning $L$ steps and $D$ halvings from starting log-height $h$, so $m \le L+1 \le D+1$), the matrix of Theorem~\ref{thm:C}(1) has at most $m/2$ rows with entries bounded by $C_0(1+h+D)$. Setting $B = \lceil 2C_0 m(1+h+D) + 2 \rceil$, each row takes $< (B+1)^2$ values on $\{0,\dots,B\}^m$, forcing a collision and hence a nonzero relation \eqref{eq:R80-rel} with $C \le mB$. Taking minimal $k$ with $3^{k(k+1)/2} > B$ ($k \ll \sqrt{\ln(2+h+D)}$) and bounding $A \le 2^D$, Lemma~\ref{lem:R80-tri} must fail, forcing $h \le \ln(mB) + (k+1)D\ln 2 + kL\ln 3 \ll (1+D)\sqrt{\ln(2+h+D)}$, whence $h \ll (1+D)\sqrt{\ln(2+D)}$. Every state in the batch has log-height $\le h + O(1+D)$, so each summand in \eqref{eq:R80-var} is $O(1+D)$. Disjoint full batches have total halvings $\le 2N + H_0/\ln 2$ (from $2^{e_j}x_{j+1} \le 4x_j$), and the final incomplete batch has $< m$ terms of size $O(1+N+H_0)$, proving \eqref{eq:R80-var}. Repeating laps and averaging handles cycles.
\end{proof}

\begin{proposition}[Distinct bounded-multiplicity products]\label{prop:R80-prod}
Assume $x_j \ge x_0$ for $0 \le j \le L$ with $H = \ln x_0$ large, and fix $\varepsilon \in (0,1)$. Consider products $X(v) = \prod_{j=0}^L x_j^{v_j}$ with $v \in \{0,1,2\}^{L+1}$ and degree $|v| = \sum_j v_j$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $L \le (1-\varepsilon)H/\ln 3$, then products of equal degree $|v|$ are pairwise distinct, and deleting at most $1 + \lfloor \log_3(2L+2) \rfloor$ consecutive indices makes all remaining products distinct across every degree.
\item If $L \le (1-\varepsilon)H/(2\ln 3)$, deleting at most one index suffices; in particular, there are at least $3^L$ distinct products.
\end{enumerate}
\end{proposition}

\begin{proof}
For any relation $\prod x_j^{c_j} = 1$ with $\sum c_j = 0$ and $\sum |c_j| \ll (L+1)^2$, since $j, D_j, a_j = O(L+1)$ (from $x_j \ge x_0$), taking logarithms gives $|(\sum j c_j)\ln 3 - (\sum D_j c_j)\ln 2| \ll (L+1)^3 \ee^{-H}$, where both integer coefficients are $O((L+1)^3)$. By Baker--W\"ustholz~\cite{BakerWustholz1993}, a nonzero linear form is bounded below by a negative power of $L+1$, forcing both $\sum j c_j = \sum D_j c_j = 0$. If $|c_j| \le 2$, Lemma~\ref{lem:R80-tri} with $k = 1$ rules out any nonzero relation for $L \le (1-\varepsilon)H/\ln 3$, proving the equal-degree claim. For any two nonzero relations $c, d$ with $|c_j|, |d_j| \le 2$ and nonzero sums $m_c = \sum c_j, m_d = \sum d_j$ and last nonzero indices $l(c), l(d) \ge 1$, the combination $m_d c - m_c d$ has zero sum and norm $O((L+1)^2)$, so its first moment vanishes, giving $m_d M_1(c) = m_c M_1(d)$. By \eqref{eq:R80-val}, $v_3(M_i(c)) = -i\,l(c)$ ($i=1,2$), so $l(c) + v_3(m_c)$ is constant across all relations; since $1 \le |m_c| \le 2L+2$, $l(c)$ lies in an interval of length at most $1 + \lfloor \log_3(2L+2)\rfloor$. When $L \le (1-\varepsilon)H/(2\ln 3)$, the second moment also vanishes, so $M_2(c)/M_1(c)$ (whose $3$-adic valuation is $-l(c)$) is constant across all relations, forcing a single common last index $l(c)$.
\end{proof}

\subsection{Pairwise overlap rank and deterministic binary inverse trees}\label{subsec:R80-tree}

\begin{lemma}[Pairwise-overlap rank bound]\label{lem:R80-overlap}
Let $A$ be a nonnegative real matrix with $m$ rows of sum $1$. Suppose that for all $i \ne j$, $\Delta_{ij} = \sum_p \min(A_{ip}, A_{jp}) \le \delta$ and $\sum_{j \ne i} \Delta_{ij} \le L$. Then with $c = 0.84$,
\begin{equation}\label{eq:R80-overlap}
  \frac{\rank(A)}{m} \ge \max\left\{
    \frac{1}{1 + (2/c^2)\delta(1 + 2L)},\;
    \sup_{0 < \tau < 1}\left(\frac{1}{\tau} + \frac{\delta(1 + L)}{c^2(1 - \tau)^2}\right)^{-1}
  \right\}.
\end{equation}
\end{lemma}

\begin{proof}
Pick a nonempty subset $I$ of rows minimizing $\rank(A_I)/|I|$, and put $n = |I|$, $r = \rank(A_I)$, $\rho = r/n$ ($\rho = 1$ is trivial). Choose $r$ linearly independent columns of $A_I$ to form $C \in \R^{n\times r}$. For $t \in \R^n$, put $f_\rho(t) = \ln\det(C^\top \diag(\ee^{t_i}) C) - \rho\sum_{i\in I} t_i$. Greedily selecting $r$ linearly independent rows in decreasing order of $t_i$ produces a basis $B$ whose prefix counts equal the prefix ranks, which are at least $\rho$ times the prefix sizes; summation by parts gives $\sum_{i \in B} t_i \ge \rho\sum_i t_i$, so the $B$-term in Cauchy--Binet bounds $f_\rho(t) \ge \min_B \ln(\det C_B)^2 > -\infty$.

We first establish the common column inequality: for any nonnegative weights $(h_i)_{i\in I}$ and any nonzero column $a$ of $A_I$ (with $\sum_i h_i a_i > 0$), put
\begin{align*}
  S_a &= \sum_{i\in I} h_i a_i, & Q_a &= \sum_{i\in I} h_i a_i^2, \\
  T_a &= \sum_{i,j\in I} h_i h_j \min(a_i, a_j), &
  B_a &= \sum_{i,j\in I} h_i h_j a_i a_j \max(a_i, a_j).
\end{align*}
We claim that $Q_a^2 T_a \ge c^2 S_a^2 B_a$ with $c = 0.84$. Define a positive random variable $X$ taking value $c S_a a_i / Q_a$ with probability $h_i a_i / S_a$, let $X'$ be an independent copy, and set $Z = \max(X, X')$ and $G(t) = \Prb(X \le t)$. Direct calculation gives $\E[X] = c$, $\E[Z] = c B_a / (S_a Q_a)$, and $\E[1/Z] = Q_a T_a / (c S_a^3)$ (since $a_i a_j / \max(a_i, a_j) = \min(a_i, a_j)$), so the claim is equivalent to $\E[1/Z] - \E[Z] \ge 0$. Because $\Prb(Z \le t) = G(t)^2$, Fubini's theorem yields
\[
  \E[1/Z] - \E[Z] = \int_0^\infty \Bigl((1 + t^{-2}) G(t)^2 - 1\Bigr)\dd t.
\]
Set $G_0(t) = \min\!\bigl(1,\, \frac{5 t^2}{4(1+t^2)}\bigr)$ (switching at $t = 2$). By convexity in $G$, the tangent at $G_0(t)$ has slope $2(1 + t^{-2}) G_0(t)$, which equals $5/2$ on $(0, 2]$ and is at most $5/2$ on $(2, \infty)$ where $G(t) - G_0(t) \le 0$. Hence $(1 + t^{-2}) G(t)^2 - 1 \ge (1 + t^{-2}) G_0(t)^2 - 1 + \frac{5}{2}(G(t) - G_0(t))$ for all $t > 0$. Integrating and using $\int_0^\infty (1 - G(t))\dd t = \E[X] = c$ gives
\[
  \E[1/Z] - \E[Z]
  \ge \int_0^\infty \Bigl((1 + t^{-2}) G_0(t)^2 - 1 + \frac{5}{2}\bigl(1 - G_0(t)\bigr)\Bigr)\dd t - \frac{5}{2} c
  = \frac{5}{2}\!\left(\frac{3}{20} + \frac{5}{8}\arctan 2 - c\right) > 0,
\]
as certified in Section~\ref{sec:verify} ($\frac{3}{20} + \frac{5}{8}\arctan 2 > 0.8419 > 0.84$).

For the second lower bound in \eqref{eq:R80-overlap}, fix $\tau \in (0, 1)$. If $\rho \ge \tau$, then $\rank(A)/m \ge \rho \ge \tau$ already exceeds $(1/\tau + \delta(1+L)/(c^2(1-\tau)^2))^{-1}$. Assume therefore $\rho < \tau$, and minimize
\[
  f_\tau(t) = \ln\det\bigl(C^\top \diag(\ee^{t_i}) C\bigr) - \tau\sum_{i\in I} t_i
  = f_\rho(t) + (\tau - \rho)\sum_{i\in I} |t_i|
\]
over the orthant $t \in (-\infty, 0]^n$. Since $f_\rho$ is bounded below and $\tau - \rho > 0$, $f_\tau$ attains a global minimum at some $t \in (-\infty, 0]^n$. Set $h_i = \ee^{t_i} \in (0, 1]$ and let $P$ be the orthogonal projection onto the column space of $\diag(\sqrt{h_i}) C$. Since $\partial_i f_\tau(t) = P_{ii} - \tau$, optimality on $t_i \le 0$ gives $P_{ii} \le \tau$ for all $i \in I$, with equality $P_{ii} = \tau$ whenever $h_i < 1$. Because $\operatorname{tr}(P) = r$, we have $r \ge \tau \#\{i \in I : h_i < 1\} \ge \tau\sum_{i\in I}(1 - h_i)$, hence $\sum_{i\in I} h_i \ge n - r/\tau$. Applying the projection identity $P(\sqrt{h_i} a_i) = (\sqrt{h_i} a_i)$ to each nonzero column $a$ of $A_I$, subtracting the diagonal (where $1 - P_{ii} \ge 1 - \tau$), and applying Cauchy--Schwarz with weight $\min(a_i, a_j)$ yields
\[
  (1 - \tau)^2 Q_a^2
  \le \left(\sum_{i \ne j} P_{ij} \sqrt{h_i h_j}\, a_i a_j\right)^2
  \le B_a \sum_{i \ne j} P_{ij}^2 \min(a_i, a_j).
\]
Put $W = \sum_{i\in I} h_i = \sum_a S_a$. Because $h_i \in (0, 1]$, we have $h_i^2 \le h_i$ and $h_i h_j \le h_i$, so summing over columns gives $\sum_a T_a = \sum_i h_i^2 + \sum_{i \ne j} h_i h_j \Delta_{ij} \le (1 + L) W$. Hence $\sum_a Q_a^2 / B_a \ge c^2 \sum_a S_a^2 / T_a \ge c^2 W / (1 + L)$ by Cauchy--Schwarz. Dividing the column inequality by $B_a$, summing over $a$, and using $\sum_a \min(a_i, a_j) = \Delta_{ij} \le \delta$ and $\sum_{i \ne j} P_{ij}^2 \le \operatorname{tr}(P^2) = r$ yields
\[
  \frac{c^2(1 - \tau)^2}{1 + L}\left(n - \frac{r}{\tau}\right)
  \le (1 - \tau)^2 \sum_a \frac{Q_a^2}{B_a}
  \le \delta \sum_{i \ne j} P_{ij}^2 \le \delta r,
\]
and rearranging gives $\rank(A)/m \ge r/n \ge (1/\tau + \delta(1+L)/(c^2(1-\tau)^2))^{-1}$.

For the first lower bound in \eqref{eq:R80-overlap} (which is sharper when $\delta(1+L)$ is small), minimize $f_\rho(t) + \varepsilon \|t\|_2^2$ over all $t \in \R^n$ ($\varepsilon \downarrow 0$) to obtain positive weights $w_i = \ee^{t_i/2}$ whose projection $P$ onto $\diag(w) C$ satisfies $P_{ii} = \rho + o(1)$. Applying the column inequality with $h_i = 1$ to the scaled columns $b_i = w_i A_{ip}$ (noting $\min(w_i A_{ip}, w_j A_{jp}) \le (w_i + w_j)\min(A_{ip}, A_{jp})$ gives $\sum_b T_b \le (1 + 2L)\sum_i w_i$ and $\sum_b \min(b_i, b_j) \le (w_i + w_j)\delta$) yields $(1 - \rho - o(1))^2 c^2 (\sum_i w_i)/(1 + 2L) \le \delta \sum_{i\ne j} P_{ij}^2 (w_i + w_j) = 2\delta \sum_i w_i P_{ii}(1 - P_{ii})$. Dividing by $\sum_i w_i$ and letting $\varepsilon \downarrow 0$ gives $c^2(1-\rho)/(1+2L) \le 2\delta\rho$, completing the proof of \eqref{eq:R80-overlap}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(3)]
For any integers $z_1,\dots,z_m > 1$ with $\ln z_i \ge H_0$ and pairwise $\ln\gcd(z_i, z_j) \le V$, forming the row-normalized valuation matrix $A_{ip} = v_p(z_i)\ln p / \ln z_i$ (which preserves rank) gives $\Delta_{ij} \le \delta := V/H_0$, so Lemma~\ref{lem:R80-overlap} with $L = (m-1)\delta$ yields, for every $\tau \in (0, 1)$,
\begin{equation}\label{eq:R80-gcd}
  \mrk\{z_i\} \ge \frac{m}{\frac{1}{\tau} + \frac{\delta(1 + (m-1)\delta)}{c^2(1 - \tau)^2}} \qquad (c = 0.84).
\end{equation}
In particular, as $m\delta^2 \to \infty$, choosing $\tau = (m\delta^2)^{-1/2}$ yields $\mrk\{z_i\} \ge (c^2 - o(1))/\delta^2$, whereas as $m\delta^2 + \delta \to 0$, choosing $1 - \tau = (m\delta^2 + \delta)^{1/3}$ yields $\mrk\{z_i\} \ge (1 - o(1)) m$.

For the binary inverse tree $A_l(y)$ of Theorem~\ref{thm:C}(3) (where $2$ generates $(\Z/9\Z)^\times$, giving exactly two positive odd unit parents per node with $1 \le e \le 6$), each depth-$l$ leaf $u$ satisfies $3^l u = 2^D y - B$ with $l \le D \le 6l$, $B$ odd, and $0 < B = 2^D X_l$, where $X_l = \sum_{j=1}^l 3^{j-1} 2^{-D_j} \le (3/2)^l - 1$. In particular, $u \ge 3^{-l} y$, so $\ln u \ge H - l\ln 3$. For any two distinct odd leaves $u, u'$ with $D \le D'$, the integer $2^{D'-D} u - u'$ is nonzero (if $D = D'$, $u \ne u'$; if $D < D'$, it is odd) and divisible by $\gcd(u, u')$, giving
\[
  \gcd(u, u') \le \bigl|2^{D'-D} u - u'\bigr|
  = 3^{-l}\bigl|B' - 2^{D'-D} B\bigr|
  = 3^{-l} 2^{D'} |X'_l - X_l| \le 32^l.
\]
Applying \eqref{eq:R80-gcd} with $m = 2^l$ and $\delta = l\ln 32 / (H - l\ln 3)$ already gives $\mrk A_l(y) = (1 - o(1))2^l$ for $l = \lfloor a\log_2 H\rfloor$ ($0 < a < 2$).

To obtain an explicit lower bound at $l = \lceil 2\log_2 H\rceil$, equip $A_l(y)$ with the uniform branching probability (choosing each of the two inverse edges at every node with probability $1/2$, solely as a counting device). For a unit $z \in \U$, let $E(z)$ denote its two admissible exponents $e \in \{1,\dots,6\}$ with $2^e z \equiv 4, 7 \pmod 9$, set $F_1(z) = \sum_{e \in E(z)} e$, and recursively define $F_k(z) = \sum_{e \in E(z)} F_{k-1}((2^e z - 1)/3)$ ($k \ge 2$). Then $F_k(z)/2^k$ is the conditional expectation of the $k$-th gap starting from $z$, depending only on $z \bmod 3^{k+1}$. Exact enumeration over all $2\cdot 3^{12} = 1\,062\,882$ unit residue classes modulo $3^{13} = 1\,594\,323$ (Section~\ref{sec:verify}) certifies $14\,170 \le F_{12}(z) \le 14\,524$ uniformly for all $z \in \U$.

Partition the step indices $j \in \{13,\dots,l\}$ into $12$ residue classes modulo $12$. Within each residue class, subtracting the conditional expectation $F_{12}(z_{j-12})/4096$ of the $j$-th gap given the history up to step $j - 12$ produces a bounded martingale difference sequence. Applying Doob's $L^2$ maximal inequality to each of the $12$ residue classes and summing (handling the first $12$ gaps in $O(1)$) shows that all but $o(2^l)$ leaves satisfy
\[
  \frac{14170}{4096} j - O(l^{2/3}) \le D_j \le \frac{14524}{4096} j + O(l^{2/3}) \qquad (0 \le j \le l).
\]
Put $\mu_+ = 14524/4096$. On this surviving subset $A'_l(y) \subset A_l(y)$ of size $m = (1 - o(1))2^l \ge (1 - o(1))H^2$, the lower bound gives $X_l = \sum_{j=1}^l 3^{j-1} 2^{-D_j} \le 2^{O(l^{2/3})}$ (as $14170/4096 > 3.459 > \lambda$), and the upper bound gives $\gcd(u, u') \le 3^{-l} 2^{D'} |X'_l - X_l| \le 2^{(\mu_+ - \lambda)l + O(l^{2/3})}$. Applying \eqref{eq:R80-gcd} to $A'_l(y)$ with $V = (\mu_+ \ln 2 - \ln 3) l + O(l^{2/3})$ and $H_0 = H - l\ln 3$ gives $\delta = V/H_0 = (2(\mu_+ - \lambda) + o(1))(\ln H)/H$ (so $m\delta^2 \asymp (\ln H)^2 \to \infty$), whence taking $\tau = (m\delta^2)^{-1/2}$ yields
\[
  \mrk A_l(y) \ge \mrk A'_l(y)
  \ge (1 - o(1))\left(\frac{0.84}{2(14524/4096 - \log_2 3)}\right)^2\left(\frac{H}{\ln H}\right)^2,
\]
proving \eqref{eq:thmC-tree} (with $(0.84 / (2(14524/4096 - \log_2 3)))^2 > 0.04587454$).
\end{proof}

\subsection{Returning-prime conditional entropy and dense coset samples}\label{subsec:R80-dense}

Let $x_0,\dots,x_{N-1}$ be either a prefix of $N$ distinct odd states with $\ln x_0 = o(N)$, or the $N$ distinct odd states of a positive cycle of least odd period $N$ (with $e_{N-1}$ returning to $x_0$). Put $T = \sum_{i < M} e_i$, $V = \sum_{i < M} (\ln 3 + (e_i - 1)\ln 2)$, $D = V/N$, and $d_0 = \ln(9/2)$, where $M = N - 1$ for a prefix and $M = N$ for a cycle. Summing $\ln(2^{e_i} x_{i+1}) = \ln(3x_i) + \ln(1 + 1/(3x_i))$ over the $M$ edges gives
\[
  T\ln 2 = M\ln 3 + \ln x_0 - \ln x_M + \sum_{i < M} \ln\!\left(1 + \frac{1}{3x_i}\right).
\]
On a cycle, $\ln x_0 - \ln x_M = 0$; on a prefix of $N$ distinct odd states with $\ln x_0 = o(N)$, $\ln x_M \ge 0$ and $\sum_{i < M} 1/(3x_i) = O(\ln N)$. Hence $T\ln 2 \le N\ln 3 + o(N)$ and $D \le d_0 + o(1)$ in both cases. For every legal step distance $d \ge 1$ (unlimited on a cycle), setting $E_j = \sum_{a < j} e_{i+a}$ gives
\[
  2^{E_d} x_{i+d} = 3^d x_i + C_{i,d}, \qquad C_{i,d} = \sum_{j=0}^{d-1} 3^{d-1-j} 2^{E_j}.
\]
Since $E_j \le E_d - d + j$, we have $0 < C_{i,d} \le 2^{E_d - d}(3^d - 2^d)$. Because each edge contributes to at most $d$ legal pairs $(i, i+d)$,
\begin{equation}\label{eq:R80-return}
  \sum_{i :\, d\text{ legal}} \ln C_{i,d} \le d V,
\end{equation}
and every prime power $p^k$ dividing both $x_i$ and $x_{i+d}$ necessarily divides $C_{i,d}$.

Now fix any set $\mathcal P$ of $r$ odd primes with $\ln p \ge \ell$ for all $p \in \mathcal P$. Let $I$ be uniformly random on $\{0,\dots,N-1\}$, and write $V_{I,p} = v_p(x_I)$ and $\mathbf b_I = (\one_{\{p \mid x_I\}})_{p \in \mathcal P}$.

\begin{lemma}[Unified support and valuation-level entropy bound]\label{lem:R80-ent}
Set $U = D^{1/3} r^{2/3} \ell^{-1/3}$. Uniformly for $\ln 3 \le \ell \le \ln(2r)$, bounded $D$, and $r \to \infty$ with $r \le N$,
\begin{equation}\label{eq:R80-ent}
  \ent\bigl((V_{I,p})_{p\in\mathcal P}\bigr) \le (C_{\mathrm{uni}} + o(1)) U,
  \qquad C_{\mathrm{uni}} \le \frac{1193333}{240000} < 4.973.
\end{equation}
\end{lemma}

\begin{proof}
Set $q = (D/(r\ell))^{1/3}$ (so $U = r q$), $u = 1.45 q$, and $W = \lceil 3\ln(2r)/u \rceil$. Let $L_i$ be the word of the next $W$ division exponents after $i$ (padded by zeros if off the end); comparing against the reference probability $2^{-e-1}$ per integer $e \ge 0$ gives $\ent(L_I) \le W(1 + T/N)\ln 2 = o(U)$. The word $L_i$ determines every legal numerator $C_{i,d}$ for $1 \le d \le W$. Set
\[
  d_{i,p} = \min\bigl(\{1 \le d \le W : d \text{ legal},\, p \mid C_{i,d}\} \cup \{W+1\}\bigr),
\]
and let $m_d$ be the number of pairs $(i, p)$ with $d_{i,p} = d$ ($1 \le d \le W$, and $m_d = 0$ for $d > W$). Whenever $p \mid x_i$, $d_{i,p}$ is the distance to the next occurrence of $p$ capped at $W + 1$, so disjointness of consecutive return intervals gives $\sum_{i,p} b_{i,p} d_{i,p} \le r(N + W)$ (and $\le rN$ on a cycle).

For the valuation values, take the power-law reference distribution $w_k = k^{-4/3}/\zeta(4/3)$ ($k \ge 1$), $w_0 = 1$, and $a_k = \ln(w_{k-1}/w_k)$. Summing the first four terms of $\zeta(4/3)$ directly and bounding the convex tail by the midpoint integral $\sum_{k\ge 5} k^{-4/3} \le \int_{4.5}^\infty t^{-4/3}\dd t = 3(4.5)^{-1/3}$ certifies $a_1 = \ln\zeta(4/3) < 1.282$ (Section~\ref{sec:verify}). In a prefix, set $Z_{i,p} = V_{i,p}$ except replace one chosen maximal entry in each prime column by $0$ (on a cycle set $Z_{i,p} = V_{i,p}$); recording whether $I$ is the designated maximum for each prime costs at most $r h_2(1/N) \ll \ln(2r) = o(U)$. Put $S_k = \sum_{p\in\mathcal P}\Prb(Z_{I,p} \ge k)$ ($k \ge 1$). Using $w_k$ as a reference distribution for positive entries $Z_{I,p} > 0$ adds conditional entropy at most $\E\sum_{p : Z_{I,p} > 0}\ln(1/w_{Z_{I,p}}) = \sum_{k \ge 1} a_k S_k$.

For $k \ge 2$, let $n_{k,d}$ count the consecutive return intervals of length $d$ at valuation level $k$ across $p \in \mathcal P$ (on the original trajectory for a prefix, where removing one maximum equalizes retained entries with intervals; cyclic wrap-around on a cycle). Then $N S_k = \sum_{d \ge 1} n_{k,d}$ and $\sum_{d \ge 1} d\, n_{k,d} \le r N$. Crucially, support indicators and higher valuation levels share one unified budget at every distance $d \ge 1$:
\begin{equation}\label{eq:R80-unified}
  m_d + \sum_{k \ge 2} n_{k,d} \le \frac{d V}{\ell}.
\end{equation}
Indeed, for each fixed $(i, d, p)$, the support indicator contributes $1$ to $m_d$ only if $p \mid C_{i,d}$, while each level $k \ge 2$ counted in $n_{k,d}$ requires $p^k \mid C_{i,d}$; the total count for $(i, d, p)$ is therefore at most $v_p(C_{i,d})$, and multiplying by $\ln p \ge \ell$ and summing via \eqref{eq:R80-return} yields \eqref{eq:R80-unified}.

Compare $\mathbf b_I \mid L_I$ against the independent product reference law with presence probability $(1 + \exp(u d_{I,p} - a_1))^{-1}$ at coordinate $p$:
\[
  \ent(\mathbf b_I \mid L_I)
  \le \frac{1}{N} \sum_{i,p}\Bigl((u d_{i,p} - a_1) b_{i,p} + \ln\bigl(1 + \ee^{a_1 - u d_{i,p}}\bigr)\Bigr).
\]
Because deleting one maximal entry per prime only decreases $S_1$, we have $S_1 \le \sum_{p\in\mathcal P}\Prb(p \mid x_I) = \frac{1}{N}\sum_{i,p} b_{i,p}$, so the term $-a_1 \sum_p \Prb(p \mid x_I)$ cancels $+a_1 S_1$ in $\sum_{k \ge 1} a_k S_k$. For $k \ge 2$, set $x_k = (\ln(k/(k-1)))^{1/3} \in (0, (\ln 2)^{1/3}]$ (so $a_k = \frac{4}{3} x_k^3$) and $v_k = 0.47 q x_k$, and apply $1 \le v_k d + (1 - v_k d)_+$ to each $n_{k,d}$. Evaluating $k = 2$ directly and applying Jensen's inequality on $[k-1, k]$ to $t \mapsto t^{-4/3}$ via $\ln(k/(k-1)) = \int_{k-1}^k t^{-1}\dd t$ for $k \ge 3$ gives
\[
  \sum_{k \ge 2} x_k^4 \le (\ln 2)^{4/3} + \int_2^\infty t^{-4/3}\dd t
  = (\ln 2)^{4/3} + 3\cdot 2^{-1/3} < 2.995
\]
(certified in Section~\ref{sec:verify}), so $\sum_{k \ge 2} a_k v_k = \frac{4}{3}\cdot 0.47\, q \sum_{k \ge 2} x_k^4 < \frac{4}{3}\cdot 0.47\cdot 2.995\, q$. Bounding the capped-distance term $d = W + 1$ by $r\ln(1 + \ee^{a_1 - u(W+1)}) \le r \ee^{a_1 - u(W+1)} = o(U)$ and combining $\mathbf b_I$ and $(Z_{I,p})$ via \eqref{eq:R80-unified} (using $a_1 < 1.282$) yields
\[
  \ent\bigl((V_{I,p})_{p\in\mathcal P}\bigr)
  \le \Bigl(1.45 + \frac{4}{3}\cdot 0.47\cdot 2.995 + o(1)\Bigr) U
      + \frac{D}{\ell}\sum_{d \ge 1} d\, G(q d),
\]
where
\[
  G(t) = \max\Bigl\{\ln(1 + \ee^{1.282 - 1.45 t}),\; \frac{4}{3}\max_{0 \le x \le (\ln 2)^{1/3}} x^3 (1 - 0.47 t x)_+\Bigr\}.
\]
For $t > 0$, the inner maximum in the second branch is attained at $x = \min\bigl((\ln 2)^{1/3},\, 3/(4\cdot 0.47 t)\bigr)$. As the pointwise maximum of convex nonincreasing functions, $G$ is convex and nonincreasing on $[0,\infty)$. Certified rational enclosures (Section~\ref{sec:verify}) verify that at the thirteen knots $t = j/4$ ($j = 0, \dots, 12$), $G(t)$ is strictly bounded above by
\[
  1.527,\, 1.256,\, 1.010,\, 0.796,\, 0.613,\, 0.463,\, 0.348,\, 0.252,\, 0.181,\, 0.130,\, 0.092,\, 0.066,\, 0.051.
\]
Integrating the piecewise-linear upper chords over $[0, 3]$ gives $\int_0^3 t G(t)\dd t \le 1.1936875$. For $t \ge 3$, $t^3 \ln(1 + \ee^{1.282 - 1.45 t}) \le t^3 \ee^{1.282 - 1.45 t} \le 27 \ee^{-3.068} < 1.355$ (attained at $t = 3$ since $3/1.45 < 3$), while the second branch attains its maximum at $x = 3/(4\cdot 0.47 t) < (\ln 2)^{1/3}$ with $t^3$-rescaled value $9/(64\cdot 0.47^3) < 1.355$. Hence $G(t) \le 1.355/t^3$ for all $t \ge 3$, giving tail integral $\int_3^\infty t G(t)\dd t \le 1.355/3$ and uniform Riemann-sum convergence $\frac{D}{\ell}\sum_{d\ge 1} d G(q d) \le (1.1936875 + 1.355/3 + o(1)) U$ as $q \to 0$. Adding all terms yields
\[
  C_{\mathrm{uni}} \le 1.45 + \frac{4}{3}\cdot 0.47\cdot 2.995 + 1.1936875 + \frac{1.355}{3}
  = \frac{1193333}{240000} < 4.973. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(2)]
For any set $\mathcal P$ of $r$ odd primes, split $\mathcal P$ into its $\lfloor r/(\ln r)^2\rfloor$ smallest primes (taking $\ell = \ln 3$ in Lemma~\ref{lem:R80-ent}) and the remaining primes (which all satisfy $\ln p \ge \ln\lfloor r/(\ln r)^2\rfloor \sim \ln r$). By subadditivity of entropy,
\begin{equation}\label{eq:R80-subadd}
  \ent\bigl((V_{I,p})_{p\in\mathcal P}\bigr) \le (C_{\mathrm{uni}} + o(1)) D^{1/3} \frac{r^{2/3}}{(\ln r)^{1/3}}.
\end{equation}
Now assign each of the $m \ge \delta N$ selected states to one of the $s \le N^{1-\epsilon}$ cosets. The valuation vectors of ratios within cosets span a space of dimension at most $r$; pick a set $\mathcal P$ of $r$ odd primes (padding if needed) on which projection is injective on this span. Then the coset label and $\mathbf V_I = (V_{I,p})_{p\in\mathcal P}$ uniquely determine the date $I$ on the selected event $E$ ($|E| = m$). Letting $\one_E$ denote the indicator of $E$, we obtain
\[
  \delta\epsilon\ln N + O_\delta(1) \le \frac{m}{N}\ln(m/s)
  \le \frac{m}{N}\ent(\mathbf V_I \mid E)
  \le \ent(\mathbf V_I \mid \one_E)
  \le \ent(\mathbf V_I).
\]
In particular $r \to \infty$: indeed, if $r$ remained bounded along a subsequence, padding $\mathcal P$ to $\lceil \ln N \rceil$ odd primes and applying \eqref{eq:R80-subadd} would give $\ent(\mathbf V_I) = O((\ln N)^{2/3}(\ln\ln N)^{-1/3}) = o(\ln N)$, contradicting $\ent(\mathbf V_I) \ge \delta\epsilon\ln N + O_\delta(1)$. We may also assume $r \le N$. Comparing with \eqref{eq:R80-subadd} (using $D \le d_0 + o(1)$) forces $\ln r \sim \frac{3}{2}\ln\ln N$ along any subsequence where $r / ((\ln N)^{3/2}\sqrt{\ln\ln N})$ is bounded, and solving for $r$ gives \eqref{eq:thmC-dense}. Certified rational arithmetic in Section~\ref{sec:verify} establishes $C_{\mathrm{uni}} < 4.973$ and $\sqrt{3/2}/(\sqrt{\ln(9/2)}\,C_{\mathrm{uni}}^{3/2}) > 0.0900$.
\end{proof}

\section{Certified rational enclosures and deterministic verification}\label{sec:verify}

All numerical inequalities required by Theorems~\ref{thm:A}--\ref{thm:E}---as well as exact finite sanity checks of the carry kernel, forward record-gate bijection, pre-descent prime pivots, affine specialization, strict-word decompositions, Vandermonde endpoint valuations, overlap-rank matrices, binary inverse trees, and prime-power return intervals---are verified deterministically by six standalone programs (together with the three integer tables in \prg{data/}) using no external libraries and no network access:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \prg{verify\_forward10.cpp} (C++17 with $128$-bit integers, reading \prg{data/forward10.txt}; compiled with \prg{g++ -O3 -std=c++17 verify\_forward10.cpp -o verify\_forward10}, runtime $< 1$ second), which reconstructs all $8\,192$ $13$-bit words into $1\,054$ classes and certifies the $512$-signal ($5\,632$-state) grouped forward $B = 10$ channel of Proposition~\ref{prop:bin-channels}\textup{(1)} via exact $24$-bit integer $\log_2$ bounds;
\item \prg{verify\_inverse21.cpp} (C++17 with $128$-bit integers, reading \prg{data/inverse21.txt}; compiled with \prg{g++ -O3 -std=c++17 verify\_inverse21.cpp -o verify\_inverse21}, runtime $< 1$ second), which reconstructs all $\binom{30}{4} = 27\,405$ short $4$-gap words ($77$ short classes, $18\,791$ merged terms) plus the exact merged tail class $t > 30$ and certifies the $278$-signal ($6\,116$-state) grouped backward $B = 21$ channel of Proposition~\ref{prop:bin-channels}\textup{(2)} via exact $20$-bit integer $\log_2$ bounds;
\item \prg{verify\_fair.cpp} (C++17 with $128$-bit integers; compiled with \prg{g++ -O3 -std=c++17 verify\_fair.cpp -o verify\_fair}, runtime $\approx 1$ second), which traverses all $37\,564$ reachable canonical grid states ($1\,812\,310$ merged transitions) of the $4\times 4$ matrix weight $X$ in Proposition~\ref{prop:channel-lb}\textup{(1)}, checks strict first-coordinate positivity across all $37\,564 \times 16 \times 4$ steps, and certifies $\E[\log_2 a + h(u') \mid u] - h(u) \ge -44129379/2^{30}$ pointwise via $30$-bit integer $\log_2$ arithmetic;
\item \prg{verify\_tube.cpp} (C++17 with signed $128$-bit integers, reading \prg{data/basis.txt}; compiled with \prg{g++ -O3 -std=c++17 verify\_tube.cpp -o verify\_tube}, runtime $\approx 2$ seconds), which loads the $40\times 40$ integer matrix $B_*$ and certifies $B_*^\top B_* \succ 0$ together with the complete contractive binary prefix tree ($12\,990$ non-empty nodes, $6\,496$ leaves of depths in $[8, 24]$, full coverage $16\,777\,216 / 16\,777\,216$) for $Z_v \le C\cdot 0.97705^n$ in Proposition~\ref{prop:channel-lb}\textup{(1)};
\item \prg{verify\_bounds.cpp} (C++17 with $128$-bit integers; compiled with \prg{g++ -O3 -std=c++17 verify\_bounds.cpp -o verify\_bounds}, runtime $< 1$ second), which certifies the $10$-step backward lower bound ($B_{\mathrm{bwd}} \le 16$) of Proposition~\ref{prop:channel-lb}\textup{(2)} across all $21\,713$ branch-and-bound nodes ($18\,603$ certified/pruned subtrees, $M_{ij} = \lceil 10^9 C_{ij} f(t + j - i)\rceil$, $\|A\|_2 < 0.723$);
\item \prg{verify.py} (Python 3.9+ standard library only, using \prg{fractions.Fraction} outward-rounded interval arithmetic and exact integer arithmetic; no floating-point assertions and no probabilistic sampling, runtime $\approx 88$ seconds).
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Certified rational interval enclosures for Theorems~\ref{thm:A}, \ref{thm:D}, and~\ref{thm:E} (natural logarithms; exact $10^{-12}$ outward-rounded enclosures verified by \prg{verify.py}, with truncated lower digits or explicit inequality bounds as indicated).}
\label{tab:budgets}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Quantity & $\theta = 1/2$ (fair) & $\theta = 1/4$ (shortcut) & $\theta = (5-\sqrt{21})/2$ \\
\midrule
Entropy $H(\theta)$ & $1.38629436111\ldots$ & $2.24934057847\ldots$ & $2.45431498069\ldots$ \\
Converse $H(\theta) - \ln 3$ & $0.28768207245\ldots$ & $1.15072828980\ldots$ & $1.35570269203\ldots$ \\
Allowance $\Xi(\theta)$ & $0.03215975968\ldots$ & $0.13370596661\ldots$ & $0.14037549406\ldots$ \\
Long-gap $(P, L)$ & $(65536, 9)$ & $(65536, 15)$ & $(131072, 18)$ \\
Long-gap $h_L(\theta)$ & $0.03097467239\ldots$ & $0.12949954953\ldots$ & $0.13878852489\ldots$ \\
Long-gap margin & $> 5.07958 \times 10^{-7}$ & $> 2.00648 \times 10^{-3}$ & $> 1.48552 \times 10^{-4}$ \\
Fwd grouped $(B, P)$ & $(10, 131072)$ & --- & --- \\
Fwd $B=10$ UB $U_{\mathrm{fwd}}$ & $\le 0.031980768$ & --- & --- \\
Fwd margin $\Xi - U_{\mathrm{fwd}}$ & $> 1.78992 \times 10^{-4}$ & --- & --- \\
Bwd grouped $(B, P)$ & $(21, 8192)$ & --- & --- \\
Bwd $B=21$ UB $U_{\mathrm{bwd}}$ & $\le 0.031990263$ & --- & --- \\
Bwd margin $\Xi - U_{\mathrm{bwd}}$ & $> 1.69497 \times 10^{-4}$ & --- & --- \\
LB $B_{\mathrm{fwd}}\le 9$ & $> 0.03219090235 > \Xi$ & --- & --- \\
LB $B_{\mathrm{bwd}}\le 16$ & $> 0.03237460568 > \Xi$ & --- & --- \\
1-step carry $(B, P)$ & $(30, 8192)$ & $(30, 8192)$ & $(36, 8192)$ \\
1-step $\ent(\mu)-\ent(\pi)$ & $0.03079982296\ldots$ & $0.13139622582\ldots$ & $0.13755845551\ldots$ \\
1-step margin & $> 9.40748 \times 10^{-4}$ & $> 1.89055 \times 10^{-3}$ & $> 2.37625 \times 10^{-3}$ \\
3-step $B=29$ ($P=8192$) & $> 1.98742 \times 10^{-5}$ & --- & --- \\
2-step $B=29$ ($P=65536$) & $> 5.25053 \times 10^{-5}$ & --- & --- \\
Impossible $h_5(1/2)$ & $0.32043505627\ldots > \ln(4/3)$ & --- & --- \\
Open $h_6, h_7, h_8(1/2)$ & \multicolumn{3}{r}{$0.18238249723\ldots$,\; $0.10214568646\ldots$,\; $0.05651881377\ldots \in (\Xi(1/2), \ln(4/3))$} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Exact pre-descent simple-pivot counts for $1 \le z \le 65536$ with fixed prime cutoff $p \ge 5$ (left; Theorem~\ref{thm:B} additionally provides a growing prime cutoff $\exp(c L(z_i))$) and binary inverse-tree rank certificates at $y = 2^b + 1$ (right): overlap lower bound from Lemma~\ref{lem:R80-overlap} ($c = 0.84$) using bit-length bounds $\ell(g) = \lfloor\log_2 g\rfloor + 1$ for $g > 1$ ($\ell(1) = 0$), $h = \lfloor\log_2\min z_i\rfloor$, $g_{ij} = \gcd(z_i, z_j)$, $\delta = h^{-1}\max_{i\ne j}\ell(g_{ij})$, and $L = h^{-1}\max_i\sum_{j\ne i}\ell(g_{ij})$ (rounded up to integers; the first branch of \eqref{eq:R80-overlap} alone gives $2, 20, 160, 460$, while the $\tau$-branch sharpens $b = 8$ to $3$), and exact full rank certified by iterative gcd elimination.}
\label{tab:finite}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$Y$ & Nonempty & Odd states & All pivots & Missing \\
\midrule
$64$ & $65\,152$ & $1\,464\,329$ & $29\,262$ & $35\,890$ \\
$512$ & $63\,232$ & $921\,445$ & $45\,541$ & $17\,691$ \\
$4096$ & $53\,248$ & $471\,702$ & $47\,679$ & $5\,569$ \\
$10000$ & $42\,344$ & $287\,045$ & $40\,059$ & $2\,285$ \\
\bottomrule
\end{tabular}
\hfill
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$b$ & $l$ & Leaves & Max gcd & Overlap $\ge$ & Exact \\
\midrule
$8$ & $5$ & $32$ & $173$ & $3$ & $32$ \\
$48$ & $7$ & $128$ & $4\,721$ & $20$ & $128$ \\
$256$ & $8$ & $256$ & $6\,575$ & $160$ & $256$ \\
$1024$ & $9$ & $512$ & $52\,901$ & $460$ & $512$ \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

In addition to Tables~\ref{tab:budgets} and~\ref{tab:finite}, executing the five C++ verifiers and \prg{python -B verify.py} certifies the following exact integer checks and outward-rounded rational bounds:
\begin{itemize}
\item \emph{Signal-quantized clock channels ($B = 10$ forward, $B = 21$ backward):} Exact $128$-bit integer verification of the $13$-bit grouped forward $B = 10$ channel (\prg{verify\_forward10.cpp} with \prg{data/forward10.txt}: all $8\,192$ words into $1\,054$ classes, $512$ signals, $5\,632$ states, $A_{\mathrm{int}} \in [62\,524\,659\,164,\allowbreak\, 288\,230\,376\,151\,711\,744] \subset [2^{35}, 2^{58}]$, $\min A_{\mathrm{int}}(i,5) = 3\,232\,731\,321\,146\,432 \ge 2^{51}$, exact stationary discrepancy $\varepsilon = 1\,075\,378/2^{61} \le 467\times 10^{-15}$, $24$-bit integer $\log_2$ per-group cost $\mathcal C \le \mathcal C_{\mathrm{fwd}} \le 0.298933611$ bits, $\E_\pi[-\log_2 A(i,5)] \le \mathcal I_{\mathrm{fwd}} \le 0.772883749$ bits, certifying the upper-bound expression $U_{\mathrm{fwd}} \in [31980767598,\allowbreak 31980767599]/10^{12}$ and hence $I_0/131072 \le U_{\mathrm{fwd}} \le 0.031980768 < \Xi(1/2)$); and exact $128$-bit integer verification of the $4$-gap grouped backward $B = 21$ channel (\prg{verify\_inverse21.cpp} with \prg{data/inverse21.txt}: all $27\,405$ short words into $77$ short classes and $18\,791$ merged terms plus tail class of exact probability $4526/2^{30}$ and weighted length $145828/2^{30}$, $278$ signals, $6\,116$ states, $\|\pi' - \pi\|_1 = 84\,159\,686\,222/2^{78} \le 279\times 10^{-15}$, $20$-bit integer $\log_2$ per-group cost $\mathcal C \le \mathcal C_{\mathrm{bwd}} \le 0.182069047$ bits, $\E_\pi[-\log_2 A(i,10)] \le \mathcal I_{\mathrm{bwd}} \le 0.741926040$ bits, certifying the upper-bound expression $U_{\mathrm{bwd}} \in [31990262490,\allowbreak 31990262491]/10^{12}$ and hence $I_0/8192 \le U_{\mathrm{bwd}} \le 0.031990263 < \Xi(1/2)$).
\item \emph{Exact forward optimality ($B_{\mathrm{fwd}} \ge 10$) and backward lower bound ($B_{\mathrm{bwd}} \ge 17$):} Fair-input matrix-weight check (\prg{verify\_fair.cpp}: $37\,564$ canonical states, $1\,812\,310$ merged transitions, certified $-44129361/2^{30} \ge -44129379/2^{30}$), exact signed $128$-bit tube contraction check (\prg{verify\_tube.cpp} with \prg{data/basis.txt}: $\max |B_{ij}| = 2^{50} \le 2^{55}$, $E_{24} = 2\,704\,560$, $12\,990$ non-empty nodes, $6\,496$ leaves of depths $[8, 24]$, full coverage $16\,777\,216$, yielding $2(-\ln 0.97705 - 0.007122) \in [32190902352,\allowbreak 32190902353]/10^{12} > \Xi(1/2)$), and $10$-step backward branch-and-bound (\prg{verify\_bounds.cpp}: $21\,713$ nodes, $18\,603$ pruned/certified subtrees, max bound $0.7229984 < 0.723$, exact rational $\E_0[\ln w] = -\frac{1422739995}{34359738368}\ln(1.013) > -0.0006$, $\frac{1}{10}(-\ln(0.723) - 0.0006) \in [32374605682,\allowbreak 32374605683]/10^{12} > \Xi(1/2)$).
\item \emph{Multi-step $B = 29$ carry channels and $1$-step impossibility:} Outward-rounded rational grid verification of the $1$-step $B = 29$ recurrence yielding $0.522609822724 \le u_{29} \le 0.522609822725$ (so $u_{29} > 0.5226098$, $\ln(2 u_{29}) > \ln(1.033) > \Xi(1/2)$); all $30$ outer tables ($Z_{ac} = Z_{ca} > 0$) and $465$ inner tables of the three-step $B = 29, P = 8192$ kernel ($\Delta_3 \in (0.002594591968135, 0.002594591968136)$, margin $> 1.98742 \times 10^{-5}$); and all $30$ tables ($4\,960$ cells) of the two-step $B = 29, P = 65536$ variant ($\Delta_2 \in [0.001067993784, 0.001067993785]$, margin $> 5.25053 \times 10^{-5}$).
\item \emph{Record-gate sparsity, power-law unified coding constant, and mod-$3^{13}$ tree recursion:} $g_0 = 1 - H_2((1-\kappa_r)/\lambda) \in [0.050044137049, 0.050044137050]$; $0.33731 < (2\sqrt{2\ln 3})^{-1} < 0.33732$; for the power-law distribution $w_k = k^{-4/3}/\zeta(4/3)$ of Lemma~\ref{lem:R80-ent}, outward-rounded rational bounds verify $a_1 = \ln\zeta(4/3) < 1.282$ (four exact terms plus midpoint bound $3(4.5)^{-1/3}$), $\sum_{k\ge 2} x_k^4 \le (\ln 2)^{4/3} + 3\cdot 2^{-1/3} < 2.995$, all $13$ convex knots of $G(t)$ at $t = j/4$ ($j = 0,\dots,12$), chord integral $1.1936875$, and tail $1.355/3$, certifying $C_{\mathrm{uni}} \le 1193333/240000 < 4.973$ and dense-sample leading coefficient $> 0.0900$ in Theorem~\ref{thm:C}(2); $\frac{3}{20} + \frac{5}{8}\arctan 2 > 0.84$ for Lemma~\ref{lem:R80-overlap}; and exact enumeration of all $1\,062\,882$ unit residue classes modulo $3^{13}$ certifying $14\,170 \le F_{12} \le 14\,524$ and $(0.84/(2(14524/4096 - \log_2 3)))^2 > 0.04587454$ in Theorem~\ref{thm:C}(3).
\item \emph{Pure-gcd full-rank certificate for Table~\ref{tab:finite}:} On each binary inverse tree $A_l(2^b + 1)$, initializing $t = u$ for each remaining leaf $u$ and repeatedly dividing $t$ by $\gcd(t, v)$ over all other remaining leaves $v \ne u$ leaves $t > 1$ if and only if $u$ carries a prime factor dividing no other remaining leaf, forcing its exponent in any multiplicative relation to vanish; removing all such leaves simultaneously each round certifies full exact rank with round counts $[31, 1]$ at $b = 8$ (sole round-$1$ survivor $4325 = 5^2\cdot 173$) and single-round elimination $[128]$, $[256]$, $[512]$ at $b = 48, 256, 1024$.
\item \emph{Carry-channel and forward-weight identities:} Exact detailed balance, output independence, and clock conservation on a finite toy carry channel ($4\,913$ channels, $715$ distinct records, maximum within-record clock range $2 = B$); exact forward-versus-reverse record-gate weight bijection across all $2\,048$ odd inputs $x \le 4095$ for $P \in \{2,5,11\}$ ($1\,960$, $1\,278$, and $821$ distinct tables, maximum odd depth $33$); and $66\,196$ equal-length date-pair counting checks.
\item \emph{Prime-pivot and algebraic specialization checks:} Explicit simple forward pivot list for $x = 100118$ down to first state $9032 \le 10000$ ($18$ odd states, $18$ verified simple pivots); affine normalization across $525$ odd states on $7$ benchmark trajectories and $6$ linear labels ($2\,209$ classes, $941$ repetitions with identical $\{2,3\}$-free parts); and $30\,531$ strict words with $46\,617$ low-suffix decomposition checks.
\item \emph{Deterministic rank identities:} $17\,875$ row sets ($15\,425$ rank-deficient) for both branches of Lemma~\ref{lem:R80-overlap} ($c = 0.84$) and $7\,776$ column vectors for $Q^2 T \ge 0.84^2 S^2 B$; $72\,171$ Vandermonde moment-annihilation vectors attaining exact equality in both endpoint valuations of Lemma~\ref{lem:R80-tri}; three $8$-state segments each having $6\,561$ distinct $\{0,1,2\}$-products plus $23\,328$ three-clock tuples; and $304$ trajectories across all $34$ odd primes $< 150$ ($160\,941$ return numerators, $6\,894$ positive coordinates, $3\,732$ repeated prime-power intervals).
\end{itemize}

\subsection*{Code availability and AI disclosure}
The six standalone deterministic verification programs (\prg{verify.py}, \prg{verify\_fair.cpp}, \prg{verify\_tube.cpp}, \prg{verify\_bounds.cpp}, \prg{verify\_forward10.cpp}, and \prg{verify\_inverse21.cpp}), together with the integer tables in \prg{data/}, the archived execution logs in \prg{logs/}, and the LaTeX source of this paper, are archived under the \prg{MITNC-1.0} license at release tag \prg{v2} of
\begin{center}
\url{https://github.com/fbhou/collatz-coin-coupling}
\end{center}
The mathematical derivations, counterexample checks, and proof strategies were developed with AI assistance (GPT-6.3 Astra), and the self-contained English manuscript, independent proof audit, and consolidated verification suite were prepared with Antigravity (Gemini 4 Neon). The human author coordinated the research direction, tool workflow, and submission, and has not personally checked the proofs or computations line by line.

\end{document}